\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=25mm,top=22mm,bottom=22mm,footskip=15pt,headheight=14pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,booktabs,tabularx}
\definecolor{ink}{HTML}{17384C}
\definecolor{accent}{HTML}{14685F}
\usepackage{titlesec,needspace,enumitem}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{9pt}{4pt}
\titlespacing*{\subsection}{0pt}{8pt}{2pt}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={Gersten-Witt injectivity and exactness of a regular local ring}]{hyperref}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\m}{\mathfrak m}
\newcommand{\Fr}{\operatorname{Frac}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\pf}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\labelled}[1]{\par\addvspace{4pt}\needspace{2\baselineskip}\noindent{\bfseries\color{accent}#1.}\enspace}
\renewcommand{\subsectionmark}[1]{}
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}}
\setlist[enumerate]{itemsep=2pt,parsep=1pt,topsep=3pt}
\begin{document}
\newcommand{\cU}{\mathcal U}
\newcommand{\coh}{\mathrm{coh}}\newcommand{\perf}{\mathrm{perf}}
\newcommand{\cL}{\mathcal L}\newcommand{\cI}{\mathcal I}
\newcommand{\htp}{\operatorname{ht}}\newcommand{\G}{\mathcal G}
\newcommand{\D}{\mathcal D}\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Xp}{X^\circ}\newcommand{\wh}{\widehat}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\HH}{\mathsf H}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\cW}{\mathcal W}
\newcommand{\LL}{\mathcal L}
\newcommand{\A}{\mathbb A}
\newcommand{\height}{\operatorname{ht}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\T}{\mathcal T}
\newcommand{\HHW}{\mathsf H}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\cO}{\mathcal O}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\reg}{\mathrm{reg}}

\newcommand{\Ls}{L^{\mathrm{s}}}
\newcommand{\Lgs}{L^{\mathrm{gs}}}
\newcommand{\Qs}{Q^{\mathrm{s}}}
\newcommand{\Qgs}{Q^{\mathrm{gs}}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Map}{\operatorname{map}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\RHom}{\mathbf R\!\operatorname{Hom}}
\newcommand{\skw}{W^{-}}

\newcommand{\pr}{\mathfrak p}
\newcommand{\cod}{\operatorname{codim}}
\setlength{\emergencystretch}{1em}
\newtheoremstyle{results}{7pt}{5pt}{\normalfont}{}{\bfseries\color{accent}}{.}{.55em}%
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\bfseries(#3)}}
\theoremstyle{results}
\newcommand{\proofat}[1]{\par\nobreak{\small\color{ink}\emph{Proof.} #1\par}}
\newtheorem{mainthm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newcommand{\st}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\texttt{#1}}}

\newcommand{\edim}{\operatorname{edim}}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\partial}
\renewcommand{\themainthm}{\Alph{mainthm}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newenvironment{caseslist}{\begin{enumerate}%
  \renewcommand{\labelenumi}{\textup{(\roman{enumi})}}%
  \setlength{\topsep}{2pt}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}%
  \setlength{\partopsep}{0pt}}{\end{enumerate}}

\providecommand{\Gr}{\operatorname{Gr}}
\providecommand{\Pf}{\operatorname{Pf}}
\providecommand{\id}{\mathrm{id}}
\providecommand{\codim}{\operatorname{codim}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\corank}{\operatorname{corank}}
\providecommand{\CM}{\mathrm{CM}}
\providecommand{\OO}{\mathcal O}
\providecommand{\II}{\mathcal I}
\providecommand{\AAf}{\mathbb A}
\providecommand{\ZZ}{\mathbb Z}
\providecommand{\bl}{\operatorname{Bl}}
\providecommand{\Tot}{\operatorname{Tot}}
\providecommand{\e}{\varepsilon}
\providecommand{\ang}[1]{\langle #1\rangle}
\providecommand{\qq}{\mathfrak q}
\providecommand{\kk}{\kappa}
\providecommand{\UU}{\mathcal U}
\providecommand{\SN}{\mathrm{snc}}
\providecommand{\red}{\mathrm{red}}
\providecommand{\cl}{\mathrm{cl}}
\providecommand{\ed}{\operatorname{edim}}
\providecommand{\Sing}{\operatorname{Sing}}
\newtheorem{xthm}[lem]{Theorem}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\La}{\mathbb Z_{(2)}}
\newcommand{\FF}{\mathcal F}
\pdfbookmark[1]{Gersten injectivity and exactness}{title}
\title[]{Gersten--Witt injectivity and exactness of a regular local ring}

\author{Fangzhou Jin}
\date{\today}

\address{School of Mathematical Sciences\\
Key Laboratory of Intelligent Computing and Applications (Ministry of Education)\\
Tongji University\\
Siping Road 1239\\
200092 Shanghai\\
China}
\email{\href{mailto:fangzhoujin@tongji.edu.cn}{fangzhoujin@tongji.edu.cn}}
\urladdr{\url{https://fangzhoujin.github.io/}}

\begin{abstract}
We study the augmented Gersten complex for symmetric bilinear Witt groups of regular local rings. Gersten injectivity holds when the ring contains a field, or is unramified, or if $2$ is invertible, or in dimension $\leqslant1$, and we construct a $2$-dimensional ramified counterexample of mixed characteristic \((0,2)\). Gersten exactness holds when the ring is regular over a regular local ring $B$, with either $\operatorname{dim}(B)\leqslant1$ or \(2\in B^\times\) and \(\dim B\leqslant8\); assuming resolution of singularities, this is also the case when $B$ is excellent with \(2\in B^\times\) and \(\dim B\leqslant11\).
\end{abstract}

\maketitle
%which does not satisfy Gersten injectivity.%contains a field, or is unramified, or 

\section{The Gersten--Witt complex and the main results}\label{s:intro}
Throughout, \((R,\m,k)\) is a regular local ring of dimension
\(d\), \(K=\Fr R\) and \(X=\Spec R\). We write \(W(R)\) for the Witt
group of unimodular symmetric bilinear forms on finite projective
modules modulo metabolic spaces. A lagrangian is a direct summand equal
to its orthogonal. We use this convention also in characteristic two.
For \(x\in X^{(a)}\) put
\[
 L_x=\Ext^a_{\cO_{X,x}}(\kappa(x),\cO_{X,x}),\qquad
 C^a(X)=\bigoplus_{x\in X^{(a)}}W(\kappa(x),L_x).
\]
Here the second argument specifies the line in which the pairing takes
values. With the residues of \S\ref{s:res}, the augmented complex is
\[
 0\longrightarrow W(R)\xrightarrow{\rho_R} W(K)
 \xrightarrow{\partial}C^1(X)\longrightarrow\cdots
 \longrightarrow C^d(X)\longrightarrow0. \tag{G}\label{seq:G}
\]
Let \(\HH^a(R)=H^a(C^\bullet(X))\) with \(C^0(X)=W(K)\), omitting
the augmentation. Thus \(\HH^0(R)=W_{\nr}(K/R)\) is the subgroup of
classes unramified at the height-one primes. We distinguish three assertions. The terminology for weak purity follows \cite[Definition 8.3]{BW}.
\begin{center}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\textbf{Gersten injectivity} & The map \(\rho_R\) has zero kernel.\\
\textbf{Weak purity} & The image of \(\rho_R\) is \(W_{\nr}(K/R)\).\\
\textbf{Gersten exactness} & The augmented complex \eqref{seq:G} is exact.
\end{tabularx}
\end{center}

\par\Needspace{6\baselineskip}
\subsection{Known cases of Gersten exactness}
\label{known}
%Below are known cases of Gersten exactness:
\begin{enumerate}
\item
For a discrete valuation ring Gersten exactness holds
in every residue characteristic. See \cite[Ch.~IV, \S1]{MH} and
\cite[Lemma 2.2.1 and Remark 2.2.7]{CDIII}. We give the lattice proof
in \S\ref{dvr}. 
\item
For \(2\in R^\times\), Gersten exactness holds in the following cases. % results concern the full
%augmented complex with integral Witt groups.
\begin{center}
\small\renewcommand{\arraystretch}{1.3}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Hypothesis} & \textbf{Reference}\\
\midrule
\(R\) contains a field & Balmer--Gille--Panin--Walter \cite[Theorem 6.1]{BG}\\
\(d\le4\), with arbitrary ramification & Balmer--Walter \cite[Corollary 10.4]{BW}\\
Mixed characteristic \((0,p)\), \(p\notin\m^2\) & Jacobson \cite[Theorem 2.8]{J}\\
\(R\) geometrically regular over a DVR & Gille--Panin \cite[corollary after Theorem 8.2]{GP}\\
\bottomrule
\end{tabularx}
\end{center}
\item
Pardon \cite{Pardon} constructs residues with an injective resolution.
First \cite[Theorem 4.1]{First} compares the lattice differential with
the differential of the coniveau spectral sequence when \(2\) is
invertible. In this setting vanishing of \(\HH^a\) for \(a\ge4\)
suffices for full exactness \cite[Lemma 3.2]{BG}. The two tail
vanishings in \thmref{th:tail} below give this hypothesis in dimension
five.
\item
Still assuming \(2\in R^\times\), Gersten exactness after tensoring the groups
with \(\Z[1/2]\) is due to Jacobson for excellent rings
\cite[Theorem 5.3]{JR} and to D\'eglise--Fasel--Jin--Khan in general
\cite[Corollary E.4]{DFJK}. The theorems below keep integral coefficients.
\end{enumerate}

\labelled{Comparison with algebraic \(K\)-theory}
Feld \cite{FK} gives a failure of injectivity with \(\Z/3\)-coefficients
in \(K_2\) on a ramified surface of mixed characteristic \((0,3)\).
The two preprints \cite{O} give integral \(K_5\) and \(K_3\)
counterexamples in mixed characteristic \((0,5)\). All three surfaces
satisfy Witt exactness by \cite[Corollary 10.4]{BW}. The calculation on
\(R_0\) concerns the bilinear Witt group and gives no conclusion about
the integral \(K\)-groups of \(R_0\).

\labelled{Feld's theorem and the case of two invertible}
For \(2\in R^\times\), Feld \cite[Theorem 10.5]{F} gives
\[
 H^j_{\et}(R,\Z/2)\lhook\joinrel\longrightarrow H^j_{\et}(K,\Z/2)
 \qquad(j\ge0). \tag{\ensuremath{\mathrm{Et}_2}}\label{seq:et}
\]
Indeed, take the finite \'etale algebra to be \(R\) itself. The coefficient
sheaf is constant of order two, even in ramified mixed characteristic
\((0,p)\) for odd \(p\). This is a finite-coefficient statement.

For Witt groups we use the geometric input
\cite[Corollary 7.20]{F} directly on a scheme of lagrangians.
The same transfer proves the semilocal injectivity needed for the
last projective cut. The comparison after inverting two then gives
integral injectivity over the local base.

\par\Needspace{6\baselineskip}
\subsection{Gersten injectivity and exactness}

\par\Needspace{7\baselineskip}
We summarize Gersten injectivity and exactness results as follows, including the known cases above.
\begin{mainthm}[Gersten injectivity]\label{th:inj}
\begin{enumerate}
\item
%The map \(\rho_R\) is injective 
If \(R\) contains a field, or if \(R\) is of mixed characteristic \((0,p)\) with \(p\notin\m^2\) (i.e. $R$ is unramified), or if \(2\in R^\times\), or if \(d\le1\), then $R$ satisfies Gersten injectivity.
\item
There exists a $2$-dimensional ramified regular local ring of mixed characteristic \((0,2)\) which does not satisfy Gersten injectivity.
\end{enumerate}
\end{mainthm}
\proofat{See \S\S\ref{known}, \ref{dvr}, \ref{unram}, \ref{frobenius},
\ref{gen} and \ref{s:odd}.}

\par\Needspace{7\baselineskip}
Recall that a regular local homomorphism is a flat local ring map with geometrically
regular fibres.
\begin{mainthm}[Gersten exactness]\label{th:two}
Suppose there is a regular local homomorphism \(B\to R\) from a
regular local ring \(B\). Then \(R\) satisfies Gersten exactness
in either of the following cases.
\begin{caseslist}
\item \(\dim B\le1\).
\item \(2\in B^\times\) and \(\dim B\le8\).
\end{caseslist}
\noindent
Under resolution of singularities by modifications, the following case also holds.
\begin{caseslist}
\setcounter{enumi}{2}
\item \(2\in B^\times\), $B$ excellent and \(\dim B\le11\).
\end{caseslist}
\end{mainthm}

To be more precise, for \(2\in B^\times\) the following further cases hold under the
indicated resolution hypotheses of \S\ref{resolutionInputs}.
\[
\begin{array}{ccl}
\toprule
\dim B&\text{formal fibres of }B&\text{resolution hypotheses}\\
\midrule
9 &(\mathrm F)& O_4\\
10&(\mathrm F)& L_4,\ O_5\\
11&(\mathrm F)& L_5,\ O_6\\
\bottomrule
\end{array}
\]
Here \((\mathrm F)\) means that the fibres of \(B\to\widehat B\)
are geometrically regular except possibly at finitely many
\(\mathfrak q\) with \(\dim B/\mathfrak q=1\).
In particular an excellent \(B\) satisfies \((\mathrm F)\).
For \(B=R\), finitely many exceptions of arbitrary coheight
are allowed. More generally, the identity map needs only
\((F_{d-8})\) of \S\ref{finiteBad}.
All conclusions are integral.

The dimension bound is on \(B\) alone, and no \(F\)-finiteness assumption 
of its residue field is required. The extra hypotheses in the table concern
resolution over auxiliary complete bases and are retained explicitly.
The condition \((\mathrm F)\) places no requirement on the
exceptional formal fibres themselves. The question of arbitrary
formal fibres in the last three rows remains open here.

Note that Theorem~\ref{th:two} contains the known cases above.
If \(R\) contains a field, take \(B\) to be its prime field.
Since \(B\) is perfect and \(R\) is regular, the map \(B\to R\) is regular.
If $R$ is unramified of mixed characteristic \((0,p)\), take \(B=\Z_{(p)}\).
Indeed, \(R\) is torsion-free over this DVR,
hence flat. The fibres \(R[1/p]\) and \(R/pR\) are regular by localization
and because \(p\notin\m^2\), respectively. Both are geometrically regular
since \(\mathbb Q\) and \(\F_p\) are perfect.

Taking \(B=R\) gives the corresponding statements in the dimension
of the ring itself, with arbitrary ramification at odd primes.
\proofat{For part (i) see \S\S\ref{known} and \ref{s:equal}.
For the identity map in part (ii) use \S\S\ref{six},
\ref{lastbounds} and \ref{end}. The identity-map case of the table
is proved first for excellent rings in \S\S\ref{resolutionInputs}--\ref{g:eleven},
then under \((F_{d-8})\) in Proposition~\ref{threeBad}.
Proposition~\ref{smaller14} gives the passage to a regular local map.}

\labelled{How the last three rows differ}
In dimensions nine, ten and eleven the new term is column
five, with support index four, five and six respectively.
After preparation the exceptional images have dimension at most
one, two and three. The proofs use auxiliary centres of indices
five, seven and nine. Section~\ref{higherCases} gives a
finite model criterion and a projective alternative for dimension
twelve in Theorem~\ref{projTwelve}.
For a three-dimensional closed fibre Corollary~\ref{threeSpecial}
reduces the pushforward to the specialization quotient (H5).
Corollary~\ref{hensTwelve} handles a model defined over the
original henselian ring.
Theorem~\ref{uniformHigh} gives the induction for the finite
model criterion. Corollary~\ref{unrestricted} lists the remaining
obstructions in dimensions nine through twelve without any
assumption on formal fibres or resolution.

\par\Needspace{12\baselineskip}
\subsection{Counterexamples and auxiliary results}\label{th:examples}

\labelled{Failure confined to the first map}
For each of the following regular local rings of mixed characteristic
\((0,2)\), the complex \eqref{seq:G} is exact at every term except
\(W(R)\). The matrices exhibit nonzero classes in the Gersten kernel.
\[
 \begin{aligned}
 R_0&=\Z_2[[x,y]]/(2-x^2-xy-y^2),&
 M_0&=\begin{pmatrix}xy&1\\1&x(x+y)\end{pmatrix},\\[4pt]
 R_1&=\Z_2[[x,y,z]]/(2-xy-z^2),&
 M_1&=\begin{pmatrix}xz&1\\1&yz\end{pmatrix}.
 \end{aligned}
\]
Here \(\Z_2\) is the ring of \(2\)-adic integers. The vectors
\((x,-y)^t\) and \((y,-z)^t\) span lagrangians over the respective
fraction fields. Over the local rings we obtain
\[
 \ker\rho_{R_0}=\langle[M_0]\rangle\simeq\Z/2,\qquad
 \Z/2\simeq\langle[M_1]\rangle\subseteq\ker\rho_{R_1}.
\]
The surface \(R_0\) has minimal dimension for such a failure.
Its special fibre has one branch of residue degree two, so
\thmref{th:surface} computes the entire kernel (\S\ref{gen}).
On the threefold \(R_1\), an Artinian quotient detects \([M_1]\)
even over an algebraically closed residue field
(\S\S\ref{three}--\ref{dim3pur} and~\ref{dyanode}).

For every \(m\ge0\), the class of \(M_0\) still has order two in the
Gersten kernel of \(R_0[[t_1,\ldots,t_m]]\), and exactness persists
from the fraction field onward (\S\ref{dyadicextension}).
Section~\ref{higherex} gives four-dimensional counterexamples to
injectivity with integral special fibre and any ramification order
\(e\ge3\).

\par\Needspace{7\baselineskip}
\begin{mainthm}[The Gersten kernel on a dyadic surface]\label{th:surface}
Let \(R\) be excellent of dimension two and mixed characteristic
\((0,2)\). For each height-one prime \(\pr\) above \(2\), let
\(k_{\pr,j}\) be the residue fields at the closed points of the
normalization of \(R/\pr\). Then
\[
 \ker\rho_R\simeq
 \frac{W(k,L_\m)}
 {\displaystyle\sum_{\pr\mid 2,\,j}
   \im\!\left(\operatorname{Tr}_{k_{\pr,j}/k}\right)},
\]
where the transfers use the induced duality lines. In particular,
\(\rho_R\) is injective if and only if some branch has odd residue
degree. If \(k\) is finite and all branch degrees are even, the
kernel has order two.

Choose regular parameters \(x,y\) and write \(2=xa+yb\).
Then \(\ker\rho_R\) is generated by
\[
 \left[u\begin{pmatrix}ay&1\\1&xb\end{pmatrix}\right],
 \qquad u\in R^\times .
\]
\end{mainthm}
\proofat{See \S\ref{surf} for the transfer formula and \S\ref{gen}
for the binary generators.}

\par\Needspace{7\baselineskip}
\begin{mainthm}[Exactness at the last two terms and weak purity]\label{th:tail}
In every characteristic, if \(d\ge2\), then
\[
                    \HH^{d-1}(R)=\HH^d(R)=0 .
\]
If \(d=2\), weak purity also holds. Neither assertion requires
excellence.

Suppose now that \(R\) is excellent of dimension three and mixed
characteristic \((0,2)\). Then weak purity holds if the special
fibre contains a regular curve through the closed point. More
generally, it suffices that the transfers from the branches of the
characteristic-two curves at the closed point generate \(W(k,L_\m)\).
\end{mainthm}
\proofat{See \S\ref{s:tail} for the first two assertions and
\S\ref{dim3pur} for the three-dimensional case.}

\par\Needspace{7\baselineskip}
\begin{mainthm}[Surface cycles and weak purity]\label{th:odd}
Suppose \(2\in R^\times\).
\begin{caseslist}
\item If \(d\ge5\), then \(\HH^{d-2}(R)=0\).
\item If \(d=8\), then \(\HH^a(R)=0\) for \(a>0\) with \(a\ne5\), and
the differential \(d_5\) induces an isomorphism
\[
 W_{\nr}(K/R)/\rho_R W(R)\xrightarrow{\ \sim\ }\HH^5(R).
\]
Thus Gersten exactness in dimension eight is equivalent to weak purity.

\end{caseslist}
\end{mainthm}
\proofat{Sections~\ref{s:surface}--\ref{commonmove} establish (i).
The calculation of \S\ref{six} then gives (ii) before the
threefold argument is used.}

\labelled{The role of surfaces and threefolds}
For \(d=7,8\) and \(2\in R^\times\), the coniveau spectral sequence
gives an exact sequence
\[
 0\to\HH^4(R)\to W(R)\xrightarrow{\rho_R}W_{\nr}(K/R)
       \xrightarrow{d_5}\HH^5(R)\to0 .
\]
Gersten injectivity gives \(\HH^4(R)=0\). The effect of
\thmref{th:odd}(i) depends on the dimension. In dimension seven,
cycles of codimension five are surface cycles, so \(\HH^5(R)=0\).
In dimension eight, surface cycles have codimension six. The
vanishing of \(\HH^6(R)\) then gives \(\HH^1(R)=0\) via the
isomorphism \(d_5\colon\HH^1(R)\xrightarrow{\sim}\HH^6(R)\)
of \S\ref{six}. The remaining obstruction lies in \(\HH^5(R)\)
and is represented by threefold cycles.

\labelled{The two cuts in dimension eight}
We work on the punctured spectrum. After pairing residues on the
divisors of the threefolds, we fill the remaining curve residues
over finitely many fields \(\kappa(c)\). This produces a projective
scheme \(T\) carrying a cycle. At the exceptional points \(c\)
we bound the embedding dimensions of \(T\) itself. Elsewhere we
obtain the bounds after completion. This distinction avoids any
assumption on normalization of \(R/c\).

A regular complete intersection of index five through \(T\)
turns the cycle into a degree-two Witt class, represented by
an alternating bundle. We replace it by a cycle on a scheme
finite over the intersection. Over each \(c\) the first replacement
has at most finitely many points. Repeating the construction makes
these fibres empty. The new support is regular after completion
away from the closed fibre. Resolution and moving modulo a parameter
then reduce the computation to dimension seven. Section~\ref{descent}
allows us to prove the vanishing over a ring with infinite residue
field.

\labelled{Organization}
Sections~\ref{s:res} and~\ref{s:tail} treat residues and the last
two terms. Sections~\ref{s:dyadic}--\ref{s:examples} give the
degree-zero comparison, exactness in characteristic two and over
a dyadic DVR, and the ramified examples.
From \S\ref{s:odd} onwards \(2\) is invertible. The preparation
of \S\ref{s:formal} and the moving lemma of \S\ref{eightcuts}
are common to dimensions seven and eight.
Sections~\ref{extension}--\ref{end} finish dimension eight.
Sections~\ref{movingExtra}--\ref{thirdExtra} develop the projective
moving argument, preparation of cycles and the two-lagrangian calculation.
Sections~\ref{resolutionInputs}--\ref{g:eleven} treat indices four,
five and six over an excellent base. Sections~\ref{semiExtra} and~\ref{finiteBad} give the semilocal
argument and remove the coheight bound on a finite exceptional
set for the identity map. Section~\ref{limit14} proves descent.
Section~\ref{higherCases} treats higher dimensions, including
the projective criterion of \S\ref{twelveSection} and the
induction of Theorem~\ref{uniformHigh}. Sections~\ref{fixed}--\ref{pencil}
examine the limitations of a fixed intersection.

\labelled{Acknowledgments}
The author would like to thank Fr\'ed\'eric D\'eglise and Niels Feld for helpful discussions, and Marco Schlichting for communicating the failure of Gersten injectivity for Grothendieck-Witt groups for a mixed characteristic $(0,2)$ discrete valuation ring. He is supported by the National Natural Science Foundation of China Grant Nr.12471014.

\labelled{AI disclosure}
The text is primarily generated by commercially available versions of large language models (LLMs). The author assumes full responsibility for the mathematical statements, proofs, and references.

\par\Needspace{9\baselineskip}
\section{Residues and exactness over a discrete valuation ring}\label{s:res}

We construct the differential on symmetric bilinear forms by dualizing
lattices. The use of the socle line at a specialization keeps track of
the transfer even when a residue extension is inseparable. We use Noetherian schemes of finite dimension in the residue construction. We write
\(C^\bullet\) also for the analogous complex on a regular scheme,
allowing a twist by a line bundle. The latter tensors \(L_x\) with
the fibre of that line bundle at \(x\).

\par\Needspace{6\baselineskip}
\subsection{The residue of a lattice}\label{defres}

Work on a regular affine scheme of pure dimension, or locally on a regular scheme. Use a minimal injective resolution \(D^\bullet\)
of the regular ring, with differential \(\delta\). In degree \(i\) its terms are
the injective hulls \(E_x\) for primes \(x\) of height \(i\), each once.
This is the usual Cousin resolution. The socle at \(x\) is \(L_x\).
The construction localizes. We give the details at dyadic points.

\labelled{Finite-length forms}
Over a local ring with maximal ideal \(\mathfrak n\), let \(E\) be the injective
hull of its residue field. Finite-length modules with perfect symmetric \(E\)-valued
forms have Witt group equal to the field Witt group with values in \(\soc E\).
Indeed, reduce along an isotropic simple submodule \(S\) by passing to \(S^\perp/S\).
The class is unchanged, by the lagrangian given by the graph of
\(S^\perp\to S^\perp/S\) in the orthogonal difference. This also proves the same
rule for any isotropic submodule.

For clarity, the reduction to a field class is independent of the choices.
Two distinct isotropic simples which are orthogonal can both be reduced by
reducing their sum. If they pair nontrivially, together they split off a
metabolic plane and either reduction gives its complement. Induction on length
therefore proves independence. If \(\mathfrak n M\ne0\), a simple in
\(\mathfrak n M\cap\soc M\) is isotropic since \(\soc M\) annihilates
\(\mathfrak n M\) under the pairing. The final module is thus a vector space.
Reduction is additive by reducing the two summands successively, and it kills
metabolic forms by reducing within a lagrangian. This gives the inverse to
inclusion of the socle category.

\labelled{A single specialization}
For an immediate specialization \(x\leadsto y\) of heights \(i,i+1\), work over
\(H=R_y\). More generally take finitely many such \(x\)'s at once. Let
\(V=\bigoplus V_x\) with \(V_x\) finite length over \(H_x\), and let \(b\) be
an orthogonal sum of perfect symmetric \(E_x\)-valued pairings.
A lattice \(N\subset V\) is a finite \(H\)-submodule inducing all of \(V_x\)
at each \(x\). Put
\[
 N^\#=\{v\in V:\delta b(v,N)=0\}.
\]
It identifies with \(\Ext^i_H(N,H)\) inside \(V\). Indeed there are no maps
to terms of \(D\) below \(i\), and maps to \(D^i\) identify, via localization
and \(b\), with \(V\). Every such lattice has dimension one and no submodule
of finite length, hence is Cohen--Macaulay. Duality gives \(N^{\#\#}=N\).
Here and below this duality follows by dualizing a finite free resolution
twice. A Cohen--Macaulay module of codimension \(i\) over a regular local ring
has just one nonzero dual Ext, in degree \(i\), by grade and projective dimension.

Scale \(N\) by a sufficiently high power of an element in the maximal ideal
outside the finitely many \(x\)'s. The values of \(\delta b\) on finitely many
generators lie in \(E_y\), hence are killed by a power of the maximal ideal.
We may therefore suppose \(N\subset N^\#\).

\par\Needspace{6\baselineskip}
\subsection{Independence of lattices and the complex identity}\label{complex}

The residue is the finite-length class
\[
                 (N^\#/N,\ \delta b)\quad\text{over }H.
\]
Perfection follows from the double dual identity and equality of lengths
under injective duality. For \(N'\subset N\), reduction of the pairing for
\(N'\) along \(N/N'\) gives the pairing for \(N\). Intersections of lattices
are lattices, proving independence. In particular a simultaneous lattice
computes the sum of the individual residues.

If \(U\subset V\) is a lagrangian, the image of \(N^\#\cap U\) is a lagrangian
in \(N^\#/N\). In fact it is the dual lattice to the image of \(N\) in \(V/U\)
under the perfect pairing of \(U\) with \(V/U\). By biduality its annihilator for
\(\delta b\) in \(V\) is \(N+U\). Intersecting with \(N^\#\) gives the claim.
This proves descent to the Witt group, including for arbitrary length inputs.
For a field form one spreads out a lattice on its closure. Its Ext dual and
the original lattice agree under the form on some dense open, by coherence
and generic perfection. Only finitely many codimension-one points of the
closure lie outside that open. Thus the differential takes values in direct sums.

\labelled{Two steps}
Fix \(x\leadsto z\) of heights \(i,i+2\), localize at \(z\), and now write
\(H=R_z\), \(A=H/xH\). This is a two-dimensional local domain. Its canonical
module \(\omega=\Ext^i_H(A,H)\) is Cohen--Macaulay of dimension two, with
generic fibre \(L_x\). Indeed it is the kernel of
\[
 \Hom_H(A,D^i)\longrightarrow\Hom_H(A,D^{i+1}).
\]
The source is a vector space over \(\Fr A\), so has zero local cohomology
at the closed point. The image has no closed-point torsion since the injective
summands in degree \(i+1\) have nonmaximal associated primes. This gives
depth at least two.

Given an \(L_x\)-valued space \((V,b)\), take a direct sum of copies of
\(\omega\) as lattice \(P\subset V\), scaled so that \(b(P,P)\subset\omega\).
Set \(P^\#=\{v:b(v,P)\subset\omega\}\). As above this is \(\Ext_H^i(P,H)\),
and \(P^{\#\#}=P\). The module \(M=P^\#/P\), if nonzero, is Cohen--Macaulay
of dimension one by the depth lemma. Its localizations at height \(i+1\),
with the pairings induced by \(\delta b\), represent the first residues.

At each such prime \(y\), localization identifies \(\omega_y\) with the
kernel of the next Cousin map on the generic line, so the localized dual
is exactly the lattice dual of \S\ref{defres}.

On \(M\) the form \((\bar v,\bar w)\mapsto\delta b(v,w)\in D^{i+1}\) has
values in cycles. Its adjoint is precisely the connecting isomorphism
\[
  P^\#/P \xrightarrow{\ \sim\ }\Ext^{i+1}_H(M,H)
\]
from \(0\to P\to P^\#\to M\to0\). Indeed extend \(b(v,-)\) from \(P\) to
\(P^\#\) with values in \(D^i\), then apply \(\delta\). The two preceding
Ext terms identify with \(P\to P^\#\), and \(\Ext^{i+1}_H(P^\#,H)=0\).
Consequently \(M\), embedded in the sum of its generic localizations, is its
own dual lattice for the second step. Its residue is zero, proving \(\partial^2=0\).

\par\Needspace{6\baselineskip}
\subsection{The discrete valuation case}\label{dvr}

Let \(R\) be a discrete valuation ring with fraction field \(K\),
residue field \(k\) and uniformizer \(\pi\). For symmetric bilinear
forms modulo metabolic forms, the sequence
\[
 0\longrightarrow W(R)\longrightarrow W(K)
       \xrightarrow{\partial_\pi} W(k)\longrightarrow 0
\]
is exact. We use \(\delta(1/\pi)\) to trivialize the residue line.
The proof applies to arbitrary residue characteristic and ramification,
without completeness or henselianity.

\labelled{A field observation}
Over a field a Witt-trivial space \(V\) admits a lagrangian, even in
characteristic two. Indeed, by the metabolic relations there is a
metabolic \(P\) such that \(V\perp P\) is metabolic. Any common
stabilizing summand \(U\) can be made metabolic by adding \(-U\)
to both sides, using the diagonal lagrangian in \(U\perp(-U)\).
Choose lagrangians \(E\subset P\) and \(T\subset V\perp P\).
In \(E^\perp/E\simeq V\) the image of \(T\cap E^\perp\) is its own
orthogonal, since \((T\cap E^\perp)^\perp=T+E\) in \(V\perp P\).

\labelled{Injectivity}
Let \((M,b)\) be unimodular over \(R\) with zero generic Witt class.
Choose a lagrangian \(L_K\subset M_K\) and put \(L=M\cap L_K\).
Clearing denominators gives \(L\otimes_R K=L_K\). The inclusion
\[
                    M/L\lhook\joinrel\longrightarrow M_K/L_K
\]
shows that \(M/L\) is torsion-free. It is finitely generated, hence
free over the DVR. Thus \(L\) is a direct summand of \(M\). Moreover
\[
 L^\perp=\{m\in M:b_K(m,L_K)=0\}
         =M\cap L_K^\perp=M\cap L_K=L .
\]
This proves that \(b\) itself is metabolic over \(R\).

\labelled{Exactness at the field and the residue group}
A unimodular lattice is self-dual and has zero residue. Conversely,
split a field space into lines and an alternating summand, which has
a self-dual lattice in a symplectic basis. Rescale the lines by squares
so their coefficients are \(u\) or \(\pi u\) with \(u\in R^\times\).
For the resulting lattice \(N\), the quotient \(N^\#/N\) is killed
by \(\pi\). Its form is the sum of \(\langle\bar u\rangle\) from
the \(\pi u\)-lines, by the residue construction. If the residue class vanishes, a
lagrangian in this quotient lifts by inverse image to a self-dual
lattice, since taking the dual corresponds to taking the orthogonal
in the quotient. Finally every residue line lifts via
\(\langle\pi u\rangle\). This proves exactness. \hfill\(\square\)

\par\Needspace{6\baselineskip}
\subsection{Regular divisors and finite normalization}\label{normal}

By the DVR calculation, unimodular spaces over \(R\) give cycles. For a regular
parameter \(f\), applying \(\Hom_R(R/f,-)\) to the injective resolution
and reindexing gives the injective resolution of \(R/f\), with the normal
line trivialized by \(f\). This identifies the subcomplex supported on
\(V(f)\) with the shifted complex of \(R/f\).

\labelled{Comparison on a finite normalization}
In a single step put \(A=H/xH\) of dimension one and suppose its normalization
\(B\) is finite. Write \(\omega_A=\Ext^i_H(A,H)\). For a field form choose
a \(B\)-lattice. Its dual with respect to \(\omega_A\) equals the dual with
respect to \(\omega_B=\Hom_A(B,\omega_A)\), by adjunction. The latter is
an invertible \(B\)-module since the localizations at the closed points are
DVRs. The quotient of the two lattices splits into its branch modules.

More explicitly, the two terms for \(B\) are obtained by applying
\(\Hom_H(B,-)\) in degrees \(i,i+1\). There is no higher Ext since \(B\)
is Cohen--Macaulay of dimension one. Evaluation at \(1\) gives the pairing
over \(H\) from the pairing over \(B\). At a branch with residue field
\(\ell/\kappa(y)\) the socle is \(\Hom_{\kappa(y)}(\ell,L_y)\), and
evaluation at \(1\) makes the field map the Scharlau transfer after a
choice of basis of this line over \(\ell\). Reduction along a branch
lagrangian or isotropic submodule commutes with this procedure by adjunction.
In particular no separability is needed. Thus the map is the sum of the
normalized second residues followed by the line-valued transfers.

\par\Needspace{6\baselineskip}
\subsection{Functoriality of the residue complex}\label{functor}

\labelled{The comparison away from two}
The single-step pairing is the lattice formula of \cite[Section 3]{First}.
Indeed for \(A=H/xH\) the sequence
\[
 0\to\omega_A\to L_x\to\Hom_H(A,E_y)\to0
\]
is obtained from the two Cousin terms by applying \(\Hom_H(A,-)\).
On the socle the connecting map is the Ext identification used in that
formula. If \(N\subset N^\#\) and \(\m_y N^\#\subset N\), the quotient
already lies in the socle category. Such a lattice is obtained by
successively enlarging an integral lattice along isotropic simples of
its linking quotient. This also compares the formulas for arbitrary
lattices. For \(2\) a unit \cite[Theorem 4.1]{First} identifies the
result with the coniveau complex up to the coherent sign convention.

\labelled{Flat operations}
Localization, polynomial extension and \'etale pullback act on cochains.
For a point take the generic points of its inverse image, with the
flat base change of the Ext line. Here the fibres are regular. The same
argument works for completion of an excellent local ring. To check the
differential, a target specialization of one further codimension lies
either over the original point or over a one-step specialization, by
flatness and going down. In the first case the constant space extends
on the regular fibre, hence has zero residue. In the second the localized
closed fibre is a field by the dimension formula. Tensor a lattice with
the target. Its generic localizations split over the generic points above
the input, and Ext duals commute with flat base change by finite free
resolutions. The quotient pairing is the base change of the connecting
map in \S\ref{complex}. Finite length, the socle identifications and the
isotropic reductions are preserved since the closed fibre is a field.
This verifies the formula also when a closure splits. In particular
pullback is an isomorphism on a closed support carried isomorphically
to its inverse image. Multiplication by a unit form commutes with
residues by the lattice description.

\labelled{Finite transfer on supports}
Let \(X,Y\) be smooth of the same relative dimension over a regular
local base, \(Z\subset X\) closed, and \(h:Z\to Y\) a finite morphism
of schemes over the base. Twist by the relative canonical lines on both sides. The
residual complexes on \(Z\) obtained by finite duality agree,
\[
 \mathcal Hom_X(\cO_Z,D_X^\bullet)
  \simeq \mathcal Hom_Y(h_*\cO_Z,D_Y^\bullet)
\]
where the right side is viewed on \(Z\). This is transitivity for the
common structure map, using the smooth formula and the normalized
Cousin representatives \cite{RD}. The common relative dimension shift
has been suppressed. This formulation permits singular and nonflat
supports.

Trace is evaluation at \(1\) on the right-hand complex.
On field summands it is transfer with the dual line. To check a
differential, localize at a target point, take the semilocal finite
algebra above it and choose a lattice over this algebra. By adjunction,
requiring \(\delta b(v,N)=0\) is equivalent to the same condition after
evaluation at \(1\), since \(N\) is stable under every scalar in that
algebra. Thus the dual and quotient lattices agree after restriction.
The quotient splits at the closed points above the given one. Isotropic
reduction commutes with restriction by the same adjunction. This proves
the cochain identity. The argument also gives the shifted transfer
from a finite regular scheme using its induced dualizing line. When the
map extends to an \'etale chart, the identifications on the isomorphic
part of the support agree with the \'etale ones by transitivity.

\par\Needspace{6\baselineskip}
\subsection{Moving relative to a regular base}\label{move}

We need a moving lemma over the fields and discrete valuation rings of
\S\ref{eqtwo} and over the surface in \S\ref{dyadicextension}.
We also use it in \S\ref{limit14}. For \(2\)
invertible it works without excellence. The regular base has
a dualizing complex given by its structure sheaf up to shift.
Thus the finite transfers of \S\ref{functor} apply directly on
closed supports. No normalization of those supports is required.

\labelled{The line}
For a regular local \(B'\) in our applications, polynomial pullback
\(C(B')\to C(\A^1_{B'})\) is a quasi-isomorphism. Filter by codimension
of the image on the base. Each graded complex is a sum of affine-line
complexes over fields with constant base lines. Their cohomology
consists precisely of constants by \cite[Theorem 3.2.1]{D} in negative
Milnor--Witt degree, valid over arbitrary fields. The filtration is finite.
A cocycle whose closed support misses the zero section therefore has zero
class. Indeed a left inverse on cohomology is restriction to \(t\ne0\),
multiplication by \(\langle t\rangle\), and the boundary at zero.
On constants this is the DVR formula. On a support missing zero the
boundary vanishes.

\labelled{Relative moving lemma}
Let \(B\) be regular local, with \(B\) excellent or \(2\in B^\times\),
and \(A\) local
essentially smooth over \(B\), with a local structure map. Put
\(\mathfrak q=\m_B A\). The closed fibre is regular local, so
\(\mathfrak q\) is prime. Then for all \(a\)
\[
                   \HH^a(A)\longrightarrow\HH^a(A_{\mathfrak q})
              \quad\text{is injective}.                         \tag{M}
\]

In particular if \(B\) is an excellent DVR, the target vanishes for
\(a>0\) since \(A_{\mathfrak q}\) is a DVR. The proof of the lemma
uses a curve projection and a finite map on the support only. We allow
arbitrary residue fields.

A kernel class of (M) has, after subtracting a lifted boundary, a representative
whose support misses \(\mathfrak q\). Spread it to a cocycle on a smooth affine
neighborhood \(X\) of the point \(a\) defining \(A\), with closed reduced
support \(Z\) whose closed fibre is a strict closed subset near \(a\). This spreading uses localization of the point complex and
finiteness of the differential. The case of fibre dimension zero at \(a\)
is immediate.

\labelled{Projection to a curve}
First use a subset of \'etale coordinates whose residues form a transcendence basis
to replace the base by a localized polynomial ring, making \(a\) closed
in the fibre. The residue extension over the image of the full
coordinate map is finite separable, so a maximal algebraically
independent subset of the coordinate values suffices. Localizing the
polynomial base at the extended maximal ideal preserves the generic
point of the local closed fibre, since the selected values are
algebraically independent. If the remaining relative dimension
is \(n\), choose \(n-1\) of the remaining coordinates. Perturb them by
elements of \(\m_a^2\) so that their differences from the given values
cut the fibre of \(Z\) to dimension zero at \(a\). More explicitly, for
each coordinate use its minimal polynomial over the new base residue
field. At each positive-dimensional component of the preceding cut,
the polynomial must be nonzero in its function field. Choose a single
element of \(\m_a^2\) outside the finitely many component primes. Its
positive powers are distinct in each such field, so adding a suitable
power avoids every forbidden value. The resulting fibre equations include
these minimal polynomials. The differentials at \(a\) and the residue values
are unchanged. Shrink and localize the new coordinate base at the image
of \(a\), obtaining \(B'\). Now \(X/B'\) is a smooth curve near \(a\)
and \(Z/B'\) is quasi-finite after shrinking.

\labelled{An affine-line chart with finite support map}
Write \(Z\) as an open in a finite \(B'\)-scheme \(\bar Z\) by Zariski's
main theorem. Choose a function \(g\) on \(\bar Z\) vanishing off \(Z\)
and at all other points of the closed fibre. At \(a\) prescribe the
restriction modulo \(\m_a^2\) of a function on \(X\) whose value is a
nonzero primitive generator of \(\kappa(a)/\kappa(B')\) and whose relative
differential is nonzero. Such a generator exists since the finite field
extension has differential dimension at most one (the primitive element
criterion). Indeed, over the maximal separable subextension a nontrivial
purely inseparable extension with one relative \(p\)-basis element is simple,
by iterating \(L=L^p L_{\rm sep}(\alpha)\). The primitive element criterion
then applies over the ground field. In the inseparable case the differential
of a generator already spans.
In the separable case adjust a lift by a local parameter. The prescriptions
are compatible by Chinese remainders. Lift \(g|_Z\) to \(X\) preserving
this jet, using the ideals of \(Z\) and of the first neighborhood of \(a\).

On \(X_g\), the map \(t=1/g\) is \'etale at \(a\) and \(Z_g\to\A^1_{B'}\)
is finite, since its algebra is \(\mathcal O(\bar Z)[t]/(gt-1)\). Its
image misses zero. The fibre over the image of \(a\) is just the reduced
point \(a\) with unchanged residue field, by \'etaleness there and the
choice of \(g\). Nakayama makes this finite map a closed immersion near
that image. Push the supported cocycle to the line, using the relative
canonical line on the curve trivialized before choosing \(g\).
It is a boundary by the line calculation. Pull back on the \'etale neighborhood of
\(a\). Locally this recovers the original cocycle, since the
section of the separated \'etale map over the closed image is open and
closed, and the complementary part misses \(a\). The change of line trivialization is a unit on this local ring. This proves (M).

\par\Needspace{9\baselineskip}
\section{Exactness at the last two residue groups}\label{s:tail}

We prove the first part of \thmref{th:tail}. The last residue is
surjective by taking the curve cut out by \(d-1\) regular parameters
and using \S\ref{dvr}. For the penultimate term, we first work on a
semilocal surface. In higher dimension we move finitely many Witt
coefficients to one parameter curve and use the surface argument a
second time.

\par\Needspace{6\baselineskip}
\subsection{The fraction field and the positive terms on surfaces}\label{elem}

Let \(S\) be regular semilocal with all maximal ideals of height
two. On a connected component, an unramified field class admits a
self-dual lattice at every height-one prime by \S\ref{dvr}. Use a fixed
lattice outside the finitely many primes where it is not unimodular.
The intersection of the chosen lattices is bounded between a nonzero
multiple of the fixed lattice and its inverse multiple, hence finite.
It is reflexive, since it is the intersection of its height-one
localizations. Duality gives the same lattice, as can be checked there.
Reflexive modules on regular surfaces are locally free by the depth
formula. This proves exactness at the field. We show next that
\(\HH^1(S)=\HH^2(S)=0\).

\labelled{Reference curves}
Work on a connected component. Each height-one prime is principal,
since \(S\) is regular and every line bundle on a semilocal scheme is
free. List the maximal ideals \(\m_i\). By Chinese remainders choose
\(h_i\) a parameter at \(\m_i\) and a unit at the other maximal ideals.
Thus \(S/(h_i)\) is a DVR. These disjoint curves already give
surjectivity onto the last term. For a prime element \(p\) distinct
up to units from the \(h_i\) put
\[
 n_i(p)=\operatorname{ord}_{S/(h_i)}(\bar p),\qquad
 n(p)=\sum_i n_i(p)>0 .
\]
The number \(n_i(p)\) is the intersection length at \(\m_i\), zero
when \(p\) is a unit there.

\labelled{Reducing an individual coefficient}
Orient the line at \(p\) by the equation \(p\). A field Witt class
is a sum of lines, since its alternating remainder is metabolic.
Consider a line \(\langle c\rangle\) with
\(c\in\Fr(S/p)^\times\). Inverting \(h=\prod_i h_i\) in \(S/p\)
gives its fraction field, since every closed point is removed.
Multiply \(c\) by a sufficiently large even power of \(h\) to put it
in \(S/p\). For each \(i\) with \(p\in\m_i\), remove the highest
possible power \(h_i^{r_i}\) dividing this element in \(S/p\).
These operations are independent because \(h_i\) is a unit at the
other closed points. The powers are finite by Krull intersection
locally. We obtain a representative \(b\prod_i h_i^{r_i}\) with
\(b\in S\) nonzero modulo \((p,h_i)\) for every such \(i\).
At the remaining maximal ideals take \(r_i=0\) and make \(b\) a unit by
changing its lift by a multiple of \(p\). Now
\[
  \operatorname{ord}_{S/(h_i)}(\bar b)<n_i(p)
     \quad\text{if }n_i(p)>0,
  \qquad \operatorname{ord}_{S/(h_i)}(\bar b)=0\quad\text{otherwise}.
\]
Thus every prime divisor \(q\) of \(b\) has \(n(q)<n(p)\), by
additivity of these orders.

Subtract the boundary of \(\langle p b\prod_i h_i^{r_i}\rangle\).
It removes the desired coefficient at \(p\) and adds terms only at
the reference curves and prime divisors of \(b\). Induction on the
largest intersection number moves every cochain modulo
boundaries onto the reference curves.

If the cochain was a cycle, its remaining entries on \(h_i=0\)
have zero residue individually because the curves are disjoint.
By the DVR criterion each extends to a unimodular space over \(S/(h_i)\).
Lift its symmetric matrix to \(S\), making it the identity at the
other closed points by Chinese remainders. The lift \(b_i\) is unimodular
and the boundary of \(\langle h_i\rangle b_i\) is precisely the
desired term. This finishes the surface lemma.

\par\Needspace{6\baselineskip}
\subsection{Reduction to a common parameter curve}\label{common}

Suppose \(R\) is excellent regular semilocal, its maximal ideals
all have height \(n\ge2\) and its closed residue fields are infinite.
We claim, in every characteristic, that
\[
                  \HH^{n-1}(R)=0. \tag{C}
\]
For a local ring the construction only needs finite normalization
of the curves in the given cocycle. We remove this condition in
\S\ref{curveavoid}.

We may work on one connected component. By catenarity each height
\(n-1\) prime defines a curve. Let \(\mathfrak r\) denote the Jacobson
radical. Fix the finite list of curves in a cocycle.
Compare Feld's transverse curves on a finite scheme for finite-coefficient
\(K\)-theory \cite[\S\S4--5]{FS}. Here a regular semilocal surface
and its ordinary Witt complex suffice to move the coefficients.

\labelled{Construction of a common parameter curve}
For each curve, let \(L\) denote the ring of its finite normalization,
a semilocal Dedekind domain. Choose \(x\in\mathfrak r\) which is a
parameter at every closed point of \(R\) and satisfies
\(\mathfrak r L=xL\) for every listed \(L\). On each branch, elements
of the corresponding maximal ideal with valuation strictly larger than
the minimum form a proper linear subspace modulo its square. Avoid these
finitely many subspaces over each infinite residue field, then use the
Chinese remainder theorem. Complete \(x\) simultaneously to parameters
\(x,x_2,\ldots,x_{n-1},y\). Write \(C_0=V(x,x_2,\ldots,x_{n-1})\).

\labelled{An auxiliary surface for one normalized curve}
Fix \(L\) and a generator \(\pi\) of its Jacobson radical. Choose
a surjection
\[
 P_0=R[T,Z_1,\ldots,Z_s]\twoheadrightarrow L,\quad T\mapsto\pi .
\]
We will construct polynomials \(F_1,\ldots,F_s,G\) with images
\(0,\ldots,0,x/\pi\) in \(L\). In the closed fibre at each maximal
ideal of \(R\), with residue field \(l\), let
\(D_l=\Spec(L\otimes_R l)\) and \(E_l=(D_l)_{\rm red}\).
The latter is contained in \(T=0\). The required fibre conditions are
as follows.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item At every point of \(E_l\), the polynomials \(\bar F_j(0,Z)\)
generate the maximal ideal locally in \(l[Z]\).
\item Away from \(E_l\) the common zeros of \(\bar F_j,T\bar G\) are
transverse. At such zeros on \(T=0\), \(\bar G\ne0\).
\item The highest total degree terms of \(F_j,G\) over \(R\) are
\(Z_j^N,T^N\) respectively, for a common sufficiently large \(N\).
\end{enumerate}

To impose the first condition prescribe simultaneous local generators
modulo the squares of the maximal ideals on \(T=0\). They can be made
zero on \(D_l\) by adding multiples of \(T\), because \(\cO(D_l)/(T)\)
is the reduced algebra of \(E_l\). Prescribe the value
of \(\bar G\) on \(D_l\) by \(x/\pi\). These restrictions concern a
fixed finite scheme. For all large \(N\), lower-degree polynomials
can correct arbitrary restrictions of the specified leading monomials
to that scheme.

Off the prescribed finite scheme, the remaining polynomial variations
span all first jets at every geometric point, uniformly for large \(N\).
Indeed a finite list of generators of its ideal and their products with
linear functions suffice. Where \(T\ne0\), a common zero imposes \(s+1\)
conditions, and deficient Jacobian rank imposes another. On \(T=0\)
away from \(E_l\), the \(s\) equations impose \(s\) conditions and either
failure of transversality on the hyperplane or vanishing of \(\bar G\)
imposes one more. In both cases the bad incidence locus has dimension
less than the parameter space. The complement of the closure of its
image therefore has a point over the infinite field \(l\).
This argument needs no separability at \(E_l\), where we only prescribed
local parameters.

Lift the fibre polynomials by the Chinese remainder theorem. Their errors
in \(L\) belong to \(\mathfrak r L\). Correct these by polynomials over
\(\mathfrak r\) of degree below \(N\), having taken \(N\) larger than
the degrees of finitely many monomials generating \(L\) as an \(R\)-module.
For lifts \(b_i\) of \(x_i/x\in L\), put
\[
 R'=P_0/(F_1,\ldots,F_s,TG-x),\qquad
 S=R'/(x_i-xb_i\mid 2\le i\le n-1).
\]
The leading monomials allow reduction of total degree, so \(R'\) and \(S\)
are finite over \(R\). We check that \(S\) is regular of pure maximal height two and that
\(T=0\) is a regular divisor mapping into \(C_0\).

\labelled{Regularity in the auxiliary construction}
Let \(\mathfrak n\) be a closed point of
\(P_0\) over a maximal ideal of \(R\). At a prescribed point, the images
of \(F_1,\ldots,F_s,T\) are a regular system of parameters in the
localized polynomial fibre. For this assertion local generators suffice,
even for inseparable residue fields. Flatness and dimension show that
these elements together with the parameters of the base give a regular
system upstairs. Replacing \(x\) by \(x-TG\) is an invertible elementary
change in the cotangent space. After imposing \(x=TG\), the equations
\(x_i-xb_i\) still have identity matrix on the \(x_i\)-coordinates
modulo \(T\). At each remaining point the fibre is \'etale, so the
parameters of the base form a regular system upstairs after imposing
\(F_j,TG-x\). Here replacing \(x_i\) by \(x_i-xb_i\) again preserves
a parameter system. In particular all maximal ideals of \(S\) have
height two. The condition on \(T=0\) ensures that every such point
on this divisor has \(T\) as a parameter. The monic leading terms for
\(F_j,TG-x\) have degrees \(N,N+1\), respectively, and imply finiteness
before any of the last \(n-2\) equations are imposed. The map to
\(L\) factors through \(S\), and every closed point of \(L\) lies
on \(T=0\). On this divisor \(x=TG=0\) and \(x_i=xb_i=0\) for
\(2\le i<n\), proving the claim about \(C_0\).

\par\Needspace{6\baselineskip}
\subsection{Transfer from the auxiliary surface}\label{finitecurves}

\labelled{Finite duality without excellence}
Suppose now that \(R\) is local of dimension \(n\) and \(S\) is a finite
regular semilocal \(R\)-algebra of pure maximal height two. Put
\(c=n-2\). Two parameters chosen from \(\m_R\) by prime avoidance
form a system of parameters at all the closed points of \(S\), since
\(\m_RS\) has zero-dimensional quotient. They are a regular sequence.
Thus \(S\) is Cohen--Macaulay of dimension two over \(R\), and
\[
 \RHom_R(S,R)[c]\simeq\omega_S=\Ext^c_R(S,R).
\]
At a maximal ideal \(\mathfrak n\) of \(S\) with residue field \(\ell\),
adjunction gives
\(\Ext^i_S(\ell,\omega_S)=\Ext^{i+c}_R(\ell,R)\).
This is a line over \(\ell\) for \(i=2\) and zero otherwise. The
self-dual Koszul resolution over \(S_{\mathfrak n}\) now gives a
one-dimensional reduction of \(\omega_S\) and zero first Tor.
Nakayama applied to a minimal presentation proves local freeness of
rank one. Hence \(\omega_S\) is free on the semilocal scheme.

Applying \(\Hom_R(S,-)\) to the Cousin resolution and shifting by \(c\)
gives the residual resolution for this line. Indeed for
\(\mathfrak q\) over \(\mathfrak p\) the equality
\(\dim S/\mathfrak q=\dim R/\mathfrak p\) gives
\(\height\mathfrak p=\height\mathfrak q+c\) by catenarity and
pure maximal height. The local socles are the dual lines by the same
adjunction. Evaluation at \(1\) gives the cochain transfer of \S\ref{functor}. This verifies the degree and the twists, including the last
pushforward from the common parameter surface.

\labelled{The Witt cochain}
Use the finite pushforward just verified by the lattice calculation
of \S\ref{functor}. This calculation is valid also at two. For \(S\) the duality has a line twist shifted by \(n-2\),
by the complete intersection presentation, and every line on \(S\)
is trivial. Degrees increase by \(n-2\). At the generic point of \(L\)
the transfer is an isomorphism onto the original curve summand
since the field extension has degree one. Lift the coefficient there.
Cancel all its closed residues by coefficients on \(T=0\), possible
by simultaneous DVR approximation on a regular semilocal curve.
For each diagonal entry choose valuation one at the required point,
zero at the others, and prescribe the leading unit by Chinese remainders.
The resulting cocycle is a boundary since
\(\HH^1(S)=0\) by \S\ref{elem}. Pushing down replaces the given
term by one on \(C_0\), modulo boundaries. Doing this for all terms
leaves a cocycle on \(C_0\), which is a boundary on the common regular
semilocal surface \(V(x_2,\ldots,x_{n-1})\) by the same vanishing.
This proves (C).

\par\Needspace{6\baselineskip}
\subsection{Moving to supports with regular generic formal fibre}\label{curveavoid}

It suffices here to take \(k\) infinite, by \S\ref{descent}.
We use the elementary graph and differential calculations of
\S\S\ref{select}--\ref{bert}. Their proofs work in every
characteristic and use no exactness assertions.

\begin{lem}[Moving a coefficient]\label{movecurve}
Let \(R\) be regular local of dimension \(n\) with infinite
residue field. Let \(1\le c<n\). Modulo boundaries, every
cochain of degree \(c\) is supported on primes \(P'\) such that
\[
             \wh R\otimes_R\kappa(P')\ \text{is regular}.
\]
In particular \(R/P'\) has reduced completion and finite normalization.
\end{lem}
\begin{proof}
It suffices to move a line at a prime \(P\) of height \(c\).
Write \(A=\wh R\) and \(U=\Spec A\setminus V(PA)\).
Choose \(a_1,\ldots,a_c\in P\) giving regular parameters at
\(R_P\). Apply Lemma~\ref{bertlem} on the base chart with
fixed terms \(a_i\) and independent variations by generators
of \(P^2\). These generators span the unit ideal on \(U\).
We obtain \(f_i\in a_i+P^2\) such that the first \(c-1\)
equations and also all \(c\) equations have independent
cotangent classes at their respective common zeros on \(U\). Put
\[
   S=R/(f_1,\ldots,f_{c-1}),\qquad h=f_c.
\]
Each component of \(\wh S\) has dimension at least \(n-c+1\)
by the height theorem, so meets \(U\) since \(\dim A/PA=n-c\).
Independence there gives the expected codimension. Hence
\(\wh S\) is a generically reduced complete intersection with
no embedded primes. This descends to \(S\), and \(S_P\) is
a DVR with uniformizer \(h\).

Let \(\lambda\) generate \(\omega_S=\Ext_R^{c-1}(S,R)\)
in the Koszul orientation. In the resulting residue basis at
\(P\) given by \(h\), represent the line by \(b_0\notin P\),
clearing the denominator by a square. Use Lemma~\ref{bertlem}
on \(S\), with fixed term \(b_0\) and variations by \(P^2\).
The cut by the resulting \(b\in b_0+P^2\) is regular on the
part of \(\wh S\) in \(U\), as is the cut by \(h\).
Neither element vanishes on a component.

Take \(\langle hb\lambda\rangle\) on all generic points of
\(S\). Its residue at \(P\) is the prescribed line.
At a codimension-one point of \(S\) where \(hb\) is a unit,
the simultaneous lattice \(S\) is self-dual after localization,
since its Ext dual is \(\omega_S\). This computes the sum
of the residues even at intersections of components
(\S\ref{complex}). Every other term is therefore at a height-\(c\)
prime \(P'\ne P\) containing one of \(h,b\), say \(g\), on \(S\).
The ring \((S/g)_{P'}\) is a field by descent of regularity
and dimension zero. Consequently
\[
 \wh R\otimes_R\kappa(P')
   \simeq (R\setminus P')^{-1}(\wh S/g)
\]
is regular, since all its points lie over \(P'\) and hence in \(U\).
The completion of \(R/P'\) embeds into this ring by flatness.
It is reduced, so \cite[Tag 032Y]{Analytic} gives finite
normalization. Subtraction of the simultaneous boundary proves
the claim.
\end{proof}

For \(n\ge3\), take \(c=n-1\) to move a cocycle to curves with
finite normalization. Apply \S\S\ref{common}--\ref{finitecurves}
to the resulting curves. This proves (C) for regular local rings
with infinite residue field in all characteristics.

\par\Needspace{6\baselineskip}
\subsection{Descent from an infinite residue field}\label{descent}

For any regular local \(R\) with residue field \(k\), pass
to \(R(s)=R[s]_{\m R[s]}\). This is regular local of the same dimension and
has infinite residue field. Restriction on \(\HH^a\) is injective.
Indeed, if a pulled-back cocycle becomes a boundary, its primitive and
the boundary equality are defined over \(R[s,1/f]\) for some \(f\)
nonzero modulo \(\m\), by localization of the point complex. If \(k\) is infinite take
\(g=s-a\) for a lift of an element of \(k\) avoiding the roots of
\(\bar f\) and put \(b=0\). If \(k\) is finite choose
a monic irreducible over \(k\) of odd degree \(2b+1\) coprime to
\(\bar f\), and a monic lift \(g\in R[s]\). The divisor of \(g\)
lies in this open since \(f\) is a unit on the finite local
\'etale algebra \(R_1=R[s]/g\).

Restrict away from \(g=0\), multiply by \(\langle g\rangle\), and take
the localization boundary at \(g\). On pullbacks from \(R\) this gives
restriction to \(R_1\) by the DVR formula on each point fibre. Thus the
original class vanishes on \(R_1\). The transfer given by the coefficient
of \(s^{2b}\) is a retraction on cohomology by the projection formula.
Indeed \(1,\ldots,s^{b-1}\) span a totally isotropic summand for the
transfer of the unit form, whose orthogonal quotient is the line of
\(s^b\) with coefficient \(1\). This retraction proves injectivity. Applying it to (C) gives the last two vanishings in \thmref{th:tail}.

\par\Needspace{9\baselineskip}
\section{The degree-zero comparison and the support filtration}\label{s:dyadic}

Two residue complexes enter the proof. One is \(C^\bullet(X)\).
The other is its subcomplex supported on \(V(2)\). Their contributions
to the kernel are different even on a surface. We give the comparison
needed to read the edge map as restriction of classical bilinear forms.

\par\Needspace{6\baselineskip}
\subsection{The edge map on bilinear forms}\label{comp}

Use homological grading and let \(D=\RHom_R(-,R)\) on \(\Perf(R)\).
The homotopy symmetric structure is
\(\Qs(P)=\Map_R(P,DP)^{hC_2}\), with mapping spectra. Write
\(\Qgs\) for the genuine symmetric structure, and \(\Ls,\Lgs\)
for the corresponding \(L\)-spectra. We use the numbering of the
linked versions of \cite{CDI,CDII,CDIII}.

For a commutative regular local ring of characteristic two or of mixed
characteristic \((0,2)\), the natural map
\[
                  W(R)=\Lgs_0(R)\longrightarrow\Ls_0(R)        \tag{D1}
\]
is an isomorphism. The first equality is the degree-zero case of
\cite[Theorem 1.2.18]{CDIII}. If \(2\) is invertible the two
structures agree since the Tate term vanishes.

\labelled{The comparison needed for surfaces and threefolds}
Suppose \(R\) is \(2\)-torsion-free, as in both examples of
\S\ref{th:examples}. Write \(L^{-\mathrm{gs}}\) and
\(L^{-\mathrm{s}}\) for the theories with the sign on the coefficient
line reversed. By \cite[Proposition R.6 and Remark 1.3.15]{CDIII}
there is a commutative square
\[
 \begin{array}{ccc}
    \Lgs_0(R)&\longrightarrow&\Ls_0(R)\\[-1pt]
    \big\downarrow\rlap{\(\scriptstyle\sim\)}&&
    \big\downarrow\rlap{\(\scriptstyle\sim\)}\\
    L^{-\mathrm{gs}}_2(R)&\longrightarrow&L^{-\mathrm{s}}_2(R).
 \end{array}
\]
Indeed the twofold suspension changes the sign and raises the Tate
truncation index from \(0\) to \(1\) on the genuine side. For the
sign action on \(R\) the intervening group is
\(\widehat H^0(C_2;R(-1))=R[2]=0\). Thus the index can be returned
to \(0\) by \cite[Remark R.4]{CDIII}. On the homotopy symmetric side
the index stays at \(-\infty\). These changes commute with passage
to the untruncated structure. By \cite[Corollary 1.3.8]{CDIII}, the comparison for either sign
is injective in degree \(n\ge d-2\) and bijective for \(n\ge d-1\).
Applying this to the bottom arrow gives bijectivity of (D1) for \(d\le3\) and injectivity
for \(d\le4\).

Thus the surface and threefold calculations only need this
comparison. We give the general argument for use in arbitrary
dimension.

\labelled{The coefficient estimate}
By \cite[Section 3.2, (67)--(69)]{CDI}
and \cite[Recollection R]{CDIII}, the cofiber of
\(\Qgs(P)\to\Qs(P)\) is
\[
 \Map_R(P,T_{<0})=DP\otimes_R^{\mathbf L}T_{<0},
 \qquad T_{<0}=\tau_{<0}\big((HR)^{tC_2}\big).                  \tag{D2}
\]
Here \(HR\) denotes the Eilenberg--Mac Lane ring spectrum. The action
on the Tate term comes from the Tate diagonal. Indeed the genuine
structure is the pullback of the symmetric structure along
\(\Map_R(P,\tau_{\ge0}(HR)^{tC_2})\to
\Map_R(P,(HR)^{tC_2})\), giving (D2) by exactness. On homotopy a scalar
\(r\) acts by \(r^2\), since a scalar acts twice on a pairing.
In characteristic two every homotopy module before truncation is
\(F_*R\), flat by Kunz. In mixed characteristic only the even
homotopy modules survive, each equal to \(N=F_*(R/2)\) viewed over \(R\).
This follows from the two-periodic resolution with maps \(0,2\).

Even with singular special fibre, \(N\) has flat dimension at most one
over \(R\). At a prime containing \(2\), resolve the residue field by
the Koszul complex on local parameters. Tensoring with \(N\) computes,
on underlying groups, the Koszul homology of their squares on \(R_\pr/2\).
For parameters \(x_1,\dots,x_s\), this is
\(\Tor^{R_\pr}_i(R_\pr/(x_1^2,\ldots,x_s^2),R_\pr/2)\),
since their squares are a regular sequence. It vanishes for \(i>1\)
by the length-one resolution of \(R_\pr/2\). At primes away from \(2\) the assertion is immediate.
For completeness, the residue field test here follows by descending
induction on the height of \(\pr\). For \(i>1\), multiplication by any
\(s\notin\pr\) on \(\Tor_i^R(R/\pr,N)\) is injective, by a prime
filtration of \(R/(\pr,s)\) and the induction hypothesis in degree \(i+1\).
Localization at \(\pr\) therefore detects this group. Prime filtrations
and filtered colimits finish the proof.

\labelled{The truncation bound}
Use homological truncations. If \(E\in\Perf(R)\) is in degrees
\(\le b\), then
\[
              E\otimes_R^{\mathbf L}T_{<0}\in D(R)_{\le b-1}.
                                                            \tag{D3}
\]
For a module \(M\) of flat dimension \(\le r\), resolving \(M\)
by flat modules in degrees \(0,\ldots,r\) bounds
\(E\otimes_R^{\mathbf L}M\) above by \(b+r\).
In characteristic two the top possible negative homotopy group
of \(T_{<0}\) is in degree \(-1\) and is flat. In mixed characteristic
it is in degree \(-2\) and has flat dimension at most one. The same
bounds on flat dimension apply to all lower groups. Finite Postnikov
filtrations prove (D3) first with \(T_{<0}\) replaced by
\(\tau_{\ge -m}T_{<0}\). Now use
\[
 \operatorname*{colim}_{m\to\infty}\tau_{\ge -m}T_{<0}
                   \simeq T_{<0}.
\]
This is a filtered colimit since the connective covers map into
\(T_{<0}\). Tensor product preserves it and homology commutes with it.
The estimate does not require a splitting of the Tate module.

\labelled{Surjectivity}
Represent a homotopy symmetric class by a Poincar\'e object \((P,q)\).
Put \(J=\tau_{\ge1}P\), perfect by regularity. The dual \(DJ\)
lies in degrees \(\le-1\), so \(\Map_R(J,DJ)\) is in degrees
\(\le-2\). Homotopy fixed points preserve this upper bound because
they are a limit. Thus the space of nullhomotopies of \(q|_J\) is
contractible. Surgery \cite[Proposition 1.1.13 and Remark 1.1.14]{CDIII}
gives a bordant Poincar\'e object
\[
          P'=\fib\big(\tau_{\le0}P\longrightarrow DJ\big).
\]
It lies in degrees \(\le0\), as does \(DP'\simeq P'\).
The cofiber (D2) evaluated at \(P'\) is therefore strictly negative
by (D3). Its infinite loop space is contractible, so the form lifts
to \(\Qgs(P')\). The comparison preserves the underlying duality,
hence this lift is Poincar\'e.

\labelled{Injectivity}
A genuine degree-zero class has a representative \(X\) in degree
zero by \cite[Theorem 1.2.18]{CDIII}. If its image vanishes, there
is a homotopy symmetric lagrangian \(L\to X\)
\cite[Definition 1.1.9 and Remark 1.1.12]{CDIII}.
Take \(Z=\tau_{\ge1}L\). The mapping space from \(Z\) to \(X\)
is contractible, so \(Z\to L\) lifts to \(\fib(L\to X)\).
In the metabolic category the form spectrum on \(Z\to0\) is
\(\fib(\Qs(0)\to\Qs(Z))=\Omega\Qs(Z)\). Its infinite loop
space is contractible by the same bound as for \(J\). Thus the square
\((Z\to0)\to(L\to X)\) admits the required isotropy datum.

\labelled{Lifting the lagrangian}

Construction 1.1.15 of \cite{CDIII} performs surgery in the metabolic
category. Since the target of \(Z\to0\) is zero, the process fixes the
middle object with its form. The new lagrangian \(L'\to X\) sits in
the fibre sequence
\[
 L'\longrightarrow L/Z=\tau_{\le0}L\longrightarrow\Omega DZ .
\]
In particular \(L'\in D(R)_{\le0}\). The lagrangian condition gives
\(DL'\simeq\cofib(L'\to X)\in D(R)_{\le1}\).
Applying (D3) to \(DL'\) shows that
\[
              C=\Map_R(L',T_{<0})\in D(R)_{\le0}
\]
on underlying spectra. Thus \(\Omega^\infty C\) is a discrete space.
It need not be contractible.

\labelled{Why the specified path lifts}
Let \(q_X\) denote the original genuine symmetric form and let
\(u\) be its restriction along \(L'\to X\).
The comparison gives a homotopy Cartesian square
\[
 \begin{array}{ccc}
 \Omega^\infty\Qgs(L') &\longrightarrow& \Omega^\infty\Qs(L')\\
 \big\downarrow && \big\downarrow\\
 * &\longrightarrow& \Omega^\infty C .
 \end{array}
\]
The upper left space is therefore the union of the components on the
right mapping to zero. The image of \(u\) and the zero form lie in
this union. The homotopy symmetric surgery supplies an actual path
between them. The square lifts this path with those prescribed
endpoints, uniquely up to contractible choice. Forgetting to bilinear
pairings takes the lifted path to the same path up to homotopy.
In particular the equivalence \(\cofib(L'\to X)\simeq DL'\)
is unchanged. This gives a genuine lagrangian and proves (D1).
\hfill\(\square\)

\par\Needspace{6\baselineskip}
\subsection{Localization and the two residue complexes}\label{suppproof}

Write \(\Ls_Z(S)\) for homotopy symmetric theory on the category
\(\Perf_Z(S)\) of perfect complexes supported on a closed subset
\(Z\) of a finite-dimensional regular affine scheme \(S\).
Use the restricted duality, allowing a line and a shift. For any
function \(f\) there is a natural fibre sequence
\[
 \Ls_{Z\cap V(f)}(S)\longrightarrow\Ls_Z(S)
      \longrightarrow\Ls_{Z_f}(S_f).                            \tag{D4}
\]
We check the Poincar\'e--Verdier criterion of
\cite[Proposition 1.1.4(iii)]{CDII}, including the form functor.

\labelled{Underlying category}
Write \(S=\Spec H\). For perfect \(P,Q\) the localized mapping
spectrum is \(\Map_H(P,Q)[1/f]\), by finite free resolution locally.
The kernel consists of perfect objects supported on \(Z\cap V(f)\).
If \(T\) is in the kernel, a power of \(f\) kills its identity in
the finite module of degree-zero endomorphisms. Consequently powers
of \(f\) suffice as denominators in the quotient.
There is no missing idempotent completion. A finite module on \(S_f\)
supported in \(Z_f\) contains a finite \(H\)-lattice generated by
any chosen finite generating set. A power of the ideal of \(Z\)
kills that lattice. It is perfect by regularity.
Full faithfulness in the quotient and the finite truncation tower
then lift every target complex.

\labelled{Quadratic functor}
At \(P_f\) the left Kan extension is computed on roofs
\(P'\to P\) with cone in the kernel, with forms pulled back along
refinements. The roofs \(f^j:P\to P\) are cofinal in this indexing
direction. Indeed for any roof the space of its refinements by powers
is the filtered colimit of the spaces of lifts of \(f^j\) through
\(P'\to P\). This is contractible since the colimit of maps from
the successive copies of \(P\) to the cone is zero. Here filtered
colimits of spaces commute with finite limits. This is the calculus
of fractions used in the Verdier quotient.

Pullback along \(f\) multiplies the bilinear mapping spectrum by
\(f^2\). Homotopy fixed points commute with this particular colimit.
For spectra bounded above by a common integer \(b\), the terms of
the totalization tower beyond stage \(s\) have successive fibres
bounded above by \(b-s-1\), from the normalized group cochains.
Each finite stage commutes with filtered colimits since \(C_2\) is
finite. Thus every fixed homotopy group stabilizes uniformly.
This proves the Kan extension assertion. The kernel has the restricted
structure, so \cite[Corollary 4.4.6]{CDII} proves (D4). The same
argument applies to localization at a multiplicative set.

\labelled{The filtration}
Let \(\mathcal F^a\) consist of perfect complexes with all support
in codimension at least \(a\), with the induced duality.
For a fixed closed support \(Z\) in this range, retain its finitely
many generic points \(x\) of height \(a\) and invert the complement
of the union of their prime ideals. This localization kills all
components of greater height. A closed subset of \(Z\) missing those
points is killed after inverting a single such element by prime avoidance.
If the list is empty the quotient is zero.

The remaining supported modules have finite length over the semilocal
ring, and decompose as the sum of their local pieces. The same assertion
for perfect complexes follows by truncation and vanishing of maps
between disjoint supports. Conversely finite-length complexes arise
in the quotient by the lifting argument of (D4). Taking the filtered
union over \(Z\), using \cite[Corollary 4.4.6]{CDII}, gives the layer
\[
 \cofib\big(\Ls(\mathcal F^{a+1})\to\Ls(\mathcal F^a)\big)
       \simeq\bigoplus_{x\in S^{(a)}}\Ls_{\{x\}}(S_x).
\]
The cofiber here is that of spectra. At a fixed support the
kernel is the union over closed subsets missing the selected generic
points. In forming this union the form functor on every old object
stays unchanged. To check passage to the union on each
\(\pi_n L\), use shifted Poincar\'e objects and bordisms
\cite[\S1.1]{CDIII}. Each object and each bordism involves
finitely many complexes and can therefore be taken on a single
support in the system. This gives surjectivity and injectivity
on the colimit of the homotopy groups. Intersecting with any fixed
closed support gives the corresponding formula on that support.

\labelled{Indexing and the heart}
Use \(E_1^{a,b}=\pi_{-a-b}\) of this layer, so \(d_r\) has bidegree
\((r,1-r)\) and the abutment is \(\Ls_{-a-b}(S)\).
The filtration is finite. At \(x\) the standard bounded
\(t\)-structure restricts to the supported category by regularity.
For a finite-length module \(M\), the only dual Ext is in degree
\(a\). Thus \(D[a]\) preserves the heart and exchanges the two
halves of the \(t\)-structure. Its heart dual is
\(\Ext^a(M,\cO_{S,x})=\Hom(M,E_x)\). The shift turns the index
\(-a-b\) into \(-b\). Corollary 1.3.3 of \cite{CDIII} gives
\[
 E_1^{a,b}=\bigoplus_{x\in S^{(a)}}\!
 \begin{cases}
 W(\kappa(x),L_x)& b\equiv0\pmod4,\\
 \skw(\kappa(x),L_x)& b\equiv2\pmod4,\\
 0& b\text{ odd}.
 \end{cases}                                                    \tag{D5}
\]
Here we used isotropic reduction in the finite-length heart, as in
\S\ref{defres}. This reduction also works for the negative sign.
The group \(\skw\) uses \(b^t=-b\). It is zero over fields of
characteristic different from two and equals \(W\) in characteristic
two. The change from the first row to the second uses the shift by
two with sign reversal \cite[Proposition R.6]{CDIII}.
It imposes no alternating condition at two.

\par\Needspace{6\baselineskip}
\subsection{Identification of the first differential}\label{boundaryproof}

Fix an immediate specialization \(x\leadsto y\) in codimensions
\(a,a+1\) and let \(H=\cO_{S,y}\). The component of the first
differential is the boundary for the closure of \(x\) with its
closed point removed. Indeed localize at \(y\) in the filtered
categories and use (D4) on this closure. Any element of the maximal
ideal outside \(x\) cuts out the closed point on it. Sum over
the finitely many input points. We compute the boundary directly
before passing to a normalization.

\labelled{Hermitian lift}
Use \(D_a=\RHom_H(-,H)[a]\). For a pairing \(b\) at \(x\), take
an integral lattice \(N\subset N^\#\) of \S\ref{defres}. In the
Cousin resolution \(I^\bullet\) of \(H\) the restriction of \(b\)
to \(N\otimes_H N\) has values in \(\ker(I^a\to I^{a+1})\).
It defines a homotopy symmetric lift by composing
\[
 N\otimes_H^{\mathbf L}N\longrightarrow N\otimes_H N
      \xrightarrow{b} I^\bullet[a].
\]
The first arrow is the equivariant truncation to ordinary tensor
product. The second is a strict symmetric pairing of complexes with
the indicated target. This supplies the equivariance data even at
two. The adjoint \(q:N\to D_a N\) is the inclusion \(N\to N^\#\)
of modules in degree zero by Cohen--Macaulay duality.
Only after deleting the closed point must it be an isomorphism.

\labelled{The form on the cone}
By \cite[Definition 4.4.7 and Proposition 4.4.8]{CDII} the boundary
is the surgery cone of \(q\) with the duality \(D_a[1]\).
Write \(Q=N^\#/N\). On underlying bilinear forms the cone adjoint
is the comparison of the triangle \(N\to N^\#\to Q\) with its
rotated dual. In detail, transposition identifies the first two
terms with \(D_a(N^\#)\to D_aN\) by biduality and the identity.
The map on cofibres is
\[
 Q\xrightarrow{\sim}D_aQ[1]=\Ext^{a+1}_H(Q,H).
\]
This is the underlying surgery diagram for the datum \(N\to0\)
of \cite[\S2.4]{CDII}. The square uses the symmetry of \(q\).
There is no ambiguity in its underlying homotopy since the mapping
space between the indicated modules in degree zero is discrete.

The map on cokernels is the Ext connecting homomorphism. Explicitly,
for \(v\in N^\#\) extend \(b(v,-)\) from \(N\) to \(N^\#\) with
values in \(I^a\). Its coboundary gives
\(\bar w\mapsto\delta b(v,w)\) on \(Q\). This proves exactly the
linking form formula of \S\ref{defres}, up to the common sign for rotation of
triangles. Such a sign is absorbed by a degreewise sign change.
For the second row use the sign reversal in \S\ref{suppproof}. Its nonzero
inputs have characteristic two and all their specializations have
the same characteristic. Choose the representatives in the socle at
\(x\). Then \(2N=0\) and the values of \(b\) lie in \(I^a[2]\).
The strict symmetric lift is thus also a strict lift for the negative
action. The identical calculation applies there.

Consequently the \(b\equiv0\bmod4\) rows are the ordinary residue
complex and the \(b\equiv2\bmod4\) rows are its subcomplex supported
on \(V(2)\). The filtration is finite. Its edge morphism in total
degree zero takes a classical form to its generic restriction, since
the comparison of structures commutes with extension to a field.

\par\Needspace{9\baselineskip}
\section{Exactness in characteristic two and over a dyadic DVR}\label{s:equal}
We first descend exactness along local maps. This gives one argument
for the passage from smooth models to regular local rings here and
again in \S\ref{limit14}.

\par\Needspace{6\baselineskip}
\subsection{Descent by removing lifted parameters}\label{continuity}
Let \(\cW\) be the Zariski sheaf associated to the presheaf of
symmetric bilinear Witt groups. Exactness of \eqref{seq:G} at all
stalks of a regular scheme makes its complex of point sheaves a
flasque resolution of \(\cW\). Indeed, restriction to an open
just discards the point summands outside it. The stalk at a point
is the Gersten complex of the local ring, with the local Ext lines.

\begin{prop}[Descent for local transition maps]\label{limitall}
Let \(R=\varinjlim A_i\) be a filtered colimit of Noetherian regular
local rings with local transition maps. Assume \(R\) is Noetherian
regular local and \eqref{seq:G} is exact at every localization
of every \(A_i\), including \(A_i\) itself. Then it is exact for \(R\).
There is no restriction on characteristic or on the stage dimensions.
\end{prop}
\begin{proof}
Induct on \(d\), starting with fields and DVRs. For \(d\ge2\)
lift a regular system of parameters \(x_1,\ldots,x_d\) of \(R\)
to a stage and use the images \(x_{ij}\) of these lifts at
later stages. They remain independent in each cotangent space,
since any relation would map to a relation over the residue field
of \(R\). Thus they form part of a regular parameter system.
Every nonmaximal localization of \(R\) is the colimit of
the corresponding localizations at the contractions, so
induction gives exactness there. Put
\[
 U=\Spec R-\{\m\},\qquad
 U_i=\Spec A_i-V(x_{i1},\ldots,x_{id}),
\]
where \(x_{ij}\) denote the lifted parameters. Then
\(U=\varprojlim U_i\) with affine transitions, and the omitted
sets have codimension \(d\), even for stages of dimension
larger than \(d\).

On \(U_i\) and \(U\) the point complexes are flasque
resolutions of the Zariski Witt sheaf \(\cW\), by exactness
on stalks. Removing codimension \(d\) preserves cohomology of
the point complex through degree \(d-2\), since the kernel
complex starts in degree \(d\) and restriction is termwise onto.
Hence
\[
 W(A_i)\xrightarrow{\sim}H^0(U_i,\cW),\qquad
 H^a(U_i,\cW)=0\quad(1\le a\le d-2).
\]
The first map is ordinary restriction of forms, as seen by
composing with the inclusion into the generic Witt group. It
is natural even for nonflat maps. On stalks, finite presentation
of forms and relations identifies the Witt sheaf on \(U\)
with the filtered colimit of the inverse images from \(U_i\).
Pass to the limit by Zariski cohomology continuity
\cite[Tag 0A37]{Cont}. Here \(U_i\) are quasi-compact and
quasi-separated, and the inverse system has affine transitions.
The stalk assertion uses only that finite projectives, nonsingular
pairings, metabolic stabilizations and isometries descend along a
filtered colimit. These facts also give
\(\varinjlim W(A_i)=W(R)\). The identical
comparison on \(U\) identifies the resulting degree-zero map
with \(W(R)\to\HH^0(R)\) and gives
\(\HH^a(R)=0\) for \(1\le a\le d-2\).
Theorem~\ref{th:tail} supplies the last two vanishings.
\end{proof}

The complements used here form an inverse system even when the
punctured spectra of the individual stages do not. We have used
only ordinary pullback of Witt classes and sheaf cohomology
along the transition maps.

\par\Needspace{6\baselineskip}
\subsection{Smooth local rings in residue characteristic two}\label{eqtwo}
Let \(A\) be local essentially smooth over a field of characteristic
two or over a DVR \(V\) of mixed characteristic \((0,2)\),
with local structure map. Such a DVR is excellent since its fraction
field has characteristic zero \cite[Tag \st{07QW}]{Tags}.
By (M) in \S\ref{move},
\[
                  \HH^a(A)=0\qquad(a>0).                    \tag{D6}
\]
Indeed the target is computed at a field in the first case and
at a DVR in the second. Consider (D5) for \(A\).
The ordinary rows have cohomology only in column zero.

If \(A\) has characteristic two, the skew rows coincide with
the ordinary rows, including their first differentials.
Over \(V\) with uniformizer \(\pi\), the skew rows are the
complex of \(A/\pi A\) shifted by one column, since \(2\) is
a unit times a power of \(\pi\). Here \(\pi\) trivializes the
adjunction line as in \S\ref{normal}. The quotient is essentially
smooth local over the residue field of \(V\), so (D6) applied
over that field puts skew cohomology only in column one.

In either case no higher differential is possible. Only \((0,0)\)
contributes to total degree zero, since the odd rows vanish.
By (D1) and the edge identification of \S\ref{boundaryproof},
\[
       W(A)\ \xrightarrow{\ \sim\ }\ W_{\nr}(\Fr A/A).
\]
Together with (D6) this proves exactness. This step uses only
the degree-zero comparison and the moving lemma.

\par\Needspace{6\baselineskip}
\subsection{Passing to regular local rings}\label{unram}
Let \(B\to R\) be as in \thmref{th:two} with \(\dim B\le1\).
Then \(B\) is a field or a DVR. If \(B\) is a field or an
equal-characteristic DVR, \(R\) contains a field.
In characteristic two we use the regular map \(\F_2\to R\)
from the perfect prime field. In mixed characteristic \((0,2)\)
we use the given regular local map \(V\to R\) with \(V=B\) a DVR.
In the unramified case one may take \(V=\Z_{(2)}\).

In both cases Popescu's theorem \cite{Pop} expresses \(R\) as
a filtered colimit of smooth algebras over the indicated base.
Localize at the inverse images of \(\m\). These are local transition
maps, and the colimit is unchanged. Each localization of a stage
is essentially smooth local over the field, the DVR, or its
fraction field. The last case is covered by \cite{BG}, the others
by \S\ref{eqtwo}. In residue characteristic two,
Proposition~\ref{limitall} thus proves \thmref{th:two} for
\(\dim B\le1\). For the same dimension bound in other residue
characteristics see \S\ref{known}.

\par\Needspace{6\baselineskip}
\subsection{Injectivity by flatness of Frobenius}\label{frobenius}

Here is an independent proof of \thmref{th:inj} in characteristic
two. Let \(b\) be a unimodular form on \(P\) with trivial generic Witt class.
Its generic form has a lagrangian \(L\) by field Witt decomposition.
The linear map \(q:P\to F_*R\), \(q(v)=b(v,v)\), uses the scalar action
\(a\cdot s=a^2s\). It factors through \(P/(P\cap L)\). The latter is
finitely presented and \(F_*R\) is flat by Kunz. Thus \(q\) factors as
\[
 P\xrightarrow{h} R^m \xrightarrow{(t_1,\ldots,t_m)} F_*R,\qquad h_K(L)=0
\]
by the finite free factorization criterion \cite{KL}. Add the metabolic
planes with matrices \(\left(\begin{smallmatrix}0&1\\1&t_j\end{smallmatrix}\right)\).
Extend \(L\) by the first vectors and map the second vectors to the standard
basis of \(R^m\), the first to zero. Now \(h\) is split surjective.
Retain the letters \(b,h,L\) for the enlarged data. The equality
\(q(v)=\sum_j t_j h_j(v)^2\) still holds, and \(h_K(L)=0\).
Thus \(E=b^{-1}(\im h^\vee)\) is a summand with
\(E_K\subset L^\perp=L\), hence isotropic. On
\(E^\perp=\ker h\) the form is alternating. Split off \(E\) and dual
partners as a metabolic space. The remaining nonsingular alternating form
is symplectic, hence metabolic. This proves injectivity.

\par\Needspace{9\baselineskip}
\section{Kernels in ramified mixed characteristic at two}\label{s:examples}

We prove \thmref{th:surface} first. The surface example in
\S\ref{th:examples} then follows from the normalization of its
special fibre. For the three-dimensional example we test the form
on an Artinian quotient. We finish by proving exactness in positive
codimensions for the threefold.

\par\Needspace{6\baselineskip}
\subsection{The kernel on an excellent regular local surface}\label{surf}

Let \(R\) be an excellent regular local ring of dimension two and mixed
characteristic \((0,2)\). Write \(k=R/\m\). For every prime \(\pr\)
of height one above \(2\), take the finite normalization of \(R/\pr\).
Write \(k_{\pr,j}\) for its closed residue fields. The branch
transfers below use the corresponding dual lines.
\[
 \boxed{\displaystyle
 \ker\big(W(R)\to W(K)\big)\simeq
 \frac{W(k,L_{\m})}
 {\sum_{\pr\mid 2,\,j}\im\!\left(\operatorname{Tr}_{k_{\pr,j}/k}\right)}.}
                                                               \tag{D7}
\]
Choosing bases changes the transfer by a unit form on the source,
so the image is well defined. The trace denotes duality transfer.

\labelled{Derivation}
In (D5), the only possible term of total degree zero in positive
codimension is \(E_1^{2,-2}\). The potential incoming \(d_2\) has
zero source in the odd row, and there are no higher differentials.
The edge map at column zero is restriction to \(K\).
Its kernel is \(E_2^{2,-2}\). To identify this with the classical
kernel it suffices to use the sign shift in \S\ref{comp} and
\cite[Corollary 1.3.8]{CDIII} in dimension two. In that row the only height-one contributions
are from the primes over \(2\). Their differentials were computed in
\S\ref{boundaryproof}. On a semilocal Dedekind normalization the residue map
to the sum of the closed branch groups is onto. For a diagonal term
prescribe valuation one and its leading coefficient on its own branch
and a unit elsewhere, using the Chinese remainder theorem. An invertible
module on the normalization is free. This proves (D7).

\labelled{Finite residue field}
When \(k\) is finite, \(W(k)\simeq\Z/2\) by rank parity. Indeed every
unit is a square and an alternating plane is metabolic. A field
transfer multiplies rank by the residue degree. Thus the kernel in
(D7) has order two precisely when all the branch degrees are even.

\labelled{The role of the branches}
For an odd-degree branch the transfer is surjective. Factor the extension into simple
extensions and apply the monic coefficient pairing of
\S\ref{descent} at each step. Up to a change of the source line
it is the given duality transfer.
The kernel is then zero. If all branch degrees are even, all transferred
forms have even rank, so every line survives in the quotient.

\par\Needspace{6\baselineskip}
\subsection{Binary generators and the surface counterexample}\label{gen}

Formula (D7) gives generators directly in terms of a parameter system.
Let \(R\) be an excellent dyadic surface as above. Choose regular
parameters \(x,y\) and write \(2=xa+yb\). If \(2\in\m^2\) one can
take \(a,b\in\m\). Put
\[
       M(a,b)=\begin{pmatrix}ay&1\\1&xb\end{pmatrix},\qquad
       e=1-xa,\qquad v=(x,-y)^t .
\]
The classes of the matrices \(uM(a,b)\), for \(u\in R^\times\),
generate the entire kernel in (D7). In particular, if the residue field
is finite and all vertical branch degrees are even, any one of these
matrices generates a kernel of order two.

\emph{Proof.} The identities needed for surgery hold in the ring itself,
\[
  \det M(a,b)=xa(2-xa)-1=-e^2,\qquad
  M(a,b)v=-e(y,x)^t,\qquad v^tM(a,b)v=0 .
\]
In particular \(e\) is a unit and the form splits generically.

The isotropic map \(R\xrightarrow{v} R^2\) gives a surgery
on the homotopy symmetric space. Its isotropy datum is supplied
by the equality \(v^tM(a,b)v=0\), since the space of homotopy
symmetric forms on the free module in degree zero is discrete.
The resulting object is
\[
   R\xrightarrow{(x,-y)^t}R^2\xrightarrow{-e(y,x)}R
\]
in homological degrees \(1,0,-1\). It is a shifted Koszul complex
and carries the induced Poincar\'e structure.

Its homology is one copy of \(k\) in degree \(-1\), so its class with
support at \(\m\) corresponds to a nonsingular one-dimensional form over
\(k\) with values in \(L_\m\). Call its coefficient \(\lambda\in L_\m\).

Tensoring this surgery diagram by \(\langle u\rangle\) multiplies
\(\lambda\) by \(\bar u\). The resulting lines generate \(W(k,L_\m)\).
Since surgery is a bordism, forgetting support sends their classes
to the original matrix classes. This map factors through (D7) and
identifies the quotient with the last filtration step. Thus the
matrices generate the kernel.
\hfill\(\square\)

Consider
\[
 R_0=\Z_2[[x,y]]/(2-x^2-xy-y^2),\qquad
 M_0=\begin{pmatrix}xy&1\\1&x(x+y)\end{pmatrix}.
\]
The linear initial form of the relation in the ambient maximal ideal
is \(2\), so the quotient is regular local of dimension two, with
parameters \(x,y\). The initial form of \(2\) there is \(x^2+xy+y^2\),
nonzero of degree two. The ring is a domain of mixed characteristic.
Modulo two the binary polynomial is irreducible over \(\F_2\), and
the normalization of the resulting domain is
\[
     \F_2[[x,y]]/(x^2+xy+y^2)
            \lhook\joinrel\longrightarrow \F_4[[y]],
       \qquad x\longmapsto \alpha y,\quad \alpha^2+\alpha+1=0 .
\]
Indeed the image is \(\F_2+y\F_4[[y]]\), the extension is finite and
birational since \(\alpha=x/y\), and the target is a DVR. Thus (D7)
gives a kernel isomorphic to \(\Z/2\).

Taking \(a=x\), \(b=x+y\) in the binary generator calculation
gives \(M_0\). Its supported form has rank one over \(\F_2\), so
\([M_0]\) is the unique nonzero element of the kernel.
Section~\ref{elem} gives exactness at all subsequent terms. The
field and DVR cases show that the dimension is minimal.

\labelled{Where the DVR proof stops}
Write \(K=\Fr R_0\). The regular sequence \(x,y\) gives an exact sequence
\[
 0\longrightarrow R_0v\longrightarrow R_0^2
     \xrightarrow{(y,x)} (x,y)\longrightarrow 0 .
\]
The quotient is torsion-free, so \(R_0^2\cap Kv=R_0v\). But the ideal
\((x,y)\) has rank one and needs two generators. Thus \(R_0v\) fails
to be a direct summand, precisely the step where \S\ref{dvr}
uses the DVR hypothesis. This only rules out extending the chosen
lagrangian. The branch calculation detects the class independently of that choice.

The localization of \(\Z[x,y]/(2-x^2-xy-y^2)\) at \((x,y)\)
gives the same example. Its normalized special fibre is
\(\F_4[y]_{(y)}\), with the same residue extension.

\par\Needspace{6\baselineskip}
\subsection{The threefold and a finite quotient}\label{three}

Write \(A=R_1\) and \(M=M_1\) in the notation of \S\ref{th:examples}. Thus
\[
 A=\Z_2[[x,y,z]]/(2-xy-z^2),\qquad M=\begin{pmatrix}xz&1\\1&yz\end{pmatrix}.
\]
The equation has linear term \(2\) in the ambient regular local ring. Hence \(A\)
is regular of dimension three, with parameters \(x,y,z\). The determinant is
\(-(1-z^2)^2\), and \((y,-z)^t\) is isotropic. Thus \(M\) is unimodular and
generically split.

To detect the class, reduce to \(B=\F_2[x,y,z]/(x^2,y^2,z^2,xy)\). For a unimodular
form \(c\) on \(P\) over \(B\), the rule \(\bar v\mapsto c(v,v)\) is an
\(\F_2\)-linear map \(P/\m_B P\to B\), since \(r^2=\bar r\) in \(B\).
Let \(\lambda,\mu\) extract the coefficients of \(xz,yz\) from this map.
The scalar
\[
 \epsilon(c)=\bar c^{-1}(\lambda,\mu)
\]
is additive and isometry invariant. For a metabolic form both functionals vanish
on the reduced lagrangian, so their dual vectors belong to that same lagrangian
and pair to zero. Thus \(\epsilon\) is a Witt invariant. For \(M\), the two
functionals are the coordinate projections, and the inverse residue matrix
interchanges the coordinates. Hence \(\epsilon(M_B)=1\).

There is a second isotropic vector \((z,-x)^t\). Away from the closed
point one of the two has a unit coordinate and therefore generates a
lagrangian. For a symmetric binary matrix \(M\) with
\(\det M=-D^2\) and \(D\) a unit, put
\(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
Then \(T=D^{-1}JM\) satisfies \(T^tMT=-M\).
This proves exact order two for \([M_1]\) without using (D1).

An equivalent representative is
\([M]=-[\pf{u,v}]\), where \(u=1+xz\), \(v=1-yzu\) and
\(\pf{u,v}=\langle1,-u\rangle\otimes\langle1,-v\rangle\).
Indeed, the leading principal minors of \(M\perp\langle1\rangle\)
in the basis \(e_1+e_3,e_2,e_3\) are \(u,-v,-(1-z^2)^2\).
Diagonalization gives \(\langle u,-uv,v\rangle\).

\labelled{Changing the coefficient ring}
The computation works over the localization of
\(\Z[x,y,z]/(2-xy-z^2)\) at \((x,y,z)\) and over its henselization.
For the latter the same map to the Artin quotient exists by henselianity.
It also works over the Witt vectors of a perfect field of characteristic
two. Compose the two coefficient functionals with inverse Frobenius
to make them linear. The value of the pairing is again \(1\).
The same test gives noninjectivity on the singular normal special fibre.

\par\Needspace{6\baselineskip}
\subsection{Exactness at the fraction field in dimension three}\label{dim3pur}

Let \(R\) be excellent regular local of dimension three in mixed
characteristic \((0,2)\). Suppose its special fibre contains a regular
local curve through the closed point. Then
\[
              \im\big(W(R)\to W(K)\big)=W_{\nr}(K/R).
                                                               \tag{D8}
\]
More generally it suffices that the branch transfers at the closed
point from the normalizations of characteristic-two curves generate
\(W(k,L_{\m})\).

\emph{Proof.} Apply (D5). The possible outgoing differential from
\(E_2^{0,0}=W_{\nr}(K/R)\) beyond the first page is \(d_3\), since
the second differential has target in an odd row. Its target is a
quotient of \(E_1^{3,-2}=W(k,L_\m)\). A regular characteristic-two
curve gives a summand in \(E_1^{2,-2}\) whose residue onto this group
is surjective by the DVR formula. More generally use the branch
calculation of \S\ref{surf}. Thus the target vanishes.
The low-dimensional comparison in \S\ref{comp} identifies the edge
image with the left side of (D8).

For \(R_1\) the curve \(x=z=0\) has ring \(\F_2[[y]]\).
This proves exactness at the field for \(R_1\). We prove exactness
at all its positive terms in \S\ref{dyanode} by writing \(xy=2-z^2\).

\par\Needspace{6\baselineskip}
\subsection{Failures at every ramification order}\label{higherex}

For an integer \(e\ge3\), put \(n=e-2\), \(s=t^n\) and \(u=t^n+z^n\).
Define
\[
 A_e=\Z_2[[x,y,z,t]]/(2-xy s-z^2u),\qquad
 M_e=\begin{pmatrix}xz&1\\1&yz\,s u\end{pmatrix}.
\]
For \(e=2\) omit \(t\) and set \(s=u=1\), so \((A_2,M_2)=(R_1,M_1)\) from \S\ref{three}. Then \(A_e\) is
complete regular local of dimension four for \(e\ge3\), and three for
\(e=2\). Indeed the equation has nonzero linear term \(2\).
In the associated graded polynomial ring on the parameters, the right
side of \(2=xy s+z^2u\) is a nonzero homogeneous polynomial of degree
\(e\). Thus \(2\in\m^e\setminus\m^{e+1}\).
Even the special fibre is integral. Its homogeneous equation is primitive
of degree one in \(y\) over the polynomial ring in the other variables,
hence irreducible. The associated graded ring of the special fibre is
therefore a domain.

\labelled{Generic splitting and order}
Write \(b_e\) for the bilinear form with matrix \(M_e\).
Let \(D=1-z^2u\), a unit. Then
\[
 \det M_e=(2-z^2u)z^2u-1=-D^2,\qquad
 b_e((ys,-z),(ys,-z))=ysz(xys+z^2u-2)=0 .
\]
Thus \(b_e\) splits over the fraction field. With
\(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
and \(T=D^{-1}JM_e\), we have
\(T^t M_e T=D^{-2}(\det M_e)M_e=-M_e\), so \(2[b_e]=0\).

\labelled{Nonvanishing}
For \(e\ge3\) reduce modulo \((2,x^2,y^2,z^2,xy)\) and extend coefficients
from \(\F_2[[t]]\) to \(l=\overline{\F_2((t))}\).
The ring obtained is \(l[x,y,z]/(x^2,y^2,z^2,xy)\).
In the invariant of \S\ref{three} apply inverse Frobenius on \(l\) to the two
extracted coefficients to make the functionals linear.
The diagonal entries become \(xz\) and \(t^{2n}yz\), giving
\(\epsilon(M_e)=t^n\ne0\). For \(e=2\) use \S\ref{three}.
This proves the existence of an element of exact order two for every
\(e\ge2\). It does not assert failure for every ramified dyadic ring.

\par\Needspace{6\baselineskip}
\subsection{Power series over the surface counterexample}\label{dyadicextension}

For \(m\ge0\) set
\[
 A=R_0[[t_1,\ldots,t_m]],\qquad
 D=\F_2[[t_1,\ldots,t_m]],\qquad D'=\F_4[[t_1,\ldots,t_m]] .
\]
Then \(A\) is complete regular local of dimension \(m+2\).
The augmented complex is exact from \(W(\Fr A)\) onward and
\[
 \ker\rho_A\simeq\operatorname{coker}\big(W(D')\xrightarrow{\operatorname{Tr}}
 W(D)\big),\qquad 0\ne[M_0]\in\ker\rho_A .
\]
Here the transfer uses the induced duality lines, trivialized over
the local rings. In particular \(m=3,4\) give failures of full
exactness in dimensions five and six. Nonvanishing itself is immediate.
Evaluation at \(t_i=0\) retracts the map from \(W(R_0)\), and the
generic lagrangian extends to \(\Fr A\). The class still has order two.
Independently, \(R_1[[t_1,\ldots,t_{d-3}]]\) carries \([M_1]\ne0\)
in its generic kernel for every \(d\ge3\) by the same retraction
and the elementary detector of \S\ref{three}.

\labelled{The ordinary row}
The map \(R_0\to A\) is regular, by excellence and completion of
the local polynomial algebra. Write \(A=\varinjlim A_i\) with local
essentially smooth models over \(R_0\). Sections~\ref{move} and~\ref{elem} give \(\HH^{>0}(A_i)=0\),
since \((A_i)_{\m_{R_0}A_i}\) is regular local of dimension two.
The rings \(A_i/x\) and \(A/x\) are regular over the excellent DVR
\(R_0/x=\Z_2[[y]]/(2-y^2)\), so \S\ref{unram} applies. Localization
therefore gives \(\HH^{>0}(A_i[1/x])=0\).
Every local ring on the opens where \(x\) is inverted, both on
the models and on \(A\), is regular over a field or an excellent
DVR obtained by localizing \(R_0\) at a nonmaximal prime.
Thus (G) holds on their stalks. As in \S\ref{continuity}, continuity of
Zariski cohomology now gives \(\HH^{>0}(A[1/x])=0\).
The map \(\HH^0(A[1/x])\to W(A/x)\) is onto by lifting matrices
and multiplying by \(\langle x\rangle\). Localization gives
\(\HH^{>0}(A)=0\).

\labelled{The skew row}
Put \(Z=V(2)\). Its normalization \(\widetilde Z=\Spec D'[[y]]\)
is finite via \(x=\alpha y\) as in \S\ref{gen}, and is an isomorphism
off \(V(x,y)=\Spec D\). The inverse image of this closed set is
\(\Spec D'\). With all duality lines induced from \(A\) there is
an exact sequence of complexes
\[
 0\to C(D')[-2]\longrightarrow C(\widetilde Z)[-1]\oplus C(D)[-2]
 \longrightarrow C_Z(A)\to0 .
\]
The first map is inclusion on the divisor \(y=0\) and negative
transfer. The second is transfer plus inclusion. Transitivity of
finite duality gives a complex. It is termwise exact by the isomorphism
off \(V(x,y)\). Over that locus the last map is of the form
\((v,w)\mapsto\operatorname{Tr}(v)+w\), with kernel the graph of
negative transfer. All three source rings are regular local. Each
is finite Cohen--Macaulay over \(A\), so its dualizing complex is
a free line in the indicated codimension. Indeed the Ext and
Koszul argument in \S\ref{finitecurves} works with its dimension
in place of two. By characteristic-two exactness the skew row
thus has cohomology only in columns one and two. In column two
it is precisely the displayed cokernel.
In (D5) the only total-degree-zero terms on the second page are then
\((0,0)\) and \((2,-2)\). Both survive, since odd rows vanish and
no column beyond two remains. The edge and (D1) give the assertions.

\par\Needspace{6\baselineskip}
\subsection{Positive exactness for the dyadic threefold}\label{dyanode}

We prove that \(\HH^a(R_1)=0\) for every \(a>0\). The same
calculation works with one further variable in the coefficient ring.
Let \(V\) be a complete unramified DVR of mixed characteristic \((0,2)\)
with residue field \(k\). Take \(z=(z_1,\ldots,z_m)\), \(m=1\) or \(2\),
and \(G\in(z)^2 V[[z]]\). Put
\[
 B=V[[z]],\qquad t=2-G(z),\qquad D=B/(t),\qquad
 A=B[[u,v]]/(uv-t).
\]
The element \(t\) is a parameter, so \(D\) is a DVR or a regular
local surface. By \S\ref{dvr} and \thmref{th:tail}, \(W(D)\to\HH^0(D)\)
is surjective and \(\HH^a(D)=0\) for \(a>0\). We will use only these
two facts about \(D\).

\labelled{Calculation before completion}
Write \(P=B[u,v]/(uv-t)\) and \(Y=\Spec P\). This scheme is regular
on the Laurent charts and also at \(u=v=0\), since \(t\) is a
parameter there in the base. Its completion at \((\m_B,u,v)\) has
ring \(A\). On \(Y\) the divisor \(u=0\) is \(\A^1_D\), with normal
line trivialized by \(u\). Its complement is \(\Gm{}_B\).
The affine-line calculation of \S\ref{move} and localization at zero give
\[
 \HH^a(\A^1_D)=\HH^a(D),\qquad
 \HH^a(\Gm{}_B)\simeq\HH^a(B)\oplus\HH^a(B).
\]
Indeed the residue at zero has a section given by pullback followed
by multiplication by \(\langle u\rangle\). The two groups in the
display vanish for \(a>0\), using \thmref{th:two} for \(B\).
Localization on \(Y\) therefore gives \(\HH^a(Y)=0\) for \(a\ge2\)
and an exact sequence
\[
 \HH^0(\Gm{}_B)\longrightarrow\HH^0(D)
 \longrightarrow\HH^1(Y)\longrightarrow0 .
\]
To lift a class in \(\HH^0(D)\), represent it by a unimodular
symmetric matrix on \(D\), lift the matrix to \(b\) over the local
ring \(B\), and use \(\langle u\rangle b\). Its residue is the
prescribed class. Thus \(\HH^1(Y)=0\) as well.

\labelled{Supports finite over the base}
Put \(\mathfrak q_u=(\m_B,v)\) and \(\mathfrak q_v=(\m_B,u)\)
in \(A\). A cocycle of positive degree whose closed support misses
both points is a boundary. Indeed, let \(I\) be the radical ideal
of its support and put \(M=A/I\). The only nonclosed points of
\(\Spec(k[[u,v]]/(uv))\) are the generic points of the two axes.
Hence \(M/\m_BM\) has finite length. Lift monomials spanning this
quotient and expand successively modulo the powers of \(\m_B\).
Completeness of \(B\) and separatedness of \(M\) show that the
same monomials generate \(M\) over \(B\).

In particular \(P\to M\) is surjective. For its kernel \(J\),
the quotient \(P/J=M\) is already complete local at the point
\((\m_B,u,v)\). Thus \(A/JA=M\) and \(JA=I\). By \S\ref{functor}
completion induces an isomorphism of the two complexes supported
on this closed subscheme, including their Ext lines. The cocycle
therefore comes from \(Y\), where it is a boundary.

\labelled{Moving the support off the axes}
In degree one first remove the components of \(V(2)\) from the
support of the cocycle. For each of the finitely many corresponding
DVRs prescribe its residue by a diagonal field form. One can arrange
each entry to have valuation one with specified leading unit at the
chosen DVR and valuation zero at the others, by weak approximation.
Subtract this boundary. The support then misses all generic
points of the special fibre. For \(a\ge2\) this holds automatically
by codimension. It remains to move
it off both axes. An automorphism may change the trivialization of the
Ext lines, but its inverse acts on any primitive we construct.

First suppose \(g=G\bmod 2\ne0\). In the special fibre write
\[
             C=k[[z,u,v]]/(uv+g(z)),\qquad e=\operatorname{ord}(g)\ge2.
\]
The weights of \(z_i,u,v\) are \(1,1,e-1\), respectively. The associated
graded ring is \(k[z,u,v]/(uv+g_e(z))\), where \(g_e\) is the initial
homogeneous part. Indeed the ideal is principal and initial forms multiply
in the ambient polynomial domain. The graded quotient is a domain since
the displayed primitive linear polynomial in \(v\) is irreducible.
Thus \(C\) is a domain.

The ideal of the support contains a function
whose reduction \(f\) in \(C\) is nonzero. We will move this function so
that it restricts nontrivially to the \(u\)-axis and then to the \(v\)-axis.

Introduce indeterminates \(c=(c_1,\ldots,c_m)\). The substitution
\[
      z=u c,\qquad v=-g(uc)/u,\qquad u=u
\]
sends \(C\) injectively to \(k[c][[u]]\). In fact the nonzero leading
weighted form of \(f\), of weight \(w\), gives the coefficient of \(u^w\)
by evaluation at \((c,1,-g_e(c))\) in the order \((z,u,v)\).
This evaluation is nonzero. Localizing the graded domain at \(u\) identifies
its degree-zero part with \(k[z/u]\), and the evaluation corresponds
to the nonzero element obtained by dividing the leading form by \(u^w\).

Even over a finite field one can substitute \(c_i=u^{N_i}\) with positive
integers \(N_i\) so the series stays nonzero. Choose the lexicographically
least exponent vector \(\beta\) of a monomial in \(c\) occurring in the
series and the least \(u\)-exponent \(l\) for that vector. Choose, from
right to left,
\[
              N_i> l+\sum_{j>i}N_j\beta_j.
\]
The resulting term \(u^{l+\sum N_i\beta_i}\) has strictly lower order
than every other term. These substitutions are legitimate since the
coefficients at each \(u\)-degree are polynomials.

Let \(b_i(u)=u^{N_i+1}\). In the mixed-characteristic ring \(A\) use
the actual automorphism
\[
 u\longmapsto u,\qquad z\longmapsto z+b(u),\qquad
 v\longmapsto v-\frac{G(z+b(u))-G(z)}{u}.
\]
The quotient is integral, the equation is preserved and the inverse uses
\(-b\). Reduction on the \(u\)-axis gives exactly the nonzero series above.
Apply the construction again interchanging \(u,v\) to the transformed
function. This second automorphism fixes the \(u\)-axis pointwise since
the translation is divisible by \(v^2\). Both generic points now lie
outside the transformed support.

If \(g=0\), then \(G=2H\) with \(H\in(z)^2\), and rescaling \(v\) by a
unit puts the equation in the form \(uv=2\), preserving the two axes.
On the special fibre the support misses the generic points of the two
components by construction. On the component \(v=0\) choose a nonzero
restriction of a function in its ideal. The substitution \(z=uc\) is
injective on \(k[[z,u]]\), and the same choice of exponents moves the
support off the \(u\)-axis by \(z\mapsto z+b(u)\). Do the same on the
other component, fixing the first axis.

Thus the transformed cocycle is a boundary. Applying the inverse
automorphism gives the same conclusion for the original class.
Taking \(V=\Z_2\), \(m=1\), \(G=z^2\) and \((u,v)=(x,y)\)
proves the assertion for \(R_1\). Together with \S\ref{dim3pur}
this proves the assertions about \(R_1\) in \S\ref{th:examples}. \hfill\(\square\)

\par\Needspace{9\baselineskip}
\section{Generic injectivity and the spectral sequence}\label{s:odd}

Assume \(2\in R^\times\) from now on. We use the two coefficient
rings \(\Lambda_2=\Z_{(2)}\) and \(\Lambda=\Z[1/2]\). Together they
detect vanishing. The semilocal calculation at two will serve both
for generic injectivity and for moving threefolds.

\par\Needspace{6\baselineskip}
\subsection{Odd-degree transfer}\label{direct}
\begin{lem}\label{seminj14}
Let \(B\) be regular local with 2 invertible. Let \(A\) be the
semilocalization at finitely many points of a closed subscheme of
affine space over \(B\) defined by equations independent in the
ambient cotangent space at each selected point. Generic restriction
on \(W(A)\otimes\Lambda_2\) is injective, with the total fraction
ring as target ring. This includes \(A=B\).
\end{lem}
\begin{proof}
First let \(A\) be a regular semilocal domain essentially of
finite type over \(\Z\), with fraction field \(F\). It suffices to
kill the integral kernel after tensoring with \(\Lambda_2\).
Represent a kernel element by a unimodular space \(b\) of rank \(2r\).
The scheme \(X\) of rank \(r\) isotropic summands is projective
and smooth over \(A\), with geometric fibres pure of dimension
\(r(r-1)/2\). Indeed at an isotropic summand \(L\) the derivative
of the equations on the Grassmannian is symmetrization from
\(\Hom(L,L^\vee)\) to \(\operatorname{Sym}^2L^\vee\), which is onto.
Witt decomposition gives a point over \(F\). Apply Feld
\cite[Corollary 7.20]{F} with the open equal to \(X\) and \(\ell=2\).
This allows disconnected geometric fibres. We obtain a regular
finite locally free \(A\)-algebra \(D\) of odd rank on which \(b_D\)
has a lagrangian.

At every closed point the fibre algebra of \(D\) is a product
of Artinian complete intersections. Indeed the base parameters
form a regular sequence by flatness with zero-dimensional quotient
in each regular local ring above the point. Choose a functional
on the fibre nonzero on the socle of each local factor. Its
multiplication pairing is perfect since each nonzero ideal in a
factor contains the simple socle. Lift these choices simultaneously
to \(\lambda\in\Hom_A(D,A)\) by Chinese remainders. Then
\(c(u,v)=\lambda(uv)\) is unimodular. The lagrangian of \(b_D\)
remains a half-rank isotropic summand after transfer, so
\([b][c]=0\) in \(W(A)\).

The odd-rank class \([c]\) is a unit over \(\Lambda_2\).
Diagonalize by choosing vectors of unit value simultaneously
in the residue fields. The diagonal lines generate a finite
elementary abelian two-group \(G\). Their sum acts invertibly
on \(\Lambda_2[G]\), since modulo two its augmentation is one
and the augmentation ideal is nilpotent. Pass to the Witt ring.
This proves the finite-type assertion, also componentwise.

\labelled{Passage to the stated semilocal rings}
Write \(B=\varinjlim B_\lambda\) by \cite[Theorem 1.1]{Swan},
using regular local stages essentially of finite type over \(\Z\)
with local maps. Descend the equations, contract the selected
primes, and form the corresponding semilocal quotients \(A_\lambda\).
Their colimit is \(A\), since an element avoids all the primes
exactly when it avoids all contractions at a stage representing it.
Independence of the equations persists at those primes. Any relation
modulo the square would map to one upstairs, and the residue field
maps are injective. Thus each \(A_\lambda\) is regular.

Descend a unimodular form in the integral kernel and a lagrangian
over \(A[1/u]\), with \(u\) nonzero on every component.
These are finite data, including a splitting idempotent, the
isotropy equations and bases on a finite principal cover.
Each component at the chosen stage has a maximal ideal coming
from a selected point. The lift of \(u\) is nonzero there because
it maps to a nonzero element of the final local domain. Hence
the form is generically metabolic on every component at that stage.
Apply the finite-type assertion and extend scalars to \(A\).
\end{proof}

\par\Needspace{6\baselineskip}
\subsection{The comparison away from two}\label{dfjkcheck}
We recall the local argument for \cite[Corollary E.4]{DFJK}.
The case containing a field follows from \cite{BG}. In mixed
characteristic \((0,p)\), \(p>2\), write \(U=X[1/p]\).
The point groups over \(p\) vanish over \(\Lambda\) since the
Witt groups of positive characteristic fields are 2-primary.
On \(U\), equicharacteristic exactness on stalks gives a flasque
resolution of the Zariski Witt sheaf \(\cW_U\). By the signature
isomorphism and exactness of direct image for the support map
\cite[Lemma 4.6 and Theorem 8.6(2)]{JR},
\[
 \begin{aligned}
 H^a(C^\bullet(X)\otimes\Lambda)
 &\simeq H^a_{\rm Zar}(U,\cW_U\otimes\Lambda)
 \simeq H^a(U_r,\Lambda)\\
 &= H^a(X_r,\Lambda)
 \simeq H^a_{\rm Zar}(X,\cW_X\otimes\Lambda).
 \end{aligned}
\]
Indeed \(U_r=X_r\) on real spectra, since ordered fields have
characteristic zero. Global sections on the local scheme \(X\)
equal the stalk at the closed point. The last group is therefore
\(W(R)\otimes\Lambda\) for \(a=0\) and zero otherwise. Naturality
of signature identifies the degree-zero map with the augmentation.
Thus \eqref{seq:G} is exact over \(\Lambda\). In particular
Lemma~\ref{seminj14} for \(A=R\) proves \thmref{th:inj} for \(2\in R^\times\)
integrally by combining the two localizations.

\par\Needspace{6\baselineskip}
\subsection{The surviving columns}\label{six}
The spectral sequence of \cite[Theorem 7.2]{BW}, with the
differential of \S\ref{functor}, has second page
\[
 E_2^{a,b}=
 \begin{cases}\HH^a(R)& b\equiv0\bmod4,\\0&\text{otherwise}\end{cases}
 \quad\Longrightarrow\quad W^{a+b}(R).
\]
We use this spectral sequence also for regular semilocal rings,
with the same codimension filtration. Over a commutative semilocal
ring with 2 invertible the shifted
groups in degrees one, two and three vanish.
More precisely, \cite[Theorem 2.3]{BP} treats the odd groups.
In degree two use \cite[Example 1.4.12]{B} and a symplectic basis
componentwise over the semilocal ring.
The first possible higher differential is \(d_5\).

\labelled{Local rings of dimension at most eight}
For \(2\le d\le8\), \thmref{th:tail} removes the last two
columns. Higher differentials have bidegree \((r,1-r)\),
so only \(d_5\) from zero to five and from one to six can
remain. In total degree zero the pieces are \(E_\infty^{0,0}\)
and \(E_\infty^{4,-4}=\HH^4\). The edge is generic restriction
by the quotient of the support filtration at its first step.
The cokernel of \(d_5^{0,0}\) in bidegree \((5,-4)\)
has total degree one and vanishes.
For the arrow \(d_5^{1,0}\), the kernel in bidegree
\((1,0)\) and the cokernel in \((6,-4)\) vanish in total
degrees one and two, respectively. Columns two and three are
permanent and vanish as well. With absent columns read as zero
(and the DVR calculation in dimension one), this gives
\[
 \begin{gathered}
 0\to\HH^4(R)\to W(R)\xrightarrow{\rho_R} W_{\nr}(K/R)
           \xrightarrow{d_5}\HH^5(R)\to0,\\
 \HH^2(R)=\HH^3(R)=0,\qquad
 \HH^1(R)\xrightarrow[\sim]{d_5}\HH^6(R).
 \end{gathered}                                               \tag{S}
\]
In particular \(\HH^4=0\) by generic injectivity. For \(d\le6\) the last two
vanishings give full exactness. For \(d=7,8\) it remains to kill
the surface term \(\HH^{d-2}\) and, when \(d=8\), the threefold
term \(\HH^5\).

\labelled{The semilocal groups for the cuts}
For a regular semilocal \(A\) of the indicated dimension we have
\[
 \begin{array}{c|c|c}
 \text{degree }a&\dim A\text{ at most}&\text{vanishing}\\ \hline
 1&5&\HH^1(A)=0\\
 2&6&\HH^2(A)=0\\
 3&7&\HH^3(A)=0\\
 4&7&\HH^4(A)\otimes\Lambda_2=0
 \end{array}                                                   \tag{1}
\]
In the last row assume the presentation of Lemma~\ref{seminj14}.
Indeed the potential targets are in columns six, seven, eight
and nine respectively, beyond the corresponding bounds.
There are no incoming differentials. The first three rows
therefore vanish by the shifted semilocal Witt calculation.
No local tail vanishing on semilocal rings is used.
For the last row the contribution in total degree zero is in
the kernel of generic restriction, which is zero at two.
If \(x\) is a parameter at every maximal ideal and the same
row applies to \(A/x\), localization gives the same vanishing
on \(A[1/x]\). The support complex is shifted by one via
adjunction for \(x\), so the relevant sequence is
\[
 \HH^a(A)\longrightarrow\HH^a(A[1/x])\longrightarrow\HH^a(A/x).
\]
We allow line twists from \(A\), which are free by semilocality.

\par\Needspace{6\baselineskip}
\subsection{Exactness and the support filtration}\label{completion}
\labelled{A criterion in arbitrary dimension}
Suppose the last nonzero column of the
Gersten--Witt second page of \(R\) has index at most \(c\ge0\).
Then (G) is exact if and only if
\[
 W(R)\twoheadrightarrow W_{\nr}(K/R)
 \quad\text{and}\quad
 \HH^i(R)=0\qquad(1\le i\le c-5).                           \tag{T}
\]
A range with upper endpoint less than one is empty. Thus for
\(d\ge2\) one can always use \(c=d-2\) by \thmref{th:tail}.
For \(d\ge5\), part (i) of \thmref{th:odd} improves this to \(c=d-3\).

\emph{Proof.} Necessity is immediate. For sufficiency, the image of the edge
map consists of the permanent cycles in column zero. Hence purity
makes every class in column zero permanent, also in the translated
rows by periodicity. Any nonzero differential after the first
page would move at least five columns to the right. Its source
must therefore be in column zero or in one of the positive columns
at most \(c-5\). The latter are zero by hypothesis, so the sequence
collapses. A positive column with index not divisible by four has
zero abutment in each of its nonzero rows. For positive columns of index
divisible by four, use periodicity to put them in total degree zero.
They lie in the positive filtration of \(W(R)\), which vanishes
by generic injectivity. This kills every positive column.
\hfill\(\square\)

\labelled{An equivalent support criterion}
For use in \S\ref{limit14} we record the criterion on the exact
couple. Put \(\T^a=\Perf_{\cod\ge a}(R)\), with the usual duality,
and \(D_a^j=W^j(\T^a)\), \(E_a^j=W^j(\T^a/\T^{a+1})\).
Localization gives
\[
 D_{a+1}^j\xrightarrow{i_a}D_a^j\xrightarrow{j_a}E_a^j
   \xrightarrow{\delta_a}D_{a+1}^{j+1}\xrightarrow{i_a}D_a^{j+1}.
\]
Here \(E_a^j=C^a(R)\) for \(j\equiv a\bmod4\) and is zero
otherwise. The Gersten differential is \(j_{a+1}\delta_a\).
Exactness of (G) is equivalent to vanishing of every \(i_a\),
or equivalently injectivity of every \(j_a\). Indeed these
conditions give short exact sequences
which splice to give (G). Conversely \(j_0\) is injective by
the augmentation and shifted vanishing. If \(j_a\) is injective
in all degrees, \(\delta_a\) is onto. For
\(\delta_a w\in\ker j_{a+1}\), the element \(w\) is a Gersten
cycle, hence in the image of \(j_a\) by exactness. Thus
\(\delta_a w=0\), proving the induction.

\par\Needspace{9\baselineskip}
\section{Coefficients and generic equations}\label{s:surface}
\par\Needspace{6\baselineskip}
\subsection{Dimension indexing and finite maps}\label{lines}
We start with infinite residue field by \S\ref{descent}.
No excellence is assumed. The finite regular ambient schemes have
pure maximal height, meaning that their local rings at closed points
have one common dimension. If \(B\) is one of them of dimension \(b\),
set
\[
  \omega_B=\Ext_R^{d-b}(B,R),\qquad
  C_i(B)=C^{b-i}(B,\omega_B).
\]
We use the same symbol for an affine scheme and its ring when the
meaning is clear. Thus \(C_2,C_1,C_0\) are the groups of surface,
curve and closed point coefficients. Write \(\dd:C_i\to C_{i-1}\).
On proper schemes over \(X\) the index is the dimension of a closure. On opens we retain the index of the ambient scheme.

\labelled{Intrinsic coefficients}
For an integral scheme \(Z\) finite over \(R\) of dimension \(i\),
with field \(E\) over \(F=\kappa(\mathfrak p)\) at its image, put
\[
   M(Z)=W\bigl(E,\Hom_F(E,L_{\mathfrak p})\bigr),\qquad
   L_{\mathfrak p}=\Ext^{d-i}_{R_{\mathfrak p}}(F,R_{\mathfrak p}).
\]
A coefficient on a point with closure \(Z\) in any such \(B\) belongs
canonically to \(M(Z)\). On a finite map preserving dimension the
transfer uses evaluation at \(1\) under the adjunction of the dual
lines. For a birational map it is an isomorphism. These conventions
also apply to a closed point and to a finite extension of its field.

\labelled{Verification of the conventions}
Parameters from \(R\) can be chosen to be a simultaneous system of
parameters on \(B\) by prime avoidance. Since \(B\) is regular, it is
Cohen--Macaulay as an \(R\)-module of dimension \(b\). If \(D_R\) is
the minimal injective resolution of \(R\), then
\(\Hom_R(B,D_R)\) has cohomology only in degree \(d-b\), where it is
the dualizing line \(\omega_B\). It is a line because the local rings
of \(B\) are regular. It is free since \(B\) is semilocal. At a point over \(\mathfrak p\) the socle in degree \(d-i\) is precisely
\(\Hom_F(E,L_{\mathfrak p})\), by adjunction and the dimension formula.
Keep the original differential on these injective complexes when
reindexing. This fixes the common residue convention.

For \(R\to B\to B'\) finite with both schemes regular the identity
\[
 \Hom_B(B',\Hom_R(B,D_R))=\Hom_R(B',D_R)
\]
makes the transfers transitive. Evaluation at \(1\) gives a chain map.
In fact at a one-step specialization take a lattice stable under the
source algebra. Its dual computed before or after evaluation is the
same, since testing against all multiples of a lattice element tests
the entire functional. The quotient pairing is therefore the transferred
pairing. Splitting the finite-length quotient over the points above
the target and reducing to the socles gives the asserted residue
identity. This is the coherent description of the Gersten--Witt complex
\cite{Gi,First,RD}. It requires no separability of residue fields.

In particular, when two surfaces are embedded into the same regular
finite scheme along an identified curve, equal and opposite coefficients
on that curve cancel literally. A choice of unrelated scalar
trivializations on the two surfaces could obscure this equality.

These conventions apply also to a finite integral support that is
regular only off its closed points, for each step involving only
points of that open. For a finite map the restriction of the
residual complex to the open still satisfies the same adjunction.
A field coefficient on any finite integral scheme is always
understood with the line in \(M(Z)\).

\labelled{The coefficient identity at a branch}
For example, let \(E'/E/F\) be a tower of finite residue field
extensions and let \(L\) be the target line. The identification
\[
  \Hom_E(E',\Hom_F(E,L))\simeq\Hom_F(E',L)
\]
sends \(h\) to \(z\mapsto h(z)(1)\). Evaluating successively at the
two units gives \(h(1)(1)\), the same functional as direct transfer.
At a shared curve the field map is the identity. The
identification of the two copies of its coefficient group therefore
introduces no numerical degree multiplier. When the map to the image
curve has higher degree we retain its full transfer.

\par\Needspace{6\baselineskip}
\subsection{Projective schemes}\label{eightinput}
For a projective \(f:T\to X\) use the dimension complex with
duality \(f^!R\), normalized to agree with \S\ref{lines}.
On an open in such a scheme keep the original dimension indices.
\labelled{Proper pushforward on the point complexes}
We detail this because a projection from a projective scheme need
not be finite on the punctured base. Use coherent Witt groups with
the dimension filtration on bounded coherent complexes. For a proper
map \(g:Z\to Y\) over \(R\), Grothendieck duality makes
\(\mathbf Rg_*\) duality preserving for the compatible dualizing
complexes \(g^!D_Y,D_Y\) \cite[Theorems 4.4 and 5.3]{CH}.
An object supported in dimension at most \(i\) is taken into the same
filtration level. The localization exact couples therefore give a
map commuting with the first differential, by the same filtration
argument as in \cite[\S4.5]{Gi}. In the quotient at dimension \(i\)
an image of smaller dimension is zero. For an image of dimension
\(i\), restrict the map on the reduced closure of the point in
its source scheme to a neighborhood
of the generic image where it is finite. D\'evissage at the point
then gives the transfer of \S\ref{lines}. Here and below the closure
of a point means its reduced Zariski closure, without normalization.
No orientation on a contracted fibre is required.

Equivalently embed the schemes into projective spaces over \(R\).
A closed immersion identifies the dimension complex with the
subcomplex supported on the closed subscheme, by the same point
description. This allows us to work throughout in the regular
ambient projective space, with its relative canonical twist and
degree shift. At a regular point of a pure \(b\)-dimensional
complete intersection, adjunction identifies the subcomplex locally
with the ordinary residue complex in codimension \(b-i\). These
conventions agree with taking restrictions to open sets. Base change
by \(R\to R(\mathbf t)\) commutes with these calculations by flat
base change or, on the point terms in a proper pushforward, by
extension of the coefficient functional. Dimension drops persist.
\par\Needspace{6\baselineskip}
\subsection{Adjoining generic coefficients}\label{generic}
For moving cycles and for the surface argument one may
replace \(R\) by
\[
 R'=R(\mathbf t)=R[\mathbf t]_{\m R[\mathbf t]}
\]
for finitely many independent variables, and keep the letter \(R\)
for the resulting ring. The dimension is unchanged. The operation
commutes with residues and finite transfers by \S\ref{functor}, and
is injective on cohomology by iterating \S\ref{descent}. In dimension eight we can make this extension before
choosing any supports, since we prove vanishing of the entire
cohomology group over the enlarged ring. Each prime of a finite algebra
extends to a prime of the same height. Indeed it is a polynomial
extension followed by localization, and its closure contains a closed
point over \(\m\) with residue field \(\ell\), which survives with
residue field \(\ell(\mathbf t)\).

Write \(\widehat Z=Z\times_R\Spec\widehat R\). For a finite scheme
this amounts to taking the completions at the finitely many closed
points. For an integral finite scheme \(N\) with generic point
\(\eta_N\) consider the condition
\[
          \widehat R\otimes_R\kappa(\eta_N)
                      \text{ is regular}.                    \tag{8.1}\label{fullfiber}
\]
It tests every prime above \(\eta_N\). It implies reducedness
of \(\widehat N\) by flatness, hence finite normalization by
\cite[Tag 032Y]{Analytic}, applied at each closed point.
It is invariant under finite birational replacement and descends
along a finite extension of the generic field by faithful flatness.

\labelled{Bad divisors on a finite scheme}
If \(N\) satisfies \eqref{fullfiber}, the singular locus of
\(\widehat N\) is closed by excellence. Contract its finitely
many generic points to \(N\). Each contraction is nonzero.
A height-one point with a singular point above it must therefore
equal one of these contractions. This argument controls all the
primes in the formal fibre, including those of positive height.

\par\Needspace{6\baselineskip}
\subsection{Testing equations before and after completion}\label{jetcalc}
On an affine chart consider an equation
\[
                       h=h_0+\sum_\nu t_\nu h_\nu ,
                                                              \tag{8.2}
\]
with coefficients defined before adjoining the \(t_\nu\). Where the
variations \(h_\nu\) generate the unit ideal, a vanishing \(h\) is
a parameter at every regular point. We use this test for cuts after the preparation. The derivations \(\partial/\partial t_\nu\)
act on the new coefficients and kill the old algebra.
For several equations use independent blocks. Selecting one nonvanishing variation per block gives a diagonal
minor with invertible entries. This proves independence.

\labelled{Avoidance by codimension}
If over an old point a condition on the coefficients has codimension
at least \(e\) in the polynomial fibre, any new point satisfying
it has height at least the old height plus \(e\). Take chains in
the polynomial fibre and use going down. In particular a condition
of fibre codimension two cannot hold at height at most one on a
finite scheme. A nonzero determinant condition at the generic
point of a prescribed divisor holds at its extended generic point
as soon as it holds for some choice over that residue field.
These counts take place before completion. A height-one prime after
completion has contraction of height at most one.

\labelled{Testing a divisor on the original base}
Suppose a function defines a parameter in a DVR on a finite
scheme \(S\) and at every point over its closed point in
\(\widehat S\) the corresponding quotient is regular. Its divisor
therefore satisfies \eqref{fullfiber}. Conversely, if a point
of any finite scheme has field \(F\) with
\(\widehat R\otimes_R F\) regular, the local maps to the completion
over that point are flat with regular closed fibre. When the
source is regular the target is regular and parameters of the
source stay part of a regular system. This follows by the flat
local dimension formula and lifting parameters of the fibre.

\par\Needspace{6\baselineskip}
\subsection{Choosing coefficients in a local ring}\label{select}
Let \(A\) be a universally catenary Noetherian local domain of
finite dimension, with closed point \(o\), maximal ideal
\(\mathfrak n\) and infinite residue field \(k\). This argument will allow preparation before any extension of
the coefficient field. For comparison with local Bertini
theorems using completed differentials see \cite{OS}.
We will use
\(A=R,\widehat R\). On a finite type \(A\)-scheme use
\[
   \delta(y)=\dim(A/\mathfrak p)+
        \operatorname{trdeg}_{\kappa(\mathfrak p)}\kappa(y),
      \qquad \mathfrak p\text{ the image of }y .
\]
This decreases by one under immediate specialization by the
dimension formula \cite[Tag \st{02IJ}]{Tags}. On the closed fibre it
is the dimension of the closure. A point of coefficient space
\(\A^m_A\) lying on the graph of \(a\in A^m\) over \(\mathfrak p\)
has \(\delta=\dim A/\mathfrak p\).

\begin{lem}[Specialization on a graph]\label{graph}
Let \(Z\subset\A^m_A\) be an irreducible closed subset with
generic point outside the closed fibre and
\(\delta(\eta_Z)\le m+b\), \(b\ge0\).
There is a dense open in \(\A^m_k\) such that for any \(a\in A^m\)
reducing into it, the graph of \(a\) meets \(Z\) off the closed
fibre only over primes with \(\dim A/\mathfrak p\le b\).
For \(b=0\) the graph misses \(Z\) altogether.
\end{lem}
\begin{proof}
Give \(Z\) its reduced structure. Blow up \(\mathfrak n\cO_Z\).
The exceptional locus \(E\), meaning the entire inverse image
of the closed fibre, has dimension at most \(m+b-1\). Indeed
the blowup is integral, has the same generic field, and \(E\)
is a proper closed subset over \(k\). By the fibre dimension
theorem a general fibre of \(E\to\A^m_k\) has dimension at
most \(b-1\), with a negative bound meaning empty. Omit the
closures of the images of nondominating components.
For \(b=0\) one may simply omit the image of \(Z_o\), of
dimension at most \(m-1\).

If the graph meets \(Z\) over a nonclosed \(\mathfrak p\),
the graph over \(\Spec A/\mathfrak p\) is a closed subscheme
of \(Z\). Its blowup in the closed point embeds in the blowup
just used, by the surjection of Rees algebras. Its exceptional
fibre has dimension \(\dim A/\mathfrak p-1\). Indeed it is
nonempty by properness, and is a Cartier divisor on an integral
scheme with generic \(\delta=\dim A/\mathfrak p\). It lies over
\(\bar a\), giving the asserted bound.
\end{proof}

\labelled{Using the lemma}
For a constructible bad incidence in
\(Y\times_A\A^m_A\), take the closures of its images in
coefficient space, stratum by stratum, away from \(o\).
If in the coefficient fibre over \(y\) its codimension is
at least \(c(y)\), every generic point of such an image closure
satisfies
\[
       \delta\le\delta(y)+m-c(y)                                \tag{8.3}
\]
for the image \(y\) of the generic point of the corresponding
irreducible stratum. This follows by adding transcendence degrees
and forgetting coordinates. We can impose finitely many such
conditions at once. Three cases will be used.

\begin{enumerate}\setlength{\itemsep}{3pt}
\item If \(c(y)\ge\delta(y)\) everywhere, all the incidences off
the closed fibre are avoided. This works also on nonproper charts.
\item Suppose \(Y\) is finite, integral, of dimension \(d\ge2\).
A fibre codimension of at least two on an open excludes bad
points of height zero or one there, by \(b=d-2\). Indeed on \(Y\)
one has \(\dim A/\mathfrak p=d-\height_Y(y)\).
\item At finitely many nonclosed points \(y\) finite over their
images, one can require nonempty polynomial open conditions on
the coefficient values over \(\kappa(y)\). Take the closures
from the fibre over each such point and use \(b=\delta(y)-1\).
A failure at \(y\) would violate this bound. For a closed point
use ordinary avoidance over its finite residue extension.
\end{enumerate}
For a single nonclosed fibre a proper closed condition over its
field spreads to a closure
with the same bound (8.3). All assertions hold for every lift of
a permissible residue vector.

\par\Needspace{6\baselineskip}
\subsection{Regular cuts after completion}\label{bert}
Here \(k\) is infinite. The arguments in \S\S\ref{select}--\ref{bert}
are independent of the assumption that \(2\) is a unit.
In mixed characteristic let \(V\)
be a Cohen ring for \(k\). In equal characteristic take \(V=k\)
using a coefficient field of the completion.
Fix generators \(x_1,\dots,x_e\in R\) of \(\m\). Choose a
Cohen presentation
\[
             V[[X_1,\ldots,X_e]]\twoheadrightarrow\widehat R,
                           \qquad X_j\longmapsto x_j ,
\]
by \cite[Tag 032A]{Coh}. The map is surjective by completeness.
We do not need a map \(V\to R\).

On a finite type affine chart over \(\widehat R\) write
\[
 B=P/J,\qquad P=V[[X_1,\ldots,X_e]][Y_1,\ldots,Y_n].
\]
Take the finite module \(D_B\) on \(dx_j,dy_l\) modulo
\(df\) for \(f\in J\), using formal partial derivatives in \(X\)
and polynomial ones in \(Y\). This gives a derivation killing
\(V\), which extends to localizations. This explicit module
suffices on each fixed chart. Write \(D(y)=D_B\otimes_B\kappa(y)\).

\begin{lem}\label{diff}
At every point \(y\) one has
\(\dim_{\kappa(y)} D(y)\ge\delta(y)-1\). If functions vanishing
at \(y\) have independent differentials in \(D(y)\), their
cotangent classes in the local ring are independent.
\end{lem}
\begin{proof}
At the prime \(Q\) of \(P\) representing \(y\), the dimension
formula gives
\(\height Q=e+\dim V+n-\delta(y)\).
Here the dimension of the quotient of \(V[[\mathbf X]]\) by
the contracted prime equals that of the corresponding quotient
of \(\widehat R\). The differentials of the relations factor at \(y\)
through \(QP_Q/(QP_Q)^2\), of dimension \(\height Q\) since \(P_Q\)
is regular. Thus the quotient of the \(e+n\) dimensional space
has dimension at least \(\delta(y)-\dim V\ge\delta(y)-1\). The last assertion
follows since the derivation kills products of two elements
of the maximal ideal after passage to the residue field.
\end{proof}

\begin{lem}[Simultaneous cuts]\label{bertlem}
On a fixed affine chart over \(R\) let an equation be the sum
of a fixed function and an \(R\)-linear combination of finitely
many functions \(h_i\).
Enlarge the list by multiplying by affine coordinates \(y_l\)
and use, for every resulting function \(g_i\), a coefficient
\[
                a_i+\sum_{j=1}^{e} b_{ij}x_j .                 \tag{8.4}
\]
Use independent blocks for different equations. On the open
of the completed chart off the closed fibre where all the
respective lists generate the unit ideal, one may choose all
coefficients in \(R\) so that at every common zero the equations
have independent cotangent classes. The affine coordinates here generate the chart algebra over
the base. On principal opens one may retain the original
coordinates since differentials localize. The assertion applies to
each sublist on its corresponding open. One may simultaneously
impose the conditions of \S\ref{select} on values.
\end{lem}
\begin{proof}
First treat the coefficient symbols as constants for the
derivation on the completed chart. At each point \(y\) of
the indicated open the map from variations to
\(\kappa(y)\oplus D(y)\), taking value and differential, is onto.
Indeed choose \(h_i\) nonzero there. Its multiples by the
\(x_j,y_l\), after subtracting their values times the jet of
\(h_i\), supply its value times \(dx_j,dy_l\). The remaining
jet supplies the value direction. A fixed summand simply translates
the jet by its value and its differential.

Put \(s=\dim D(y)\). For \(u\) equations the bad incidence has
codimension at least
\[
 \begin{cases}
 u+(s-u+1)=s+1,&u\le s,\\
 u,&u>s.
 \end{cases}
\]
These are the value equations followed by the rank failure of
a matrix of \(u\) vectors. The incidence is constructible by
stratifying a finite presentation of \(D_B\) by rank. The bound
is at least \(\delta(y)\) by Lemma~\ref{diff}. Apply
Lemma~\ref{graph} over \(\widehat R\) with \(b=0\). This gives a
dense open on the residue vectors for which the calculation
with symbols held constant succeeds for every lift to \(\widehat R\).

\labelled{Returning to the actual derivation}
Choose the residue vector also in the finitely many opens
required for the value conditions. Lift each entry to \(R\)
congruent modulo \(\m^2\widehat R\) to a representative in \(V\).
This is possible since \(R/\m^2=\widehat R/\m^2\widehat R\).
For the chosen lifts, in the differential module on \(\widehat R\)
write
\[
             da_i+\sum_j x_j\,db_{ij}=\sum_j u_{ij}\,dx_j,
                        \qquad u_{ij}\in\m\widehat R .
\]
Indeed the differential of \(\m^2\widehat R\) lies in \(\m D_{\widehat R}\).
In the completion form a second tuple by setting
\[
          b'_{ij}=b_{ij}+u_{ij},\qquad
          a'_i=a_i-\sum_j u_{ij}x_j .                            \tag{8.5}
\]
It has the same residue vector and gives exactly the same value
in (8.4). The differential of (8.4) with the original entries
differentiated is \(\sum_j b'_{ij}dx_j\). This is exactly its
differential with the second entries held constant. The equality
continues to hold after multiplication by \(g_i\), addition of a
fixed term, or passage to a polynomial expression in the resulting
functions. The preceding avoidance applies to the second tuple because
it was proved for \emph{every} lift of the chosen residue vector.
Only the original tuple has to belong to \(R\). It therefore proves the assertion for the actual equations in
\(R\). This calculation also applies on restrictions, and after
division by a fixed local equation when every summand is divisible. In that case apply the jet count
to the divided functions, with their coordinate multiples,
where the divided list generates the unit ideal. The incidence
calculation uses the whole tuple of symbols, including the
\(b_{ij}\). Value conditions on the effective coefficients
remain available since the \(a_i\) vary freely.
\end{proof}

\labelled{A nonlinear version}
Suppose a vector of functions varies with arbitrary values and
first derivatives as above. For a polynomial \(H\) in its entries
with regular local coefficients, on the locus where \(H=0\) has
nonzero differential in the entry variables, the condition
\(H=0,\ dH=0\) has codimension \(1+s\). After fixing the values
on the smooth hypersurface, the derivative can be varied freely.
The same graph argument and (8.5) therefore give a nonzero
differential at all such zeros off the closed fibre. This will
be used for Gram determinants.

\par\Needspace{6\baselineskip}
\subsection{Two applications to ambient schemes}\label{cigen}
In this and the next section \(k\) is infinite. All new schemes
are over the same \(R\). A hat always denotes base change to
\(\widehat R\). We need two applications of the preceding argument to
prescribed closed subschemes.

\begin{lem}\label{genambient}
Let \(Z\) be finite over \(R\), reduced and pure of dimension
\(b-1\), where \(2\le b\le4\), \(d=\dim R>b\). It embeds into a finite normal complete
intersection \(Y\) of pure dimension \(b\) with \(\widehat Y\)
regular off \(\widehat Z\). Suppose in addition that \(Z\) is regular
at all but finitely many height-one points, with embedding
dimension at most two at the exceptions. Then \(Y\) may be
made regular also at its points of height two.
\end{lem}
\begin{proof}
Embed \(Z\) in the standard affine chart of \(\PP^N_R\), a
closed immersion also into projective space by finiteness.
Cut by \(h=N+d-b\) equations of high degree through \(Z\).
For the variations take generators of a sufficiently high
twist of the ideal times all homogeneous coordinates, including
the homogenizing coordinate, and use (8.4). On the chart this
includes the required products with the affine coordinates.
On the closed fibre the variations generate the unit ideal off
\(Z\) in local trivializations. Since \(h>N\), the incidence
of an additional common zero projects into a proper closed
subset after taking closure in coefficient space over \(k\).
Choose outside it. The resulting projective intersection is
finite by upper semicontinuity and properness, and lies in the
chart since no point at infinity occurs over the closed point.

Off \(Z\), Lemma~\ref{bertlem} makes the intersection regular
after completion, hence also before completion by faithfully
flat descent. No component lies in \(Z\) by the height theorem,
since \(\operatorname{codim} Z=h+1\) in the ambient chart.
Thus the intersection has the expected codimension, and the
equations form a regular sequence along it.

For the extra assertion with \(b\ge3\), away from a closed subset containing
no generic point of \(Z\), its ideal is locally generated by a
regular sequence of length \(h+1\). Indeed at the generic
points it is the maximal ideal of the ambient regular local
ring. Spread out the sequences using the Koszul complexes.
The conormal module is free locally on this open. Failure of
the \(h\) equations to have rank \(h\) in this module has
fibre codimension two. Their values there are arbitrary as
conormal vectors, by generation. Use \S\ref{select}, case 2,
on the integral components over \(R\). This excludes failure at
all height-one points of this open. Wherever the local ring
of \(Z\) is regular the conormal vectors inject into the
ambient cotangent space. This gives the required independence
there.

When \(b=2\) all height-one points on \(Z\) are in the
finite closed fibre and we use the individual test below.
At a height-one point where \(Z\) has embedding dimension two,
independence in the conormal module alone does not suffice.
By the extra hypothesis, only finitely many singular height-one
points have to be considered. Add also the finitely many
height-one points outside the complete intersection open.
At each of these points the ambient local ring has
dimension \(h+2\) and the ideal spans at least \(h\) independent
cotangent directions. Use case 3 of \S\ref{select} for these
points. At generic points of \(Z\) the same test always gives
rank \(h\), without any extra hypothesis. Thus \(Y\) is
regular in codimension one and is Cohen--Macaulay, hence normal.
This proves both assertions.
\end{proof}

\begin{lem}\label{branch}
Let \(i=2,3\), and let \(E\) be integral of dimension \(i-1\) in \(X\). Take the component
\(P_E\) through \(E\) in Lemma~\ref{genambient} with \(b=i\).
If \(C\to E\) is finite dominant with \(C\) integral, there is
a finite dominant map \(T_C\to P_E\) from a normal integral
\(i\)-fold containing \(C\) as a closed subscheme over \(E\).
Its completion is regular away from the inverse image of
\(\widehat E\).
\end{lem}
\begin{proof}
Cut through \(C\) in \(\PP^N_{P_E}\) by \(N\) sections of a
high twist of the ideal. Include products by the homogeneous coordinates, including
the chart coordinate, and by generators of the finite \(R\)-algebra of \(P_E\), so
the affine variations span jets over the Cohen ring as in
Lemma~\ref{bertlem}. As before, make the intersection avoid
infinity in the closed fibre, of ambient dimension \(N\)
with infinity of dimension \(N-1\). Its entire intersection
lies in the chart by properness. It is then affine and
proper over \(P_E\), hence finite. The height theorem gives
pure dimension \(i\), so the cut is a complete intersection
and its components dominate \(P_E\). Outside the inverse image
of \(E\) we have regularity after completion by
Lemma~\ref{bertlem}.

Above \(\eta_E\) the old base is a DVR locally. At \(\eta_C\)
the ambient local ring is regular of dimension \(N+1\) and
the sections can be chosen independent in its cotangent space.
At the other points of the fibre over \(\eta_E\) require
independence of the \(N\) differentials in the projective-space
directions at all common zeros. Over \(\kappa(E)\), outside
the prescribed point, the equations span all relative first
jets even after extending the field. A failure has codimension
at least \(N+1\) over a point of a space of dimension \(N\).
Its projection has closure a proper subset of coefficient space
over \(\kappa(E)\). Both requirements therefore follow from
\S\ref{select}, case 3. This argument uses the actual DVR,
even when its completion over \(\widehat R\) has singularities.
Thus the intersection is normal by Serre's criterion.
Take its component through \(C\).
\end{proof}

\par\Needspace{9\baselineskip}
\section{Preparing surfaces and threefolds together}\label{s:formal}

Take \(i=2,\ d\ge5\), or \(i=3,\ d=8\). A divisor in this
section means a point of height one or its reduced
Zariski closure. The constructions
use only local calculations at points of height at most two
on the ambient \((i+1)\)-folds.

\begin{prop}[Preparation in codimension one]\label{prep3prop14}
Suppose the residue field is infinite. Modulo boundaries,
over \(R\) itself, every \(i\)-cycle is a sum of transfers from integral normal
\(i\)-folds \(S\) finite over the base, with coefficients \(q\in M(S)\),
such that
\begin{enumerate}\setlength\itemsep{2pt}
\item \(\widehat S\) is regular at every point above a point of
height at most one of \(S\),
\item every prime divisor of nonzero residue of \(q\) satisfies
\eqref{fullfiber}.
\end{enumerate}
\end{prop}

For \(i=2\) the first condition gives normality of \(\widehat S\).
The completion is Cohen--Macaulay at closed points, and a prime
of height at most one contracts to a point of height at most one.
Thus Lipman's theorem \cite[Tag 0BGP]{Lip} gives a projective
resolution. The second condition gives finite normalization of
each curve used for pairing. For \(i=3\) the assertions leave
curves and closed points to be treated in \S\ref{extension}.
Over an excellent base normalization of the original supports
already suffices for the geometric arguments below.

\par\Needspace{6\baselineskip}
\subsection{The first perturbation}\label{firstpert}
Throughout this section a general combination is chosen
in \(R\) by \S\S\ref{select}--\ref{bert}. Include the coordinate
multiples and (8.4) in every variation. Use case 3 of
\S\ref{select} for open conditions at finitely many points.
Intersect the dense opens over the common residue field,
including tests over \(R\) for dimensions and over \(\widehat R\)
for regularity. Use all required sublists and charts simultaneously.

Apply Lemma~\ref{movecurve} with \(c=d-i\).
Each resulting component satisfies \eqref{fullfiber}. Take
its finite normalization and transport the field coefficient by
the birational identification. Only the sum of these pushforwards
has to be a cycle. We next arrange regularity over the height-one
points of the normalizations and control their nonzero residues.

\par\Needspace{6\baselineskip}
\subsection{The divisors to be treated together}\label{markcurves}
For each resulting \(S\) choose a rational canonical generator
and a diagonal presentation of its coefficient. Both have
only finitely many divisorial zeros and poles. We make the
following replacement twice.

\begin{enumerate}\setlength\itemsep{2pt}
\item First mark the divisors of the presentations and generators,
the divisors of nonzero residue and those in
\S\ref{generic}. Collect their images \(E\) over all
the \(S\) and mark every divisor over each such image on every \(S\).
\item The second time we work on a single normal \(i\)-fold
whose nonzero residues already satisfy \eqref{fullfiber}. Mark
only the divisors in the preceding lists that fail
\eqref{fullfiber}. All marked residues are now zero.
\end{enumerate}

At any unmarked divisor the completion of the ambient \(S\)
is regular over its generic point. This follows from the list
or from the converse test in \S\S\ref{jetcalc}--\ref{bert}. Outside the marks and finitely
many divisors satisfying \eqref{fullfiber} the chosen presentation
is unimodular in a local basis.

\par\Needspace{6\baselineskip}
\subsection{The auxiliary components}\label{branchmodel}
In the first replacement, cut through each image \(E\) by
\(N+d-i\) equations in \(\PP^N_R\) as in
Lemma~\ref{genambient}, using only its generic-point calculation
on \(E\). This requires no hypothesis on \(E\) at its height-one
points. The resulting complete intersection is regular in
codimension one and normal. Take its component \(P_E\) through
\(E\). Its completion is regular off \(\widehat E\).

For every marked \(C\subset S\) over \(E\), use
Lemma~\ref{branch} to supply \(T_C\). Both \(P_E\) and \(T_C\)
satisfy \eqref{fullfiber}. The cut over \(\eta_E\)
uses the actual regular local ring at that point in \(P_E\),
so makes no assumption on the generic formal fibre of \(E\).

\labelled{The ambient \((i+1)\)-fold}
Join \(S\) to one separate \(T_C\) along each \(C\) by taking
the equalizer of their rings over the rings of the \(C\)'s.
Every projection to a component is surjective. To extend a
function on one \(T_C\), lift its restriction first to \(S\)
and then lift the other restrictions from \(S\) to the other
components. This gives a reduced finite union
\(U_0=S\cup\bigcup_C T_C\). In codimension one it is regular
except at the prescribed pairs, where the local ring is a
fibre product of two DVRs over their common residue field.
Its embedding dimension there is two.

Apply Lemma~\ref{genambient} with \(b=i+1\) to \(U_0\).
Its singular height-one points are among the finitely many
junctions. Thus the extra condition of the lemma is satisfied.
The component \(Y\) through \(S\) contains all \(T_C\).
At a joined divisor the local equations of the two branches
form parameters in the regular local ring of dimension two,
since their common quotient is the residue field.
Mark on \(Y\) all points of dimension \(i-1\) over the listed
images. In the second replacement use \(U_0=S\) alone and
mark only the specified divisors of \(S\) as points of \(Y\).

\par\Needspace{6\baselineskip}
\subsection{Choosing the equations}\label{frame}
Use functions \(f,g_C\) vanishing on \(S,T_C\), respectively,
which generate the corresponding ideals at the marks on \(Y\)
and at the generic points of all prescribed components. Indeed
the ideals are invertible at this semilocalization, hence
principal. Clear denominators that are units there. Perturb
independently using generators of the corresponding divisor
ideal times the square of the ideal of the marked union.
The generator conditions at marked points persist by
reduction in the fibres of the ideals. At prescribed generic
points impose them by case 3 of \S\ref{select}. No extra component passes through a mark.

On a prescribed branch restrict the other equations directly
and divide its own equation by a local generator before
restricting. At any unmarked height-one zero the variations
then generate the unit ideal. Use finitely many charts on the invertibility locus of
the branch ideal. All height-one points of the branch are
there by regularity of \(Y\) in codimension two.
Restrict the coordinate multiples from \(Y\) as well.
Away from the branches and the closures of
the marked points, impose the simultaneous single and double
cuts of Lemma~\ref{bertlem}. Thus each such zero
satisfies \eqref{fullfiber} by \S\S\ref{jetcalc}--\ref{bert}. On \(T_C\)
all divisors above \(E\) were marked. On \(S\) orient the
rational adjunction basis \(\ell_f\) by the residue of
\(\langle f\rangle\) in the Koszul generator on \(Y\). By
the division check, this is a local basis at all marks and
off finitely many other divisors satisfying \eqref{fullfiber}.

\par\Needspace{9\baselineskip}
\begin{lem}[A diagonal presentation with controlled divisors]\label{diagonal}
The coefficient \(q\) can be written
\[
              \langle a_1,\ldots,a_r\rangle\,\ell_f
\]
with all orders at each marked divisor \(C\subset S\) equal to zero
or one. If the residue there is zero, all these orders can be taken
zero. Every unmarked divisor in the divisor of an \(a_j\) is
known to satisfy \eqref{fullfiber}.
\end{lem}
\begin{proof}
Take an actual nonsingular field space in the original presentation.
At a marked DVR, choose a diagonal lattice with orders zero and one
in the basis \(\ell_f\), and use a self-dual lattice when the residue
is zero, by \S\ref{dvr}. Take the standard lattice of the original
basis at the remaining divisors. The intersection \(M\) is finite and
has precisely these height-one localizations. Indeed it is bounded
between a common nonzero scalar multiple of a free lattice and its
inverse multiple by normality. To localize at any one divisor, clear
the finitely many other obstructions by a product of elements outside
that prime in sufficiently high powers of the other primes.

Take \(r\) columns given by independent general combinations of
generators of \(M\). They form a basis over the function field.
In this frame let \(\Delta_i\) be the leading Gram determinants
measured in \(\ell_f\), with \(\Delta_0=1\). At a marked DVR with
\(u\) unit diagonal entries, one has
\[
                  v(\Delta_i)=\max(0,i-u).
\]
Indeed expansion gives the lower bound for every integral choice.
The basis with unit entries first attains equality, so after division
by that power of the uniformizer the leading polynomial is nonzero.
By case 3 of \S\ref{select} these requirements and
nonvanishing at the generic point hold simultaneously. Gram--Schmidt
gives \(a_i=\Delta_i/\Delta_{i-1}\).

\labelled{Checking the new divisors}
Away from the marked divisors and
the finitely many exceptions satisfying \eqref{fullfiber} above, the
initial matrix is unimodular in \(\ell_f\) and the generators span
the standard lattice. For \(i<r\) an \(r\)-by-\(i\) matrix of columns
has rank less than \(i\) in codimension \(r-i+1\ge2\). At full rank
the differential of the Gram map \(V\mapsto V^t B V\) is onto the
symmetric matrices, since \(V^t B\) is onto and 2 is a unit.
Symmetric matrices of corank at least two have codimension three
when the locus is nonempty. Thus the determinant hypersurface has
nonzero derivative in the column variables at every height-one zero,
by case 2 of \S\ref{select}. Apply the count
on the open where the lattice is free in the
initial basis and the matrix is unimodular in \(\ell_f\).
All excluded unmarked height-one points already satisfy
\eqref{fullfiber}. Explicitly the map from the
coefficient variables to the \(i\) columns is a surjective linear
map on the old fibre. The inverse image of the deficient-rank locus
has the same codimension. On the full-rank open the Gram map is
smooth, and at corank one the adjugate of the symmetric Gram matrix
is nonzero, giving a nonzero differential on symmetric matrices. For \(i=r\) use the determinant of
the frame itself, since the Gram determinant is its square times a
unit. Matrices of corank at least two again have codimension at least
two. Apply the nonlinear version of Lemma~\ref{bertlem}
simultaneously to the leading Gram determinants with index
less than \(r\) and to the frame determinant. The columns
vary with arbitrary first jets since the generators span
the frame lattice and we included their coordinate multiples.
The nonzero differential in entry variables persists at
every completed point above the given height-one point.
Hence the actual determinant cuts there with nonzero cotangent
class by (8.5). This proves \eqref{fullfiber} for every new
prime divisor, including poles of the successive ratios.
\end{proof}

\par\Needspace{6\baselineskip}
\subsection{Lifting the lines and checking their other divisors}\label{residual}
Put \(e_{jC}=v_C(a_j)\). At \(C\) the restriction of \(g_C\) to \(S\)
is a uniformizer and the other \(g\)'s are units. In the second use
all \(e_{jC}\) are zero, and all products over auxiliary components
are interpreted as empty. Thus the functions
\[
                  u_j=a_j\prod_C(g_C|_S)^{-e_{jC}}
\]
are units at the marked divisors of \(S\). Their zeros and poles are
on divisors satisfying \eqref{fullfiber}.

Write \(u_j=b_j/d_j\) in the ring of \(S\), with numerator and
denominator units at the marked divisors and all their divisorial zeros
on divisors satisfying \eqref{fullfiber}. To do so take \(d_j\) to be a
general combination of generators of the ideal
\(\{a\in\cO(S):au_j\in\cO(S)\}\).
At the marked primes this ideal is the unit ideal. Outside the
divisor of \(u_j\) it is again the unit ideal, so Lemma~\ref{bertlem} and
\S\S\ref{jetcalc}--\ref{bert} apply there. The other primes in question are
already allowed. Set \(b_j=d_j u_j\).

Lift \(b_j,d_j\) to functions \(B_j,D_j\) on \(Y\) by perturbing
arbitrary lifts independently by general combinations of generators
of \(I_S\). At every marked divisor these are units. This is true by
restriction on \(S\) and by case 3 of \S\ref{select}
outside \(S\). At the finitely many divisorial zeros on \(S\)
require the respective lift to be nonzero modulo the square
of the maximal ideal of the two-dimensional local ring on
\(Y\). This is a polynomial open condition on values since
the lift and all variations vanish at the point. It is nonempty
because the variations supply a parameter defining \(S\).
Use Lemma~\ref{bertlem} on the other prescribed branches away
from \(S\) for the restricted lifts, and off the union for
single and double cuts. For intersections with a previously
chosen cut apply the lemma on that cut.
On the function field of \(Y\), using its canonical generator, take
\[
          \gamma=\mathop{\perp}_{j=1}^r
             \left\langle f\,\frac{B_j}{D_j}
                              \prod_C g_C^{e_{jC}}\right\rangle .
                                                               \tag{9.1}
\]
With the residue orientation fixed by \(f\), its coefficient on
\(S\) is exactly \(q\). All remaining possible terms are on the
\(T_C\) or on other prime divisors of the displayed functions.

\labelled{Other prime divisors of (9.1)}
Let \(G\) be a prime divisor of the functions in (9.1)
other than \(S,T_C\). We check regularity of \(\widehat G\)
over every point of \(G\) of height at most one. Off \(U_0\)
the ambient completion is regular. At the generic points in
question the marked points can be excluded since \(G\)
contains none of them. Elsewhere off \(U_0\) every variation
ideal is the unit ideal. The simultaneous cuts give regularity
of each cut and of intersections of distinct cuts, also
after completion, by \S\S\ref{jetcalc}--\ref{bert}. This proves the required
regularity there and (8.1) for the intersections.

Let \(L\subset G\) be a prime divisor in the intersection with
\(U_0\). Its generic point is unmarked and is on just one
prescribed branch. For \(f,g_C\) the calculation after
restriction or division above shows (8.1) for \(L\).
For a lift on \(S\) use the numerator or denominator already
checked. On any other branch the lift varies by the unit
ideal there. Consequently, for every \(\lambda\) above
\(\eta_L\) the map
\[
       \cO_{Y,\eta_L}\longrightarrow \cO_{\widehat Y,\lambda}
\]
is flat local with regular source of dimension two and
regular closed fibre. Its parameters remain independent.

The equation for \(G\) from \(f\) or \(g_C\), after division
when necessary, has nonzero differential on the branch. This holds also for a lift with full variation. For a lift along \(S\) the divisor
\(L\) is a component of the numerator or denominator on
\(S\), defined before this last variation. The preceding finite
test ensures a nonzero cotangent class even for a multiple
zero on \(S\). It stays nonzero
at every \(\lambda\) by the preceding flat local test.
The local quotient is regular, hence locally the single
component \(G\). This proves the assertion also along \(U_0\).

Regularity above the generic point gives \eqref{fullfiber}
for \(G\), hence finite normalization. By faithfully flat descent
of regularity this normalization is an isomorphism at every
point of height at most one. At a point of height two with just one divisor in (9.1),
the ambient local ring is factorial. Each entry is a unit times
a power of one prime equation. On the regular branch the odd
powers therefore give unit coefficients in the local adjunction
basis and the next residue vanishes.
All other unmarked loci of possible residue on \(G\)
or \(T_C\) were checked above. This proves both desired
properties on the normalizations of the \(G\)'s.

\par\Needspace{6\baselineskip}
\subsection{Why two applications suffice}\label{twopasses}
At a joined \(C\), only \(S\) and \(T_C\) occur in the first
residue. Write \(q_{T_C}\) for the term on \(T_C\). The identity
\(\partial^2=0\) in the common line gives
\[
            \partial_C q_{T_C}=-\partial_C q.                \tag{9.2}
\]
At every other marked divisor of \(T_C\) its residue vanishes
since there is no other contribution. For each \(E\) let \(a_E\)
be the sum of the transfers of the \(q_{T_C}\) to \(P_E\)
over all the original components. Thus
\[
 \partial_E a_E=-\sum_{C\mapsto E}(C\to E)_*\partial_C q=0.    \tag{9.3}
\]
This is the original cycle relation, since all branches over
\(E\) were marked. Every other nonzero residue of \(a_E\) lies
on a divisor satisfying \eqref{fullfiber}, by descent from a
contributing finite field extension. Pushing (9.1) to the
base expresses the initial cycle modulo boundaries as the
negative sum of the prepared residual terms and the transfers
of these \(a_E\).

Repeat separately on each \(P_E,a_E\), with the second choice
of \S\ref{markcurves}. All marked orders are zero in
Lemma~\ref{diagonal}. Now (9.1) has no auxiliary \(T_C\)
and only the already verified residual components occur.
This proves Proposition~\ref{prep3prop14}. All calculations
with two successive residues were in regular local rings
of dimension two. Intersections of distinct marks in higher
codimension require no further choices. \hfill\(\square\)

\par\Needspace{9\baselineskip}
\section{Moving and pairing the residues}\label{commonmove}

For \(i=2\) take \(d\ge6\) and integral coefficients.
For \(i=3\) take \(d=8\) and coefficients in \(\Lambda_2\).
Fix a parameter \(x\), write \(H=V(x)\), and work modulo the
subcomplex supported over \(H\). This is restriction to
\(X\setminus H\), with the original dimension indices. Write
\(C_a(T;X\setminus H)\) for the resulting quotient of \(C_a(T)\)
on a scheme \(T\) over \(X\). There is no regularity assumption
on \(T\) or on its inverse image of \(H\).

\par\Needspace{6\baselineskip}
\subsection{Successive projective cuts}\label{eightcuts}
\begin{lem}[Moving modulo a parameter]\label{mover14}
Let \(T\) be projective over \(X\) and \(v\in C_i(T)\) a cycle
off \(H\). Let \(Z\) be the reduced union of the closures of its
nonzero terms off \(H\). Suppose \(\dim Z_k\le i-1\) and for every point
\(y\in Z_k\), with \(r=\operatorname{trdeg}_k\kappa(y)\),
\[
                \edim\cO_{Z/x,y}\le 2i-2r .                  \tag{10.1}
\]
Then the pushforward of \(v\) is a boundary modulo \(C_i(H)\).
It suffices to bound the embedding dimension before quotienting
by \(x\).
\end{lem}

\begin{proof}
Embed in \(P=\PP^N_R\). At step \(j=i-1,\ldots,0\) use the
current reduced support \(Z\), whose closed fibre has dimension
at most \(j\). Skip the step if it has smaller dimension. Put
\[
 b=2i+1-j,\qquad h=N+d-b>N,\qquad a=b-i.
\]
Cut through \(Z\) by \(h\) independent generic sections of
\(I_Z(n)\) for large \(n\), as in \S\ref{generic}. We will solve
a codimension \(a\) residue equation in the semilocal ring
\(A\) at the generic points of the \(j\)-dimensional components
of the new closed fibre. Here are all the cases.
\begin{center}
\begin{tabular}{ccccc}
\toprule
\(i\)&\(j\)&\(b\)&\(a\)&\(\dim A=b-j\)\\
\midrule
2&1&4&2&3\\
2&0&5&3&5\\
\midrule
3&2&5&2&3\\
3&1&6&3&5\\
3&0&7&4&7\\
\bottomrule
\end{tabular}
\end{center}

\labelled{The rank estimate}
The intersection \(Y\) has pure dimension \(b\). Off \(Z\)
this follows from (8.2), and \(b>i\) excludes components
inside \(Z\) by the height theorem. Thus the cuts form a
regular sequence. Its closed fibre has underlying set
\(|Z_k|\) after extension, since off the old support in
\(\PP^N_k\) a common zero would impose \(h>N\) conditions.

At an old point of \(Z_k\) the available rank in the
cotangent space of \(P/x\) is at least
\[
               N+d-1-r-(2i-2r)=h-(j-r).
\]
Indeed the ideal maps onto the ideal in the quotient. Put
\(s=j-r\). The locus where the \(h\) images have rank at most
\(h-s-l\), \(l\ge1\), has codimension at least \(l(s+l)\)
in the polynomial fibre, by the matrix rank formula and
surjectivity of evaluation for each block. A negative rank
bound describes the empty locus.

At a new point above it let \(e\) be the height in the
polynomial fibre. Its residue transcendence degree over
\(k(\mathbf t)\) is \(r'=r-e\), by counting transcendence
degrees in the two towers. The old cotangent space injects
after residue extension by flatness and regularity of the
polynomial fibre. Terms differentiating coefficients multiply
equations vanishing at the old point. The rank is therefore
at least \(h-s-e\), since a further drop would impose
\((e+1)(s+e+1)>e\) conditions. It follows that
\[
 \edim\cO_{Y/x,y'}\le N+d-1-r'-\big(h-(j-r')\big)=2i-2r'.
\]
This gives (10.1) for every subsequent reduced support in
\(Y\). At \(r'=j\) the equations are independent modulo \(x\),
so \(A\) and \(A/x\) are regular and \(x\) is a parameter
at each selected point. No openness of the regular locus of
the original support was used.

\labelled{The semilocal calculation}
The selected points lie in a common affine chart by avoidance
of finitely many linear subspaces over the infinite residue
field. For \(A\) use the \(h\) equations and for \(A/x\)
adjoin \(x\). Thus both have the presentations required by
Lemma~\ref{seminj14} in the last row. The table and (1) give
\(\HH^a(A[1/x])=0\) in the indicated coefficients. The
adjunction twist on the semilocal ring is free.

\labelled{Lowering the fibre dimension}
By \S\ref{eightinput} the point complex on the current support
embeds in that of \(Y\). At the selected points its dimension
\(i\) terms have codimension \(a=b-i\) in \(Y\). Thus the cycle
restricts to a boundary on \(A[1/x]\). Extend a primitive
to an \((i+1)\)-cochain on \(Y\) by taking the same finite list
of field coefficients. Subtract its boundary and discard terms
over \(H\). No surviving closure contains a selected point,
since its generic point would occur in the localized calculation.
Thus the closed fibre dimension drops. Use fresh cuts through
this smaller union. The entire calculation takes place on
the fixed \(P\), so the cycle condition persists even at singular
points of an intermediate intersection.

After \(j=0\) the remaining support is empty by properness over
a local ring. Push to \(X\) by \S\ref{eightinput} and undo the
generic extensions by \S\ref{descent}. That retraction works
on the quotient complex as well, since spreading out, multiplication
by the specializing form, the boundary and finite transfer preserve
supports over \(H\).
\end{proof}

\par\Needspace{6\baselineskip}
\subsection{Pairing by projective lines}\label{trees14}
Suppose an \(i\)-cycle \(z\) is the pushforward of field
coefficients on normal integral \(i\)-folds finite over \(X\).
The current base may already be a generic extension.
For a point \(s\) of image dimension \(i-1\) let \(b_j\)
be the nonzero residues above it, over fields \(F_j\) finite
over \(F=\kappa(s)\). Proper pushforward gives
\[
                \sum_j\operatorname{Tr}_{F_j/F} b_j=0.       \tag{10.2}
\]
Here \(\operatorname{Tr}\) denotes transfer by evaluation at
one, including in the inseparable case.

\labelled{Replacing a transfer relation by pairs}
For a field \(L\), a closed point \(P\) of \(\A^1_L\) and a coefficient
\(b\) there, one can find a field coefficient \(w\) on \(\PP^1_L\)
with
\[
            \partial w=-b_P+
                 (\operatorname{Tr}_{\kappa(P)/L}b)_\infty . \tag{10.3}
\]
Use the relative canonical twist and the coefficient line at
the base point. Affine-line residue surjectivity gives the finite
part. Proper pushforward kills the one-dimensional term, hence
determines the coefficient at infinity.

For each \(j\), write \(F_j/F\) as a tower of simple extensions.
Use a separate line for each step, with the upper field at a
finite point of the line over the lower field. Match that point
first to the branch and then successively to the infinity of
the preceding line going down the tower. At the bottom add a
line over \(F\) with rational input if needed, including when
\(F_j=F\).

Match the final infinities to distinct rational affine points
on a central \(\PP^1_F\). The field \(F\) is infinite since
\(s\) has positive-dimensional closure over a local base.
Use (10.3) successively and sum on the central line. Equation
(10.2) kills the residue at its infinity. Each matched pair
now has opposite coefficients over the very same field.
Omit zero pairs. A paired point is used only once on its line.

To use these lines we need projective regular models \(V_a\)
with field coefficients \(q_a\) of the original components
and the line components. In each pair the two corresponding
prime divisors must be disjoint from all other marked divisors
on their respective models and identified with a common
regular model \(S_e\) of their field over \(X\). Suppose all
other nonzero residues, intersections and modifications have
image in a closed set \(B\subset X\) of dimension at most \(i-2\).
Here the intersection condition is imposed before separating
the marked divisors. We explain the gluing under these conditions.
For \(i=2\) we verify these conditions in \S\ref{lastbounds}.
For \(i=3\) we use this construction on the punctured spectrum
in \S\ref{puncture}. There the models are regular on the puncture
and the exceptional set is a finite set of curve points.

\par\Needspace{6\baselineskip}
\subsection{Gluing the matched divisors}\label{bridges14}
\labelled{Projective gluing}
The following construction works over any Noetherian
quasi-affine base, including the punctured spectrum used below.
Glue projective pieces along pairwise identified
closed subschemes which are disjoint on each piece. Each pair joins
distinct pieces. Suppose relatively ample bundles have been identified
on corresponding subschemes. A common high power embeds the pieces
in one projective space, with exactly the prescribed scheme intersections.
Indeed the ample bundles of the pieces can be used with a common
power such that restriction to the disjoint union of attaching schemes
is onto as a map of direct-image sheaves, and the twisted ideals are
relatively generated. Use the sheaf of tuples agreeing on all pairs.
Locally over the base it surjects onto the sections on each piece,
since prescribed restrictions can be extended on the other pieces.
It also contains all sections supported on one piece vanishing on
its attaching schemes. On the quasi-affine base take finitely many
global generators of this coherent sheaf. This realizes each closed
immersion. The sections supported on one piece exclude extra
intersections off its attaching schemes. Sections prescribed independently
on the disjoint attachments separate distinct pairs. Near each pair
the ideal of the other piece restricts to the attaching ideal by the
sections supported on just the first piece. Taking the scheme union
therefore gives the local ring \(A\times_L B\) at a junction.

Here \(A,B\) are the local rings of the two pieces and \(L\)
is the local ring of the attaching scheme. If \(B\to L\) has principal kernel, the kernel of the surjection
\(A\times_L B\to A\) is principal, since the other projection is
surjective. This adds at most one to the embedding dimension.
If both attaching ideals are Cartier and the two pieces are regular
along their generic attaching points of codimension one, the
embedding dimension at such a point is two.

For a pair \(e\) let \(S_e\) denote its common regular model in
either dimension. On the disjoint union of all \(V_a\) fix
relatively very ample bundles. Their two restrictions on \(S_e\)
are denoted by \(A_0,A_1\). Insert
\[
          \pi_e:Q_e=\PP_{S_e}(A_0\oplus A_1)\to S_e
\]
in the quotient convention. Its two quotient sections are disjoint
and the tautological bundle restricts to \(A_0,A_1\). It is ample
over \(X\) since a direct sum of ample lines is ample. Equivalently,
after taking powers, use all the mixed monomials with coefficients
in the sections of \(A_0^{n-j}A_1^j\). On the chart where the
first coordinate is nonzero the pure first block recovers the base
and the next block recovers the affine coordinate. The other chart
is identical.

Apply the gluing construction to the disjoint union of the
\(V_a\) and the disjoint union of the \(Q_e\), identifying
the prescribed sections simultaneously. This gives a reduced
projective union \(T\), without extra intersections even
around a circuit of pairs.

\labelled{The coefficient on \(Q_e\)}
Let \(b\) be the residue on the first side, so the residue on the
second side is \(-b\) in the field line of \(S_e\).
Use a fibre coordinate \(t\) with these sections at zero and
infinity. The rational relative differential \(dt/t\) is preserved
under \(t\mapsto ut\) for a unit \(u\) from the base. Pull \(b\)
to the generic line, using \(dt/t\) for the relative canonical
factor, and choose the overall sign to give residue \(-b\)
at zero. The order there is minus one. At infinity \(t'=1/t\)
gives \(dt/t=-dt'/t'\), so the residue is \(b\). Equivalently
the second value follows by proper pushforward on the generic
projective line. No other horizontal divisor occurs.

At a prime divisor \(J\) of \(S_e\), trivialize the lines over
the DVR. At the generic point of \(\pi_e^{-1}J\), \(t\) is a unit
and \(dt/t\) generates the relative line. Hence the vertical
residue vanishes if \(\partial_J b=0\), by the DVR formula.
For \(J\) with generic point outside the inverse image of \(B\)
this equality follows from \(\partial^2 q_a=0\) on the first
side, since only the distinguished divisor can contribute there. All
changes of model occurred over \(B\). Thus every extra residue
of the inserted bundle lies over \(B\).

Let \(v\) consist of the coefficients \(q_a\) and these new
coefficients on the \(Q_e\). The identifications at the sections
are identifications of the point lines by transitivity of duality.
The residues there cancel inside \(T\). The auxiliary line
components and all \(Q_e\) have smaller image dimension, and the
original field coefficients are unchanged. Thus \(f_*v=z\) and \(\Supp\partial v\subset T\times_X B\).

\labelled{Embedding dimensions}
For a closed-fibre point of transcendence degree \(r\), a single
regular component has local dimension \(i-r\). At a junction
the local ring is a fibre product of two regular local rings
over their common regular Cartier quotient. Projection to one
of them has principal kernel, generated by the Cartier equation
on the other extended by zero. Hence
\[
                        \edim\cO_{T,y}\le i+1-r.
\]

None of the components maps to the closed point alone.
Consequently the closed fibre has dimension at most \(i-1\).
As \(i+1-r\le2i-2r\) for \(r\le i-1\), this union satisfies
(10.1). The only remaining task before using the moving lemma
is to arrange that its boundary be supported over a parameter
divisor.

\par\Needspace{6\baselineskip}
\subsection{Proof of the surface vanishing}\label{lastbounds}
We prove \(\HH^{d-2}(R)=0\) by induction from \(d=5\), where
it follows from (S). Let \(d\ge6\), and take a cycle in \(C_2(R)\).
Use \S\ref{descent} for an infinite residue field if necessary,
then apply Proposition~\ref{prep3prop14}. For excellent rings one can instead
normalize the original surfaces. There are two checks needed to
apply the pairing of \S\ref{trees14}.

\labelled{Models of the coefficients and of the lines}
Resolve each finite normal surface projectively by Lipman's
theorem, using the normal completed local rings verified above.
The resolution can be chosen to be an isomorphism over its
regular locus. Thus all original branch residues are preserved
and exceptional curves map to the closed point.

For every nonzero branch \(b_j\) over an image curve \(E\),
its curve on the finite surface has finite normalization.
This is the normalization of \(E\) in \(F_j\), by integrality.
Consequently the normalization of \(E\) in each intermediate
field of the tower is finite too, being a submodule of that
finite algebra. Take the projective line over this regular
semilocal curve for the corresponding line of \S\ref{trees14}.
The marked points have closures finite over \(E\) by properness
and dimension, with finite normalization by the same argument.
All other residues on these models lie over the closed point.

\labelled{Separating the marked curves}
On each of these regular surfaces make the strict transforms
of the finitely many marked curves regular by blowing up closed
points \cite[Tags 0BI4, 0BI5]{Lip}. Earlier regular curves
remain regular since a point on a regular curve is Cartier.
Blow up the remaining intersections of distinct marked curves.
This terminates since at each common point the local intersection
multiplicity of two regular branches drops by one on blowing up.
Indeed in parameters \(u,v\) with the first branch \(v=0\),
the chart \(v=uw\) divides the restriction of the second
equation to that branch by \(u\). Distinct tangents separate
at once. All centres are over the closed point.

The resulting matched curves are regular and finite over the
same image curve, with identified function fields over its
generic point.
Both are its normalization in that field, so the identification
required in \S\ref{bridges14} is canonical. This uses only the
finiteness obtained for the particular branches.

\labelled{Descending the dimension}
The construction of \S\ref{bridges14} gives \(f:T\to X\)
and \(v\) with \(f_*v=z\), for the modified cycle \(z\), and
\(\partial v\) supported over the closed point. Choose any regular parameter \(x\). At closed-fibre points one has \(r=0,1\) and
\(\edim\cO_{T,y}\le3-r\le4-2r\). Apply Lemma~\ref{mover14}
integrally over the current ring \(R'\), which is \(R\) or the
extension used to make its residue field infinite. We obtain
\[
 z=\partial w+j_*u,\qquad j:\Spec(R'/x)\hookrightarrow\Spec R',
 \qquad \partial u=0.                                       \tag{10.4}
\]
Indeed \(j_*\) is injective on cochains. The class of \(u\)
belongs to \(\HH^{d-3}(R'/x)\), zero by induction. Undo all
generic extensions by \S\ref{descent}. This proves \thmref{th:odd}(i)
without an injectivity theorem for the semilocal rings of the
cuts, since only degrees two and three of (1) occur.

\labelled{Consequences}
By \thmref{th:odd}(i), \(\HH^5=0\) for \(d=7\) and
\(\HH^6=0\) for \(d=8\). In view of (S) and generic injectivity we have
\[
 \begin{array}{c|c|c}
 d & \text{positive cohomology} & W_{\nr}(K/R)/\rho_R W(R)\\ \hline
 \le7 & 0 & 0\\
 8 & \HH^a=0\ (a\ne5,\ a>0) & \HH^5(R)
 \end{array}
\]
In particular the vanishing of column six forces the
vanishing of column one by (S). The kernel of \(d_5^{0,0}\)
is the degree-zero edge image \(\rho_R W(R)\), while its
cokernel survives to \(W^1(R)=0\). This proves
\thmref{th:two} for \(B=R\) with \(2\in R^\times\) through
dimension seven and \thmref{th:odd}(ii) in dimension eight.

\par\Needspace{9\baselineskip}
\section{Threefolds on the punctured spectrum}\label{extension}

Until the end of \S\ref{end}, let \(d=8\), \(2\in R^\times\),
\(o\) be the closed point and \(\Xp=X\setminus\{o\}\).
We first work with \(k\) infinite. By \thmref{th:odd}(ii) and
\thmref{th:inj} it suffices to kill \(\HH^5(R)\).
Since \(C_4,C_3,C_2\) are unchanged on removing \(o\), this group
can be computed on \(\Xp\). We work there until the last moving step.
In particular, we will never have to extend a chosen normalization
of a curve across \(o\).

For a scheme of finite type over \(X\) we use the dimension function
\[
 \delta(y)=\dim(R/\mathfrak p)+
 \trdeg_{\kappa(\mathfrak p)}\kappa(y),\qquad
 \mathfrak p=\text{image of } y\text{ in }X.
\]
We call \(\delta\) the index. A pure index-\(b\) scheme has all
generic points of index \(b\). Strict specializations lower the
index. A curve point \(c\) of \(X\) has index one and is closed
in \(\Xp\). A surface over \(\kappa(c)\) has index three.
A hat means base change by \(\wh R\), using the analogous
dimension function there. Over the puncture we always remove
the closed fibre after base change.

We use the dimension complex of \S\S\ref{lines}--\ref{eightinput}.
The group \(C_i(P)\) is the direct sum of the Witt groups of the
index-\(i\) fields with lines obtained by exceptional inverse image
from \(X\). Write \(\dd:C_i\to C_{i-1}\).
Closed immersions identify subcomplexes. Proper pushforward
commutes with \(\dd\), by transfer at equal index and zero when
the index drops. The identifications use transitivity of finite
duality, including over inseparable extensions. On a pure
index-\(b\) complete intersection with adjunction line \(\cL\)
we have \(C_i=C^{b-i}(-,\cL)\) in coherent Witt theory.
Over a field we also use ordinary dimension subscripts relative
to that field, retaining its induced line. Over \(\kappa(c)\)
this subtracts one from the index.

\par\Needspace{6\baselineskip}
\subsection{Resolution supported on a closed subset}\label{formal14}
In passing from local models to modifications over \(X\)
we complete only at the closed point of \(X\).
We need the centres to stay inside a prescribed closed set. We use the following consequence of
domination by a blowup and principalization.

\begin{lem}\label{supported14}
Let \(S\) be reduced, separated and Noetherian of dimension
at most three, and let \(O\) be a dense regular open. Suppose
there is a proper regular resolution \(W\to S\) isomorphic
over \(O\), with \(\dim W\le3\). If \(W\) has three-dimensional components, suppose
they are excellent. There is a regular projective modification
obtained by successive blowups supported outside \(O\).
\end{lem}
\begin{proof}
Keep only the components of \(W\) meeting \(O\).
One must arrange centres over \(S\setminus O\). A blowup
which is an isomorphism over \(O\) could have there a
nontrivial invertible ideal. By \cite[Tag 081T]{Admiss} there
is a blowup \(P=\operatorname{Bl}_{J}S\to S\), with
\(J|_O=\cO_O\), admitting an \(S\)-morphism \(P\to W\).
Principalize \(J\cO_W\) by a sequence \(W_j\to W_{j-1}\) of
regular blowups starting at \(W_0=W\), all with centres outside
\(O\). Use \cite[Proposition 4.4]{CP} on each three-dimensional
component. On a regular surface apply \cite[Tag 0C5H]{Admiss}
to the rational map to \(P\) defined on \(O\). In dimension at
most one the ideal is already invertible. Thus \(W_n\) is regular
and maps to \(P\). Its composite to \(W\) is the given map,
by separatedness and density.

Starting with \(P_0=P\), blow up on \(P_{j-1}\) the pullback
of the centre on \(W_{j-1}\). The result \(P_j\) is the schematic
closure of \(O\) in \(P\times_W W_j\). Indeed the quotient of
the pulled-back Rees algebra gives the closed immersion at each
step, and the blowup has schematically dense \(O\). The latter
follows on the blowup charts by taking subrings of localizations
of the reduced ring, with no component supported off \(O\).
At the last step this closure is the closed graph of the map
\(W_n\to P\) over \(W\). Thus \(P_n\simeq W_n\).

\end{proof}

\labelled{Descent at the closed point}
On a model over \(\widehat R\) obtained by base change,
any centre supported over \(o\) lies on a finite thickening
defined by \(\m^n\), by Noetherianity. It therefore descends
to the original model since \(R/\m^n=\widehat R/\m^n\widehat R\).
Flat base change for blowups allows iteration. Regularity
of the result descends by faithful flatness. This argument
does not descend a Witt cochain from the completion.

\labelled{Application in dimension three}
If \(S\) is a reduced projective threefold over \(X\) and
\(\wh S\) is reduced, of dimension three and regular off the
closed fibre, apply \cite[Theorem 1.1]{CP} on \(\wh S\).
It is excellent since \(\wh R\) is complete. The resolution
is an isomorphism over the regular locus. Lemma~\ref{supported14}
with \(O\) the complement of the closed fibre and the descent
just proved give a regular projective modification of \(S\)
unchanged over \(\Xp\).

\par\Needspace{6\baselineskip}
\subsection{Finitely many image curves}\label{nagata14}

\labelled{What is left on each threefold}
Write \(A=R\), with infinite residue field for now. Apply
Proposition~\ref{prep3prop14} with \(i=3\) over \(A\) itself. The singular locus of
\(\widehat S\) is closed. By part (1) of that proposition each of its generic points
contracts to a point of height at least two on \(S\).
Similarly on the completion of every nonzero residue surface
the singular locus contracts into a finite union of proper
closed subsets. Since all the schemes are finite over \(A\),
their images are thus contained in a finite union of curves
and the closed point. For the surface assertion, at a point above the generic
point the local ring of the completed surface is a localization
of \(\widehat A\otimes_A F_j\), regular by part (2). This
excludes the generic point from the contractions even when
the generic formal fibre has positive dimension. Distinct
residue surfaces on a given threefold meet in dimension at
most one as well. This is
where it matters to have tested all primes over each surface,
even those of positive height in its generic formal fibre.
\labelled{The field extensions on the lines}

For the output of Proposition~\ref{prep3prop14}, consider
a surface image \(V(s)\) and a contributing field \(F_j/F\)
in (10.2). For every intermediate field \(L\), the ring
\(\widehat A\otimes_A L\) is regular by (8.1) for \(F_j\)
and faithful flatness. A finite integral model with function
field \(L\) exists by clearing denominators in finitely many
monic equations for field generators. It has reduced completion
by (8.1), so its normalization \(N_L\) is finite. This is
also the normalization of \(V(s)\) in \(L\). The singular
locus of \(\widehat N_L\) contracts into finitely many curves
and closed points by the same argument.

Over each \(N_L\) use the preliminary model \(\PP^1_{N_L}\)
of the line in (10.3). Over a dense open of \(V(s)\) the
closures of the marked points on each line are disjoint and
are isomorphic to the finite normalizations in their respective
fields. To see this, identify the generic fibres, spread the
isomorphisms by finite presentation and remove the proper
images of the intersections. Equivalently the closures
become finite after shrinking by properness and generic
finiteness, and the isomorphism of finite algebras and its
inverse extend after clearing denominators. The same argument
compares the residue surfaces on the original \(S\)'s with
their finite normalizations. Off the resulting excluded curves
all these identifications persist after completion.

All field extensions used here are the finitely many
members of the chosen towers, including their endpoints.
The line coefficients can have additional divisorial residues
above lower-dimensional images. Include their images as well.
They are finite in number, by coherence or by writing a finite
diagonal presentation in a rational basis on the normal
projective line model. Define \(B_0\) by taking the reduced
union of all these excluded closed subsets, the images
of the singular loci and intersections above, the exclusions for
the \(N_L\)'s and the closed point. It has dimension at most
one. For singular loci on the completion, take as images
the union of the closures of the contractions to \(X\)
of their finitely many generic points. The map from the
completion need not be closed. The resulting \(B_0\) is fixed
before any resolution or extension of coefficients.

\par\Needspace{9\baselineskip}
\section{Gluing and the boundary over a field}\label{glue}

Call a reduced projective curve \(D\) over a field \(K\) a curve
with simple crossings if its components are regular, at most two
pass through a point, and at a meeting point \(m\) the local ring is
the fibre product of the two local rings over \(\kappa(m)\).
No smoothness or separability over \(K\) is included. In particular
the embedding dimension is at most two. In \S\S\ref{glue}--\ref{termination}, \(K\) denotes any infinite field of characteristic different from two.

\begin{prop}[Filling a fibre curve]\label{fill}
Let \(D\) have simple crossings. For every cycle
\(\alpha\in C_1(D)\) there are a reduced projective surface
\(W/K\) of pure dimension two, a closed embedding \(i:D\to W\),
and \(b\in C_2(W)\) satisfying
\[
                  \dd b=-i_*\alpha .
\]
At points of transcendence degrees \(2,1,0\) over \(K\) the
embedding dimension of \(W\) is at most \(0,2,4\), respectively.
Near the input copy of \(D\) the surface can be taken to be a
line bundle over \(D\) near its zero section. This assertion is
local on \(D\).
\end{prop}

We use the projective gluing of \S\ref{bridges14} throughout.

\par\Needspace{6\baselineskip}
\subsection{Matching line bundles and taking a cone}

When the ample bundles on two copies of \(D\) differ, join them
by the two quotient sections of
\[
                    P=\PP_D(A_0\oplus A_1),
\]
where \(A_0,A_1\) are the two restrictions. The tautological line
is ample and has the prescribed restrictions. The sections are Cartier and disjoint. This also works relatively for other projective
attaching schemes with relatively ample restrictions.

For a cycle \(\alpha\) the coefficient on each generic line given
by the corresponding coefficient of \(\alpha\) times \(dt/t\)
has residues of opposite signs at the two sections. Orient it to
give \(-\alpha\) at the input. There are no further residues
on \(P\). At a closed point of \(D\), choose frames on a
neighbourhood on the whole curve. Then each vertical contribution
is the corresponding curve residue times the same relative form
on the fibre, up to the common order convention for the factors.
Their sum vanishes. This can also be checked by first working on
the disjoint regular components and pushing the residue identities
down. Changing a frame scales \(t\) by a base unit and preserves
the relative \(dt/t\). We shall insert these bundles between
successive stages. They preserve the embedding bounds, since
near a section the bundle is locally a product with an affine line.
At a closed point of \(D\) this gives embedding dimension at most
three before attachment, and at its generic points one.

\begin{lem}[The last surface]\label{cone}
If \(D\) embeds in \(\PP^3_K\), Proposition~\ref{fill} holds.
\end{lem}
\begin{proof}
Take the reduced projective cone over \(D\) in \(\PP^4_K\).
Off the vertex this is a line bundle over \(D\), with the base
hyperplane as zero section. On the generic lines take the form
of \(-\alpha\) times \(dt/t\), adjusting the common sign at zero.
The calculation just made applies on the complement of the vertex.
There is no divisor supported at the vertex. Equivalently take
the projective bundle compactification and contract the other
section, whose degree-one pushforward to a point is zero.
The vertex has embedding dimension at most four. On the complement
the product description gives the stated bounds, also along the
rulings over crossings.
\end{proof}

\labelled{An embedding criterion}
Suppose the components are smooth over \(K\) and the node fields
are separable. Over an algebraic closure every tangent space at a
closed point has dimension at most two and the singular points are
finite. In a high projective embedding the closure of the union
of secants has dimension at most three, by the two points and
one line parameter. The tangent lines at smooth points sweep out
dimension at most two and the finitely many tangent planes have
dimension two. A general centre of projection to \(\PP^3\)
misses all these sets and the curve. The projection separates
geometric points and tangent vectors, hence gives a closed immersion.
To see the last assertion about immersion, over the algebraic
closure the map is proper and quasi-finite, hence finite.
Each nonempty closed fibre is one reduced point by tangent separation. Nakayama's lemma applied to the finite
algebra gives surjectivity of the structure map at each
closed image point. A closed immersion descends under this
field extension. The open of centres is defined over \(K\)
and has a \(K\)-point since the field is infinite.

\par\Needspace{9\baselineskip}
\section{One purely inseparable extension}\label{root}

Assume \(\operatorname{char}K=p>2\) and let
\(K'=K[\theta]\), \(\theta^p=a\notin K^p\).
We construct a surface with an incoming copy of \(D\) and
a disjoint outgoing curve \(D'\) with simple crossings over \(K'\).
As a \(K\)-scheme it carries a cochain with boundary
\[
                  -\alpha_D+\alpha'_{D'},\qquad
                      \dd\alpha'=0.                         \tag{13.1}
\]
Throughout, the subscripts in this equation denote closed
pushforwards. The line on \(K'\) is the exceptional inverse image
of the given line on \(K\), using finite duality.

\labelled{Starting surfaces}
On each component \(C\subset D\) use \(C\times\PP^1_K\).
This surface is regular. Use \(t=\infty\) for the input. Put
\[
  f=t^p-a,\qquad H_C=(C\times_K K')_{\rm red}
       \ \subset\ C\times\A^1_K .
\]
The curve \(H_C\) is integral since the field extension is radicial.
For each node \(m\in C\) mark the fibre
\(L_m=\PP^1_{\kappa(m)}\). Its intersection with \(H_C\) has
a unique underlying point \(w_m\), with residue field
\((\kappa(m)\otimes_K K')_{\rm red}\).

On the generic line use the form with entries obtained from
\(\alpha_C\) and the relative differential
\[
                         \frac{dt}{t^p-a}.
\]
For \(s=t^{-1}\) this is
\(-s^{p-2}ds/(1-as^p)\). The exponent is odd and the leading
unit is \(-1\). Thus the input residue is \(-\alpha_C\) in
the usual section convention, with a common sign adjustment
if required. The only other horizontal residue is supported
on \(H_C\). We need no formula for it. In particular we do
not identify an inseparable transfer with a field trace.

At the generic point of the fibre above a closed point of
\(C\), the polynomial \(f\) is a unit. The vertical residue is
the residue on \(C\) extended to the rational function field
of the fibre, with the factor \(dt/(t^p-\bar a)\). This follows
by diagonalizing over the DVR and applying the second residue.
Away from nodes it vanishes. On paired fibres it cancels after
identification by the same \(t\), since \(\dd\alpha=0\)
in the common node line. All signs from permuting the relative
and base factors are the same on both components.

\labelled{Why resolution is needed at this stage}
The reduced multisection need not have small geometric tangent
spaces. Taking its product with another projective line without
first modifying it could increase the embedding dimension at
every stage. We retain the exceptional curves of the modification
in the next boundary.

\par\Needspace{6\baselineskip}
\subsection{Blow up the joined surface}\label{join}

Start on the projective surface \(D\times\PP^1\), so the two
copies of each \(L_m\) are identified from the outset. Over
\(w_m\), blow up the common point on the strict fibre as long
as that fibre meets a strict horizontal curve on either side.
Perform at least one such blowup. The intersection multiplicity
on each side which still meets the fibre strictly decreases,
since the fibre is regular. The strict fibre maps isomorphically
to \(L_m\). Thus the operation terminates even if the two
sides require different numbers of blowups.

\labelled{Local check}
At a point of the common fibre write the local ring as
\(A\times_L B\), where \(A,B\) are regular surface rings and
\(L\) is the DVR of the fibre. Let \(x,y\) be equations for
it on the two sides, extended by zero, and let \(u\) be a
compatible lift of a uniformizer of \(L\).
The maximal ideal is \((x,y,u)\). In the blowup the \(x\)-chart
is solely on the first side and the \(y\)-chart solely on the
second. On the \(u\)-chart the ring is
\[
           A[x/u]\ \times_L\ B[y/u].
\]
Indeed the two chart rings map onto \(L\) with kernels generated
by \(x/u\) and \(y/u\). The original ring surjects onto each
side, so adjoining these two fractions gives the full fibre
product. Injectivity follows by computing the chart inside the
localization at \(u\). Hence the modified pieces are the
ordinary point blowups, meeting along the strict fibre alone.
This proves projectivity without matching any degrees on the
modified fibres.

At separation each strict fibre meets the reduced inverse
image of \(H_C\) transversely at a single point on one
exceptional component, with field \(\kappa(w_m)\). At each
blowup the old exceptional curve at the meeting, if present,
was transverse to the strict fibre and separates from it.
Away from the strict fibres resolve the reduced inverse images
of the horizontal curves to strict normal crossings by
\cite[Tag 0BIC]{SP}. All remaining centres are over the
horizontal curves and outside the already resolved neighbourhoods.
The surface near the infinity section is unchanged.

\labelled{The output}
Denote by \(D'\) the reduced inverse image of \(V(f)\).
The two sides of \(D'\) at a junction meet over the reduced
point just described. Locally their two equations restrict
to parameters on the common fibre. Rescale by a lifted unit
to make them agree. The quotient by that pair is the fibre
product of the curve rings over the point field, by lifting
compatible residues and cancelling the common parameter.
This proves the simple crossing assertion scheme-theoretically.
The function \(t\) on \(D'\) satisfies \(t^p=a\) by reducedness,
so it defines the claimed \(K'\)-structure.

\par\Needspace{9\baselineskip}
\section{Termination of the field construction}\label{termination}

The surface just constructed has regular components and only
double intersections along disjoint regular curves, with
embedding dimensions at most two at generic points of junctions
and at most three at their closed points. Its input is locally
\(D\times\A^1\) near infinity. The curve \(D'\) has simple
crossings. Its components are the regular models of the
\((C_{K'})_{\rm red}\), and exceptional projective lines over
finite extensions of \(K'\). In fact every exceptional curve is
created over a point where \(t^p=a\) in the residue field.
Its strict transforms are unchanged as curves.

Use the same generic coefficients on the modified surfaces.
All additional residues lie on \(D'\), since the strict fibres
still cancel and all exceptional curves lie in \(D'\). This gives
(13.1), defining \(\alpha'\) by the actual remaining coefficients.
The identity \(\dd^2=0\) and injectivity of the point maps for
the two disjoint closed curves give \(\dd\alpha'=0\).
This also proves the claim when a component of \(D'\) has
zero coefficient. We keep the entire reduced inverse image.

\begin{proof}[Proof of Proposition~\ref{fill}]
In characteristic zero the embedding criterion and
Lemma~\ref{cone} apply immediately. Otherwise choose a common
finite purely inseparable extension \(K_1/K\) over which the
normalizations of the reduced base changes of the original
components are smooth. Use \cite[Tag 0BXT]{SP} and geometric
normality in dimension one. Factor into degree-\(p\) steps
and perform \S\ref{root} at each. The successive regular models
of an original component are the regular projective models of
the successive composite function fields. This follows by
uniqueness of the normal projective model of an integral curve.
Thus at the end each component is smooth or a projective line
over a finite field extension of \(K_1\).

Choose a second finite purely inseparable extension \(K_2/K_1\)
making the reductions of the constant fields of these lines
and of all current node fields separable over \(K_2\).
Such a field exists by passage to the perfect closure and
finite presentation, or by Tag 0BXT for the finite schemes.
There is a termination issue here, since further point
blowups could in principle introduce new fields.

At any further degree-\(p\) step the reduced horizontal curve on
a smooth component is smooth. On a projective line over \(L\)
it is a projective line over \((L\otimes K')_{\rm red}\).
Hence all horizontal curves are regular already. The only
centres needed are the meetings with marked fibres and the
successive intersections above them. Two regular curves can be
separated by blowing up their common points, decreasing intersection
multiplicity. Each point on a strict transform above the original
meeting has precisely the original residue field, since the blowup
restricts to an isomorphism on each regular curve.

\labelled{Tracking the new fields}
More explicitly, follow the two regular curves at a meeting.
If transverse, one blowup separates them and the two strict
curves meet the exceptional line transversely at distinct
rational points over the meeting field. If tangent, after the
first blowup both strict curves are transverse to the exceptional
line, and still pass through the same rational point. At the
next blowup the older exceptional line separates from them,
because its tangent is different. Continue until separation.
The exceptional lines form a chain with rational intersections
over that same field. This gives strict normal crossings, without
any other field extension. Gluing the strict fibres adds nodes
over the same fields. Inductively each new exceptional constant
field and node field is the reduced compositum of an earlier
node field with the current base field. In particular the single
choice of \(K_2\) suffices.

The final curve therefore has smooth components and separable
node fields. Apply the embedding criterion and the cone over
\(K_2\). Regard all stages as schemes over the initial \(K\).
Composition with a finite field map preserves projectivity and
the local rings are unchanged. The lines in successive complexes
are identified by finite duality. No projection of the final
cycle through an inseparable extension is being inverted.

Join each output to the next input by the projective bundle
of \S\ref{glue}, using the current boundary on its generic lines.
Do this also at the first input if prescribed ample restrictions
must be matched. The successive boundaries telescope, leaving
\(-\alpha\) at the first copy. Along each attachment the
bundle section adds at most one to the embedding dimension on
the other piece. There the old bounds were one at the generic
points of the attaching curve and three at closed points.
On the cone the vertex is disjoint from the attachment. These
estimates give \(0,2,4\) as claimed.
\end{proof}

\par\Needspace{9\baselineskip}
\section{A cycle over the punctured base}\label{puncture}

\begin{prop}\label{projective}
Each class in \(\HH^5(R)\)
is represented over \(\Xp\) by \(f_*v\), where \(f:T\to\Xp\)
is projective of pure index three and \(v\in C_3(T)\) is a
cycle. There is a finite set \(I\) of curve points such that
\[
\begin{array}{c|ccc}
 &s=3&s=2&s=1\\ \hline
\edim\cO_{\wh T,y}\quad
    \text{off the inverse image of } I,\quad s=\delta(y)&0&2&4\\
\edim\cO_{T,y}\quad\text{over } I,\quad s=\delta(y)&0&2&4
\end{array}                                                     \tag{15.1}
\]
where the entries are upper bounds. The second line concerns
the local ring of the total space at a point in the fibre.
\end{prop}

\begin{proof}

Use the models of \S\ref{nagata14}, with \(I=B_0\cap\Xp\).
The preparation in Proposition~\ref{prep3prop14} changes the original
cycle only by a boundary. The line construction of \S\ref{trees14}
replaces each transfer relation by pairs of opposite residues in
identical fields. Its added components have image of index two.
Call the paired divisors the marks. Away from \(I\) the pieces
and marks are regular even after completion, the marks are disjoint
on each piece and the paired marks are identified.

\labelled{At a point \(c\in I\)}
Localize at \(R_c\). No normalization of \(R/c\) will be used.
A nonempty localized finite threefold has dimension two. The
corresponding line models are projective lines over semilocal
curves. The marks on these surfaces are curves.
First \(\widehat S\) is normal for every original threefold
\(S\). It is regular above points of height at most one by
Proposition~\ref{prep3prop14}. At the other points a regular
sequence of length two survives by flatness and normality
of \(S\). This gives \(S_2\) and, by going down, \(R_1\).
For \(v\) above \(c\) choose \(\hat v\) above \(v\) in
\(\widehat S\). The map
\[
 \widehat{\cO_{S,v}}\longrightarrow
 \widehat{\cO_{\widehat S,\hat v}}
\]
is faithfully flat by \cite[Tag \st{0C4G}]{Tags}. Its target
is normal by excellence, so the source is normal.

Thus each nonempty \(S_{R_c}\) is a normal semilocal surface
with normal completions at its closed points. Apply Lipman's
criterion \cite[Tag \st{0BGP}]{Lip}. Use the proof of
Lemma~\ref{supported14} in dimension two to arrange blowups
supported over \(c\). Each line model is already regular,
being a projective line over a normal semilocal curve.

Principalize the ideal of the closed fibre by resolving the
map to its blowup on the regular surface
\cite[Tag \st{0C5H}]{Admiss}. This gives divisorial support.
The original marks have finite normalization by
\eqref{fullfiber} and localization. On a line the closure
of a marked point is proper and quasi-finite over the
one-dimensional base, hence finite. Use the finite
normalization in the marked field from \S\ref{nagata14}.
A strict transform of a mark stays finite birational over it
by properness and dimension.

The fibre curves have finite normalization since they are of
finite type over \(\kappa(c)\).
Resolve the union of the reduced fibre and the marks by
\cite[Tag 0BIC]{SP}. The centres are closed points, hence lie
over \(c\) by properness. Blow up any remaining crossing of two
marks. This separates their strict transforms and preserves strict
normal crossings. The reduced fibre includes each new exceptional
component.
Each mark meets the reduced fibre transversely at smooth points
of the latter, and its trace there is reduced. The common
marks are the same normal curves over the localized base.
Indeed they are finite over their common image by properness
and dimension and have the same field. Each centre supported over \(c\) extends by schematic
closure over \(\Xp\), with support still over the closed point
\(c\) of \(\Xp\). Flat localization recovers the centre and
its blowup. The modifications for different \(c\)'s are disjoint. The resulting marked surfaces are also
identified globally on \(\Xp\), by the same finite normalization
description. In this argument the image of a mark has index
two. Its normalization in the marked field is one of the finite
models already supplied by the preparation.

\labelled{Joining the marks}
Join each pair by \(\PP_S(A_0\oplus A_1)\) over the common
marked surface \(S\), as in \S\ref{glue}. On its generic line
use the common residue and \(dt/t\), with signs cancelling the
two marks. All further residues on the bundles lie over \(I\).
Indeed at any other divisor of \(S\) the original mark is
the only contributing divisor on its side at the corresponding
point, so its next residue is zero by \(\dd^2=0\).
Write \(T_0,v_0\) for this union and cochain.

At \(c\in I\) the reduced union \(D_c\) of fibre curves on
\(T_0\) has simple crossings. On the pieces this follows from
the local construction. On an intervening bundle the reduced
fibre is a disjoint union of lines over the point fields of
the trace. The transverse traces on the two sides of a junction
are identical reduced points. The local calculation of \S\ref{join}, with the transverse traces on the mark, gives the reduced union over each such point. This calculates the reduced divisor in the total space, without commuting a nonflat fibre with a fibre product. In particular there is no triple meeting. The total
space \(T_0\) at points of relative transcendence degrees
one and zero over \(c\) has embedding dimensions at most
one and three, respectively. Junctions over \(c\) occur only
at the latter points.

We have \(\dd v_0=\sum_c i_{c*}\alpha_c\) with
\(\alpha_c\in C_1(D_c/\kappa(c))\) cycles, by the closed
point-complex inclusions. Apply Proposition~\ref{fill} separately
and join via the intervening bundles of \S\ref{glue}.
The new terms have image \(c\), so push to zero, and the
combined cochain \(v\) is a cycle. Glue to the entire preceding union each time, including at old junctions. At a new attachment the
bundle section adds at most one generator to the cotangent
space on the old side. At a generic point of a fibre curve the previous bound was
one, and at a closed point it was three. On the other side the
same bounds hold near the input by the line bundle description
in Proposition~\ref{fill}. Elsewhere use the bounds on the
filling surface itself. This gives the second row of (15.1).
Off \(I\) after completion the pieces are regular with only
double junctions along regular Cartier divisors. At index \(s\)
their local dimension is \(3-s\), with at most one extra
generator at a junction, which occurs only for \(s\le2\).
This gives the first row.
\end{proof}

\par\Needspace{9\baselineskip}
\section{Regular intersections on the puncture}\label{cuts}

\begin{lem}[Cut through a projective support]\label{five}
Let \(T\) be projective of pure index three over \(\Xp\), satisfying (15.1) for a finite set \(I\) of curve points. Embed \(T\)
in \(\PP^N_{\Xp}\). One can choose \(h=N+3\) equations of
high degree through \(T\) so that their intersection \(Y\)
is regular of pure index five, and
\[
        |Y_c|=|T_c|\quad(c\in I),\qquad
        \wh Y \text{ is regular away from the inverse image of } I .
                                                               \tag{16.1}
\]
\end{lem}
\begin{proof}
Take closure over \(X\), use generators of its ideal in high
degree and the coordinate multiples in Lemma~\ref{bertlem}.
Choose independent lists for the equations. Off \(\wh T\)
local Bertini gives independence after completion, hence
regularity there. Over \(c\) outside \(T_c\), a common zero
imposes \(h>N\) independent value conditions on \(\PP^N_{\kappa(c)}\).
The bad incidence misses a dense open of coefficient space
over \(\kappa(c)\).

On the imposed support an equation vanishes, so its cotangent
class involves the values of the coefficients only. For a point
of index \(s\) with embedding dimension \(e\) on the support
the available rank is \(r=8+N-s-e\), in either row of (15.1),
with the indicated choice of base. Failure of independence
has codimension
\[
      r-h+1=6-s-e\ \ge\ s .
\]
The support after completion has index at most three.
For instance, on the projective closure over \(X\) each
closed-fibre closed point has local dimension at most three,
unchanged under the flat local extension at such a point.
Every point of the completed closure specializes to such a point.
The dimension formula in the regular ambient projective space
gives the bound.

\labelled{Constructibility}
On the completed support outside the indicated fibres, stratify
the reduction into regular locally closed schemes by excellence.
A regular stratum is locally regularly immersed in the regular
ambient. Its conormal fibres inject into the ambient cotangent
spaces, since the quotient local rings are regular. The ranks
of the ideal generators can therefore be read on conormal
bundles. Refine the strata by these ranks. Now apply graph
avoidance over \(\wh R\). Namely, the generic index of the
bad incidence in \(m\) variables over such a stratum is at
most \(s+m-s=m\), so its projected closure is avoided off
the closed fibre by Lemma~\ref{graph}. Here one uses the
generic point of the image of each incidence component in
the stratum. This argument permits the value of \(s\) to vary.

On the actual fibre over \(c\) stratify its reduction over
\(\kappa(c)\) in the same fashion. Use its conormal bundle
in the \emph{total} ambient projective space. A point of
transcendence degree \(j\) has \(s=j+1\). The codimension of
failure at this point is at least \(j+1\). Thus the projection
of every bad incidence has closure of dimension at most \(m-1\)
over \(\kappa(c)\). This works also on the vertical surfaces,
where \(j=2\) is possible. All the resulting polynomial opens
over the finitely many fields \(\kappa(c)\) can be imposed with
the completed conditions by case~3 of \S\ref{select}.
In particular the equations have independent classes at every
required point, using descent of regularity elsewhere.
The height theorem excludes components inside \(T\), and
the indicated codimension gives the regular sequence and
pure index. This proves (16.1).
\end{proof}

\par\Needspace{6\baselineskip}
\subsection{Sections of bundles on an open set}\label{sections}

We record the other use of the same selection argument. Let
\(P\) be an open in a projective scheme over \(\Xp\), of index
at most five, and let \(E\) be a bundle of rank \(u\). Use a
high twist and finitely many generators. A section can be
chosen with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item It is nowhere zero on any given finite list of constructible
sets of index at most \(u\). More generally on a set of index at
most \(a\) its zeros have index at most \(a-u\).
\item At every zero on \(\wh P\) the local entries of the section
are independent in the cotangent space. In particular the zero
scheme is regular of codimension \(u\) where \(\wh P\) is regular.
If \(P\) is regular, the actual zero scheme is regular of
codimension \(u\) everywhere.
\end{enumerate}

For (a) the zero condition has coefficient codimension \(u\).
Stratify the projected incidence in coefficient space over \(X\)
by fibre dimension \(j\). The index of each image stratum at
its generic point is at most \(m+a-u-j\), by the dimension
formula. Graph avoidance with bound \(\max(0,a-u-j)\)
gives the assertion, since a surviving base point has index
at least one, and a point of the fibre adds at most \(j\).
The same count holds after completion. All incidence estimates
are for constructible sets, so they apply on open charts too.

In particular a set of index at most one is finite if it is
constructible on the puncture. Decompose it into finitely many
irreducible locally closed sets and use the strict drop of index
under specialization. A closed fibre of dimension
two over a curve point has index three. A rank-two section need
not avoid it. Its intersection has index at most one, precisely
the estimate used below.

\labelled{Independence of the entries}
In a local frame each generator of a high twist and its coordinate
multiples give arbitrary first jets, by the argument of
Lemma~\ref{bertlem}. In detail, after fixing the values, subtract
each coordinate value times the original jet from the jet of the
corresponding multiple. The resulting directions span the tensor
product of the fibre with $D(y)$. Hence when $l=\dim D(y)$ a zero
with deficient differential rank has codimension $l+1$ for $u\le l$
and $u$ otherwise. Apply Lemmas~\ref{diff} and~\ref{graph} and the
coefficient correction (8.5). The correction preserves the values
of the coefficients, so works in all frames simultaneously.
Dependence of cotangent classes before completion would persist
at each point above the zero. This proves (b).

The same proof works for a polynomial in the entries which has
nonzero derivative in the entry variables along its zero set,
by the nonlinear version of Lemma~\ref{bertlem}. For the rank and
avoidance tests of (a) we may likewise impose any constructible
condition on the values of fibre codimension at least $u$.

\labelled{The scope of the assertion}
At a singular point of \(\wh P\) the completed zero scheme
may still be singular. We shall use the conclusion about
\emph{actual} regularity there in the first construction.
After the second cut the section will avoid the inverse image
of all the remaining possible singular points. These two
uses of the assertion have different hypotheses.
\par\Needspace{9\baselineskip}
\section{A finite representative for an alternating bundle}\label{replace}

Let \(Y\subset\PP^N_{\Xp}\) be a closed local complete intersection
of pure index five. Let \(\cL\) be its
adjunction line. Let \(B\subset Y\) be closed of index at most
three with \(\wh Y\) regular outside the inverse image of \(B\).
We assume that one of the two conditions in (17.1) holds.
\[
   Y\text{ is regular},\qquad\text{or}\qquad
                    \delta(B)\le2.                         \tag{17.1}
\]
Here \(\delta(B)\) is the largest index, with value \(-\infty\)
for the empty set.

\begin{prop}[Finite replacement]\label{finite}
Assume \(k\) infinite. Let \(z\in C_3(Y)\) be a cycle whose degree-two coherent class
admits a perfect lift. Under \textup{(17.1)} there is a finite
map \(g:Z\to Y\) from a regular scheme of pure index three
and a cycle \(w\in C_3(Z)\) such that
\[
       [g_*w]=[z],\qquad
       \delta(g^{-1}B)\le\delta(B)-2.
\]
The empty scheme is allowed. The scheme \(\wh Z\) is regular
off the inverse image of \(B\). In particular for \(\delta(B)\le2\)
the representative misses \(B\) and is regular after completion
everywhere on the puncture.
\end{prop}

\begin{proof}
Every point has index at least one on the puncture. A chain
of points in \(Y\) therefore has length at most four. In the
coherent coniveau sequence of \cite{Gi} only rows divisible by
four occur. Only column two contributes to total degree two,
and the first possible outgoing higher differential would land
in column seven. Thus restriction to opens is compatible with
\[
              W^2_{\coh}(Y,\cL)\simeq\HH^2(Y,\cL).
\]
An ample line bundle gives the vector bundle model for perfect
complexes. By \cite[Theorem 1.4.11 and Example 1.4.12]{B} the
perfect lift is represented by an alternating bundle \(E\)
with values in \(\cL\). On a regular \(Y\) this lift always
exists. Here the shift by two changes the sign of the duality.
The comparison for vector bundles applies because \(Y\) is
quasi-projective over a Noetherian affine scheme. Bounded complexes
of vector bundles model the perfect category there. Work on the
open-and-closed parts of constant rank.

\labelled{A finite spectral scheme of constant corank two}
Discard rank zero and write $\rk E=2m$. Choose a high twist $M$
and a general $M$-valued self-adjoint endomorphism $T$ of $E$.
In a symplectic frame these endomorphisms give all alternating
matrices by pairing with the form $\omega$. On $\Tot(M)$, with
tautological coordinate $\lambda$, set
\[
       \omega_\lambda(u,v)=\omega((\lambda-T)u,v),\qquad
       p(\lambda)=\frac{\Pf(\omega_\lambda)}{\Pf(\omega)},\qquad
       \pi:D=V(p)\longrightarrow Y .
\]
The polynomial is monic of degree $m$, so $\pi$ is finite
flat. We may exclude corank at least four everywhere. At fixed
$\lambda$ its codimension in the alternating matrices is six,
by choosing a four-plane in the kernel. Projection along
$\lambda$ costs at most one. The resulting condition on $T$ has
codimension at least five on $Y$, and the same holds over the
completion. It is empty for $m=1$. The avoidance calculation of
\S\ref{sections} excludes it on the puncture of index at most five.
Here and below we use the completed bound as well, obtained from a
projective closure as in Lemma~\ref{five}.

At corank two a sub-Pfaffian of size $2m-2$ is a unit. Thus $p$
has a nonzero derivative in the entries of $T$. For the cotangent
test on $\Tot(M)$ one extra detail is needed. We do not vary $T$
in the $\lambda$ direction. At a zero where $p_\lambda\ne0$ the
cotangent test is automatic. Even at a multiple root we have the
following count. For $m\ge2$ the conditions
$p=p_\lambda=0$ at fixed $\lambda$ have codimension at least two
in the entries. Indeed the Pfaffian hypersurface is irreducible,
and the second polynomial is nonzero on it, as seen by taking
one scalar block with eigenvalue $\lambda$ and all other blocks
with distinct eigenvalues different from $\lambda$ over an
algebraic closure. For $m=1$ there is no multiple root.
With those values fixed, vanishing of the horizontal differential
of $p$ imposes a further $l=\dim D_{Y}(y)$ conditions, by the
free first jets on the completed base chart at $y$ and the
nonzero entry derivative. Eliminating $\lambda$ leaves at least
$1+l\ge\delta(y)$ conditions. The graph argument and (8.5)
therefore give independence at all completed zeros. It descends
on the actual chart. Consequently $D$ is regular over the regular
locus of $Y$, and $\wh D$ is regular over the regular locus of
$\wh Y$.

\labelled{A rank-two zero scheme}
The cokernel of $\lambda-T:E\otimes M^{-1}\to E$ defines a
rank-two bundle $F$ on $D$. Indeed splitting off the invertible
alternating block leaves a two-by-two block with entry a unit
times $p$. Polynomial division gives $\pi_*F=E$, with $\lambda$
acting by $T$. Self-adjointness makes $\omega$ balanced over
the finite algebra. Its adjoint is the perfect alternating pairing
on $F$ with values in $L_D=\pi^!\cL$, given by
$(v,w)\mapsto(a\mapsto\omega(av,w))$. It is alternating since
two is a unit. Evaluation at one recovers $\omega$.

Apply \S\ref{sections} on $D$ itself to a section of $F\otimes A$
for a sufficiently high ample twist $A$, using the finite map
and a projective embedding of $D$ over the puncture. Its zero
scheme $Z$ is finite over $Y$ and has index at most $\delta(B)-2$
over $B$. If $Y$ is singular this avoids $B$ altogether by
(17.1). Therefore at all zeros the actual ambient is regular,
the entries are independent, and $Z$ is regular of pure index
three. The completed assertion follows in the same way off $B$.

The Koszul complex of the section, tensored by $L_D A$, has
wedge pairing into $L_D[2]$ since $\det F=L_D$. Reduction by
its degree-zero isotropic subcomplex leaves $F^\vee\otimes L_D$
in degree $-1$, with its alternating form up to the uniform
shift sign. Choose that sign on the Koszul form. The complex
resolves the line $(L_D A)|_Z$ with its adjunction pairing.
Its top coefficient is a cycle, and the finite pushforward of
the middle form is the original alternating bundle. Compatibility
of the edge with finite pushforward gives $[g_*w]=[z]$.
This argument allows multiple roots throughout.
\end{proof}

\par\Needspace{9\baselineskip}
\section{The two cuts and the conclusion}\label{end}

\begin{lem}[Final moving step]\label{final}
Suppose \(Z\) is projective over \(\Xp\), of pure index three,
and \(\wh Z\) is regular. Then any cycle \(w\in C_3(Z)\)
pushes to zero in \(\HH^5(R)\) for infinite \(k\).
\end{lem}
\begin{proof}
By faithfully flat descent \(Z\) is regular. Its irreducible
components are disjoint. Discard the ones whose images have
index less than three. Take reduced schematic closures in
a projective compactification over \(X\). Each has dimension
three by the dimension formula. The closure after completion
still has pure dimension three. Indeed embed it in projective
space over \(R\) before base change. At a minimal point of
the pullback of a component, the flat local map of ambient rings
has zero-dimensional closed fibre, by minimality. Hence its
height in the ambient space is unchanged. The dimension formula
over \(\wh R\) gives the same index three. After completion the punctured
open is still schematically dense by flatness, so the completed
closure is reduced and regular off the closed fibre. Use
\S\ref{formal14} to obtain regular projective modifications
which are isomorphisms off that fibre. Form the disjoint union \(V\).

The original coefficients on \(V\) have no residue away
from the closed fibre. Choose a regular parameter \(x\).
They therefore form a cycle over the complement of the parameter divisor \(H\subset X\) defined by \(x\).
At a closed-fibre point of residue transcendence degree \(r\)
the local ring on \(V\) is regular of dimension \(3-r\).
Here \(r\le2\) since no component is vertical over \(o\).
For the reduced support \(S\) of the coefficients we get
\[
             \edim\cO_{S/x,y}\le3-r\le 6-2r .
\]
These are the hypotheses of Lemma~\ref{mover14} for \(i=3\).
Indeed discarding components over \(H\) and quotienting by \(x\)
can only lower embedding dimension.
Over \(\mathbb Z_{(2)}\) the pushforward is a boundary modulo
the subcomplex on \(H\). The remaining cycle on \(H\) has
codimension four and is a boundary by exactness on the
regular local ring \(R/(x)\) of dimension seven, with its
free adjunction line. This proves vanishing at two. The
comparison of \S\ref{dfjkcheck} gives vanishing over
\(\mathbb Z[1/2]\). The two localizations detect integral
vanishing. There is no change in \(C_4,C_3,C_2\) on restoring
the closed point of \(X\).
\end{proof}

\begin{proof}[Proof of \thmref{th:two} for \(B=R\), \(2\in R^\times\) and \(d=8\)]
For infinite \(k\) represent an arbitrary class in \(\HH^5(R)\) by \((T,v)\) from
Proposition~\ref{projective}. Apply Lemma~\ref{five} to obtain
\(Y_1\). Put
\[
                B_1=\bigcup_{c\in I}|(Y_1)_c| .
\]
This closed set has index at most three by (16.1). The cycle
pushed into \(Y_1\) has a perfect lift because \(Y_1\) is regular.
Proposition~\ref{finite} gives a regular \(Z_1\) finite over
\(Y_1\), with a cycle representing the same pushforward. It
has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At \(c\in I\) the fibre of \(Z_1\) has index at most one,
so it is finite or empty. At its points the actual local rings
of \(Z_1\) are regular of dimension two.
\item Outside those fibres \(\wh Z_1\) is regular, with local
dimension \(3-s\) at index \(s\). Indeed it is a regular codimension-two zero
scheme on the finite spectral scheme, which is regular there
after completion.
\end{enumerate}
 Hence \(Z_1\) satisfies (15.1) with the \emph{same} set \(I\).
It is projective over \(\Xp\) since the first map is finite.
Use a projective embedding of \(Z_1\) itself in the second
application of Lemma~\ref{five}. No embedding bound on its
image in \(Y_1\) or \(X\) is needed.

On the resulting \(Y_2\), the analogous \(B_2\) is finite
of index at most one. Apply Proposition~\ref{finite} to the
cycle pushed into \(Y_2\). The new \(Z_2\) misses \(B_2\)
and is regular after completion everywhere on the puncture.
Lemma~\ref{final} gives \(\HH^5(R)=0\).

For finite \(k\), apply this vanishing to the eight-dimensional
regular local ring \(R(t)=R[t]_{\m R[t]}\). Its residue field
\(k(t)\) is infinite. By \S\ref{descent},
\[
          \HH^5(R)\lhook\joinrel\longrightarrow \HH^5(R(t))=0.
\]
The supports and the exceptional points can all be chosen over
\(R(t)\) since only the cohomology class must descend.
Now \thmref{th:odd}(ii) gives weak purity and all positive
vanishings, and \thmref{th:inj} supplies injectivity.
\end{proof}

\labelled{When one cut suffices}
If the original exceptional fibres have dimension at most one,
then \(\delta(B_1)\le2\). The first replacement already misses
\(B_1\), so Lemma~\ref{final} applies immediately.

\par\Needspace{10\baselineskip}
\section{Moving perfect forms on projective schemes}
\label{movingExtra}
In the rest of the proof of Theorem~\ref{th:two} two is invertible.
We keep the indexing of \S\ref{lines}. The next two moving
statements hold over an arbitrary regular local ring.

For a projective local complete intersection (lci) $f:V\to X$ of
pure virtual relative dimension $i-d$, write
\[
           f^!\OO_X=\omega_V[i-d],\qquad b(V)=\dim V_k .
\]
The dimension of the empty set is $-\infty$. Equivalently, in a
projective embedding into $\PP^N_X$ the ideal of $V$ is locally
generated by a regular sequence of length $N+d-i$. We call $i$ its
dimension index. At closed points $V$ has pure dimension $i$.
Write $[V,q]$ for the top-dimensional point cycle of a perfect
degree-zero Witt class $q$ with values in $\omega_V$. At nonreduced
generic points this means finite-length d\'evissage.

\begin{xthm}[Projective vanishing]\label{p:main}
Let $0\le i<d$. For every such $V$ of index $i$ and every
$q\in W^0_{\perf}(V,\omega_V)$,
\[
                   f_*[V,q]=0\quad\text{in }\HH^{d-i}(R).
\]
In particular this holds for a line $J$ with $J^{\otimes2}\simeq\omega_V$
and for any unimodular symmetric bundle with these values.
\end{xthm}

\begin{xthm}[Two degrees higher]\label{p:alt}
Let $g:Y\to X$ be projective lci of pure index $i+2$, where $0\le i<d$.
For $\xi\in W^2_{\perf}(Y,\omega_Y)$ let $\e_2(\xi)$ be its
degree-two coherent edge class. Then $g_*\e_2(\xi)=0$ in $\HH^{d-i}(R)$.
\end{xthm}

Theorem~\ref{p:alt} applies to a perfect lift on a fixed projective intersection
without any dimension bound on its singular locus. It does not assert
that every coherent class lifts. The proof of Theorem~\ref{p:main} first
places $V$ in codimension two on a modified ambient scheme $Y$ with
$b(Y)\le b(V)+1$. The construction for $\xi$ then reduces this bound
by two. No exactness assumption in smaller dimensions enters.

\subsection{Point complexes, edge classes and parameters}\label{p:conv}

On a scheme projective over $X$ use the point complex $C_\bullet$ for
the dualizing complex relative to $R$. The index of a point is the
dimension of its closure. On opens retain the original indices.
On an lci of index $h$ use $C^a=C_{h-a}$ and the line $\omega$.
Thus $C^a(X)$ is the sum at height $a$ of the Witt groups with lines
$\Ext^a_{R_x}(\kappa(x),R_x)$. We write $H_i$ for homology of the
dimension complex. In particular $H_i(X)=\HH^{d-i}(R)$.

\labelled{The two edge maps}
For $a=0,2$ we use
\[
 W^a_{\perf}(Y,\omega_Y)\longrightarrow
 W^a_{\coh}(Y,\omega_Y)\xrightarrow{\e_a}H_{h-a}(Y).
 \tag{P1}
\]
Here and below the same symbol denotes the composite. Filter coherent
complexes by dimension of support. By finite-length d\'evissage the
first page in codimension notation is supported on rows divisible by
four, and its differential is the point differential
\cite{BW,Gi,First}. In total degree two columns zero and one contribute
nothing. There are no incoming higher differentials to column two.
Thus the first possible quotient of the filtration maps injectively
into the second-page group there. For zero the same argument uses the
first column. This proves (P1), including the case of outgoing higher
differentials. Surjectivity of the edge map is never assumed.

Proper pushforward preserves the dimension filtration by Grothendieck
duality. On point terms of equal index it is the duality transfer, and
on contracted terms it is zero. This follows by restricting to the
generic point of the image, where a proper generically finite map
is finite. In particular a regular immersion of codimension two sends
the top cycle of a perfect form to the degree-two edge of its perfect
pushforward. A finite flat map between lci schemes of equal index
uses the trace on dualizing modules and commutes with the edges.
These assertions also follow by using the dimension filtration in
regular projective ambient schemes and the duality adjunctions for
closed immersions \cite{Gi,CH}. We use the same ordering of the
duality shifts throughout. A uniform negative sign in a Koszul
calculation can be absorbed by negating its symmetric form.

The exact category of vector bundles on a scheme projective over an
affine Noetherian scheme models perfect complexes by bounded complexes.
Indeed the ample line gives the resolution property, and a locally
perfect complex has a bounded vector bundle resolution. The comparison
of ordinary and derived Witt groups \cite[Thm.~1.4.11 and
Ex.~1.4.12]{B} identifies degrees zero and two with symmetric
and alternating bundles, respectively, also on singular schemes.

\labelled{Generic coefficients}
We may adjoin finitely many independent variables and replace $R$ by
$R(\mathbf u)=R[\mathbf u]_{\m R[\mathbf u]}$. For high twists of a
finite list of coherent sheaves take global generators and form
linear combinations with separate variables. Before localization,
on a chart where the generators surject onto a free module, invert
a suitable minor. Its coordinate functions in a general section
are independent polynomial variables, up to an affine change of
coordinates and surplus variables. This proves the scheme-theoretic
assertions used below by calculation on the universal family.
An lci presentation over the old base also gives one over the
polynomial parameter base when the parameter functions are specified.
Indeed the graph in the product with affine space is a regular
immersion, cut out by the variables minus their given values.
The relative dimension drops by the number of variables. This
justifies the dimension counts before and after localization.
For a condition of codimension $l$ in the coefficient fibre over
a locally closed subset of the closed fibre of dimension $s$, the
dimension after generic extension is at most $s-l$. This is the
dimension theorem over $k$ applied to the incidence. In particular
negative bounds mean emptiness. All modifications and incidences
below are projective over the indicated base, except for intermediate
charts where properness is checked separately.

\labelled{Descent}
For one variable the map $\HH^c(R)\to\HH^c(R(t))$ is injective.
A primitive spreads to $R[t,1/f]$ for a polynomial with $\bar f\ne0$.
Lift a monic separable irreducible over $k$ of odd degree $2e+1$
coprime to $\bar f$ to a monic $g$. Use a linear polynomial if $k$
is infinite and a sufficiently large odd degree otherwise.
The algebra $D=R[t]/g$ is finite \'etale local. On the complement of
$g=0$ multiply by $\ang{g}$ and take the localization boundary along
$g$, orienting by $g$. On constant cycles this gives restriction to
$D$, by the one-variable residue at each point. Transfer using the
functional picking out the coefficient of $t^{2e}$ retracts this
restriction. Its multiplication pairing is unimodular by the
anti-diagonal entries, and the span of $1,\ldots,t^{e-1}$ is
isotropic with orthogonal quotient $\ang{1}$ on $t^e$.
Use the projection formula and iterate. The proper pushforwards and
the perfect classes in (P1) commute with this flat polynomial
extension, by flat base change or the pointwise transfer formula.

\subsection{An alternating bundle in any rank}\label{p:pf}

\begin{prop}[Pfaffian replacement]\label{p:replacement}
Suppose $Y$ is projective lci over $X$ of pure index $i+2$.
Given $\xi\in W^2_{\perf}(Y,\omega_Y)$, after generic extension
there exist a projective lci $Z$ of pure index $i$, a projective map
$h:Z\to Y$ and a line $J$ with a symmetric isomorphism
$J^2\simeq\omega_Z$ such that
\[
 h_*[Z,J]=\e_2(\xi)\quad\text{in }H_i(Y),
 \qquad b(Z)\le b(Y)-2 .
 \tag{P2}
\]
Here powers of lines denote tensor powers. The empty scheme is allowed.
\end{prop}

\begin{proof}
Write $L=\omega_Y$ and represent $\xi$ by an $L$-valued symplectic
bundle $(E,\omega)$ of rank $2m$. Work separately on the
open-and-closed rank pieces and discard rank zero. Choose high
line twists $M,A$ and independent general sections
\[
 T\in H^0(Y,\End_{\rm sa}(E)\otimes M),\qquad
 s\in H^0(Y,E\otimes A).
\]
Here self-adjoint means $\omega(Tu,v)=\omega(u,Tv)$. In a symplectic
frame the first set of parameters is a full alternating matrix,
via $T\mapsto\omega(T-,-)$. We impose no trace condition and
never divide by $m$.

\labelled{The incidence}
On $P=\Tot(M)$ write $\lambda$ for the tautological section.
With pullbacks suppressed put
\[
  G=E\oplus (M A^{-1}),\quad H=L M,\quad N=2m+1.
\]
Define the $H$-valued alternating form $B$ on $G$ by the block on $E$
given by $\omega((\lambda-T)u,v)$ and the cross term
$\omega(s,v)$ paired with the last summand. In coordinates this is
the bordered alternating matrix with that cross column and zero
bottom-right entry. On $\Gr_P(3,G)$ let $K$ be the universal
three-plane and $Q=G/K$. Define
\[
 Z=\{K\subset\ker B\},\qquad
 \mathcal C=(\Lambda^2 G^\vee/\Lambda^2 Q^\vee)\otimes H .
 \tag{P3}
\]
Thus $Z$ is the zero scheme of the induced section of $\mathcal C$.
For $n=N-3$, the rank of $\mathcal C$ is $3n+3$ and the relative
Grassmann dimension is $3n$. The independent variables of $T,s$
supply all entries of $B$ for fixed $\lambda$. Locally on the
Grassmannian the equations eliminate $3n+3$ independent variables.
This proves the regular immersion assertion, even over singular $Y$.
It gives index $i$ and, over the closed fibre, dimension at most
$b(Y)+1+3n-(3n+3)=b(Y)-2$ after generic extension.

Let $p(\lambda)$ be the Pfaffian of the block on $E$, divided by
the Pfaffian of $\omega$. It is monic of degree $m$, with values
in $M^m$. On $Z$ the form $B$ factors through a bundle of rank
$2m-2$, so $p=0$ scheme-theoretically. Consequently $h$ factors
through the finite flat spectral scheme
\[
                    \pi:D=V(p)\longrightarrow Y
\]
and is projective. In particular the closed-fibre bound applies
to a proper scheme.

\labelled{A rank-two bundle over the finite algebra}
Remove from $Y$ the image of the locus on $P$ where the alternating
block on $E$ has corank at least four. Denote the remaining open by
$U$. The omitted locus has codimension at least five. Indeed corank
at least four in alternating matrices of even order has codimension
six, by choosing a four-plane in the kernel and counting the independent
entries. The parameter $\lambda$ costs one dimension. This computation
can be made before localization on the universal family, with finite
projection on the degeneracy locus. Heights are preserved on surviving
localizations. For $m=1$ the omitted locus is empty.

On $D_U$ the block has constant corank two. Its cokernel, in the
presentation $\lambda-T:E\otimes M^{-1}\to E$ on $P$, defines a
rank-two bundle $F$ on $D_U$, and $\pi_*F=E|_U$. In fact the
cokernel over the polynomial ring is $E$ with $\lambda$ acting by
$T$. Where a Pfaffian minor of size $2m-2$ is a unit, split off
that invertible alternating block. The remaining two-by-two block
is the standard alternating matrix times a unit times $p$.
This proves the assertion over the scheme, including multiple roots.

Set $L_D=\pi^!L=\pi^*(L M^{m-1})$ on $D$. Self-adjointness makes
the original pairing balanced over the finite algebra. Its adjoint
under finite duality is a perfect alternating $L_D$-valued form
on $F$. In algebra notation it sends $(u,v)$ to the functional
$a\mapsto\omega(au,v)$, which is alternating since $2$ is a unit.
Evaluation at $1$ recovers the original pairing. Thus
$\det F\simeq L_D$ with its specified isomorphism.

On $D_U$ the map $h$ identifies $Z_U$ with the zero scheme of the
section of $F\otimes A$ induced by $s$. To check the equations,
eliminate the invertible block as above. The residual alternating
matrix of size three has three upper entries given by a unit times
$p$ and the two remaining entries of the cross column. These latter
entries on $D$ are the two components of $s$ in the cokernel, in
dual coordinates under the original symplectic identification.
The three-plane in (P3) is uniquely determined when these entries
are zero. The section is regular by the universal independent
variables of $s$.

\labelled{Computing the edge class}
On $Z_U$ adjunction gives the symmetric line
\[
       J_U=(L_D A)|_{Z_U},\qquad
       J_U^2\simeq (L_D\det(F\otimes A))|_{Z_U}=\omega_{Z_U}.
 \tag{P4}
\]
The length-two Koszul resolution of the section, tensored by
$L_D A$, has wedge pairing into $L_D[2]$. Reduction along its
degree-zero isotropic term leaves its middle alternating term
$F^\vee\otimes L_D\simeq F$ in degree $-1$. Choose the common
sign of (P4) according to this shift. After finite pushforward
the middle form is exactly $(E,\omega)|_U$ by the functional
description above. Applying (P1) gives (P2) on $U$. The argument
uses the finite dualizing functional even along the discriminant.

\labelled{Extension across the omitted locus}
Although the omitted set has high codimension on $Y$, it can contain
the image of an entire divisor on $Z$. We construct the extension
with its pairing. The relative canonical line of the Grassmannian is
$(\det K)^N(\det G)^{-3}$, and the determinant of $\mathcal C$ is
$(\det G)^{-3}(\det K)^{-(n-1)}H^{3n+3}$. By adjunction,
\[
 \begin{split}
 \omega_Z
 &= L M^{-1}(\det K)^4(\det G)^{-6} H^{3n+3},\\
 J&=L(\det K)^2(\det G)^{-3}H^{3m-2},
 \qquad J^2\simeq\omega_Z .
 \end{split}                                                    \tag{P5}
\]
Indeed $H=LM$ and $n=2m-2$. Write
$P_Q=(\det Q)^{-1}H^{m-1}$ and let $\sigma$ be the residual
Pfaffian on $Q$. Since $\det G=L^m M A^{-1}$ via $\omega$,
\[
                  J\simeq L M^{m-1} A\otimes P_Q^2 .
 \tag{P6}
\]
The section $\sigma^2$ identifies (P4) with the restriction of $J$
where the block on $E$ has corank two. In particular the discrepancy
in dualizing lines along the residual Pfaffian is a fourth power.

For precision, the two pairings under (P6) agree up to a universal
unit, which we incorporate in (P5). Here is a way of checking this
without choosing a sign convention for determinants. Trivialize the
three lines and choose a symplectic frame. Do the calculation with
independent entries of $T,s$ over $\ZZ[1/2]$, using relative
dualizing lines with the common base line factored out. The universal
incidence is an affine line times the total space of the bundle of
alternating forms on $Q$ over $\Gr(3,N)$, since $\lambda,T,s$ can
be replaced by $\lambda,B$. It is regular and integral. On the
corank-three stratum of $B$ its map to the parameter space of $T,s$
is quasi-finite, since $\lambda$ is integral and the kernel plane is
unique. Thus the inverse image there of the omitted set has
codimension at least three in the incidence, by the bound five
on the parameter space and the index difference two.
The only possible missing divisor is $\sigma=0$. For $n>0$ this is
an irreducible reduced divisor by the usual alternating rank
calculation, or by choosing a kernel two-plane on $Q$ and using
the simple Pfaffian zero along the corank-two stratum.
Its line has infinite order, as restriction to the zero section
and then to a Grassmannian line has degree of absolute value one.

The ratio of the pairings is an invertible function on the indicated
open. Its divisor is a multiple of this one divisor, hence zero by
the infinite-order calculation. It extends as a unit on the whole
universal incidence by normality. For $n=0$ there is no divisor.
Units on this vector bundle times an affine line are units of
$\ZZ[1/2]$, as seen on the affine fibres and the projective
Grassmannian. Consequently the ratio is a single scalar for each
rank. All the determinant, finite duality and Koszul identifications
used here commute with substitution of the entries in local frames.
In particular the same scalar works on every chart of $Y$.
This proves the extension with the actual pairing of (P4), including
the sign already fixed there.

The top cycle of this perfect line on $Z$ is a cycle everywhere.
Removing a subset of codimension at least five from $Y$ leaves
$C^1,C^2,C^3$ unchanged. The equality already checked over $U$
therefore proves (P2) globally.
\end{proof}

\subsection{Lowering the ambient codimension by two}\label{p:pair}

The next construction keeps the square root needed for Witt transfer.
A single ordinary blowup need not have this property. The two
equations below give a modification of the imposed subscheme whose
relative canonical line has an even exponent.

\begin{prop}[A pair of cuts]\label{p:pairprop}
Suppose $V\hookrightarrow P$ is a regular immersion of codimension
$n\ge4$, with $n$ even, and $P$ is projective lci of pure index $i+n$
over $X$. Put $j=b(V)$. After generic extension there is a diagram
\[
 \begin{array}{ccc}
 V'&\lhook\joinrel\longrightarrow&P'\\
 {\scriptstyle \rho}\downarrow&&\downarrow\\
 V&\lhook\joinrel\longrightarrow&P
 \end{array}
\]
with projective vertical maps. The top immersion is regular of
codimension $a=n-2$, and $P'$ is lci of pure index $i+a$.
The map $\rho$ is an isomorphism on a schematically dense open
containing the generic points of $V$. For a line $D_0$ on $V'$,
canonically trivialized there,
\[
 \omega_{V'}\simeq\rho^*\omega_V\otimes D_0^{\,a},\quad
 b(V')\le j,\qquad b(P')\le\max\{b(P)-2,j+n-3\}.             \tag{P7}
\]
In particular every perfect degree-zero form $q$ on $V$ with
values in $\omega_V$ gives such a form $q'$ on $V'$ satisfying
$\rho_*[V',q']=[V,q]$ as cochains.
\end{prop}

\begin{proof}
Let $I$ be the ideal of $V$. Take two independent general high-degree
sections of $I$ with twists, and denote their common zero scheme by
$Y$. They give on $V$ a map
\[
                \phi:F\longrightarrow C=I/I^2 ,
\]
where $F$ is the sum of the inverse twists and has rank two.
Let $J_0\subset\OO_Y$ be the inverse image of the ideal of two-row
minors of $\phi$ on $V$. Form $Y_1=\bl_{J_0}Y$.
A second blowup, specified below, gives $P'$.

\labelled{Universal local coordinates}
Near $V$ choose a regular sequence $x_1,\ldots,x_n$ for $I$ and
local frames for the twists. Write $x$ as a column. The equations
of $Y$ take the form
\[
                x^t M=0,\qquad M=(u\ v),\quad
                 J_0=(x_1,\ldots,x_n,I_2(M)).
 \tag{P8}
\]
Here $I_2$ denotes the ideal of $2$-minors. Before localization the
entries of $M$ may be taken as independent variables over the old
chart with surplus variables. Indeed express each generating section
in terms of $x$. For each column the coefficient matrix has an
invertible $n$-minor locally at $V$ by generation of $I/I^2$.
Change the coefficient variables using this minor.
Off $V$ both equations eliminate independent variables. On $V$
their common zero locus has ambient codimension $n>2$, so no
component of the two equations is contained there. The equations
are a regular sequence by the Cohen--Macaulay property.

\labelled{Charts indexed by a minor}
For the chart of the first two rows use a $2$-by-$2$ matrix $B_0$,
an $a$-by-$2$ matrix $C_0$ and a column $y$ of length $a$. Its
presentation is
\[
     M=\binom{1_2}{C_0}B_0,\qquad
     x=(\det B_0)\binom{-C_0^t}{1_a}y .                       \tag{P9}
\]
The first equation specifies the map to the old variables, and
the second imposes $n$ equations over the old ambient chart.
Indeed, where $\det B_0$ is invertible these formulas are just
(P8) with lower rows solved by Cramer's rule. The entries of $C_0$
are signed ratios of minors, and those of $y$ are the last entries
of $x$ divided by $\det B_0$. All other ratios are given by (P9).
There is no hidden torsion in this presentation. Modulo $\det B_0$
the equations for $x$ are the original regular sequence.
The determinant is a nonzerodivisor in the polynomial ring over
the old base and its quotient is flat over that base, by its monic
leading term. Permuting the regular sequence at points over the
determinant proves that it remains a nonzerodivisor after (P9).
This verifies the blowup chart and its lci assertion. Here and in
the other charts one may first retain all coefficient variables
and then localize as in Section~\ref{p:conv}.

In these charts $V'$ will be $y=0$. These are regular equations
of length $a$, by setting $y=0$ first in (P9) and using regularity
of $x$. The intrinsic description is
\[
 V'=\{S\in\Gr_V(2,C)\mid\im\phi\subset S\}.
 \tag{P10}
\]
Indeed the column plane in (P9) is the graph of $C_0$.
The two-minor coordinates are precisely its Pl\"ucker coordinates,
and all homogeneous $x$-coordinates of the blowup are zero on (P10).
Thus these charts give the closed subscheme defined by vanishing of
the homogeneous $x$-coordinates. It is disjoint from the $x$-charts.
The description also follows by taking closure of the rank-two
part of $V$, since in each such chart the determinant is regular
on $y=0$.

\labelled{The charts indexed by an equation of $V$}
We detail the extra blowup needed here. In the $x_1$-chart set
$t=x_1$, $x=t(1,l)^t$ with $n-1$ entries in $l$, using this
notation for the column with first entry $1$. Write $u',v'$ for
the two columns of the last $n-1$ rows of $M$. The first row is
$(-l^t u',-l^t v')$. The additional coordinates of the chart
are the entries of $w=u'\wedge v'/t$. Thus, before imposing
$x=t(1,l)^t$, the variables
\[
                          (t,u',v',w)                         \tag{P11}
\]
describe the affine Pl\"ucker cone over $\Gr(2,n+1)$.
Indeed on its big cell the first Pl\"ucker coordinate is $t$,
the mixed ones are $u',v'$ up to order and sign, and the
remaining coordinates satisfy $t w=u'\wedge v'$.
The cone is the schematic closure of this cell. Its coordinate
ring is flat over $\ZZ$ and the quotient by $t$ is flat over
$\ZZ$. For example, the standard monomial basis for the two-row
Pl\"ucker algebra consists of products of pairs ordered
componentwise. Straightening uses the three-term Pl\"ucker
relations, and independence follows by the distinct diagonal
leading monomials in the generic two-row matrix. Multiplication
by the least pair sends this basis onto the monomials containing
that pair. This gives both flatness assertions and injectivity
of multiplication by $t$ after arbitrary base change.

It follows, as for (P9), that the equations $x=t(1,l)^t$ preserve
$t$ as a nonzerodivisor. Hence the cone presentation is exactly
the blowup chart, by comparison after inverting $t$ and the listed
generators of the chart algebra. Away from its vertex the cone
is smooth over $\ZZ$ by the Pl\"ucker charts.

Blow up the vertex ideal $(t,u',v',w)$ on these charts.
This is a global closed centre disjoint from (P10). To see
independence of choices, above $V$ the centre has $M=0$ and
all homogeneous minor coordinates zero, with the homogeneous
$x$-coordinates arbitrary. Scheme-theoretically in an $x$-chart
use $I$, the entries of $M$, and all minors divided by the chart
generator. Changing a lift of a column by entries in $I$ changes
each divided minor by terms in $(M,I)$, since $I$ is divisible by
the chart generator. A change of local regular generators of $I$
is invertible near $V$ and acts on the minors by its exterior
square, up to those same terms. This checks gluing, including a
change of chart generator by a unit on overlaps. In the minor
charts the ideal is the unit ideal.

The blowup of the cone at its vertex is the total space of
$\OO(-1)$ over the Grassmannian. In a standard chart write (P11)
as $g$ times the normalized Pl\"ucker coordinates, so that
$t=g t_0$. The equations are now
\[
                         x=g t_0(1,l)^t .                    \tag{P12}
\]
Modulo $g$ these are the regular sequence $x$, so $g$ remains
regular in this presentation. It agrees with the vertex blowup
after inverting $g$, and all coordinate ratios are present, proving
the assertion also before inversion. This chart is lci.
On the original cone away from the vertex, the same conclusion
follows from smoothness there and the regular-sequence calculation
modulo $t$ when $t=0$. When $t$ is a unit we are off $V$.
The count of variables and equations gives the index of the
two original cuts throughout. Explicitly, in (P9) there are
$4+2a+a=3n-2$ variables replacing the $2n$ entries of $M$,
and $n$ equations. In (P12) there are $n-1$ variables $l$ and
$2(n-1)+1$ cone blowup coordinates, again $3n-2$.
This proves the assertion on $P'$.

\labelled{Adjunction and the form}
Let $S$ also denote the tautological plane in (P10).
The equations in the Grassmannian are the regular section of
$F^\vee\otimes(C/S)$, by the independent columns. Taking
determinants gives
\[
 \omega_{V'}\simeq \rho^*\omega_V
       \otimes\big(\det S\otimes(\det F)^{-1}\big)^{n-2}.
\]
Put $D_0=\det S\otimes(\det F)^{-1}$ with section
$\det(F\to S)$. On its nonvanishing locus the adjunction
identification agrees with the identity over $V$ using this
section. In graph coordinates the derivative in the plane
variables is right multiplication by $-B_0$ on $a$ rows,
with determinant $(\det B_0)^a$. This also fixes any common
ordering sign. Pull back $q$ and tensor by $D_0^{a/2}$ using the
displayed isomorphism. The determinant trivialization then
identifies the generic form with the original one, including
over nonreduced generic points.

\labelled{Closed-fibre dimensions}
The loci of ranks $2,1,0$ in $V_k$ have dimensions bounded by
$j,j-(n-1),j-2n$ by independent matrix entries. The fibres in
(P10) have dimensions $0,n-2,2(n-2)$ respectively, giving
$b(V')\le j$. Off $V$ the two sections give the bound $b(P)-2$.
Above rank two the modification is the identity. Above rank one
the minor chart (P9) has at most $n-2$ plane parameters and
$n-2$ entries of $y$. On an $x$-chart, $l$ has at most $n-2$
parameters since the direction annihilates the nonzero column
space. With the two lower columns fixed and of rank one,
$w$ belongs to their common line wedged with the whole
$(n-1)$-space, of dimension $n-2$, by the Pl\"ucker equations.
The vertex centre is absent. Thus the rank-one bound is
$j-(n-1)+2(n-2)=j+n-3$.

Above rank zero (P9) gives at most $3(n-2)$ free parameters.
In an $x$-chart off the vertex only $l$ and a decomposable
two-vector in dimension $n-1$ remain, of combined dimension
at most $(n-1)+2(n-3)+1$. At the vertex the new fibre has
$l$ and the whole $\Gr(2,n+1)$, of combined dimension
$(n-1)+2(n-1)=3n-3$. Thus the bound above rank zero is
$j-2n+3n-3=j+n-3$. These estimates give (P7).
\end{proof}

\subsection{Iteration and proof of the theorems}

\begin{proof}[Proof of Theorem~\ref{p:main}]
Induct on $j=b(V)$ simultaneously over all the rings in question.
If the closed fibre is empty, projectivity over a local base implies
$V=\varnothing$. Otherwise embed $V$ into $P=\PP^N_X$ with $N$
chosen so that $n=N+d-i$ is even and at least four. Put $c=d-i>0$.
At the start
\[
                      b(P)=n-c\le j+n-1 .
\]
Suppose the current codimension is $n$ and the bounds are $j$ for
the imposed scheme and $j+n-1$ for the ambient scheme.
Proposition~\ref{p:pairprop} replaces $n$ by $n-2$ and gives
\[
                  b(P')\le j+n-3=j+(n-2)-1 .
\]
The top form at each stage pushes to the previous one. After finitely
many steps we have a regular immersion $V_2\hookrightarrow Y$ of
codimension two and a form $q_2$, with $b(Y)\le j+1$.
The pushforward of $q_2$ is perfect, since the immersion has a
finite Koszul resolution locally. Its edge in (P1) is the cycle
of $q_2$ pushed into $Y$.

Apply Proposition~\ref{p:replacement} to this class. Its pushforward
to $X$ is represented by a perfect symmetric line on a projective
lci $Z$ of the same index $i$, with
\[
                         b(Z)\le j-1 .
\]
This is zero by induction. All comparisons were made after finitely
many generic extensions and descend by Section~\ref{p:conv}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p:alt}]
Apply Proposition~\ref{p:replacement} directly, then
Theorem~\ref{p:main} to $Z$ and descend. No bound on $b(Y)$ is needed.
\end{proof}

\subsection{A supported obstruction in degree three}\label{p:excep}

We now start with a general class in a highest positive column.
The preceding results permit a reduction to a kernel on a proper
closed subset. In this reduction the class on the complement is
already perfect. We do not require a resolution theorem.

\begin{prop}[Lifting away from a smaller set]\label{p:highest}
Let $c\ge 3$, $i=d-c$, and assume $\HH^j(R)=0$ for $j>c$.
For every $z\in\HH^c(R)$ there are a complete intersection
$j_Y:Y\hookrightarrow X$ of codimension $c-2$, a closed set
$D\subset Y$ of dimension at most $i-1$, and
$\xi\in W^2_{\coh}(Y,\omega_Y)$ such that
\[
                 j_{Y*}\e_2(\xi)=z,\qquad
                 \xi|_{Y-D}\text{ is represented by a perfect complex}.
 \tag{P15}
\]
Here the edge on coherent groups is the second arrow of (P1).

\end{prop}
\begin{proof}
Start the coniveau spectral sequence of perfect complexes on $X$
at codimension $c$, with support of codimension at least $c$.
The second-page term in column $c$ and row zero is now the
group of cycles, since there is no preceding column. Every
higher target is zero by the hypothesis, as the second page
to its right is unchanged. There is no incoming differential.
Consequently a chosen cycle representing $z$ is the leading term
of a supported symmetric complex of degree $c$. Here one uses
the hypothesis over $R$ itself before any extension of coefficients.

Let $Z$ be its reduced closed support, including the supports of
all its cohomology modules. Choose $c-2$ elements of $I_Z$ forming
a regular sequence and independent in the cotangent spaces at all
height-$c$ generic points of $Z$. For the latter condition choose
the lists first in the semilocalization at these points, where the
ideal is the radical with distinct maximal ideals, and clear
denominators avoiding those primes. To achieve regularity successively
perturb the next element by $I_Z^2$, avoiding the finitely many
minimal primes of the preceding cuts. They have height less than
$c$ and none contains $I_Z$. Explicitly, add an element of $I_Z^2$
lying in the primes already avoided and outside the others, using
incomparability and prime avoidance. If the initial cycle is zero
there is nothing to prove.

The quotient $Y$ is regular at the selected points. Coherent Witt
d\'evissage for the closed immersion, with supports in $Z$, gives
the class in degree two on $Y$ with adjunction line. In detail,
both supported coherent filtrations have the same points of $Z$
and the same duality transfers, and the closed pushforward is
the identity on the point terms after the shift by $c-2$.
Finite filtration comparison gives the supported isomorphism.
Forget supports on $Y$ to obtain $\xi$. The leading term on $Y$
has the claimed image by compatibility of the filtrations.
A bounded coherent representative with support in $Z$ is perfect
at the selected points and off $Z$. The perfect locus is open
by finite local resolutions. Its closed complement $D$ has
dimension at most $i-1$. An isomorphism with the coherent dual
on this open is also an isomorphism in the full perfect subcategory.
\end{proof}

\labelled{Making the open regular}
If $R$ is excellent, after a generic extension one can take
$U=Y-D$ regular in (P15). First lift the cycle with support in
$Z$ over $R$ as above. Take $c-2$ independent generic linear
combinations of generators of $I_Z$. Away from $Z$ each equation
eliminates one independent variable, so this open is regular.
At the generic points of $Z$ of height $c$ the conormal rank is
$c-2$ by the same independent variables. The equations have
height $c-2$ since no component can be supported on $Z$.
The singular locus is closed by excellence and is contained in
$Z$ with dimension at most $i-1$. Take it for $D$. The lifted
complex was formed before adjoining variables, so no assertion
on higher columns of the new ring is needed. The following
calculation on a regular modification applies whenever one has a
projective resolution that is an isomorphism on this open.

For the pair in (P15) put $U=Y-D$. Let $\pi:\widetilde Y\to Y$ be
any projective morphism which is an isomorphism over $U$, with
$\widetilde Y$ projective lci over $X$ of pure index $i+2$.
Write $E=\pi^{-1}D$. We suppress the dualizing lines in the groups
below. Without any regularity condition on the modification define
\[
 B(\pi,D)=
 \frac{\{\eta\in W^2_{\perf}(U)\mid
       \eta_{\coh}\in\im(W^2_{\coh}(Y)\to W^2_{\coh}(U))\}}
      {\im(W^2_{\perf}(\widetilde Y)\to W^2_{\perf}(U))}.
 \tag{P16}
\]
The denominator lies in the numerator by proper coherent pushforward.

\begin{prop}[Detection on the exceptional set]\label{p:kernel}
There is a homomorphism $\Theta_{\pi,D}:B(\pi,D)\to\HH^c(R)$
taking the class of the perfect restriction in \textup{(P15)}
to $z$. When $\widetilde Y$ is regular, localization identifies
$B(\pi,D)$ with
\[
 \ker\bigg(
 W^3_{\coh,E}(\widetilde Y)
 \xrightarrow{(\text{forget support},\,\pi_*)}
 W^3_{\coh}(\widetilde Y)\oplus W^3_{\coh,D}(Y)
 \bigg).                                                        \tag{17}\label{GWkernel}
\]
Thus a nonzero $z$ forces a nonzero class in \textup{(17)} on
every such regular modification.
\end{prop}
\begin{proof}
Given $\eta$ in the numerator, lift its coherent image to
$\beta\in W^2_{\coh}(Y)$. Define
$\Theta_{\pi,D}(\eta)=j_{Y*}\e_2(\beta)$.
The difference of two lifts comes from support in $D$ by coherent
localization. Its edge is zero since $D$ has no point of index $i$.
For an element in the denominator take the pushforward from
$\widetilde Y$ as the lift. Its pushed edge is zero by
Theorem~\ref{p:alt}, using compatibility of (P1) with proper
pushforward for the common dimension index. This proves independence
and additivity. Formula (P15) gives the assertion about $z$.

When $\widetilde Y$ is regular, so is $U$. The upper row of the
following diagram is then also the required perfect calculation.
All displayed groups here are coherent, and subscripts denote supports.
\[
\begin{array}{ccccccc}
 W^2(\widetilde Y)&\longrightarrow&W^2(U)&\xrightarrow{\partial}
   &W^3_E(\widetilde Y)&\longrightarrow&W^3(\widetilde Y)\\
 \downarrow&&\Vert&&\downarrow{\scriptstyle\pi_*}&&\downarrow\\
 W^2(Y)&\longrightarrow&W^2(U)&\xrightarrow{\partial}
   &W^3_D(Y)&\longrightarrow&W^3(Y).
\end{array}
\]
The rows are exact. The upper boundary therefore identifies the
quotient in (P16) with (17). For a singular $\widetilde Y$ one must
keep (P16) unless there is a further comparison. In particular
idempotent completion of a Verdier quotient of perfect categories
can contribute Tate cohomology of a $K_0$ quotient
\cite[Thm.~1.4.17]{B}.
\end{proof}

\par\Needspace{10\baselineskip}
\section{Twists, centres and preparation}
\label{twistsExtra}
We first keep the target fixed throughout the moving process.
We then give a way to remove a twist by controlling the error
supported on a divisor. 
\subsection{A fixed projective target and a twist}\label{k:twisted}

For a scheme $P$ regular and projective over $X$ of pure index $g$,
write $\omega_P$ for the line in $p^!\OO_X=\omega_P[g-d]$.
For a line $L$ on $P$, write $H_i(P,L)$ for the point homology with
the extra twist by $L$ in addition to the intrinsic dualizing line.
For a map $v:V\to P$ write $\omega_V v^*L$ for the tensor product.

\begin{prop}[Moving with a fixed target]\label{k:fixed}
Suppose $b(P)\le g-i-1$. Let $v:V\to P$ be projective, with
$V$ projective lci over $X$ of pure index $i$. For any
$q\in W^0_{\perf}(V,\omega_V v^*L)$,
\[
                        v_*[V,q]=0\quad\text{in }H_i(P,L).
 \tag{K3}
\]
\end{prop}
\begin{proof}
Induct on $j=b(V)$, allowing fresh generic coefficients. Choose a
closed immersion $V\hookrightarrow\PP^N_P$ over $P$ with
$n=g+N-i$ even and at least four. This is a regular immersion
because the ambient scheme is regular and the source is lci over
the regular base. Indeed each source local ring is
a complete intersection ring, so any surjection from a regular
local ring to it has kernel generated by a regular sequence
(\href{https://stacks.math.columbia.edu/tag/09PZ}{Stacks Project,
Tag 09PZ}).
The initial bound is
\[
                     b(\PP^N_P)=b(P)+N\le n-1 .
\]
The pair of cuts of Proposition~\ref{p:pairprop} replaces $n$ by $n-2$,
does not increase $j$ on the imposed scheme, and replaces the
ambient bound $j+n-1$ by $j+n-3$. All schemes still map to $P$.
The line $L$ just pulls back. The relative canonical factor on
the imposed scheme is the $(n-2)$-nd power of the determinant
line of the new plane, trivialized generically by the two columns.
Tensor by its half power as in that proposition. This preserves
the pushed coefficient with the extra twist.

At codimension two we obtain a projective lci $Y$ of index
$i+2$ with $b(Y)\le j+1$. The perfect pushforward to $Y$ is a
degree-two class with values in $\mathcal B=\omega_Y L|_Y$,
where the notation denotes pullback along $Y\to P$. The edge
calculation is unchanged by the extra line.
For clarity, in the construction of Proposition~\ref{p:replacement} use
a $\mathcal B$-valued alternating bundle of rank $2m$, twists
$M,A$, a self-adjoint $T$ and a section $s$. On $\Tot(M)$ the
bordered alternating matrix has values in $H=\mathcal B M$ on
$G=E_0\oplus M A^{-1}$, where $E_0$ is the alternating bundle.
The incidence of a kernel three-plane $K$ gives a projective
lci $Z$ of index $i$ with $b(Z)\le b(Y)-2$. In fact at fixed
spectral coordinate the independent entries of $T,s$ give the
full space of alternating matrices. Setting the three-plane in
the kernel imposes three more conditions than its Grassmann
dimension, with one spectral coordinate added.

The determinant calculation now reads
\[
 \omega_Z L|_Z=
 \mathcal B M^{-1}(\det K)^4(\det G)^{-6}H^{6m-3}
   \simeq\big(\mathcal B(\det K)^2(\det G)^{-3}H^{3m-2}\big)^2 .
\]
Over the rank-two spectral bundle locus the Koszul line is
$\mathcal B M^{m-1}A$. It extends by the square of the residual
Pfaffian line. The comparison of pairings is the same universal
calculation in local frames as in (P4)--(P6). It uses
finite duality, so it also applies when the spectral algebra has
multiple roots. This proves that the pushed class on $P$ is
unchanged, with the prescribed line $L$.
The new scheme satisfies $b(Z)\le j-1$. Re-embed it over the
\emph{same} $P$ to continue the induction. For $j=0$ the new
scheme is empty by properness.

Descent for the generic coefficients works on $P$ with the
twist. Spread a primitive to a principal open in $\AAf^1_R$
meeting the generic point of the closed fibre. Specialize by
multiplication by $\ang{g}$ off a monic divisor $g$ and the
residue at that divisor, taking $g$ separable irreducible of odd
degree modulo $\m$ and avoiding the excluded polynomial.
The resulting finite \'etale extension retracts by transfer with
the functional taking the top coefficient, whose multiplication
pairing has Witt class $\ang{1}$. The projection formula on $P$
gives the retraction. The same argument works over an open of
$X$ and for a finite list of variables.
\end{proof}

\labelled{A useful variant}
The regularity of $P$ in (K3) is only used to ensure the initial
and subsequent regular immersions. For the applications here the
ambient schemes will all be regular. In the spectral construction
on a regular open, $Z$ is regular as well. Locally the universal
incidence is an affine bundle over the Grassmannian and the
spectral line, with surplus variables. Generic localization
preserves regularity. A high twist on a quasi-projective open
is generated using a coherent extension to a projective closure.

\subsection{Removing a twist and keeping track of the error}\label{k:error}

Let $H=V(x)$ for a regular parameter $x$, and put $X_0=X-H$.
For an $X$-scheme $P$ put $P_0=P\times_X X_0$.
A rational section $\gamma$ of the dualizing line on a regular
integral $V$ represents a one-dimensional generic form. Suppose
\[
         \operatorname{div}(\gamma)=2B+F+F_H ,
 \tag{K4}
\]
where $F,F_H$ are reduced effective divisors without common
components, $F_H$ lies over $H$, and $F$ has no component over $H$.
The divisor $B$ is allowed to have negative coefficients.
For an integral $V$ generically off $H$, the pullback of $x$
vanishes on $F_H$. The pairing on $\OO_V(B)$ with generic
coefficient $\gamma$ is unimodular with values in
$\omega_V(-F-F_H)$. This sign follows from
$\operatorname{div}(\gamma)-2B=F+F_H$.

\begin{lem}[Removing the twist]\label{k:errorlemma}
Let $v:V\hookrightarrow P$ be a closed immersion into a regular
projective target as in (K3). Suppose there are effective Cartier
divisors $G,G_H$ on $P$ pulling back to $F,F_H$ respectively,
with $G_H$ over $H$. Suppose $G_0$ has a projective map to a
scheme $C_0$ proper over $X_0$ through which its map to $X_0$
factors. If
\[
 (F_0\to C_0)_*\partial\gamma=0
       \quad\text{as a cochain of index }i-1,
 \qquad H_i(C_0)=0,                                           \tag{K5}
\]
then the push of the generic coefficient to $X_0$ is a boundary.
For several components the first condition may be imposed on
their sum if the maps have a common target.
\end{lem}
\begin{proof}
Use (K3) on $P$ with $L=\OO_P(-G-G_H)$. Take a primitive $a$
of the pushed twisted top cycle. On $P_0-G_0$ use the canonical
inclusion of this ideal line into $\OO$. There the untwisted
boundary of $a$ is exactly $v_*\gamma$ with its original
generic coefficient. Retain the entries of this primitive outside
$G_0$ and extend by zero to get an ordinary cochain $\bar a$ on
$P_0$. In the dimension complex this gives
\[
                    v_*\gamma=\partial\bar a+\iota_*u ,
         \qquad u\in C_i(G_0),\quad \iota:G_0\hookrightarrow P_0 .
 \tag{K6}
\]
Write $p:G_0\to C_0$. By the closed point-complex inclusion,
$\partial u$ is the push of the actual residues of $\gamma$
on $F_0$. Thus $p_*u$ is a cycle by (K5), and is a boundary
on $C_0$. Push (K6) to $X_0$. When $F$ is empty one can omit
$G$ and $C_0$ entirely, and the first primitive suffices.
\end{proof}

In particular, when the whole discrepancy is over a regular
parameter one needs no exceptional Witt group calculation. The
next construction supplies the ambient divisors. It is important
that $G$ may map to a scheme considerably larger than the image
of $F$. Requiring it to map just to that image can violate (K3).

\subsection{Constructing the two ambient divisors}\label{k:embed}

\begin{lem}[Realizing a prescribed inverse image]\label{k:realize}
Let $V$ be regular projective of index $i$, $F\subset V$ an
effective Cartier divisor and $r:F\to C$ a map over $X$, where
$C$ is regular projective of pure index $h$, embedded in
$\PP^m_X$. There is a projective space $P$ over $X$ containing
a regular closed centre $S=C\times_X\PP^\ell_X$ and a map
$V\to P$ such that the scheme inverse image of $S$ is $F$
and the induced map to $C$ is $r$. One may make the map a
closed immersion by taking an extra projective factor on both
$P$ and $S$.
\end{lem}
\begin{proof}
Fix a very ample line $A$ on $V$. For large $n$, generate
$A^n|_F\otimes r^*\OO_C(-1)$ by $\ell+1$ sections. Multiply
them by the pulled-back coordinates of $\PP^m$ and lift all the
products to sections of $A^n$ by Serre vanishing for $\II_F A^n$.
Add a generating set of $\II_F A^n$ as further coordinates.
These sections give a morphism to projective space, since on $F$
the products generate and elsewhere the additional sections
generate. Embed $S$ by Segre in the linear subspace where the
additional coordinates vanish. The inverse image is exactly $F$,
since those additional coordinates generate its ideal after
trivialization and the restriction to $F$ factors through $S$.
Take the graph with a closed embedding of $V$ for the final
assertion. This construction needs no extension of $r$ to $V$.
\end{proof}

\begin{prop}[A centre of small closed fibre]\label{k:ambient}
Assume $d>i$ and that $C$ as in Lemma~\ref{k:realize} satisfies
\[
                         h-b(C)\ge i
 \tag{K7}
\]
and that $C_H$ is regular, cut by $x$ as a nonzerodivisor.
Then (K4) and $r:F\to C$ admit an ambient realization as in
Lemma~\ref{k:errorlemma} satisfying $b(P)\le\dim P-i-1$.
One can omit the first centre if $F$ is empty.
\end{prop}
\begin{proof}
First use Lemma~\ref{k:realize}. In its notation write $g$ for the
index of the initial ambient product of projective spaces, and
$s$ for the total dimension of the projective factors in the
centre besides $C$. Blow up this regular centre. The blowup
$P_1$ is regular, and the immersion lifts to a closed immersion
since the restricted ideal is invertible. Indeed the blowup of
the restricted ideal embeds by the surjection of Rees algebras.
Its exceptional divisor pulls back to $F$. By the projective
normal bundle description,
\[
 b(P_1)\le\max\{g-d,\ b(C)+s+g-h-s-1\}\le g-i-1 .
 \tag{K8}
\]
The inverse image of $H$ in $P_1$ is regular.
Locally along the centre its ideal generators and $x$ are
independent parameters by regularity of the centre and its
section by $x$. The blowup charts restrict to the corresponding
charts of the blowup over $H$. The same facts hold for the
unmodified ambient product if the first centre is absent.

To realize $F_H$, use extra projective coordinates on $V$
given by generators of $\II_{F_H} A^n$ together with generators
of $A^n$. In the new $\PP^N$ factor let $\PP^l$ be the linear
subspace where the first block vanishes. The inverse image of
$(P_1)_H\times\PP^l$ under the graph into $P_1\times\PP^N$
is $F_H$ scheme-theoretically, since $x\in\II_{F_H}$.
Blow up this regular centre of codimension $1+N-l$. The
new regular ambient scheme $P$ has index $g+N$ and
\[
                  b(P)\le b(P_1)+N\le g+N-i-1 .
\]
In fact the exceptional part has bound $b(P_1)+l+(N-l)$.
Use the total pullback of the first exceptional divisor and
the second exceptional divisor for $G,G_H$. Off $H$ the
second blowup is the identity, so the required projective map
$G_0\to C_0$ is still defined.
\end{proof}

\subsection{A finite regular centre for the curves}\label{k:finite}

\begin{lem}\label{k:centre}
Let $B$ be the disjoint union of normalizations of finitely many
integral curves in $X$ and suppose normalization is finite. Let
$x\in\m-\m^2$ avoid their generic points. For $2\le h<d$, after
generic extension there is a regular scheme $C$ finite over $X$,
of pure index $h$, containing $B$ as a closed subscheme over $X$,
such that $C_H$ is regular of pure index $h-1$.
\end{lem}
\begin{proof}
Embed $B$ as a closed subscheme of $\PP^m_X$. It is regular
semilocal of dimension one. Through $B$ cut by $d+m-h$ general
sections of its highly twisted ideal. Off $B$ there are no
closed-fibre points, since $d+m-h>m$. At a point of $B_k$ the
ideal supplies $d+m-1$ independent cotangent directions. Even
after reduction modulo $x$ it supplies at least $d+m-2$.
Thus the equations can be chosen independent modulo $x$
simultaneously at the finitely many points. The parameter $x$
is itself nonzero in the ambient cotangent space by smoothness.
Independence is preserved under generic extension, including
inseparable residue fields, since the fibre over a closed point
of $B_k$ gives the corresponding rational function field
extension. The intersection and its $x$-section are therefore
regular of the stated dimensions at the closed fibre and hence
everywhere by localization and properness. Upper semicontinuity
of fibre dimension and properness imply finiteness, since the
closed fibre is finite.
\end{proof}

\begin{lem}\label{k:semiloc}
Let $C$ be as in Lemma~\ref{k:centre} with $h=i+1\le5$.
Then $H_i(C_0)=0$.
\end{lem}
\begin{proof}
Both $C$ and $C_H$ are regular semilocal and have free dualizing
lines. In the Gersten--Witt spectral sequence the degree-one
column has no incoming higher differential, and the first
possible target is column six. In dimension at most five it is
therefore a subquotient of $W^1$, which is zero over a semilocal
ring \cite{BP,BW}. Apply the localization sequence
\[
                 H_i(C)\longrightarrow H_i(C_0)
                           \longrightarrow H_{i-1}(C_H).
\]
The outside groups are precisely the degree-one groups just
computed. All dualizing lines agree by adjunction.
\end{proof}
\subsection{Inserting a projective line on the source}
\begin{lem}[Inserting a projective line]\label{k:insert}
Let $V$ be a regular integral projective model with a rational
dualizing form $\gamma$ as in (K4). Let $A,J$ be two disjoint
lists of components of the odd divisor, also denoting their
reduced sums. Assume the entire boundary is strict normal
crossings. Put $M=A\cap J$. After generic extension there is a
sequence of blowups with regular centres with the following
properties.
\begin{enumerate}
\item The strict transforms of $A$ and $J$ are disjoint. The
only new odd components form a divisor $Q$ over $M$.
\item $Q$ maps to $M\times\PP^1$, over $M$. On its intersection
with the transform of $A$ the second coordinate is zero, and on
its intersection with the transform of $J$ it is infinity.
\item The enlarged boundary is strict normal crossings.
One may iterate at the new meeting with $J$. The successive
insertions have no meetings with nonadjacent pieces if the
initial meeting is disjoint from those pieces.
\end{enumerate}
\end{lem}
\begin{proof}
At a blowup in a regular centre of codimension $r$ the order of
the transported rational dualizing form at the exceptional
divisor is the order of the pulled-back rational section plus
$r-1$. This is the relative canonical formula, or the determinant
of the substitution $x_j=x_1(x_j/x_1)$ for $2\le j\le r$.
In particular blowing up the transverse meeting of two odd
divisors creates an odd divisor. Blowing up a transverse
codimension-two centre generically on just one odd divisor
creates an even divisor. Even orders in the original divisor
may be ignored in these computations since their pullbacks
are even Cartier divisors.

\labelled{Adjusting the two lines}
Choose a high power $L$ of a very ample line so that $L(A)$ and
$L(J)$ are generated. Take general divisors $U$ and $W$ in
these two systems. They have normal crossings with each other
and all boundary strata. Indeed on each regular stratum a
generating coordinate eliminates a coefficient variable, and
the same calculation applies to every intersection, with
independent variables. This works over imperfect fields as well.

Blow up the meetings of the strict transform of $U$ with the
successive components of $A$. Then do the same for $W$ and $J$.
These are transverse codimension-two centres, each generically
on just one odd component. All new orders are even. If the
resulting map is $f$, and primes denote strict transforms, then
\[
 \OO(U'-A')\simeq f^*L\simeq\OO(W'-J').
\]
Indeed the two members in each difference acquire the same
exceptional multiplicity, and all later centres not in either
member contribute zero. The transform of $U$ misses $A'$ and
the transform of $W$ misses $J'$. Hence the two divisor lines
$\OO(A')$ and $\OO(J')$ are identified on an open neighbourhood
of $A'\cap J'$. This adjustment allows a single projective line
coordinate along the entire meeting.

\labelled{Separating the two lists}
Blow up all nonempty pairwise meetings of a remaining $A'$-component
and a remaining $J'$-component, always using strict transforms.
The two members of a pair separate, and a disjoint pair stays
disjoint. All centres are regular of codimension two. For the
new map $g$ the total transforms are
\[
               g^*A'=A''+Q,\qquad g^*J'=J''+Q .
\]
Every centre is generically on the indicated pair alone, by
normal crossings. Thus each new exceptional divisor occurs
once in both pullbacks and has odd order. In the neighbourhood
where the two lines were identified, divide their canonical
sections by the common exceptional factor. The resulting pair
has no simultaneous zero. Its ratio gives the asserted map on
$Q$, since $A''$ and $J''$ are disjoint. Projection to $M$
is defined on the reduced union $Q$ by construction. All
operations are coordinate blowups for a normal crossings
boundary. At the next insertion the new meeting maps to
$Q\cap J''$ and hence to $M$. The strict transform of every
old component retains its previous maps by composition.
This also proves the last assertion.
\end{proof}
\subsection{Preparation outside a smaller closed set}\label{k:four}

For preparation we assume excellence and allow generic extensions.
For the weaker formal fibre conditions, Section~\ref{finiteBad}
will specify the excellent closed subschemes on which it is used. Put
$\delta(y)=\dim\overline{\{y\}}$ on a projective model over $X$.
Thus for $y$ over $s$ we have
$\delta(y)=\delta(s)+\operatorname{trdeg}_{\kappa(s)}\kappa(y)$.
Write $\operatorname{edim}$ for embedding dimension.

\begin{lem}[Preparation through relative codimension two]\label{k:prepared}
For $i\ge3$ put $t=\max(1,i-3)$. A cycle of index $i$
on $X$ is the pushforward, outside a closed subset of
dimension at most $t$, of a top cycle
on a projective scheme $T$ of pure index $i$ over that open.
For $s=\delta(y)\ge t+1$ one can arrange
\[
                 \operatorname{edim}\OO_{T,y}\le 2(i-s).
 \tag{K10}
\]
\end{lem}
\begin{proof}
Normalize the finitely many integral supports. They are finite
over $X$ by excellence. Retain the generic coefficients. At
each point of index $i-1$ the sum of the transfers of their
residues is zero. Use the projective line construction of
\S\ref{trees14} to replace each such relation by pairs of
opposite residues in identical fields. To recall it, write a
finite extension as a tower of simple extensions. For a finite
point $P$ of the affine line over $K$ with coefficient $b$, a
coefficient on the generic line with relative canonical values
can be chosen with boundary
\[
              -b_P+\big(\operatorname{Tr}_{\kappa(P)/K} b\big)_\infty .
\]
This is affine-line residue surjectivity followed by reciprocity
on the projective line. At the bottom of the towers use distinct
rational points on one line and the given transfer cancellation.
The fields in question are infinite. The models are projective
lines over the finite normalizations of the closures of the
corresponding image points in the tower fields. Call the paired
divisors marks.

Away from a closed image set of index at most $i-2$ the pieces
and marks are regular, the marks disjoint on each piece and
identified in pairs. Indeed at every image of index $i-1$
these assertions follow by normality, the construction on the
generic lines and the common marked fields. All unwanted loci
have closed images by properness, using the finite models of
the marks to identify them on a dense open. Include the images
of every additional residue. Join matching divisors by
$\PP(A_0\oplus A_1)$ on the common mark with its two sections,
where $A_0,A_1$ are the restrictions of relatively ample lines.
On the generic fibre use the matched coefficient times $dt/t$,
with signs cancelling the two inputs. This is the projective
gluing of \S\ref{bridges14}. The extra components have smaller
image index. On the indicated good locus at most two regular
pieces meet, along regular Cartier divisors. The embedding
dimension is at most $i-s+1$ at a meeting, and $i-s$ otherwise.
There are no additional residues on the joining bundles
over this good locus. At any codimension-one point of a mark
the next residue of its coefficient is zero by the complex
identity, since the other marks on its side are disjoint.
In local frames the vertical residue of the joining form is
that same next residue multiplied by $dt/t$. This proves (K10)
there and completes the case $i=3$.

\labelled{The additional surface calculation for $i\ge4$}
Do the following modifications before joining. Only finitely many
generic image points $p$ of index $q=i-2$ remain in the bad set.
At each $p$ localize at $R_p$. The original finite supports
present there are normal semilocal surfaces, and an auxiliary
line piece present there is a projective line over a normal
semilocal curve. A mark present there is a curve. The residue
field $\kappa(p)$ is infinite of characteristic different from
two. These are precisely the surface and field data in the
local calculation of \S\ref{puncture}. The index in that
calculation is shifted by $q$ here, since the closed point
of $\Spec R_p$ has original index $q$.

Resolve the normal surfaces over their closed fibres, principalize
the fibre ideals and use embedded resolution of curves on the
resulting regular surfaces to make the reduced fibres and marks
strict normal crossings. Separate intersections of distinct marks
by further point blowups. The line pieces already start regular.
Strict transforms of the marks are finite over their semilocal
image curves by proper quasi-finiteness. They are the common
normalizations in the marked fields. Each mark has reduced
transverse trace on the fibre and meets no crossing of the fibre.
These are the surface modifications used in \S\ref{puncture}.
Join by the indicated projective bundles. On the joined surface
the reduced fibre $D_p$ has simple crossings in the sense of
\S\ref{glue}. At a junction the transverse traces coincide
as reduced points. The local ring of the joined surface is the
fibre product along the common Cartier curve. Taking the
reduced union of the two fibre curves gives the fibre product
over their common trace, by using the two transverse equations
with identical restriction to the mark. In particular this does
not require fibre products to commute with arbitrary reduction.

The cochain on the joined surface has boundary a one-cycle
$\alpha_p$ on $D_p$, by the complex identity. Apply the
field-curve filling proposition of \S\S\ref{glue}--\ref{termination}.
Its precise input is a reduced projective curve with regular
components and simple crossings over the infinite field
$\kappa(p)$, with arbitrary canonical-line cycle on it. Its
output is a projective surface carrying a two-cochain with
boundary $-\alpha_p$, locally a line bundle along the input
curve, with embedding dimensions at most $0,2,4$ in relative
transcendence degrees $2,1,0$. The imperfect-field part of
that proposition is needed here. No assertion that all regular
curves are smooth over their field is used.

Attach this filling using an intervening projective bundle if
needed to match ample lines. It contracts to $p$. On the old
side, at relative transcendence degrees one and zero the
embedding dimensions before attachment are at most one and
three. Attaching the section adds at most one cotangent
generator, since the section has principal ideal on the added
bundle. The same bounds hold on the filling side near the
input. Elsewhere use the bounds of the filling proposition.
Adding $q$ to the relative indices gives exactly (K10).

\labelled{Spreading the local calculations}
For precision, all modifications over $p$ may be spread while
discarding a closed set of index at most $q-1$. Take closures of
the successive centres with support over $\overline{\{p\}}$.
The distinct closures of the points $p$ are disjoint after removal
of their pairwise intersections, which have index at most $q-1$.
The identifications of the modified marks can be made over the
same open after further shrinking. Indeed after localization they
are the identical finite normalizations, and the maps, inverse
maps and equalities spread by finite presentation on a neighbourhood
of $p$. They agree with the generic identifications by separatedness
on the reduced marks. The failure sets on the image closure are
proper closed subsets. One can equivalently take the closures
of the graphs of the identifications and remove the images
where a projection fails to be an isomorphism.
Spread the projective fillings, their embeddings on the reduced
fibre and the ample bundles over dense opens of the
closures of the points $p$. Use the projective gluing construction on the resulting
quasi-affine base. In that construction high powers of the ample
bundles generate agreeing tuples of sections by relative Serre
vanishing along the disjoint attaching schemes. The intervening
projective bundles supply the matching restrictions. Thus the
result is projective and localization gives the prescribed
joined schemes. Keep just the closures of the designated generic
components, with reduced structure. The generic cochain data
are field entries, so the unaccounted terms of their boundary
form a finite list. Their images inside those closures
miss all the chosen generic points and may also be removed.
Additional bad loci off those closures were removed at
the start. This leaves a cycle with the required pushforward and
the claimed embedding bounds at every point of index at least
$q=t+1$ on this open.
\end{proof}

\begin{prop}[A regular intersection off a small image]\label{k:regint}
For $i\ge3$, $c=d-i\ge5$ and $t=\max(1,i-3)$,
after generic extension and removing a closed set of dimension
at most $t$ from $X$, every class of $H_i(X)$ is a pushforward
of a perfect degree-two edge on a regular scheme of index
$i+2$ projective over the remaining open.
\end{prop}
\begin{proof}
Embed $T$ of Lemma~\ref{k:prepared} into $\PP^N$ over the
remaining open. Extend its ideal by the ideal of the schematic
closure. Take
\[
                     h=N+d-i-2
\]
independent generic sections of a sufficiently high twist of
that ideal. Off $T$ their common zero scheme is regular, as
is seen by eliminating one independent variable in each row
before generic localization. At an old point $y$ of $T$ of
index $s\ge t+1$ and embedding dimension $e$ the rank available
in the ambient cotangent space is $r=N+d-s-e$. Thus the
codimension in the coefficient fibre of a failure of independence
is at least
\[
              r-h+1=i+3-s-e\ \ge\ s+3-i\ \ge\ s-t .
 \tag{K11}
\]
The following are the estimates for $i=5$.
\[
\begin{array}{c|ccc}
  s&5&4&3\\ \hline
  \text{upper bound for }e&0&2&4\\
  \text{lower bound for the bad codimension}&3&2&1
\end{array}
\]
The calculation controls indices of new points, including
nonclosed points. Indeed a point above $y$ of height $l$ in
the polynomial coefficient fibre has new index $s-l$ by the
dimension formula. This follows by counting transcendence degrees
over $\kappa(y)$ before localizing at the generic coefficient
base, or by subtracting its ambient height from $N+d$.
The old ambient cotangent space injects after extending the
residue field because the polynomial extension is smooth.
All differentiations of the coefficients multiply equations
vanishing on $T$. The rank condition therefore forces $l\ge s-t$
at a failure. Points above old points of smaller index already
have index at most $t$. The cuts have the expected codimension,
since off $T$ the equations are independent and no component
can lie inside $T$ by the height bound.

By excellence the singular locus is closed. It projects to a
closed set of index at most $t$ on the open base by projectivity,
and its closure in $X$ still has that bound. Delete this image.
Also remove the closed point. The regular intersection
$Y$ now has index $i+2$. The given
cycle pushed into $Y$ represents a degree-two class, with its
intrinsic adjunction line.

\labelled{Removing the higher differentials}
In the coniveau spectral sequence this class lies in
$E_2^{2,0}$. There is no incoming higher differential.
For $i\le5$ the first possible higher target is in column
seven, beyond $\dim Y\le i+1\le6$ on the puncture.
For arbitrary $i$ suppose that the class has survived to
page $r$, with $r\ge5$. Its differential has target
$E_r^{2+r,1-r}$, zero unless $r\equiv1\pmod4$. This group
is a subquotient of the point cochain group of index
$i+2-(2+r)=i-r$. Choose a representative there, lifting
through the subquotient. It is a finite sum of field entries.
Delete from the base the closures of the images of these
points. This increases the deleted set only by closed subsets
of dimension at most $i-r\le i-5$. Restriction is a morphism
of coniveau spectral sequences. The chosen representative
restricts to zero already on the first page, so the restricted
differential vanishes on page $r$. The restricted source
therefore survives to page $r+1$.

There are only finitely many pages to consider. The final
restriction is a permanent cycle in column two, hence the edge
of a degree-two Witt class because the finite filtration
converges and no earlier column contributes in that total
degree. The intersection is regular, so the lift is perfect.
The pullback of the original class on the base has not lost
information. Restriction on $H_i(X)$ is injective whenever
the deleted set has dimension less than $i$, by localization.
\end{proof}

\subsection{The centre of index seven}
\begin{lem}\label{sevenExtra}
Let $C/X$ be regular projective of pure index seven, $b(C)\le1$,
with regular parameter section $C_H$ of pure index six.
Then $H_5(C_0)=0$.
\end{lem}
\begin{proof}

On either of $C,C_H$ every alternating bundle with line values
is Witt zero after generic extension. Indeed a bundle of rank
at least two has a twisted section nowhere zero on the closed
fibre, by the bound one on that fibre and generation after a
high twist. It is nowhere zero by properness. This gives an
isotropic line subbundle. Replace it by the orthogonal quotient
in the sublagrangian reduction, lowering the rank by two, and
iterate. The comparison with degree-two Witt groups and
descent on point homology suffice here.

The only possible higher differential out of column two on
$C$ goes to column seven. That target vanishes already on
the second page. For any closed point $y$ cut six high
equations through its reduced subscheme. They avoid the rest
of the closed fibre and are independent at $y$ after generic
extension. This follows from the seven independent parameters
at $y$ and the closed-fibre bound one. The intersection is
a regular local curve finite over the extended base, with
unique closed point the extension of $y$. Any point form is
a residue there by diagonalization, lifting units and multiplying
by a uniformizer, with its point line identified by adjunction.
Push the primitive to $C$ and descend. This proves $H_0(C)=0$.
On $C_H$ the target is out of range. There is no incoming
higher differential to column two on either scheme. Therefore
the degree-two edge surjects on both. The alternating-bundle
argument and descent give
\[
                      H_5(C)=0,\qquad H_4(C_H)=0.
\]
Localization gives $H_5(C_0)=0$.

\end{proof}

\par\Needspace{10\baselineskip}
\section{The degree-three calculation}
\label{thirdExtra}
There is a useful further step for $i=6$. We prove the
vanishing needed on a centre of index nine with closed fibre
of dimension at most two. This does not construct the centre.

\begin{prop}[Odd shift on a small closed fibre]\label{k:flip}
Let $S$ be regular projective over $X$, $b(S)\le2$, and
let $L$ be a line on $S$. Each element of $W^3(S,L)$
becomes zero after a finite sequence of generic extensions.
\end{prop}
\begin{proof}
Write $(-)^*$ for $L$-duality. We give the chain calculation
to specify which odd shift is involved. We use the presentation
of \cite[\S5]{TW} and include the two-term reduction, whose
proof is omitted there. Use homological indexing and the
degree-one alternating pairing convention for $W^{-1}=W^3$.
The pairing $B$ pairs degrees $j,1-j$, is skew under exchange
of the arguments, and satisfies
\[
                 B(dv,w)+(-1)^j B(v,dw)=0
                   \quad(v\in P_j,\ w\in P_{2-j}).
\]
In this convention the two-term differential obeys
$f^*d+d^*f=0$ as in \cite[Remark 5.4]{TW}. All complexes
are bounded complexes of vector bundles. A symmetric
isomorphism in the derived category can be represented by
such a strict pairing inducing a quasi-isomorphism. Use a roof
$P\leftarrow P'\to P^\vee$ for the shifted duality, pull the
target back by the dual of the left arrow, and skew-symmetrize
the resulting pairing by averaging. This preserves the derived
map. The ample family permits these vector bundle models.

\labelled{A criterion used in the calculation}
For a nondegenerate shifted pairing on $K$, a map $D\to K$
with null-homotopic restricted pairing gives a map from its
cone to the shifted dual of $D$. If on every residue field the
map on homology is injective and has self-annihilating image,
this cone map is an isomorphism. Indeed it induces on homology
the quotient map to the dual of the image, which is bijective.
A perfect complex acyclic on every derived fibre is zero.
This is the lagrangian criterion in triangular Witt theory.
One can use the skew part of the null-homotopy by averaging.

\labelled{Reduction to two terms}
For such a complex $P$ put $U=P_0$, $E=U\oplus U^*$ with
its symmetric hyperbolic pairing $b$, and put
\[
 N=\im\big(P_1\oplus P_{-1}^*\longrightarrow E\big),\qquad
        (v,e)\longmapsto (dv, B(v,-)+e\,d).
\]
This is a lagrangian subbundle. Indeed, writing
$\phi_j(v)=B(v,-)$, the exact mapping cone of the self-duality
has consecutive terms
\[
 \cdots\longrightarrow P_2\oplus P_{-2}^*
 \longrightarrow P_1\oplus P_{-1}^*
 \longrightarrow E\longrightarrow P_{-1}\oplus P_1^*
 \longrightarrow\cdots ,
\]
with arrows
\[
           (v,e)\longmapsto
           \big(dv,\phi_j(v)+(-1)^{j+1}e\,d\big).
\]
These square to zero by the displayed pairing identity.
The arrow from $E$ is adjoint to the arrow into $E$ up to
sign and permutation of the two target summands. Exactness
and local splitting give $N=N^\perp$. Let $Q=[N\to U]$ in
degrees one and zero, using the first projection for the
differential and the second projection for the pairing with
$U$. The lagrangian equality makes $Q$ self-dual.

To compare $Q$ with $P$ use a complex $D$ equal to the
displayed cone in degrees $j\ge1$ and to $P_j$ in degrees
$j\le0$, with differential $(v,e)\mapsto dv$ at degree one.
Map $D$ to $P$ by projection, and to $Q$ by the map onto
$N$ and the identity on $U$. On $D$ the difference of the
two pairings is null-homotopic. The homotopy on a positive
degree $j$ and the opposite degree is
$h((v,e),w)=e(w)$, extended by graded skew symmetry and zero in
degree $(0,0)$. Indeed for $j\ge2$ the expression
$h(d(v,e),w)+(-1)^j h((v,e),dw)$ equals $B(v,w)$, and
for $j=1$ it equals $-e(dw)$, as required. On fibres
$D\to P$ induces an isomorphism on homology in degrees
$\le0$, and $D\to Q$ does so in degrees $\ge1$ by exactness
of the cone. Thus the image in $P\oplus(-Q)$ is isotropic,
injective on homology and of half total dimension by duality.
The criterion proves equality of the Witt classes.

\labelled{Changing one lagrangian}
More generally take two lagrangians $N,M$ in a symmetric
bundle $(E,b)$ of rank $2n$. Use the complex
\[
 K(N,M)=[N\oplus M\xrightarrow{+}E],\qquad
 B_K((v,w),z)=\tfrac12 b(v-w,z)
 \tag{K12}
\]
with skew extension. It is nondegenerate since the kernel on
fibres is $N\cap M$ with opposite entries and the cokernel is
its dual. With $M=U^*$ in the previous hyperbolic space,
$Q\to K(N,M)$ sends $(a,f)\in N$ to $((a,f),-f)$ and
$u\in U$ to $(u,0)$. It is an isometry in the derived category,
as the quotient is contractible.

Let $A\subset N$ be a subbundle of corank one. In the
nonsingular plane $A^\perp/A$ the given isotropic line has
a unique other isotropic line complementary to it. Locally
subtract half the self-pairing from a dual vector in a
hyperbolic frame to find that line. Uniqueness glues it.
Let $N'$ be its inverse image. Then $N\cap N'=A$ and
\[
                   [K(N,M)]=[K(N',M)] .                     \tag{K13}
\]
Indeed put $[A\oplus M\to E]$ diagonally in the difference
of the two complexes. Its pairing vanishes. On a fibre write
$r=\dim(A\cap M)$. The image of $M\cap A^\perp$ in the plane
has dimension one, since $\dim(M\cap A^\perp)=r+1$. It is one
of the two isotropic lines. The two intersections with $M$
therefore have dimensions $r,r+1$ in some order. The diagonal
map on kernels is injective. On cokernels it is the map
\[
 E/(A+M)\longrightarrow E/(N+M)\oplus E/(N'+M).
\]
It is injective since one of the two denominators equals
$A+M$. The diagonal has total homology dimension $2r+1$,
half that of the difference. This proves (K13) by the criterion.

\labelled{Choosing successive quotients}
Stabilize by adding common lagrangians in hyperbolic summands
so $n\ge3$. Such summands have zero class, since the intersection
is a subbundle and the kernel in degree one is a lagrangian
of (K12). Use general maps $N\to L'$ with $L'$ a sufficiently
high ample power. They are surjective on the closed fibre
by $n>2$, hence everywhere. Use their kernels as $A$ in (K13),
with new coefficients at every step.

At a fibre where $r=\dim(N\cap M)$, the new dimension is
$r-1$ unless the quotient kills the intersection, when it
is $r+1$. The second event has codimension $r$ in the
coefficient fibre, by generation. The parity of $r$ is
locally constant on the original base. For example, the
isometry sending the standard lagrangian in a local hyperbolic
frame to another given lagrangian has determinant $(-1)^{n-r}$,
as seen in a basis adapted to the two spaces. The stabilizer
has determinant one. Such frames for either lagrangian exist
locally, so the sign is locally constant.

Work componentwise. Choose a number of steps at least $n+5$
making the final parity odd. For any path of intersection
dimensions the locus following it on the closed fibre has
dimension at most two minus the sum of the costs $r$ of the
upward steps. This follows successively by the fibre dimension
estimate on the locally closed constant-rank strata. A path
of cost at most two has at most two upward steps from positive
levels. It must reach zero, or it could last at most $n+4$
steps. After zero it cannot reach three without paying
$1+2=3$. Hence the final dimension is one at every point of
the closed fibre. Properness excludes higher dimensions
elsewhere, and parity excludes zero. The scheme is reduced,
so the kernel is a line subbundle. Placed in degree one it
is a lagrangian for (K12), by the fibre criterion. Equations
(K12)--(K13) prove the proposition.
\end{proof}

\subsection{Curves on a projective centre}

\begin{lem}\label{curveProjective}
Let $P$ be regular projective of pure index $g$ over the regular
local base, with $2$ invertible. If $g\ge3$ and $b(P)\le g-2$,
then $H_1(P)=0$. The same assertion holds over the equidimensional
semilocal bases of \S\ref{semiExtra}, without excellence.
\end{lem}
\begin{proof}
Here and in the semilocal version, hats denote base change to
the completion, or to the product of the completions at the
maximal ideals. First observe that $\wh P$ is regular. At a
closed point the flat local map from $P$ has field fibre,
since all closed points lie over closed points of the base.
Regularity follows there and hence everywhere by specialization.
The same observation holds after adjoining generic coefficients.
The retraction of \S\ref{p:conv}, with the simultaneous choice
in \S\ref{semiExtra} for several maximal ideals, applies on $P$.

\labelled{Moving one entry}
Let $Z$ be an integral curve occurring in a cycle. We first
replace one diagonal coefficient at its generic point by
coefficients on curves with finite normalization. Take $g-2$
general high equations through $Z$ on $P$, using independent
generic coefficients, and call the intersection $S$. At the
generic point of $Z$ these equations are independent in the
ambient cotangent space of dimension $g-1$. Elsewhere off $Z$
they eliminate independent variables. Thus $S$ is a complete
intersection of pure index two and $S_{\eta_Z}$ is a DVR.
In this argument and the next, elimination works also after
completion of the old base. To pass to the completion of the
new base, first localize the polynomial algebra over each old
complete ring at the extended maximal ideal and then complete.
The second arrow is regular by excellence, and the two
completions agree by reduction modulo all powers of that ideal.

Choose an ample line $L$ and a further general section
$f$ of $\mathcal I_{Z/S}L^a$ generating the ideal at
$\eta_Z$, for large $a$. Take a section $b$ of
$\omega_S L^{2l-a}$ for $l$ sufficiently large so that the
residue of the rational pairing $fb$ on $L^{-l}$ is the
specified line there. Indeed in the adjunction orientation
determined by $f$ the prescribed rational coefficient is a
rational section on $Z$. Clear its poles by the square of
a nonzero high twisted section of its denominator ideal,
and extend by Serre vanishing. Vary this lift by general
sections vanishing on $Z$, increasing $l$ first if necessary.
The restrictions of $f$ and $b$ off $Z$ have independent
coefficient blocks and individually define regular divisors
there even after completion. This follows by the same elimination
on the charts where a generator is a unit. Neither vanishes
at a generic point of $S$.

Use the pairing on all top components of $S$ and push its
boundary to $P$. At $\eta_Z$ we get the chosen line.
There are no other entries outside the two divisors, by the
unimodular pairing on their complement. For every other
contributing integral curve $Z'$ the completed base change
is regular over its generic point. Indeed one of the two
divisors has that generic point and is a field there, and all
points above it are off $Z$. Flatness then gives reducedness
of $\wh Z'$. It is excellent. At a closed point the completion
of the local ring of $Z'$ agrees with that of $\wh Z'$ at
the corresponding point, by reduction modulo powers of the
maximal ideal. It is reduced, hence normalization is finite
locally there by \cite[Tag 032Y]{Analytic}. To see finiteness
globally, one can also use faithfully flat descent. The finite
normalization of $\wh Z'$ contains the pullback of the integral
closure of $Z'$ on each affine chart, since nonzero denominators
stay nonzerodivisors. This pullback is a submodule of a finite
module over a Noetherian ring, hence finite. Descent proves
the assertion. Finite normalization persists under the remaining
polynomial localizations. Subtract these boundaries for all
the original entries.

\labelled{Pairing and cutting}
Normalize the curves in the new representative. Over each
closed point with nonzero residues use \S\ref{trees14} to
pair them in identical fields. All the finitely many endpoints
are disjoint on each piece. Insert projective lines as in
\S\ref{bridges14} to match the ample bundles. This gives a
projective curve $T$ over $P$ with a top cycle, and embedding
dimension at most two at closed points. The construction
also applies to curves in a closed fibre.

Embed $T$ in $\PP^N_P$ and cut by $N+g-3$ general high
equations through it. The result is regular of index three.
Off $T$ use elimination. On $T$ the rank-failure codimension
is at least $4-s-e$ at index $s$ and embedding dimension $e$.
It exceeds $s$ for $(s,e)=(1,0),(0,2)$, so no failure
survives the generic localization. The degree-two edge is
onto by dimension. Apply Proposition~\ref{p:replacement}
and Proposition~\ref{k:fixed} with fixed target $P$ and
$i=1$, then descend. This proves the lemma.
\end{proof}

\begin{cor}[The centre needed for support dimension six]\label{k:nine}
Let $C$ be regular projective of pure index nine with
$b(C)\le2$ and with regular parameter section $C_H$ of
index eight. Then
\[
                              H_6(C_0)=0.                   \tag{K14}
\]
\end{cor}
\begin{proof}
The first possible higher target from column three is column
eight. On $C_H$ this is the group of closed points modulo
residues, zero by cutting a regular curve through each point
as in Lemma~\ref{sevenExtra}. On $C$ use Lemma~\ref{curveProjective} to get $H_1(C)=0$.
Consequently the degree-three edge is surjective on both
$C,C_H$, there being no incoming higher differential to that
column. Proposition~\ref{k:flip} followed by descent kills both
edges. Localization from $H_6(C)$ to $H_6(C_0)$ and then
$H_5(C_H)$ gives (K14).
\end{proof}

\par\Needspace{10\baselineskip}
\section{Resolution inputs and the three dimension bounds}
\label{resolutionInputs}
Let $X=\Spec R$ for an excellent regular local ring $(R,\m,k)$
with $2\in R^\times$. Put $o=\{\m\}$ and $d=\dim R$. We use
the dimension complex with the point lines of exceptional inverse
image. A point $y$ over $a\in X$ has index
$\delta(y)=\dim(R/a)+\operatorname{trdeg}_{\kappa(a)}\kappa(y)$.
Write $H_i$ for its homology, so $H_i(X)=\HH^{d-i}(R)$ for
the unaugmented Gersten--Witt complex. For a projective scheme
$P/X$ put $b(P)=\dim P_k$. A parameter belongs to $\m-\m^2$.
The resolution hypotheses are specified below.

\begin{xthm}[Dimension nine]\label{g:nineTh}
Under $O_4$ the augmented Gersten--Witt complex is exact for
$d\le9$. No normal crossings assertion in dimension four is needed.
\end{xthm}
\begin{xthm}[Dimension ten]\label{g:main}
Under $L_4$ and $O_5$ one has $\HH^5(R)=0$ in dimension ten
and augmented exactness for $d\le10$.
\end{xthm}
\begin{xthm}[Dimension eleven]\label{g:elevenTh}
Under $L_5$ and $O_6$ one has
$\HH^5(R)=0$ for $d=11$, hence augmented exactness for
$d\le11$. More generally one has
\[
 \HH^{d-i}(R)=0\qquad(0\le i\le6,\ d-i\ge5).
\]
\end{xthm}
\labelled{Resolution assumptions}
In $O_n$ and $L_n$, the scheme being resolved is reduced,
projective of dimension at most $n$ over a complete regular
local ring $S$. Either $S$ contains $\mathbb Q$, or it has mixed
characteristic $(0,p)$ with $S/pS$ $F$-finite.
\begin{itemize}[leftmargin=*,nosep]
\item $O_n$ gives a regular blowup with centre supported on the
closed fibre if its complement is regular and schematically dense.
\item $L_n$ gives strict log resolution by a blowup for a closed
nowhere dense boundary containing the singular locus. Its centre is
supported on the boundary and the map is an isomorphism on the
strict normal crossings locus of the pair.
\end{itemize}
These are the cases we use of the announced theorem \cite[Theorem A]{Res},
since all positive-characteristic point fields in these inputs are
$F$-finite. We use them as hypotheses. The status discussion in \cite[\S1.7]{Res}
lists conditional steps in the written exposition. We do not
claim a verification of the formalization. The assumptions are
nested in dimension, and $L_n$ implies $O_n$ by taking the
closed fibre as boundary. None of the statements
assumes $F$-finiteness for any residue field of $R$.

\labelled{Dependence of the arguments}
We use the point-complex constructions of Sections~\ref{eightinput}
and~\ref{glue}--\ref{termination}, the preparation in
Lemma~\ref{k:prepared} and Proposition~\ref{k:regint}, and the
moving results proved above. The degree-three assertion for
dimension eleven is proved in Corollary~\ref{k:nine}.
The three dimension bounds here are first proved for excellent rings.
In equal characteristic use Theorem~\ref{th:two}(i), whose
proof does not use these results. In what follows the local base
has mixed characteristic $(0,p)$ with $p$ odd.

\labelled{The exceptional map}
In the notation of \S\ref{p:excep}, (P15)--(17), for a regular
modification $\pi:\widetilde Y\to Y$ which is an isomorphism
off $D$ put $E=\pi^{-1}D$. The kernel referred to below is
\[
 K_{\pi,D}=\ker\!\left(
 W^3_{\coh,E}(\widetilde Y)
 \xrightarrow{(\text{forget support},\,\pi_*)}
 W^3_{\coh}(\widetilde Y)\oplus W^3_{\coh,D}(Y)\right).
\]
For $c=d-i$ the map $\Theta_{\pi,D}:K_{\pi,D}\to\HH^c(R)$
takes a class to the push of the degree-two edge of its
coherent lift on $Y$. The proof will treat any class of
$\HH^c(R)$ in the indicated range, including this image.

\labelled{Conventions for the proof}
A generic extension adjoins finitely many independent variables
and localizes at the extension of $\m$. We use the retraction on
point homology in \S\ref{p:conv}. A rational symmetric line
on a regular model has a coefficient in the intrinsic dualizing
line after choosing a rational basis. Its odd divisor is the reduced
sum of primes where that coefficient has odd order. The definition
is independent of the basis. Normal crossings always means strict
normal crossings in the Zariski local rings.

\par\Needspace{10\baselineskip}
\section{Coefficient extensions and dimension nine}
\label{gammaExtra}
\subsection{Changing the residue field}

Fix lifts $a_\lambda\in R$ of a $p$-basis $\Lambda$ of $k$.
For a finite $E\subset\Lambda$ and $e\ge1$ put $q=p^e$ and
\[
 R_{E,e}=R[T_\lambda\mid\lambda\in E]/
                  (T_\lambda^q-a_\lambda\mid\lambda\in E).
 \tag{GA}
\]
These rings are finite free local with maximal ideal generated
by $\m$, since the residual monomials of exponents less than
$q$ form a basis of the field $k(E^{1/q})$ over $k$. They
are regular of dimension $d$. Use the power maps for increasing
$e$ and the inclusions for increasing $E$.

\begin{lem}\label{g:change}
For a finite list of regular schemes $U$ of finite type over
$R$, there is a complete regular local faithfully flat
$R$-algebra $S$ with maximal ideal $\m S$ and $S/pS$ $F$-finite
such that all $U_S$ are regular. For a cofinite
$\Gamma\subset\Lambda$, $S$ is faithfully flat over each
$R_{E,e}$ with $E\subset\Gamma$, compatibly with (GA), and
\[
       S/\m^nS =
       \varinjlim_{E\subset\Gamma\ {\rm finite},\,e}
                     R_{E,e}/\m^nR_{E,e}
                       \qquad(n\ge1).                         \tag{GB}
\]
\end{lem}
\begin{proof}
Write $A=\widehat R$. By excellence the map $R\to A$ is
regular, so $U_A$ is regular. Choose a complete Cohen ring
$V\subset A$ of $k$ containing the prescribed lifts of the
$p$-basis. To see the flexibility in this choice, start with
a Cohen ring of $k$ and representatives of $\Lambda$ in it.
In the usual proof of the Cohen structure theorem
\cite[Lemma 10.160.7 and Theorem 10.160.8]{Stacks}, at the
step from $A/\m^n A$ to $A/\m^{n+1}A$, correct any lift of
the ring map by a derivation into $\m^n A/\m^{n+1}A$.
Derivations from $k$ over $\mathbb F_p$ take arbitrary
prescribed values on the $p$-basis. Composing with reduction
$V\to k$ gives the required correction. The inverse limit
map is injective since $p$ is a nonzerodivisor.

\labelled{The complete extension}
For cofinite $\Gamma$ form the union of the corresponding
rings (GA) over $V$ and complete it at $p$, obtaining $V'$.
Before completion this union is a DVR with uniformizer $p$.
Indeed each finite stage is such a DVR, and the transition
maps preserve the valuation. Its residue field and that of
$V'$ are
\[
          k'=\bigcup_e k(\Gamma^{1/p^e}).
\]
This is $F$-finite since $k'=k'^p(\Lambda\setminus\Gamma)$.
This coefficient construction also occurs in
\cite[Proposition 5.7]{HJ}.

Present $A=V[[z_1,\ldots,z_r]]/I$ and put
\[
                  S=V'[[z_1,\ldots,z_r]]/I V'[[z_1,\ldots,z_r]].
\]
The power series extension is flat, for instance by the local
flatness criterion applied successively to the variables and
flatness of $V'$ over $V$. The same argument works starting
from each finite coefficient DVR. Base change and completion
of the original ring thus give faithfully flat local maps
$R_{E,e}\to S$. Their maximal ideals extend to the maximal
ideal of $S$. The closed fibre over $R$ is a field, which
gives regularity of $S$. Its quotient by $p$ is a quotient
of $k'[[z_1,\ldots,z_r]]$ and hence $F$-finite.
Modulo $\m^n$ both the variables and $p$ are nilpotent.
Consequently the base change is ordinary tensor product with
$V'/p^n$ over $V/p^n$ on $A/\m^n A=R/\m^n$. Completion of
the coefficient DVR does not change this quotient. This
proves (GB).

\labelled{Regularity above $p$}
Stratify the reduction of each $U_A\times_A A/pA$ into
finitely many regular locally closed schemes by excellence
and Noetherian induction. For all sufficiently small cofinite
$\Gamma$ these strata stay regular over $S/pS$. In detail,
apply the equal characteristic gamma construction to the
complete local ring $A/pA$ with coefficient field $V/pV$.
Murayama's theorem \cite[Theorem 3.4(ii)]{Mur} gives simultaneous
preservation of their regularity over $(A/pA)^\Gamma$.
The completion of this last ring is $S/pS$, by the corresponding
truncated power series calculation in (GB). The completion map
is regular since the gamma ring is Noetherian and $F$-finite,
hence excellent \cite[Theorem 2.7 and Lemma 3.2]{Mur}.

At a point in a stratum, its ideal locally in the regular
scheme $U_A$ is generated by a regular sequence because the
quotient is regular. This remains a regular sequence after
flat pullback. The quotient upstairs is regular by the
stratum calculation. A local ring with regular quotient by a
regular sequence is regular. This proves the assertion over
$p$, even if the original fibre over $p$ is nonreduced.

\labelled{Regularity away from $p$}
Here $A[1/p]\to S[1/p]$ is regular. We give the argument to
account for completion. Let $P$ be a prime of $A$ avoiding
$p$ and put $B=A/P$. Choose elements $y_1,\ldots,y_s$ lifting
parameters of $B/pB$, where $s=\dim B-1$. Then
\[
             D=V[[y_1,\ldots,y_s]]\longrightarrow B
\]
is finite by completeness and the parameter criterion,
and injective by dimension. For $D'=V'[[y_1,\ldots,y_s]]$
one has
\[
                       S/PS \simeq B\otimes_D D'.
\]
Indeed the right side is finite and complete over $D'$.
On both sides the quotients by $(p,y_1,\ldots,y_s)^n$
are obtained by coefficient extension of the same Artinian
quotient of $B$, and these ideals define the respective
maximal-ideal topologies. Since the fraction field extension
of $D$ in $B$ is finite separable, $B$ becomes finite
\'etale over $D$ after inverting one nonzero element of $D$.
Thus $S/PS$ is regular after this inversion. The fibre at
$P$ is a further localization, geometrically regular because
$\kappa(P)$ has characteristic zero. This proves regularity
of the flat map after inverting $p$ and completes the proof.
\end{proof}

\subsection{Descending the regular model}

\begin{prop}\label{g:descend}
Let $W$ be integral, projective over $X$, of dimension at most
four and regular off the closed fibre. Assume it dominates a
positive-dimensional closed subset of $X$. Under $O_4$ there exists a finite extension (GA) for
which $W_{R_{E,e}}$ has a regular projective modification,
unchanged off the closed fibre.
\end{prop}
\begin{proof}
Apply Lemma~\ref{g:change} to the complement of the closed fibre.
This is a quasi-compact regular open. The complement stays
schematically dense in $W_S$ by flatness. In particular
$W_S$ is reduced since it has a schematically dense reduced
open. Its components have the original dimension. Indeed, in a
projective space over $R$ containing $W$, a minimal point after
flat base change lies over the generic point by going down.
The localized fibre there has dimension zero, so the ambient
height is unchanged by the flat local dimension formula.
The ambient dimension is unchanged as well.

Take a regular blowup of $W_S$ with ideal $\mathcal J$ whose
cosupport lies over $o$. For some $n$,
$\m^n\OO_{W_S}\subset\mathcal J$. The closed subscheme it
defines is a finitely presented closed subscheme on
$W\times_R S/\m^nS$. By (GB) it descends to the corresponding
thickening over one $R'=R_{E,e}$. Equivalently descend
generators and the finite gluing relations on an affine cover.
Take the inverse image ideal on $W_{R'}$. Blowup commutes
with the flat extension $R'\to S$, so the resulting blowup
over $R'$ is regular by faithfully flat descent. The centre
misses the puncture. Its complement is schematically dense
before and after blowup. This proves the proposition.
\end{proof}

\begin{lem}[Transfer and odd orders]\label{g:transfer}
Let $R_0$ be the current base ring and $P$ an algebra of
the form (GA) over $R_0$ with arbitrary right sides and odd
$q$, including the variant (G2) below. Use the functional
\[
              \tau:P\to R_0,\qquad
        \tau=\text{coefficient of }\prod_{\alpha\in E}T_\alpha^{q-1}.
\]
It generates $P^\vee=\Hom_{R_0}(P,R_0)$ over $P$ and
\[
               [P,\ (a,b)\mapsto\tau(ab)]
                         =\ang{1}\quad\text{in } W(R_0).
                                                               \tag{GC}
\]
For the corresponding base change $f:V'\to V$ on a regular
open model with regular source, the line pairing obtained
by pullback and tensoring its values with $\tau$ has the
old top point cycle after proper pushforward. The odd
prime divisors of the new rational pairing lie over the
odd divisor of the old pairing.
\end{lem}
\begin{proof}
For one equation $T^q=b$ the matrix in the monomial basis is
antidiagonal with entries one. Exponents from $q$ to $2q-2$
reduce below $q-1$. This proves perfection, and $q$ odd
leaves one middle square and hyperbolic planes. Tensor the
calculations for all variables. By finite flat duality the new
dualizing line relative to $R_0$ is
\[
         f^*\omega_{V/R_0}\otimes_{\OO_{V'}}
                    (\OO_{V'}\otimes_P P^\vee).
\]
Evaluation at one gives exactly (GC) on the extra factor of
the pushed pairing. Finite-length d\'evissage at the generic
points gives the assertion on top cycles. The functional is
a generator, so in this trivialization the divisor of a
rational section is just the Cartier pullback of its old
divisor. An even order remains even after multiplication
by any ramification index. These arguments also apply to
a tower by composition. No field trace or division by the
degree is used.
\end{proof}

\subsection{Dimension nine and exceptional curves}\label{g:nine}

\begin{proof}[Proof of Theorem~\ref{g:nineTh}]
In dimension nine the remaining support indices are $i=3,4$ with $d-i\ge5$. Use the preparation
and perfect lift of Proposition~\ref{k:regint}, followed by
Pfaffian replacement on the open. After generic extension we
have regular models of index $i$ projective over $X-D$ carrying
unimodular symmetric lines, where $D$ is reduced of dimension
at most one. Include $o$ in $D$. Treat each integral component
of full image index separately and take its reduced projective
closure $W$. It has dimension $i$. We give an argument using only ordinary resolution at the last step.

\labelled{Arrange one map to the normalized curves}
If there are curves, let $A_D=\OO(D)$ and $\widetilde A_D$
be its finite normalization. Choose a nonzerodivisor $a$ with
$I_D=a\widetilde A_D\subset A_D$ by clearing denominators.
Then the blowup of $I_D$ on $D$ is the normalization. In fact
$I_D^n=a^n\widetilde A_D$ for $n\ge1$ and the chart of $a$
is the entire blowup, with ring $\widetilde A_D$. The chart covers since the square of any degree-one
element of the Rees algebra is divisible by the degree-one
element defined by $a$. The ideal is the unit ideal off $o$. Lift it by inverse image in $R$, and
replace $W$ by its graph closure over the resulting blowup of
$X$. The strict transform of $D$ is its normalization by the
surjection of Rees algebras. Now on any subsequent model
mapping to this ambient blowup, the reduced union of divisors
dominating curves of $D$ maps to their normalization by the
same morphism. This follows from the generic points and
reducedness. No normal crossings resolution is needed.

\labelled{Regularity on the puncture and over the closed point}
The punctured closure $W^\circ=W\times_X(X-\{o\})$ has
dimension at most $i-1\le3$. Every chain there can be extended
by a specialization into the closed fibre by properness.
Apply three-dimensional resolution \cite{CP} in the supported
form of \S\ref{formal14}, preserving $W|_{X-D}$. Extend
the successive centres by schematic closure to obtain a
projective integral model regular off the closed fibre.
Apply Proposition~\ref{g:descend} and regard its regular output
as projective over the original $X$. Its open over $X-D$ is
precisely the finite flat base change by (GA), since the last
centre lies over $o$. Over $X-D$ use the pairing
twisted by $\tau$ from (GC). Its proper push gives the old top
cycle. Each resulting regular component has index $i$ and
all its odd orders are over $D$.

\labelled{Finish over the original base}
Let $F$ be the reduced union of odd divisors dominating curves
and $F_H$ the remaining odd divisors over $o$. The former
maps to the normalization already constructed. Choose a
regular parameter $x$ avoiding all the indicated curves,
and set $H=V(x)$. The divisors $F,F_H$ are Cartier by
regularity, and the pullback of $x$ belongs to the ideal
of $F_H$ on components generically off $H$. Components
mapping into $H$ can be omitted after restricting away from it.

Use Lemmas~\ref{k:centre} and~\ref{k:semiloc} to put the normalized curves
in a regular finite centre $C$ of index $i+1\le5$ with
$H_i(C[1/x])=0$. The residues on $F$ have index $i-1>1$
and are contracted there. Proposition~\ref{k:ambient} and Lemma~\ref{k:errorlemma} remove the twist. If there are no curves the first
centre is unnecessary. Thus the push vanishes on $X[1/x]$.
Agreement with the initial class on this open follows from
(GC) and the injectivity of restriction after deleting $D$,
since $D$ has no point of index $i$. The class comes from
$H_i(H)$, zero by \S\ref{end}.
Descend the generic extensions as in \S\ref{p:conv}.

This kills columns five and six in dimension nine. The tail
for support dimension at most two is supplied by Theorems~\ref{th:tail} and~\ref{th:odd}(i). The remaining columns are handled by the
coniveau spectral sequence, generic injectivity and shifted
Witt vanishing exactly as in \S\ref{six}.
\end{proof}

\par\Needspace{10\baselineskip}
\section{Resolution on the puncture and dimension ten}
\label{tenExtra}
\subsection{The residue fields on the puncture}
A projective fivefold over $X$ may have a four-dimensional
puncture. Over a curve point $\qq$ its residue field is
$\kk(\qq)$, and a $p$-basis of $k$ need not account for the
$p$-basis of this field. A pure root extension chosen at $\qq$
also need not preserve regularity elsewhere. We choose the
lifts of the $p$-basis at $\qq$ so that any finite set of
the root equations eliminates independent variables away
from $V(\qq)$. This permits one to work on one irreducible
image at a time.

\subsection{Root equations with global coefficients}\label{g:coeff}

Write $R(\mathbf u)=R[\mathbf u]_{\m R[\mathbf u]}$
for a generic extension. Its base change preserves the indices
of integral projective schemes.

Fix a prime $\qq$ containing $p$, write $A=R_\qq$,
$K=\kk(\qq)$ and let $g_1,\ldots,g_l$ generate $\qq$ in $R$.
Choose a $p$-basis $\Lambda$ of $K$ in $R/\qq$. Indeed a
maximal $p$-independent subset of that domain generates the
domain over $K^p$ as a field, hence generates $K$ over $K^p$.
Choose lifts $c_\lambda\in R$ for $\lambda\in\Lambda$.

For each label $\lambda\in\Lambda$ introduce distinct variables
$u_{\lambda,1},\ldots,u_{\lambda,l}$. Recursively do the same
for each variable already introduced. All children are new.
Let $\UU$ be the resulting set of variables. The field
$K(\UU)$ has $p$-basis $\Lambda\sqcup\UU$. For each label
$\alpha$ in this union take the lift
\[
        b_\alpha=c_\alpha+\sum_{j=1}^l g_j u_{\alpha,j},
        \qquad c_\alpha=\alpha\quad\text{if }\alpha\in\UU .
        \tag{G1}
\]
For finite $E\subset\Lambda\sqcup\UU$, $e\ge1$, $q=p^e$, take
a finite list $\mathbf u$ containing all variables occurring
in the corresponding formulas (G1). Define
\[
 \begin{split}
 R_0&=R(\mathbf u),\\
 P_{\mathbf u,E,e}
   &=R_0[T_\alpha\mid\alpha\in E]/
                      (T_\alpha^q-b_\alpha\mid\alpha\in E),\\
 B_{\mathbf u,E,e}
   &=P_{\mathbf u,E,e}\otimes_{R_0}(R_0)_{\qq R_0}.
 \end{split}                                                   \tag{G2}
\]

\begin{lem}[Two properties of the same equations]\label{g:linear}
The middle algebra in (G2) is finite free over $R_0$. Its
localization $B_{\mathbf u,E,e}$ is a regular local ring
with maximal ideal generated by $\qq$ and residue field
$K(\mathbf u)(E^{1/q})$. Over $R[1/g_j]$ the middle algebra
is a localization of a polynomial algebra over $R[1/g_j]$.
The latter description works after arbitrary base change
from $R[1/g_j]$.
\end{lem}
\begin{proof}
Monicity gives freeness. Modulo $\qq$ in the localized ring
the distinct $p$-basis elements give a field extension of
degree $q^{|E|}$. The parameters of $A$ generate the maximal
ideal in a flat local extension with field fibre. This gives
regularity. For the last assertion work in the polynomial
presentation before localizing at $\m$. Invert $g_j$ and use
the equation for $\alpha$ to solve for $u_{\alpha,j}$.
The variables so solved for are distinct. A solved variable
may also occur as $c_\beta$ for its own equation. Process
the equations in increasing generation order, substituting
each solution into the later equations. There is no cycle
of substitutions. The result before the final localization
is a polynomial algebra. This proves the assertion even for
a finite list which omits some ancestors.
\end{proof}

\labelled{Allowing the finite list to be chosen last}
Put
\[
 A_*=\varprojlim_n\ \varinjlim_{\mathbf u\subset\UU\ {\rm finite}}
                 A(\mathbf u)/\qq^n A(\mathbf u).
 \tag{G3}
\]
This is a complete Noetherian regular local ring with maximal
ideal $\qq A_*$ and residue field $K(\UU)$. Here is a verification.
If $x_1,\ldots,x_h$ are parameters of $A$, the successive layers
of the inverse limit filtration have the degree-$n$ monomials
in the $x_i$ as a basis over $K(\UU)$, by flatness at each
finite stage. Successive expansion and completeness express
every element of filtration at least $n$ as a finite sum of
degree-$n$ monomials times elements of $A_*$. Thus this
filtration is the maximal-ideal filtration. The associated
graded ring is polynomial, so completeness gives Noetherianity
by lifting generators of initial ideals, and regularity follows.
For each finite list the map $A(\mathbf u)\to A_*$ is flat
by the regular sequence criterion, as the parameters stay
parameters. It is faithfully flat and local.
In particular $A\to A_*$ is regular by Andr\'e's theorem
\cite[Tag 0H7U]{Stacks}, since $A$ is excellent and its closed
fibre is the purely transcendental extension $K(\UU)$.

\begin{lem}[Finite descent at the selected prime]\label{g:trunc}
For a finite list of regular schemes of finite type over $A$
there is a complete regular local $A_*$-algebra $S$ as in $L_4$,
with maximal ideal $\qq S$, over which all schemes in the list
remain regular. For a cofinite $\Gamma\subset\Lambda\sqcup\UU$
one has faithfully flat local maps $B_{\mathbf u,E,e}\to S$
for $E\subset\Gamma$, and
\[
                 S/\qq^n S \ \simeq\
       \varinjlim_{\mathbf u,E,e} B_{\mathbf u,E,e}/\qq^n
                         B_{\mathbf u,E,e}\qquad(n\ge1).
                                                               \tag{G4}
\]
Here $E$ is finite in $\Gamma$, and the transition for a larger
exponent sends a root to the corresponding power of the new root.
\end{lem}
\begin{proof}
First base change the list to $A_*$ by the regular map just
proved. Apply Lemma~\ref{g:change} to $A_*$ with the prescribed
lifts (G1). To recall the construction, choose a complete
Cohen coefficient DVR containing these lifts. In the successive
lifts through powers of the maximal ideal, derivations of the
residue field into a square-zero layer can adjust the values
on its $p$-basis arbitrarily. Complete the coefficient DVR
after adjoining all $p$-power roots of the lifts in $\Gamma$
and use this coefficient ring in a power series presentation
of $A_*$. The residue field has finite $p$-basis since the
complement of $\Gamma$ is finite. The preservation of a finite
list of regular schemes is the regularity assertion of that
lemma, using the gamma construction on the strata over $p$
\cite[Theorem 3.4(ii)]{Mur} and regularity after inverting $p$.

At a finite root stage over $A_*$ the ring is the base change
of (G2) from $A(\mathbf u)$. Faithful flatness follows first
from (G3) and then from the coefficient lemma. Modulo $\qq^n$
the coefficient lemma gives the union of the finite root
stages over $A_*/\qq^n A_*$. Substitute (G3) modulo $\qq^n$.
Each root equation uses only a finite list of variables, so
the resulting filtered colimit is exactly (G4).
\end{proof}

All algebras used in the eventual modification involve only
finitely many variables. The complete ring in (G3) serves to
make the choices of lifts before choosing the finite list.

\subsection{Descending a strict normal crossings boundary}

We call a pair good at a point if its local ring is regular and
the reduced boundary there is a strict normal crossings divisor,
possibly empty. Equivalently, the reduced prime components through
the point are divisors and all their scheme-theoretic intersections
are regular of the expected codimensions. This is Zariski local.
In particular the good locus is open on an excellent scheme, by
the regular loci and codimension tests for the finite collection
of components and intersections.

\begin{prop}[Local improvement]\label{g:local}
Let $W$ be a reduced projective scheme over $A=R_\qq$ of
dimension at most four, with schematically dense complement
of its closed fibre. Let $Z$ be a closed boundary containing
that fibre and no irreducible component. Assume $(W,Z)$ is
good outside the closed fibre. Subject to $L_4$, there is a
finite choice in (G2) such that $W_{B_{\mathbf u,E,e}}$ admits
a sequence of blowups supported on its closed fibre with
regular result and strict normal crossings reduced inverse
boundary. If $p\notin\qq$, one may use $B=A$.
\end{prop}

\begin{proof}
On the puncture take the list consisting of the whole regular
open, the individual boundary components and their nonempty
intersections. Apply Lemma~\ref{g:trunc}. If $p\notin\qq$, use
$S=\widehat A$ instead. The completion map is regular, and
(G4) holds with the single stage $A$.
The punctured pair over $S$ is good. Indeed all the listed
schemes are regular, and their local equations remain regular
sequences by flatness. The closed fibre has schematically
dense complement by flat base change, so $W_S$ is reduced.
Dimension does not increase. To see this, embed in a projective
space. Each minimal point upstairs lies over a minimal point
by going down, with zero-dimensional localized fibre. Hence
the ambient height is unchanged by the flat dimension formula.
Both base rings have the same dimension, and projectivity over
the local base gives the dimension of each component from its
ambient height.

\labelled{Two uses of $L_4$}
First use only the closed fibre as boundary. Obtain a regular
scheme $W_1$ by a blowup supported there, with the reduced
inverse closed fibre a divisor. Next apply $L_4$ to $W_1$ with
the entire reduced inverse image of $Z$. The second ideal is
invertible off the closed fibre. To make its cosupport lie
over the closed point, divide out its divisorial part on
$W_1$. Indeed on a regular scheme that part is an effective
Cartier divisor, and after division the ideal is the unit
ideal wherever the original ideal was invertible. Multiplying
an ideal by an invertible factor does not change its blowup.
This step is why we first made the ambient scheme regular.

On the resulting $W_2$ the boundary has strict normal crossings.
The inverse closed fibre is still supported on a divisor
because it was so on $W_1$, and no component of the modification
is contained in it. We call its prime components vertical.
The other boundary primes are horizontal.

\labelled{Separating branches with the same label}
Label each horizontal prime by the original punctured boundary
component from which it comes. Two primes with the same label
are disjoint off the closed fibre, because the base change of
that individual component is regular there. They could meet
on the closed fibre. Blow up their entire intersection when
nonempty. This is a regular centre over the closed point.
In coordinate charts it is the blowup of two parameters.
The two strict transforms become disjoint and the entire
boundary stays strict normal crossings. Every new prime is
vertical. Repeat for the finite list of pairs of the same
label. A disjoint pair stays disjoint. Denote the final model
over $S$ by $W_3$.

\labelled{Descent of the centres}
Every centre used above has ideal containing some power of
$\qq$ on its current model. By (G4) the corresponding closed
subscheme of a finite thickening descends to one finite stage.
Indeed it is finitely presented and one may descend its equations
and gluing relations on a finite affine cover. Take the
inverse image ideal on the model over that stage and blow up.
The base change to $S$ is the required blowup by flatness.
Iterate, enlarging the finite stage when necessary. All
transition maps used here are flat. One can see this by first
adjoining and localizing polynomial variables, then adjoining
roots of new labels and higher roots of existing ones by
monic equations. The final model $W_B$ over a finite stage
$B$ is regular by faithful flatness.

\labelled{Descent of the reduced components}
For each horizontal label take the schematic closure on $W_B$
of the pullback of the designated punctured component.
Flat base change to $S$ commutes with this closure, as can
also be seen by taking kernels of restriction on a finite
affine cover. Its pullback is the disjoint union of the
corresponding strict transforms on $W_3$, with reduced
structure. This uses precisely the separation just performed.

For the vertical primes descend their individual reduced
closed subschemes on the special fibre of $W_3$. This is
possible after enlarging $B$ by (G4) with $n=1$. We do not
assume that taking a reduction commutes with an inseparable
extension. The new subschemes and the horizontal closures
cover the reduced boundary set-theoretically, by surjectivity
of the base change. Each is a regular effective Cartier
divisor by faithfully flat descent, possibly disconnected.
All intersections are regular by the same descent, and their
local equations form regular sequences of the indicated
lengths since this can be checked after faithfully flat
base change. These properties imply the required coordinate
description. In a regular local ring, equations of length
$r$ with regular quotient of codimension $r$ are independent
in the cotangent space. This proves the proposition.
\end{proof}

\subsection{Improvement over the punctured base}\label{g:global}

\begin{prop}\label{g:puncture}
Let $D\subset X$ be closed of dimension at most two containing
$o$. Let $W$ be integral projective of dimension five over $X$,
with image of dimension five and regular over $X-D$. Subject
to $L_4$, after a finite generic extension there is a projective
model $W'$ over the new base, mapping to the base change of
$W$, with the following properties.
\begin{enumerate}
\item Off $D$ the map is a composite of base changes of the
finite free monic covers in (G2).
\item Over $X-\{o\}$ the model is regular and the reduced
inverse image of $D$ is a strict normal crossings divisor.
\end{enumerate}
The model may be taken reduced with every component of
dimension five and meeting the preimage of $X-D$.
\end{prop}

\begin{proof}
Continue writing $X,D$ for their generic extensions.
The boundary is always the inverse image of $D$ as a closed
set. Take the image $Y$ in $X$ of the locus where the pair
is not good. This is closed by projectivity and contained in
$D$. If $Y\subset\{o\}$ we are done. Otherwise let $\qq$ be
the generic point of a component of $Y$ of maximal dimension
$t>0$.

Over $A=R_\qq$ the complement of the closed fibre is good,
because all strict generalizations of $\qq$ lie outside $Y$.
Every component that occurs after localization has dimension
$5-t\le4$ by the dimension formula, and none is supported
on that closed fibre. Apply Proposition~\ref{g:local} with
boundary the inverse image of $D$.

\labelled{Spreading to the original local base}
For the resulting finite list change $R$ to $R_0=R(\mathbf u)$
and base change the current model along the finite free algebra
$P_{\mathbf u,E,e}$ of (G2), viewing the result over $R_0$.
The localization at $\qq R_0$ is exactly the model over $B$
before the local sequence of blowups, since
$(R_0)_{\qq R_0}=R_\qq(\mathbf u)$. Extend each successive
centre by schematic closure on the current global model.
Its support lies over $V(\qq R_0)$, and localization recovers
the prescribed blowup. For residue characteristic zero at
$\qq$ just spread the blowups, using the trivial cover.

Away from $V(\qq R_0)$ the new pair remains good wherever
the original pair was good. In fact the opens $g_j\ne0$
cover that complement. On each, Lemma~\ref{g:linear} realizes
the entire cover together with the change of parameters
as a localization of a polynomial extension of the old
base. A regular scheme and its strict normal crossings
strata retain these properties under such an extension.
This use of the variables before localization is important.
After the variables have been fixed as base coefficients,
the finite free morphism by itself need not be smooth.

The complement of the inverse image of $D$ remains
schematically dense by flatness and then by the blowup
charts. It is regular, so the total scheme is reduced.
Generic extension, finite flat base change and closure under
the indicated modifications preserve the component dimensions
and the full image index. The same argument therefore applies
at the next step.

\labelled{Termination}
The new bad image lies inside $Y_{R_0}$ and misses
$\qq R_0$. This last assertion follows from the local
calculation, since the test for goodness is a test on
the local rings. Each irreducible component of $Y$ stays
irreducible and of the same dimension under the generic
extension. Thus the number of components of maximal
dimension drops, or the maximal dimension drops.
There are only the levels $t=2,1$ to treat. This proves
termination. Generic extensions made at different stages
can be combined into a single finite list, pulling the
earlier equations along the later extensions.
\end{proof}

\subsection{The surface target and the last closed fibre}\label{g:witt}

All point pushes below use the original
base after the indicated generic extension. Only the
auxiliary projective models are subjected to the finite
root covers.

\begin{prop}[A target for the odd divisors]\label{g:target}
Let $W$ be as in Proposition~\ref{g:puncture}, carrying over
$X-D$ a unimodular symmetric line with values in its dualizing
line. Under $L_4$ and $O_5$, after generic extension one can replace
it by regular projective models of index five with rational
symmetric lines having the same sum of pushed top cycles
over $X-D$. All odd divisors lie over $D$. On each model
the reduced union $F$ of the odd divisors not over $o$ maps
over $X$ to a projective scheme $B$ satisfying
\[
 \dim B\le2,\qquad \dim B_k\le1,\qquad
         \operatorname{edim}\OO_{B,y}\le3-\delta(y)
                              \quad(y\in B_k).                  \tag{G5}
\]
Here $\delta(y)=\dim\overline{\{y\}}$ on the projective scheme.
\end{prop}
\begin{proof}
Write $D_2$ for the union of the surface components of the
reduced image. Choose $L\subset D$ of dimension at most one
containing the singular locus of $D_2$, the other components
and $o$. The following preliminary steps concern only
excellent surfaces and curves.

\labelled{Choose the surface model first}
Resolve $D_2$ by blowups supported
over $L$ and separate the curves dominating components of
$L$ by point blowups. Denote the regular model by $B_2$,
these disjoint curves by $N$, and the normalization of the
curve part of $L$ by $T$. This uses ordinary resolution of
excellent surfaces and embedded resolution of curves
\cite[Tags 0BGP and 0BIC]{Stacks}, with supported blowups
as in \S\ref{formal14}. Each curve of $N$ is finite over
its image by proper quasi-finiteness and maps to $T$.
If $D_2$ is empty, omit $B_2$ and $N$.

Lift each centre ideal by inverse image along the closed
immersion of the current surface into the current ambient
scheme over $X$. The surjection of Rees algebras identifies
the prescribed blowup with the strict transform of that
surface. Take the graph closure of $W$ over this ambient
modification. This preserves the original open model.
Apply Proposition~\ref{g:puncture} to the graph closure.
The resulting models still map to the ambient modification.
All surface and curve data are pulled back along the generic
extensions of the base. These are polynomial localizations
and preserve the regular components and their incidences.
Over $X-D$ use Lemma~\ref{g:transfer} for each successive cover.
This preserves the pushed top cycle. Keep all resulting
components and work on them separately.

\labelled{Do the insertions only on the puncture}
Put $X^\circ=X-\{o\}$. On our regular model there the odd
divisor is a subunion of the strict normal crossings boundary.
Write $A_1$ for the sum of the odd components with image
not contained in $L$ and $J$ for the remaining ones.
By the common ambient map, $A_1$ maps to $B_2$.
The map of $J$ factors through $T$ on the puncture, since
$L\cap X^\circ$ is just a disjoint union of the curve fields.
On $M=A_1\cap J$ the map to $B_2$ factors through $N$.
Indeed the intersection is reduced and the only points of
$B_2$ over those curve fields are the generic points of $N$.
The maps from $M$ to $T$ agree.

We recall the gluing to specify the target used here. For
each branch in $N$ express its finite field extension over
the corresponding component of $T$ as a tower of simple
extensions, padding with identity steps to a common length.
Normalize the base
curve in the intermediate fields. At each step take a
projective line over the lower regular semilocal curve, with
an incoming point given by a generator of the upper field
on the generic line and the outgoing infinity section.
At the last step use one line for all branches at the same
curve, with distinct finite incoming points. The base field
is infinite. Separate and resolve the marked closures by
point blowups over $o$. The resulting marked curves are
the prescribed normalizations. Glue the resulting surfaces
to $B_2$ and to each other along these disjoint curves
as in \S\ref{bridges14}. The outgoing sections give the
copies of $T$ used for $J$. For an unattached component of
$T$ one can simply use its projective line. Ample lines
match on semilocal curves. The target is projective with
regular surface pieces and only double meetings along
regular Cartier curves. This gives (G5), by lifting one
curve parameter and using the two normal generators at a
closed junction.

Use the insertion of Lemma~\ref{k:insert} on $X^\circ$.
High twists of the two line bundles have finite generating
systems by coherent extension to a projective closure.
The remaining operations are coordinate blowups.
More explicitly, for two reduced sums of odd
components with no common prime, adjust their divisor lines
at the meeting by blowing up each component against an
auxiliary general divisor. The new orders are even because
the centre has codimension two and lies generically on just
one odd prime. Next blow up the pairwise meetings of the two
lists. These orders are odd by the same relative canonical
formula. After dividing by the common exceptional factor
the two sections give a projective line coordinate on
the inserted union, with values zero and infinity on the
two attaching sides. The generic choices are transverse
on every stratum because a generating section lets one
eliminate one independent coefficient in each row.

Repeat along the tower. On each inserted union use
$t\mapsto t+\lambda$ on the corresponding projective line,
where $\lambda$ is the chosen field generator pulled back
from $N$ through $M$. This sends the incoming and outgoing
ends to the required points. Such translations need only
be defined over the curve fields. The maps agree at the
meetings and glue on the reduced union of odd divisors
by the coordinate description of a strict normal crossings
divisor. We have obtained a morphism
\[
                             F^\circ\longrightarrow B
                                                               \tag{G6}
\]
on the puncture. All these operations preserve the open
model over $X-D$.

\labelled{Extend the map before the last resolution}
Extend the blowup centres to the full model by schematic
closure. Take the reduced closure $\overline F$ of $F^\circ$.
The graph closure of (G6) in $\overline F\times_X B$ is proper
over $\overline F$ and an isomorphism over $F^\circ$. By
\cite[Tag 081T]{Stacks} it is dominated by a blowup of
$\overline F$ with centre supported over $o$. Lift the
centre ideal by inverse image to the ambient model and
blow it up. The strict transform of $\overline F$ now maps
to $B$. Denote this transform by $F_*$. This step extends
one map on the whole reduced union. When $F^\circ$ is
empty there is no map to extend.

The current model is regular off the closed fibre and has
dimension five. Over the closed point use the proof of
Proposition~\ref{g:descend} with $O_5$. Explicitly, apply its
coefficient lemma to the punctured model, make a regular
blowup over the auxiliary complete ring, and descend the
centre on a finite thickening to a finite root extension.
The argument uses the dimension only in choosing the
resolution input. If necessary apply this separately to the
integral components, which are disjoint on the puncture.
The result is regular, projective over $X$, and on the
puncture is just the indicated finite flat base change.

Use Lemma~\ref{g:transfer} again, now on the entire puncture.
The nonclosed odd primes after the last modification are
contained generically in the inverse image of $F_*$. Hence
their reduced union maps into $F_*$ by closedness and
reducedness, and thus into $B$. Every remaining odd prime
lies over $o$. The pushed cycle on $X-D$ is preserved by
(GC). This proves the proposition.
\end{proof}

\subsection{Dimension ten and the six final support indices}

\begin{proof}[Proof of Theorem~\ref{g:main}]
Let $d=10$ and $z\in H_5(X)$. By Proposition~\ref{k:regint}
and Pfaffian replacement on the regular open, after generic
extension $z$ is represented outside a closed set $D$ of
dimension at most two by a sum of proper images of unimodular
lines on regular schemes of index five. Enlarge $D$ by $o$.
Discard components contracted at the generic point and take
reduced projective closures. Apply Proposition~\ref{g:target}.
The new top coefficients push to cycles on $X$, since their
residues have index four and image of dimension at most two.
They still represent $z$ by localization, since $D$ has no
points of index five.

We use (G5) to construct the centre. Choose a parameter $x$ and write
$H=V(x)$. On each regular model split the odd divisors into
those over $H$ and the others, restricting the map to $B$
to the latter. Components with top image in $H$ may be omitted
when working over $X[1/x]$. Embed $B$ in $\PP^n_X$ and cut
$n+3$ general high equations through $B$. At $y\in B_k$,
of index $s\le1$, the available cotangent rank modulo $x$
is at least
\[
                 n+10-s-(3-s)-1=n+6 .
\]
The locus of failure of independence has codimension at
least four in the coefficient fibre. The closed fibre off
$B_k$ is avoided. The resulting regular centre $C$ of
index seven has closed fibre of dimension at most one and
regular $x$-section. If $B$ is empty the centre can be
omitted. Lemma~\ref{sevenExtra} gives $H_5(C[1/x])=0$.
The ramification residues transferred to $C$ vanish term by
term since their images lie in $B$. The ambient construction
and removal of the twist in Proposition~\ref{k:ambient} and Lemma~\ref{k:errorlemma} yield
\[
             z|_{X[1/x]}=0,\qquad
             z\in\im\big(H_5(H)\longrightarrow H_5(X)\big).
\]
The first new use of the dimension-nine result is now on
the original parameter quotient, after the generic extensions.
It is excellent regular local and $H_5(H)=\HH^4(R/(x))=0$
by Theorem~\ref{g:nineTh}. Descend the generic extensions
using the retraction of \S\ref{p:conv}. This proves the
degree-five assertion.

For clarity, the other positive columns require no extra
field hypothesis. For support indices $i=3,4$ the argument
of Section~\ref{g:nine} in dimension ten is identical up to its last
parameter quotient. The representatives have dimensions at
most four and the exceptional image consists of curves and
points. This time the quotient has dimension nine and the
relevant columns are $9-i>0$, zero by Theorem~\ref{g:nineTh}. The tail $i\le2$ is covered by Theorems~\ref{th:tail} and~\ref{th:odd}(i).
Thus every column at least five vanishes. The remaining
coniveau spectral sequence degenerates, since the first
possible higher differential has length five. Shifted Witt
vanishing for local rings kills columns one through three,
and generic injectivity kills column four and identifies
the degree-zero edge. This proves exactness.
\end{proof}

\begin{cor}[Image of the exceptional kernel]\label{g:tail}
Assume the same inputs in the dimensions under consideration.
For any $d$, if $0\le i\le5$ and $c=d-i\ge5$, then
\[
       \HH^c(R)=0,\qquad
       \Theta_{\pi,D}\big(\ker\textup{(17)}\big)=0
\]
in the notation of (P16)--(17), without a field
restriction on $R$.
\end{cor}
\begin{proof}
Theorems~\ref{g:nineTh} and~\ref{g:main} start the induction for $d\le10$.
For $d>10$ the cases $i\le2$ are among the tail inputs.
For $i=3,4$ the curve argument still uses a centre of index
$i+1\le5$. For $i=5$ the auxiliary models still have
dimension five, and the exceptional image still has dimension
at most two by Proposition~\ref{k:regint}. In constructing
$C$ use $n+d-7$ equations. The available rank modulo $x$
is at least $n+d-4$, so the same codimension bound of four
applies. In each case the class comes after generic extension
from $H_i(V(x))$, which vanishes by induction since
$(d-1)-i\ge5$. Descend the extension. The assertion for
$\Theta_{\pi,D}$ follows because its target is $\HH^c(R)$.
\end{proof}

\par\Needspace{10\baselineskip}
\section{Dimension eleven and the threefold target}
\label{g:eleven}
Now $d\ge11$, $i=6$. In dimension eleven Corollary~\ref{g:tail}
leaves just column five among the columns $c\ge5$. 
The issue is to map the odd divisor to one target even along
curves where closures of surface branches meet.
\labelled{The exact numerical requirement}
By Corollary~\ref{k:nine}, if $C$ is regular
projective of pure index nine, $b(C)\le2$, and $C_H$ is a regular
parameter section of index eight, then
\[
                  H_6(C[1/x])=0,\qquad H=V(x).                  \tag{G7}
\]
This is the degree-three calculation, including the change of
lagrangians and the control of the higher differential on the
two regular schemes. 

\begin{lem}[A sufficient bound]\label{g:rank}
Suppose the regular models carrying the rational lines have
index six and their odd divisors have image of dimension at
most three. Suppose the reduced union of the odd divisors
not over $o$ on each model maps over $X$ to a projective $B$
with
\[
 \dim B\le3,\quad b(B)\le2,\quad
 \ed\OO_{B,y}\le 8-2s\quad(y\in B_k,\ s=\delta(y)).
                                                                  \tag{G8}
\]
Under (G7) their pushed classes vanish on $X[1/x]$ after generic
extension, for a parameter $x$.
\end{lem}
\begin{proof}
Embed $B$ in $\PP_X^n$. Cut $n+d-9$ high general equations
through it. At an old point of index $s$ and embedding dimension
$e$ the rank modulo $x$ is at least $n+d-s-e-1$. Thus failure
of independence has codimension at least $9-s-e\ge s+1$.
A point of height $l$ in the polynomial coefficient fibre has
new index $s-l$ after generic localization if it survives, by
the dimension formula as in Proposition~\ref{k:regint}. Hence
no failure survives. Off $B_k$ the closed fibre is avoided
since more than $n$ equations are imposed. Properness gives the
required regular $C,C_H$. In particular $9-b(C)\ge7$.
Every transferred residue of index five is contracted on $B$.
Move primes over $H$ to the vertical part, omitting top
components over $H$ on this open. Apply (G7) and the two
ambient blowups and twist removal of Proposition~\ref{k:ambient} and Lemma~\ref{k:errorlemma}. The empty target case needs only the
vertical blowup.
\end{proof}

\labelled{Strategy}
We first form a projective target over the threefold image,
with chains of ruled varieties above the surface points of its
bad locus. At finitely many curve points $a$ this leaves a
projective curve $E$ in the target over $K=\kappa(a)$.
We need a family of projective lines leading from $E$ to a
single $K$-point. A cone over an arbitrary embedding has
too many coordinates at the vertex. Instead, we change the
curve by finite maps until a cone in $\PP^4_K$ suffices.
The intermediate surfaces must also admit compactifications
satisfying (G8).

\subsection{Changing a curve by finite maps}\label{g:curves}

A curve with simple crossings here has regular integral
components. Its only junctions are double points with local
ring the fibre product over the common residue field. We
allow disconnected curves. A subdivision replaces a junction
of field $F$ by a chain of copies of $\PP^1_F$, with the
successive attachments at distinct $F$-rational points.

\begin{prop}[A sequence of curves over an imperfect field]\label{g:fields}
Let $E$ be a projective curve with simple crossings over
an infinite field $K$. After subdividing its junctions one
can construct a sequence of finite maps of projective curves
with simple crossings
\[
             E_0\longrightarrow E_1\longrightarrow\cdots
                        \longrightarrow E_m,                   \tag{G9}
\]
where $E_0$ is the subdivision, and $E_m$ has smooth
components over $K$ and separable junction fields.
For each $f:E_j\to E_{j+1}$ and any sufficiently high power
$A$ of an ample line on the target there is a closed immersion
over the target
\[
                    E_j\hookrightarrow
                \mathbb V(A\oplus A)                           \tag{G10}
\]
where $\mathbb V$ denotes the total space. The final curve
embeds in $\PP^3_K$.
\end{prop}

\begin{proof}
In characteristic zero we only need the last embedding.
Let the characteristic be $p>0$.

\labelled{The original components}
For an original component of function field $L$, pass to
the regular projective model of $K L^{p^a}$ for $a$ large.
It is smooth over $K$. Indeed the normalization of the
reduced base change becomes geometrically normal over
some finite purely inseparable extension by
\cite[Tag 0BXT]{More}. Enlarge to $K^{1/p^a}$ containing
that extension. The regular model there stays geometrically
normal, and its function field is $K^{1/p^a}L$. Raising to
$p^a$ identifies the base and field with $K$ and $K L^{p^a}$.
Geometric normality of a curve implies smoothness.
By increasing the exponent further on this smooth model
we can make the images of all marked points separable.
Indeed relative Frobenius on the smooth model has smooth
target and sends a point of field $F$ to a point of field
$KF^{p^b}$ at step $b$, by affine coordinates.

The purely inseparable extension $L/K L^{p^a}$
is finite because $L/K$ is finitely generated. Refine into
degree-$p$ steps by adjoining one element at a time in the
reverse direction, and take regular projective models.
The maps are finite radicial. At a marked point the residue
extension at each step has degree one or $p$ by the degree
formula for DVRs. The final residue is exactly the maximal
separable subfield $F_s$ of $F/K$, since $F$ is purely
inseparable over it. Distinct marks remain distinct. Pad
with identity steps to the same length $m$ on all components.

\labelled{Synchronizing the two residue towers}
At an old junction the two descending sequences from $F$
to $F_s$ may differ. Interpolate between them by a finite
list of descending towers of length $m$, with consecutive
towers differing at just one intermediate level. Each step
is an equality or has degree $p$. To prove this, move all
repetitions to the same end by adjacent exchanges. For
strict towers work upwards from $F_s$. Two distinct
degree-$p$ choices above the same field have compositum of
degree $p^2$ over that field, since they are purely inseparable.
Extend the compositum to a tower up to $F$. By induction on
the length, keeping the first choice fixed, the remaining
tower can be changed to one passing through the compositum.
Exchange the two first choices and use induction again.
For coincident first choices apply induction above that field. Reinsert the repetitions.

Insert one line for each tower in this list, including both
end towers. At level $j$ a line is over its level field $D_j$.
For two consecutive towers use as common mark the compositum
$P_j=D_jD'_j$ in $F$. At either exterior end use the actual
mark on the old component, matching its tower. In every
case $[P_j:D_j]\le p$. Indeed at a differing level the two
fields lie between common neighbours at distance at most
two, each at distance at most one from either neighbour.
Thus each common field is realized by an affine point on
either line. Two prescribed marks on a line can be chosen
distinct by translation over the infinite field. At level
zero this is precisely a subdivision, and at level $m$ all
the inserted lines are over separable fields. Gluing the
components at these disjoint marks gives projective curves
by the gluing argument of \S\ref{bridges14}.

\labelled{Maps on the inserted lines}
The prescribed mark fields decrease by inclusion. A map
$\PP^1_{D_j}\to\PP^1_{D_{j+1}}$ over $K$ is given by the
field inclusion and a polynomial over $D_j$ in the affine
coordinate. Prescribe its values at both old marks to be
the images of the new coordinates. This is interpolation
modulo the two coprime irreducible polynomials of the marks.
When the target mark is rational over $D_{j+1}$, prescribe
the polynomial modulo the square of the corresponding old
polynomial $g$ to be the target constant plus $g$. The
pullback of the target parameter then has order one,
including for an inseparable $g$. By adding a multiple of
the product of both squares we can take the polynomial of
positive degree prime to $p$. It is generically separable
over $D_j$. The resulting morphisms agree on the marks,
so they glue. They are proper with finite fibres and hence
finite. Extra inverse images of the marks are allowed.

\labelled{The relative tangent spaces}
We verify that the geometric fibres have tangent dimension
at most two, and at most one except over finitely many
target points. At a smooth point of a line component away
from the joins this follows from one coordinate and at most
one field generator, with the coordinate differential killed
generically by the polynomial derivative. On an original
component the degree-$p$ map between regular curves is finite
flat. At a point the local fibre has residue degree $p$
and length one, or residue degree one and length $p$ in a
DVR, or the map is the identity. The geometric tangent
dimension is at most one. For a point mapping to a join
from just one component, the local map factors through the
corresponding quotient on the target, giving the same bounds.

At a source join of field $P$ over $P'$ the dimension of
the relative cotangent space is at most
\[
 \dim_P\Omega_{P/P'}+
       \#\{\text{branches with parameter order greater than one}\}.
                                                               \tag{G11}
\]
Indeed the maximal ideal modulo its square has the two
branch parameters as a basis. In detail, for the local map
$A\to B$ at the join, with respective maximal ideals
$\mathfrak a,\mathfrak b$, there is an exact sequence
\[
 \mathfrak b/(\mathfrak b^2+\mathfrak a B)
 \longrightarrow \Omega_{B/A}\otimes_B P
 \longrightarrow \Omega_{P/P'}\longrightarrow0 .
\] Each target branch parameter
of order one kills one of these directions in relative
differentials. Use the cotangent sequence for the residue
field. This computes geometric fibre tangent dimensions
after scalar extension.

For an exterior join the line has order one and the residue
degree is at most $p$. For an interior join the consecutive
towers differ at no more than one level. If the new fields agree,
both target marks are rational over their respective line
fields. Both orders are one and $[P:P']\le p^2$, so the
differential dimension is at most two. If the new fields
differ, the old fields agree and their common value equals
the new compositum. Indeed two different subfields each
of index at most $p$ in a purely inseparable field generate
that field. Hence $P=P'$ and even two higher orders are
allowed. These alternatives prove (G11) is at most two.

\labelled{Two sections}
Take $A$ so positive that $f_*\OO_{E_j}\otimes A$ is
generated. On a finite geometric fibre two elements generate
its algebra if they separate points and span each cotangent
space by their differentials. This follows from the Chinese
remainder theorem and Nakayama, or by filtering by the
nilradical. For a fixed pair of different points, simultaneous
failure of separation imposes two independent scalar
conditions on the two sections. At a point of tangent
dimension one, simultaneous vanishing of the differentials
also has codimension two. At a point of tangent dimension two
the failure has codimension one. The last case occurs over a
finite set. The other conditions have codimension at least
two over a base of dimension one. Equivalently, take the
closed failure locus of the algebra generated by the two
universal sections, tested by the cokernel of the finite
span of monomials using a uniform bound on fibre length.
The fibre estimates show that its projection misses a
nonempty open of the space of sections. Choose a $K$-point.
Fibrewise generation implies generation on the base, proving
(G10).

Finally over an algebraic closure the last curve has smooth
branches and only ordinary double points. In a high embedding
the secant locus has dimension at most three, the smooth
tangent lines sweep out dimension at most two and the
finitely many tangent planes have dimension two. Projection
from a general centre to $\PP^3$ separates geometric points
and tangent vectors. Properness and Nakayama give a closed
immersion. The open of choices has a $K$-point.
\end{proof}

\subsection{Matching surface closures over the closed point}\label{g:match}

We give the details of the compactification argument. All
schemes in this section are projective over $X$. By a model
of a curve over a curve point $a$ we mean its reduced closure
with no additional components over $o$. It is a surface. Over
the puncture $X^\circ=X-\{o\}$ its only base point is $a$.

\begin{lem}[Ambient bound]\label{g:embedbound}
Suppose $Y$ satisfies $\ed\OO_{Y,y}+\delta(y)\le r$ along
the closed fibre. The same is true after blowing up a regular
closed subscheme over $o$, including on any strict transform.
\end{lem}
\begin{proof}
Near $y$ embed $Y$ in a projective space over $X$, and
cut the ambient space by elements of the ideal of $Y$
with independent linear parts forming a basis of the
kernel on cotangent spaces. The resulting ambient scheme
is regular locally and has index $\ed\OO_{Y,y}+\delta(y)$.
Shrink using excellence. The given centre in it is regular,
so its blowup is regular with the same index. The blowup
of $Y$ embeds in this blowup by the surjection of Rees
algebras. The dimension formula in the regular ambient
gives the assertion at each point above $y$.
\end{proof}

\begin{lem}[Matching models]\label{g:matching}
Let a finite collection of reduced surfaces on a piece
have disjoint restrictions over $X^\circ$, each a curve with
simple crossings over a curve point. Using blowups in regular
centres over $o$ one can make these surfaces disjoint, with
regular components meeting only in disjoint regular curves
given by the closures of the original junctions, and with
the fibre product structure along these curves. Two such
models of the same marked curve on different pieces can be
made isomorphic by further such blowups. The operations
can be performed on the containing pieces.
\end{lem}
\begin{proof}
Work on the reduced union. A blowup of a subscheme by a
centre on it is its strict transform in the ambient blowup
when the centre contains no component. This follows from
the Rees algebra surjection and density of the complement.
Thus every construction below lifts to the containing piece.

\labelled{Separating one component}
Choose an integral component $S$ and let $T$ be the union
of the others. By \cite[Theorem 0.1]{CJS} resolve $S$ by
regular centres in its successive singular loci. These
lie over $o$. Use the strict transform of $T$ throughout.
On the regular surface $S$ principalize the ideal of its
intersection with $T$ by point blowups. More precisely,
principalize the current ideal by dominating its blowup
as in \cite[Tag 0C5H]{More}. Resolve and separate the
horizontal curves of its divisor by further point blowups
\cite[Tag 0BIC]{Stacks}. Here horizontal means the closure
of an original junction with $T$. All closed points are over
$o$. The total transform of the initial ideal is now
$\OO_S(-W-V)$ for a disjoint union $W$ of regular horizontal
curves with multiplicity one and an effective vertical
divisor $V$. We may take the components of $V$ regular by
embedded resolution on $S$. The actual ideal of intersection
contains this total transform and is contained in $\II_W$.
Indeed horizontal junctions were reduced, and strict
transforms still agree with them on the puncture.

Blow up each component of $V$ as a centre on the union,
repeating with multiplicity. On $S$ the blowup is the
identity since the centre is Cartier. The following
detail is needed if the current intersection no longer
contains the entire centre. Locally write $u$ for its
equation on $S$ and $J$ for the current ideal of $T$ on
the union. In the chart of a lift of $u$ belonging to the
centre ideal, every element of $J$ vanishing on the centre
can be divided by that lift and still vanishes on the
strict transform of $T$. Every local section of the given
lower bound $\OO(-W-V)$ lifts to such an element, since
the centre lies in $S$ and the section is divisible by $u$.
The new lower bound is therefore the old one divided by
$u$. After all divisions the intersection is exactly $W$.

\labelled{Effect of subsequently modifying the other side}
The scheme union has local rings given by the fibre product
over the scheme intersection. Suppose $S$ and $T$ meet
exactly along a regular curve $W$ as above. A centre in $T$
over $o$ restricts on $S$ at a meeting point to an ideal
$(v,t^a)$, where $v$ defines $W$ and $t$ lifts its local
parameter, with $a\ge1$. If it misses that point there is
nothing to check. Choose a common lift of $t^a$ belonging
to the ideal of the centre and having restriction $t^a$
on $S$. It exists by the fibre product description.
The element $(v,0)$ also belongs to the ideal. Their
restrictions generate the ideal on $S$. The chart of
$(v,0)$ misses the strict transform of $T$. On the other
chart the transform of $S$ has equation
\[
                         v=t^a w .
\]
It is regular along $w=0$. The quotient $w$ vanishes on the
strict transform of $T$, and the strict transform of $W$
persists by closure. Thus the new intersection is exactly
$W$, with its original structure. Possible singularities
on $S$ away from $W$ can be resolved independently.

Apply induction to $T$. The already regular curves $W$
remain isomorphic to themselves, since a nonzero ideal on
a regular curve is invertible. After the induction, on
each regular component of $T$ separate the traces of $W$
from the other horizontal meeting curves by point blowups
at their intersections. At a double curve, a point blowup
induces the ordinary point blowup on each side and leaves
the double curve itself as the only meeting, by the preceding
chart with $a=1$. The intersection multiplicity of the
distinct marked curves on the side in question decreases.
The curves of $W$ belong generically to individual components
and are disjoint, so there are only finitely many such
separations. Resolve any remaining singularities of $S$
away from $W$. This proves the first assertion, including
separation of surfaces with no common horizontal junction.

\labelled{Independent point blowups on a component}
To compare two models, first arrange on each side at every
closed point of a double curve a regular vertical curve
meeting that double curve transversely at that point alone
and missing all other double curves. A simultaneous blowup
of the point on the union supplies the two exceptional lines.
To blow up just one side at the point, use as centre the
vertical curve on the opposite side. Its ideal there is
invertible and restricts to the maximal ideal on the chosen
side. The same chart calculation gives the unchanged common
curve. An exceptional line on the chosen side is again
available, and the curve on the opposite side is unchanged.
Thus further point blowups at the mark can be made independently.
Blowups away from the marks are already independent. If an
auxiliary vertical curve is transformed by a blowup away
from its mark it is still a regular curve transverse there.

On each pair of corresponding regular components resolve
the rational identification by point blowups and factor the
proper birational morphism on the other side by point
blowups \cite[Tags 0C5H and 0C5Q]{More}. The centres lie
over $o$ and the common model identifies the strict transforms
of all marked curves by closure. The preceding construction
performs these sequences independently on the components.
The identifications glue by the fibre products. This proves
the lemma.
\end{proof}

\labelled{Gluing with ample lines}
After matching, if two ample lines restrict on the common
surface $S$ to $A_0,A_1$, insert the projective bundle
$\PP_S(A_0\oplus A_1)$ with its quotient sections and
tautological ample line. Use this even when a direct
identification might be possible. The projective gluing of
\S\ref{bridges14} now applies with disjoint attachments.
At a join the added bundle section is Cartier, so a local
ring of the original piece needs at most one extra generator
of its maximal ideal. In fact projection of the fibre product
onto the original ring has kernel generated by the normal
coordinate on the bundle. A matched surface has local embedding
dimension at most $3-s$ at index $s$ by its description above.
Consequently the interior of the added bundle has embedding
dimension at most $4-s$.

\subsection{Joining a fibre curve to a point}\label{g:cylinder}

Let $a$ be a curve point of $X$, $K=\kappa(a)$, and let $E_0$
be a subdivided curve as in Proposition~\ref{g:fields}. Suppose
that on a projective threefold $B'$ the reduced fibre at $a$
is $E_0$. We describe the target to be attached to $B'$.
All projective lines with coordinates in this section use
the convention of lines in a vector bundle.

\begin{prop}[Attaching the surfaces]\label{g:attach}
Assume that every component of $B'$ dominates a positive-dimensional image and $\ed\OO_{B',y}+s\le4$ over $o$.
One may do the following simultaneously at finitely many
such curve points. After modifications over $o$ and
projective gluing there is a target $B$ satisfying (G8).
On the puncture it contains $B'|_{X^\circ}$. Over each
chosen $a$ the inclusion of $E_0$ can be joined to a
constant $K$-point by a finite sequence of maps from
projective line bundles over $E_0$. More precisely, the
two coordinate sections of each bundle give the consecutive
maps $E_0\to B_a$ in the sequence.
\end{prop}
\begin{proof}
For a step $f:E_j\to E_{j+1}$ first choose a projective
surface model $S$ of $E_{j+1}$ over the closure of $a$,
for example by projective closure. Apply Lemma~\ref{g:matching}
to make its components regular with just the indicated double
curves. Now choose $A$ in (G10) to be the restriction of a
high ample power on $S$. Write $b_1,b_2$ for the two sections
of $f^*A$ giving (G10). In the projective bundle over $E_{j+1}$
of lines in $\OO\oplus A\oplus A\oplus\OO$ take the
reduced image of
\[
       E_j\times\PP^1\longrightarrow
           \PP_{\rm lines}(\OO\oplus A\oplus A\oplus\OO),
  \qquad (z,[u:v])\longmapsto
      [\,u:u b_1(z):u b_2(z):v\,]_{f(z)}.                    \tag{G12}
\]
The end $v=0$ is an embedded copy of $E_j$ by (G10).
The end $u=0$ is the section $E_{j+1}$, and the map at
that end is $f$. These are disjoint closed subschemes.
Take the reduced closure of the image in the projective
bundle over $S$. Its components have dimension three and
dominate the curve. Its ambient embedding dimension plus
index is at most six, since on $S$ it is at most three and
the relative dimension of the bundle is three. The same
inequality holds on the closure.

For the final curve take its projective cone in $\PP^4_K$
using Proposition~\ref{g:fields}. The tautological subline
$U\subset\OO_{E_m}^{4}$ gives the map from the bundle
of lines in $U\oplus\OO$ onto the cone, with the embedded
curve and the vertex as its ends. Take the closure in
$\PP^4$ over the normalization of the base curve. The latter
is a finite regular semilocal curve by excellence, so this
piece has embedding dimension plus index at most five.
All of these constructions allow disjoint components of the
curve. The common vertex is $K$-rational.

Match all the successive end surfaces, including the input on
$B'$, by Lemma~\ref{g:matching}. On each piece the collection
of its end surfaces is disjoint away from $o$, as required.
Use Lemma~\ref{g:embedbound} at every step, then glue with
the intervening projective bundles just described. All
changes to the existing pieces are over $o$. On the
puncture the intervening bundles contribute one more
projective line bundle with its two prescribed ends.
Pull the successive bundles back to $E_0$ along the earlier
maps in (G9). This produces the asserted sequence of maps.

There is no three-dimensional component over $o$, so $b(B)\le2$.
Away from attachments we have $\ed+s\le6$. At an attachment
we have $\ed+s\le7$ and $s\le1$, since the attachment
surface dominates a curve. For $s=0,1,2$ these estimates
give respectively $\ed\le7,6,4$, sufficient for (G8).
\end{proof}

\subsection{Realizing the prescribed line bundles on the source}\label{g:ratio}

For the application of Proposition~\ref{g:attach} it matters
that the last ruling and the intermediate bundles used for
projective gluing need not be trivial. We give the source
construction explicitly. We work on a regular open model
over the indicated open of $X$, with a strict normal crossings
boundary. The operations are projective over that open.

\begin{lem}[Prescribed ratio]\label{g:twistedinsert}
Let $A,J$ be disjoint lists of odd boundary components, also
denoting their reduced sums. Put $M=A\cap J$. After generic
extension one can separate $A$ and $J$ as in
Lemma~\ref{k:insert}, prescribing a map of the intervening
odd union to the bundle of lines in $\OO_M\oplus D$ for
any line $D$ on $M$, with the two coordinate ends on the
respective sides. An additional intervening union mapping
just to $M$ is allowed. Any finite sequence of such
prescriptions can be made in order.
\end{lem}
\begin{proof}
First suppose $D$ extends to a line $D_A$ on $A$. Choose
a high ample twist $L$ on the open model. On $A$ take a
general section of
\[
              \OO(A)|_A\otimes L|_A\otimes D_A^{-1},
\]
and on $J$ take a general section of $\OO(J)|_J\otimes L|_J$.
Their zero schemes are Cartier on the two unions, and cut
all boundary strata transversely, also in combination.
Indeed generation holds by extending coherent sheaves to
a projective closure. On each stratum one coefficient of a
generating section is eliminated for each imposed equation
before generic localization. This gives regular intersections
of the expected codimensions even over imperfect fields.

Locally at a point of $A$, trivialize the line and lift the
section to a function on the ambient scheme. Where it
vanishes its class is independent of the boundary parameters
by transversality. Blow up its intersections with the
successive $A$-components as in Lemma~\ref{k:insert}.
These centres are intrinsic. One takes the strict transforms
of the zero schemes on the individual components. Locally
they are the meetings with the strict transform of the
lifted equation, by the coordinate charts for blowing up a
pair of parameters. Repeat on $J$. The centres are generically
on only one odd component, so all these new divisors have
even order by the relative canonical formula.

Write $h$ for the composite. On the transformed $A'$ the
pullback of its chosen section has divisor the restriction
of the sum of the exceptional factors of $h^*A-A'$.
Locally the lifted equation acquires exactly the same
exceptional factors as $A$, and its strict transform
misses $A'$. Later centres for $J$ contribute to neither
divisor generically. This proves the identity on $A'$
independently of the local lifts. The corresponding identity
holds on $J'$. In particular on $M'=A'\cap J'$ one has
\[
         \OO(A'-J')|_{M'}\simeq h^*D|_{M'} .
\]
Here $h$ on $M'$ means its induced map to $M$.

Blow up all successive pairwise meetings of the two lists.
For this composite $g$, the two total transforms are
$A''+Q$ and $J''+Q$ with $Q$ the new reduced exceptional
sum. Each such centre is generically on precisely two odd
components, so every new order is odd. The two residual
sections have no simultaneous zero because the strict lists
are disjoint. On $Q$ they give, in the order $J'',A''$,
a map to the lines of $\OO\oplus D$ over $M$. Indeed the
ratio of their lines is the pullback of the displayed
ratio on $M'$. Only its restriction there was needed.
The $A$-side has second coordinate zero and the $J$-side
first coordinate zero.

For arbitrary $D$ first blow up just the successive pairwise
meetings of the two original lists, without adjusting either
line. The new odd union $Q_0$ maps to $M$ by projection.
Map it to the initial end by this projection. Use $Q_0$ as
the next $A$ and pull $D$ to it. This is the extension just
required. In particular if $J$ lies over a given closed
subset of the open base, every operation can be confined
there. The preliminary centres are over $M$, and both
$Q_0$ and the remaining $J$ now lie over that subset. At the next step
the meeting still maps to the original $M$. Strict transforms
retain their maps by composition, and nonadjacent pieces
remain disjoint by the coordinate blowup description.
This proves the assertion for a finite sequence, including
bundles given as sums of two lines by tensoring with the
inverse of the first.
\end{proof}

\subsection{The threefold target and its finite set of curves}\label{g:bprime}

Let $D\subset X$ be reduced of dimension at most three and
contain $o$. Write $D_3$ for its three-dimensional part. Choose
a reduced $L\subset D$ of dimension at most two containing
the singular locus of $D_3$, the other components and $o$.
We describe the target before modifying the six-dimensional
source. Omit empty pieces at any step.

\begin{prop}\label{g:firsttarget}
One can choose a finite union $Z\subset L$ of curves and the
closed point, a projective $B'$ with $\dim B'\le3$ and
$\ed\OO_{B',y}+\delta(y)\le4$, and an ambient modification
of $X$ supported over $L$ with the following properties.
\begin{enumerate}
\item Over $U=X-Z$ the strict transform of $D_3$ is a
piece of $B'$. The other pieces provide projective lines
along the branches above the surfaces of $L$, joining those
branches to a common section over each such surface in $U$.
\item At each curve point $a$ of $Z$ the nonempty reduced
fibre of $B'$ is a curve with simple crossings. We can
arrange the subdivisions of Proposition~\ref{g:fields}.
\item Every component dominates a positive-dimensional
subset of $X$.
\end{enumerate}
\end{prop}
\begin{proof}
Resolve $D_3$ by supported blowups over $L$, using
three-dimensional resolution \cite{CP} in the form of
\S\ref{formal14}. Denote the regular threefold by $T_3$.
The prime surfaces above the generic points of the surfaces
of $L$ are its incoming marks. More precisely take the
reduced closures of all points in those fibres. The fibres
are zero-dimensional by the dimension formula and dominance
on each component. Resolve the reduced union of these marks
by \cite[Theorem 0.1]{CJS}. Lift the regular centres to
$T_3$. This makes the marks regular and disjoint, keeping
the ambient threefold regular. All the changes to $T_3$
lift to ambient modifications of $X$ by the inverse image
of centre ideals as in Section~\ref{g:witt}.

\labelled{Ruled pieces over surfaces}
Over each integral surface $P$ of $L$ take a projective
regular surface model of its normalization. The extension
of function fields from $P$ to each incoming mark is finite.
Factor it into simple extensions, padding to a common positive
length. Use regular projective models of the normalizations
of $P$ in the intermediate fields. These normalizations are
finite by excellence. As in Section~\ref{g:witt}, use a
projective line over each lower model with the finite
incoming point defined generically by a field generator and
with the outgoing infinity section. The last line over the
model of $P$ is common to all its branches, with distinct
incoming points. Use it also for a surface with no incoming
mark. The closures of the indicated points and sections are
surfaces. On each regular threefold so obtained resolve
their reduced union by the same surface theorem. The marked
surfaces are now disjoint and regular on each piece.

Choose $Z$ to include the lower-dimensional components of
$L$, the intersections and singular loci of its surfaces,
and the closures of the failures of the preceding generic
descriptions. In particular over $U$ the lowest model of
each $P$ is $P$ itself, every paired mark is identified
through the common finite normalization, the ruled pieces
are the indicated projective lines over their bases, and
the translations by the chosen generators are defined.
Also require that the reduced inverse image of $L$ on
$T_3$ there consists of just the incoming marks. All these
conditions hold on dense opens of the surfaces, by finite
presentation, properness and agreement at the generic points.
The omitted sets therefore have dimension at most one.

\labelled{Work above one curve point}
For a curve point $a$ of $Z$ localize the pieces at $a$.
The nonempty ones are regular surfaces. Each mark present
there is a regular curve finite over its image, since its
generic image is a surface and its fibre at $a$ is finite.
On paired marks the resulting identification is the common
finite normalization over this local base. On each surface
make the closed fibre divisorial by principalizing its ideal,
then resolve its reduced support together with the marks
by point blowups \cite[Tags 0C5H and 0BIC]{More,Stacks}.
The centres are over $a$, since the marks were regular
and disjoint elsewhere. Each mark meets the reduced fibre
transversely at points of just one fibre component by strict
normal crossings. The trace on the mark is its reduced
closed fibre. These traces agree on paired marks.
Perform this at all the indicated curve points.
A local point centre spreads by closure to a curve over
$X$ with generic image $a$. Before blowing it up make that
curve regular by point blowups over $o$, which have no
effect at $a$. Thus all global threefold pieces stay regular.
The global marks need only remain regular off $o$ at this
stage.

\labelled{Identifications and the reduced fibre}
Make paired surface models identical by regular-centre
blowups over $o$. For these integral surfaces one simply
resolves them and uses the common model by point blowups
as in Lemma~\ref{g:matching}. Their identification outside
$o$ follows from the one over $U$ and the local identifications
at the finitely many remaining points, by spreading the
maps and their inverses. Glue using one intervening bundle
per pair as above. Each piece is regular with disjoint
Cartier attaching surfaces, so the resulting scheme $B'$
has embedding dimension plus index at most four.

At $a$ the intervening bundles give lines over the trace
fields. The reduced fibre of the union has simple crossings.
To check this at an attachment, the two regular local
surface rings map onto the same DVR of the mark. Equations
of the reduced fibres there restrict to uniformizers.
After unit rescaling these restrictions coincide. Modulo
the pair of equations the fibre product is the fibre
product of the two curve rings over the residue field.
Indeed lifts with equal residues can be adjusted by the
two equations to have equal restrictions, and the kernel
calculation uses that the common parameter is a
nonzerodivisor. This quotient is reduced with exactly the
required support. This argument concerns the reduced fibre,
so no flatness assertion for the scheme fibre is required.

\labelled{Making the subdivisions}
Plan the inserted lines of (G9) for these fibre curves.
At a crossing inside one localized surface, blowing up the
point inserts a line over its residue field between the
two branches. At a crossing on an attachment blow up the
point on just one localized surface. Its mark stays the
same curve, and its trace now lies on the exceptional line,
away from the old strict fibre. Gluing again inserts one
line with the same residue field. Iterate to obtain the
required lengths. These operations can be made before final
gluing, as follows. An intervening bundle has just one line
over each trace point, with no internal crossings. At its
ends always make the blowups on the adjacent original
piece. The new auxiliary lines have internal crossings
on that piece where further subdivisions can be made.
Spread the centres as before, rematch the paired surfaces
over $o$ and use the intervening bundles for the new
restrictions of ample lines. This changes no counts at
$a$. Two marked rational points on any inserted line can
be sent to the chosen pair by an automorphism. The same
number of bundles is used over $U$, where their ratios
can be arbitrary. This finishes the construction.
\end{proof}

\subsection{Putting the maps together}\label{g:end}

\begin{prop}[A target for the index-six models]\label{g:finaltarget}
Assume $L_5$ and $O_6$. Let $W$ be integral projective of
dimension and image dimension six over $X$, regular over
$X-D$, with a unimodular symmetric line there with dualizing
values. After generic extension there are regular projective
models of index six with rational lines giving the same
pushed top coefficients on $X-D$. Their odd divisors lie
over $D$ and the reduced union of those not over $o$ maps
to a target satisfying (G8).
\end{prop}
\begin{proof}
Construct $B',Z$ and the ambient modification of
Proposition~\ref{g:firsttarget}. Apply Proposition~\ref{g:attach}
at each nonempty fibre above a curve point of $Z$. If
the fibre is empty use a separate copy of the normalization
of that base curve with its generic point as the constant
value. This still gives (G8). If $D$ has only the closed
point, use the empty target. The changes to $B'$ in
Proposition~\ref{g:attach} affect only the fibre over $o$.
In particular the entire $B'$ over $X^\circ$ still maps
to the final target $B$.

\labelled{The first improvement}
Take the graph closure of $W$ over the ambient modification.
The proof of Proposition~\ref{g:puncture} applies to index six
with $D$ of dimension at most three. The possible maximal
indices $t$ of bad image components off $o$ are now $3,2,1$.
The localized dimension is $6-t\le5$, so the proof of
Proposition~\ref{g:local} uses exactly $L_5$. The same two
uses of strict resolution, separation of equal labels,
finite descent and termination apply. Thus the model is
regular with strict normal crossings boundary on $X^\circ$.
Use the dualizing functional of Lemma~\ref{g:transfer} on
$X-D$. This respects the required coefficients. All the
target data above are simply pulled along generic
extensions. A polynomial localization preserves the given regular
strata. For the embedding bound, in a smooth polynomial fibre
of local height $l$ the embedding dimension increases by at
most $l$ and the index decreases by $l$. Thus (G8) persists.
The finite covers are made only on the source.

\labelled{The map outside $Z$}
Over $U=X-Z$ group the odd components into $A$ with
generic image outside $L$ and $J$ with image inside $L$.
The first group maps to $T_3$ by the common ambient map
and reducedness. The second maps to the disjoint union
of the open surfaces of $L$ and hence to the final
sections. The reduced intersection $M=A\cap J$ maps to
the disjoint incoming marks on $T_3$. The composites to
the corresponding base surface agree. These statements
also cover components whose image is a proper subvariety
of one of the indicated surfaces.

Insert lines successively following each tower, starting
at $A$. On a ruled piece use $t\mapsto t+\lambda$ with
the chosen field generator pulled back from its incoming
mark. The zero section goes to the given point and infinity
to the outgoing section. On the intervening bundles use
Lemma~\ref{g:twistedinsert} with the ratio of their two
lines pulled to $M$. The data can be given separately on
the disjoint inverse images of the marks in $M$.
Any extra insertion required by that lemma is mapped to
the common endpoint. The sections match as morphisms at
every step. A strict normal crossings union is locally
a union of coordinate hyperplanes, so functions agreeing
on pairwise intersections glue. Thus on $U$ we obtain a
single morphism from the reduced odd union to $B'$.

\labelled{The second improvement}
Extend the blowups by closure. On the reduced closure of
the odd union just mapped, dominate the graph of this
one morphism by a blowup supported over $Z$
\cite[Tag 081T]{Stacks}. Lift the centre to the whole
model by inverse image. The strict transform of that
closure maps to $B'$ everywhere. The model still has
strict normal crossings off $Z$ for the inverse boundary
of $D$, since all insertions preserved this condition.

Apply the same local improvement again, now only to bad
images inside $Z$. The only nonclosed level is $t=1$.
The covers are polynomial localizations over the earlier
open in the sense of Lemma~\ref{g:linear}, and the centres
miss it. Use Lemma~\ref{g:transfer} on $U$ with the existing
rational pairing. Thus every odd prime meeting $U$ lies
generically in the pullback of the strict transform that
maps to $B'$. Its reduced closure lies there as well.
On $X^\circ$ call their reduced union $A'$. The remaining
odd primes $J'$ are over the curve points of $Z$, where
there is no assertion of a pre-existing map. This second
step accounts in particular for new odd divisors caused
by extending the translations over the curves.

\labelled{Joining to the constant values}
On $X^\circ$ the components over different curve points
are disjoint. For each $a$, the reduced meeting
$M_a=A'\cap J'_a$ maps to the reduced fibre $E_0$ of
$B'$ at $a$. Indeed its map to the base is supported at
$a$, and the meeting is reduced by strict normal crossings.
Use the sequence of Proposition~\ref{g:attach} pulled to
$M_a$. Start with the preliminary separation of
Lemma~\ref{g:twistedinsert} even when a ratio already
extends. Realize the sequence by that lemma. Formula
(G12) prescribes the maps on the inserted unions, followed
by the last ruling to the cone vertex. Map $J'_a$ to that
vertex through $a$. When the meeting is empty simply use
the constant map. The prescribed end sections give
agreement on every meeting. We have obtained one map of
the whole reduced odd union on $X^\circ$ into $B$.
All these new operations were over the curve points.

\labelled{The last closed fibre}
Now repeat the graph argument of Section~\ref{g:witt} for
this whole union over $X^\circ$. Its strict transform
maps to $B$ after the lifted blowup over $o$. The model
is regular off the closed fibre. Use the proof of
Proposition~\ref{g:descend} with $O_6$, on each integral
component if needed, and the functional of
Lemma~\ref{g:transfer} on $X^\circ$. Every remaining odd
prime not over $o$ maps into the indicated strict transform
by parity, closedness and reducedness. Every other new
prime is over $o$. The top coefficients over $X-D$ have
the original push at every finite step. This proves the
proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{g:elevenTh} under the stated inputs]
In dimension eleven let $z\in H_6(X)$. By preparation
Proposition~\ref{k:regint} the class over the complement
of a closed $D$ of dimension at most three is a push of
a perfect degree-two edge from a regular scheme of index
eight, after generic extension. Include $o$ in $D$.
Use Pfaffian replacement there, discard generically
contracted components and take the projective closures
of the remaining index-six schemes. The hypotheses of
Proposition~\ref{g:finaltarget} hold. The pushed rational
lines give cycles on $X$ because their residues have
index five and image of dimension at most three. Their
sum represents $z$ by localization, since $D$ has no
point of index six.

By Lemma~\ref{g:rank} and localization, after the generic
extensions,
\[
 z\in \im\big(H_6(V(x))\longrightarrow H_6(X)\big),
 \qquad H_6(V(x))=\HH^4(R/(x))=0 .
\]
The vanishing is Theorem~\ref{g:main} on the parameter
quotient. Descend using \S\ref{p:conv}. Thus column five
vanishes in dimension eleven. Corollary~\ref{g:tail} handles
all higher columns. The same degeneration, shifted Witt
vanishing and generic injectivity used in dimension ten
give augmented exactness.

For $d>11$ the same proof for $i=6$ still uses
$L_5,O_6$ and (G7). The changes to the number of cuts were
already included in Lemma~\ref{g:rank}. Now $H_6(V(x))$
vanishes by induction in dimension, since $(d-1)-6\ge5$.
The smaller indices are covered by Corollary~\ref{g:tail}.
\end{proof}

\labelled{The exceptional kernel}
In particular $\Theta_{\pi,D}(K_{\pi,D})=0$ for $c\ge5$ and
$0\le d-c\le6$ under the stated hypotheses, because the
target vanishes. We have used the freedom to change the auxiliary
model. No vanishing of $K_{\pi,D}$ itself is asserted.
\par\Needspace{12\baselineskip}
\section{Simultaneous moving over a semilocal base}\label{semiExtra}

For the next argument, moving away from each of several points
separately would not suffice. A correction at the last point might
have support through a point treated earlier. We prove the part of
semilocal exactness needed to make a single correction.

\begin{prop}\label{semiTail}
Let $A$ be an excellent regular semilocal ring, equidimensional
at its maximal ideals of height $n$, with $2$ invertible. Suppose
that its components have characteristic zero, and that the positive
residue characteristics, if any, are all the same prime $p$.
Suppose $A$ has the presentation of Lemma~\ref{seminj14} over
a regular local ring. Write $S=\Spec A$ and use the intrinsic lines.
Then
\[
      H_j(S)\otimes\La=0 \qquad (0\le j\le 6,\ n-j\ge5).
      \tag{S1}
\]
For $j\le3$ no additional resolution is needed. For $j=4,5,6$ use,
respectively, $O_4$, the pair $L_4,O_5$, and the pair $L_5,O_6$.
Only the hypotheses up to the index being used are required.
\end{prop}

\begin{proof}
Work componentwise. In the previous geometric arguments replace
the closed point by the finite set $T$ of closed points, and $b(P)$
by the maximum of the fibre dimensions over $T$. The index at $y$
over $a$ is $n-\htp(a)+\trdeg_{\kappa(a)}\kappa(y)$.
Catenarity, the dimension formula and the equal maximal heights
give this index at every specialization. We give the details of the
changes involved in this replacement.

\labelled{Parameters and retraction}
Localize $A[\mathbf t]$ at the complement of the union of the
ideals $\mathfrak n[\mathbf t]$ for $\mathfrak n\in T$.
The maximal ideals are exactly the extended ideals, with residue
fields $\kappa(\mathfrak n)(\mathbf t)$. An extended prime remains
prime of the same height and its localization is the usual
generic extension of the corresponding local ring. The dimension
estimates on the closed fibre apply to every member of $T$.
Every nonempty closed subset of a proper $S$-scheme meets one of
these fibres. All the coefficient eliminations before localization
and the height counts in (K11) are unchanged. One can iterate the
one-variable extension, since an element inverted in the last
localization has nonzero reduction at every maximal ideal.

To descend one variable, spread out a primitive over the complement
of a polynomial with nonzero reduction at all these ideals.
Choose one sufficiently large odd degree. At every finite residue
field choose a monic irreducible of that degree prime to the
excluded polynomial. At each infinite field use the product of
that many distinct allowed linear factors. Lift simultaneously
by Chinese remainders. The resultant and discriminant are units.
The monic algebra is finite \'etale, possibly disconnected.
The coefficient functional and the calculation of \S\ref{p:conv}
give the retraction over $S$, also on any fixed projective target.
We can therefore start with infinite residue fields. The presentation
in Lemma~\ref{seminj14} persists on adjoining these variables and
on cutting by a simultaneous parameter. Indeed the new rings are
semilocalizations at the corresponding finite lists of primes,
and independence lifts by the cotangent sequence. Equations given
only after localization can be cleared of denominators.

\labelled{The initial indices}
For $H_0$ choose at a given maximal ideal a system of parameters
and use the first $n-1$ of them, making the equations units at
all other maximal ideals by Chinese remainders modulo the squares.
Their quotient is a regular local curve. The DVR residue kills
the given entry. For $1\le j\le3$ we use the more
general Lemma~\ref{smallSemi} below. Its proof uses only the
preceding retraction, the parameter choice by prime avoidance
and the index-zero argument of this proof.

\labelled{Indices four through six}
Proceed by increasing $j$, and for fixed $j$ by increasing $n$
starting at $j+5$. Use Lemma~\ref{k:prepared} and
Proposition~\ref{k:regint}. All the positive-dimensional
point fields are infinite. The surfaces treated locally have
the same dimension two, and the schemes in the argument are
excellent. Include $T$ in the deletion, of index at most $j-3$.
Apply Pfaffian replacement over the retained open.

For $j=4$ normalize the
curve image by the conductor blowup of \S\ref{g:nine}. The conductor
can be cleared simultaneously on the finite semilocal curve and
is the unit ideal off $T$. The puncture has dimension at most
three on the fourfold models by properness. Apply the same
three-dimensional resolution there. For $j=5,6$ use respectively
Propositions~\ref{g:target} and~\ref{g:finaltarget} with $T$ in
place of $o$. Here are the details concerning locality in those proofs.
\begin{enumerate}
\item On the puncture the choices at a generic bad image point $q$
use $A_q$ and its generic extension. The root equations (G2)
can be taken with coefficients in $A$ since the chosen $p$-basis
lies in $A/q$. Off $V(q)$ the same polynomial elimination applies.
Spreading by closure preserves all previous good opens outside
$V(q)$. The drop in dimension or in the number of components
is unchanged.
\item The target constructions are projective over the semilocal
base. A curve finite over a closed curve of $S$ is semilocal
and its invertible modules are free. All surface modifications
needed solely above closed points can be made successively
over those points, since their centres are disjoint across
different fibres. The matching of ample restrictions on surfaces
uses intervening projective bundles as before. The graph
domination is applied with the complement of all the closed
fibres as its open. These operations preserve the stated
bounds on each closed fibre separately.
\item At the last step take one $\mathfrak n\in T$ at a time.
Over $A_{\mathfrak n}$ the puncture is regular on the current model.
Use the variables and lifts of (G1)--(G4) for $q=\mathfrak n$,
now with ordinary resolution $O_j$ as in
Proposition~\ref{g:descend}, without a boundary. This avoids
choosing incompatible coefficient rings at different closed points.
In residue characteristic zero use ordinary completion. Descend
the centre on a finite thickening and extend it with support over
$\mathfrak n$. Earlier regular fibres stay regular since over the
other closed points the whole extension with its variables is a
polynomial localization locally. Transfer by (GC) on the puncture
preserves the pushed coefficients and only pulls back old odd
divisors there. Previously constructed targets need only the
generic extensions. The process stops after the finite list $T$.
\end{enumerate}

For $j=4,5,6$
the respective centre calculations are Lemma~\ref{k:semiloc},
Lemma~\ref{sevenExtra} and Corollary~\ref{k:nine}. In the last
two calculations the closed-point argument uses a regular curve
cut through the specified point avoiding the other closed fibres,
and the curve assertion is Lemma~\ref{curveProjective}. The lagrangian calculation bounds the dimension of
each closed fibre separately. Hence these calculations work over
$S$. The parameter $x$ can be chosen in every maximal ideal
and outside its square, avoiding any specified finite list of
nonmaximal primes. Indeed first specify the linear terms by
Chinese remainders, then perturb by the product of the squared
maximal ideals using prime avoidance, discarding redundant smaller
primes. Include the height-one primes over $p$ if there are any,
so every component of $A/x$ still has characteristic zero.
One can also arrange the required parameter choices after generic
extension by using general combinations of generators of the
Jacobson radical. We obtain, up to generic extensions,
\[
      z\in\im\big(H_j(V(x))\longrightarrow H_j(S)\big).
\]

If $n-j>5$, induction on $n$ applies to the regular semilocal
parameter quotient. If $n-j=5$ its required column is four.
There is no incoming higher differential, and the first possible
target is in column nine, of support index $j-5\le1$.
This group vanishes by the small indices already proved, with a
negative index read as zero. Later targets are out of range.
Thus column four belongs to the generic kernel in total degree
zero, zero at two by Lemma~\ref{seminj14}. Semilocal line twists
are free. Descent proves (S1).
\end{proof}

\par\Needspace{10\baselineskip}
\section{Avoiding exceptional formal fibres}\label{finiteBad}

We isolate the use of excellence in the proof of the last three
rows. In particular there is no need for a bound on the coheight
of a finite set of exceptional primes. The order of operations
matters. We choose one projective intersection before making
any transcendental extension of the base.

\subsection{The unrestricted initial indices}

\begin{lem}\label{smallSemi}
Let $A$ satisfy the hypotheses on the semilocal base in
Proposition~\ref{semiTail}, omitting excellence. For $0\le j\le3$
and $n-j\ge5$ we have $H_j(\Spec A)\otimes\La=0$.
\end{lem}
\begin{proof}
We use only the simultaneous generic extension, retraction
and elementary parameter choices of \S\ref{semiExtra}, independently
of (S1). Make all residue fields infinite.
Index zero is its parameter argument, and index one follows
from Lemma~\ref{curveProjective}. We give the semilocal details
for indices two and three, where it is important to test formal
regularity on the right schemes. Denote the closed points of
the base by $T$ and remove all of them when taking the puncture.

\labelled{The common choices}
Work on one domain component. The coefficient selection of
\S\S\ref{select}--\ref{bert} works simultaneously in the
localizations at the members of $T$. In (8.4) use a generating
list of the Jacobson radical. It generates the maximal ideal
in each localization. Apply the graph tests and (8.5) separately
at the finitely many completions and choose the coefficients
by the Chinese remainder theorem modulo the squares of the
maximal ideals. The Cohen representatives can be different
at different points. All indices agree on a localization
at a maximal ideal, since maximal heights are equal.
Every point is seen in at least one of these localizations.
For a nonclosed field test common to several localizations,
each of the prescribed open conditions on residue vectors
suffices for every lift, by case~3 of \S\ref{select}.
Consequently they impose no incompatible choices.

In \S\ref{s:formal} use the product of these completions for
(8.1). The list of contractions of singular components remains
finite. The denominator and lattice choices at height one are
made on finite semilocal schemes. They use only prime avoidance
and the common coefficient choices just described. In the
construction of Lemma~\ref{genambient}, avoidance of extraneous
points on the closed fibre is imposed separately at all members
of $T$. A nonempty proper scheme over the base has a point
over some member of $T$. Thus the finiteness and regularity
tests of that lemma and of Lemma~\ref{branch} still apply.
The two replacements (9.1)--(9.3) then give
Proposition~\ref{prep3prop14} with all completions tested.

\labelled{Surfaces and threefolds}
For $j=2$, use the proof of \S\ref{lastbounds}. The normal
surfaces have normal completions at the closed points, and
the marks have finite normalization. Resolution and separation
over one closed fibre preserve the others. The matching of
ample lines uses that a finite curve over the semilocal base
is semilocal. Lemma~\ref{mover14} uses the maximum of the
closed fibre dimensions, cutting through all components attaining
that maximum at once. The semilocal ring at their generic
points has the presentation in Lemma~\ref{seminj14} by taking
a common affine chart. The table and the rank estimate of
Lemma~\ref{mover14} are unchanged for $n\ge j+5$.
Choose a simultaneous parameter $x$ avoiding the height-one
primes over $p$, as in Proposition~\ref{semiTail}.

For $j=3$, the same argument of \S\ref{nagata14} gives a finite
list of points of index one using the product of completions.
For the surface localizations at these points choose any
closed specialization and use the faithfully flat comparison
of completions in Proposition~\ref{projective}. The ensuing
fillings take place over disjoint points of the puncture.
Apply Lemma~\ref{five} and Proposition~\ref{finite} twice.
In the cut through the index-three scheme use $N+n-5$
equations. This is greater than $N$, and the rank bound
is still $6-s-e$. All choices are by the simultaneous graph
tests above. After the second step the completed threefolds
are regular away from the closed fibres. The supported
resolution in \S\ref{formal14} descends separately at each
member of $T$, since the thickenings there are disjoint.
This gives the regular models used in Lemma~\ref{final}.
The projective cuts of Lemma~\ref{mover14} again apply,
since their largest index is seven and $n\ge8$.

In both cases the class now comes from $H_j(V(x))$ at two
after generic extensions. Induct on $n$ at fixed $j$.
When $n=j+5$, the quotient has dimension $j+4\le7$ and
column four vanishes at two by (1). For larger $n$ the
quotient satisfies the inductive hypotheses. Its maximal
heights are all $n-1$ and the presentation persists by
independence of the extra equation. Retract the generic
extensions.
\end{proof}

\subsection{A finite sequence of semilocalizations}

For a regular semilocal $A$ with all maximal heights $n$ call
$q$ exceptional if for some maximal ideal $\mathfrak n$
containing it the formal fibre at $q$ of
$A_{\mathfrak n}\to\widehat{A_{\mathfrak n}}$ is not
geometrically regular. A maximal ideal is never exceptional.
The coheight is $n-\htp q$.

\begin{lem}\label{goodQuot}
The following tests apply to such a ring.
\begin{enumerate}[nosep]
\item In a semilocalization at primes of the same height,
every exceptional prime contracts to an exceptional prime.
\item A quotient $A/I$ whose spectrum misses the exceptional
primes is excellent.
\item For a local essentially smooth map $B\to B'$ of regular
local rings with $\m_BB'=\m_{B'}$, exceptional primes upstairs
contract to exceptional primes downstairs. Above each prime of
coheight one there are just finitely many nonclosed points,
all of coheight one.
\end{enumerate}
\end{lem}
\begin{proof}
For (1), take $q\subsetneq v\subseteq\mathfrak n$, write
$D=\widehat{A_{\mathfrak n}}$, and choose $w$ over $v$ in $D$.
If the fibre at $q$ is geometrically regular, the same holds
for $A_v\to\widehat{D_w}$ at $q$, by localization and excellence
of $D$. The map $\widehat{A_v}\to\widehat{D_w}$ is faithfully
flat by \cite[Tag 0C4G]{Tags}. Descend regularity after each
finite extension of $\kappa(q)$. The closed formal fibre of
$A_v$ is its residue field.

In (2) the completion maps at the maximal ideals of the quotient
are regular by base change, and universal catenarity follows
from regularity of $A$. The product of these completions is
faithfully flat and regular. For any finite type algebra the
inverse image of the regular locus equals the regular locus
after this base change, by regular ascent and flat descent.
Openness descends from the excellent completions by faithfully
flat quasi-compact descent. This gives J-2 as well as the
G-ring condition \cite{FormalExtra}.

For (3), factor completion through
$(B'\otimes_B\widehat B)_{\m_{B'}}$, localizing at the extended
ideal. It is maximal, and reduction modulo all its powers agrees
with that for $B'$. This intermediate local ring is excellent.
The first map is a localized base change and the second regular.
The flat dimension formula gives $\dim B'/qB'=1$ for $q$
of coheight one, proving the last assertion.
\end{proof}

For $r\ge0$ use the following condition $(F_r)$ on $A$.
Start at $A_0=A$. At each of $r$ steps choose a finite set of
primes of coheight one in the current semilocal ring such that
each of its exceptional primes is contained in a chosen prime.
Semilocalize at the chosen set to obtain the next ring.
One may stop early if there are no exceptional primes.
There is no condition on the ring after the last step.
In particular $(F_0)$ is automatic. A finite
exceptional set suffices for any number of steps used here,
by saturated chains and Lemma~\ref{goodQuot}(1).

\begin{lem}[A cut before generic extension]\label{earlyCut}
Suppose $4\le j\le6$, $n-j\ge5$, and a cycle on $\Spec A$
is supported on a closed set missing a finite list of
coheight-one primes $v$ covering the exceptional primes as
above. Then the intersection in Proposition~\ref{k:regint}
can be chosen with its entire projective closure supported
over an excellent quotient of the base. An odd finite
\'etale extension of the base is allowed.
\end{lem}
\begin{proof}
The support is over an excellent quotient by
Lemma~\ref{goodQuot}(2). In Lemma~\ref{k:prepared} take all
normalizations and modifications over this support. All new
pieces map into it, including the projective lines and the
surface fillings. The fields used at indices $j-1,j-2$ are
infinite even for a finite closed residue field. Thus no
generic extension is yet needed. Take the earlier deletions
inside the support together with the closed points. The
projective closure of the imposed scheme still misses the $v$.

Take $h=N+n-j-2>N$ high equations through this closure.
Use the simultaneous graph construction in the proof of
Lemma~\ref{smallSemi}. Off the imposed scheme, away from the
deleted set, Lemma~\ref{bertlem} gives regularity. On the
imposed scheme the bad rank incidence is constructible. Indeed
it is a scheme over an excellent quotient and hence admits a
finite regular stratification. In the regular ambient scheme
the conormal spaces of these strata inject into the ambient
cotangent spaces. On a stratum the ranks of the imposed
generators can therefore be tested by matrices. At index $s$
the bad coefficient codimension is at least $s-t$ by (K11),
where $t=j-3$. For $s\le t$ the same inequality is automatic.
If there are $a$ coefficient variables, (8.3) bounds the index
of the projected incidence by $a+t$. Lemma~\ref{graph} bounds
its image on the chosen graph by $t$ on the base, which is
exactly the bound needed for the deletion.

At each $v$ the equations have no base point. At fixed point
of $\PP^N_{\kappa(v)}$ the zero conditions cost $h$ independent
values, so that after projection to coefficient space a proper
closed condition suffices to describe the unwanted fibre.
Use case~3 of \S\ref{select} at these finitely many $v$.
The whole projective intersection then misses them. Its
scheme-theoretic image is closed by properness and its quotient
is excellent by Lemma~\ref{goodQuot}(2). The singular locus is
now closed and has the required image bound off the earlier
deletions. All further deletions for the higher differentials
may be taken inside this image.

\labelled{Finite closed residue fields}
The dense residue opens in this argument are formed before
choosing their rational points. For each finite residue field
choose a point over an extension of the same sufficiently large
odd degree $a'$ for all of them. This is possible by the bound
on zeros of a nonzero polynomial over a finite field. Over the
infinite fields use $a'$ copies of the ground field. Lift the
monic separable polynomials defining these algebras by Chinese
remainders, obtaining a finite \'etale algebra $A'$ of constant
odd rank. The graph bounds persist on this extension. Indeed
the incidence closures can be pulled back as closed upper bounds,
and the blowup used to test the dimension of their exceptional
fibres commutes with flat base change. At each new closed point
the residue vector is in the prescribed open. The completed
local extensions are unramified, obtained by the corresponding
finite \'etale extension of the coefficient ring in the Cohen
presentation, by lifting the separable residue polynomial.
Consequently the same jet tests and the choice modulo the
squares in (8.5) apply over $A'$. These choices miss the entire
inverse image of each $v$. The projective image in $\Spec A$
is closed since $A'$ is finite over $A$, so one can use the
excellent quotient of $A$ directly. Descent on the original
class uses the coefficient retraction of \S\ref{p:conv}.
\end{proof}

\begin{prop}[Exceptional formal fibres]\label{threeBad}
In Proposition~\ref{semiTail} for $4\le j\le6$, excellence can
be replaced by $(F_{j-3})$. In particular the last three rows
of Theorem~\ref{th:two} for $B=R$ hold under $(F_{d-8})$,
with the indicated resolution inputs.
\end{prop}
\begin{proof}
Induct on $j$ starting with Lemma~\ref{smallSemi}.
If there are no exceptional primes, use
Proposition~\ref{semiTail}. Otherwise take the first
semilocalization $A_1$ in $(F_{j-3})$. Its maximal heights
are $n-1$ and it has the required presentation by further
semilocalization. The restricted cycle has index $j-1$ in
the same column. The hypotheses for that index hold on
$A_1$, so the cycle has a primitive there at two. Lift the
finite list of point entries to the original complex and
subtract the boundary. A point survives localization precisely
when its closure contains one of the selected $v$. The remaining
support therefore avoids them all. This is a single correction,
regardless of the number of selected points.

Apply Lemma~\ref{earlyCut}. From now on arbitrary generic
extensions are allowed. All closures of the Pfaffian models
lie over the closed image of the intersection. This follows by
taking their projective closures over that intersection.
The targets constructed from the deleted loci also lie over
excellent quotients. Finitely many such closed sets can be
combined by taking the union before extension. Polynomial
localizations of their excellent coordinate rings are excellent.

For the completion arguments at a selected prime let $A_*$ now
denote the ring of (G3) for the current local base $A_0$, and
let $A_0/I$ be the excellent quotient carrying the model
there. For ordinary completion use the completion of $A_0/I$.
For (G3) the map $A_0/I\to A_*/IA_*$ is regular by
Andr\'e's theorem \cite[Tag 0H7U]{Stacks}. It is flat local
with purely transcendental closed fibre and excellent source.
Thus the regular opens and the regular strata used in
Lemmas~\ref{g:change} and~\ref{g:trunc} stay regular at the
initial completion step. The remaining coefficient construction
is over the complete regular ambient ring, exactly as before.
This justifies the resolution and target constructions of
Proposition~\ref{semiTail}.

Choose a simultaneous parameter at the finite \'etale stage,
avoiding the finitely many primes above the selected $v$ and
the height-one primes above $p$. Make this choice before adjoining the transcendental variables. The quotient is excellent:
the image of its vanishing set in the original base is closed
and misses the $v$. Use the vertical part for any odd prime over
this parameter. In the curve case retain just the normalizations
of the curves outside the parameter divisor. The centre
calculations in Lemmas~\ref{k:semiloc}, \ref{sevenExtra} and
Corollary~\ref{k:nine} require no excellence of the centre,
by Lemma~\ref{curveProjective}. In particular the centres do
not have to miss all primes over an old exceptional prime.
Finish with the excellent parameter quotient and the two
retractions as in Proposition~\ref{semiTail}.

For $B=R$, each $j=d-c$ with $c\ge5$ requires at most $d-8$
steps. Apply the comparison away from two and the coniveau
argument of \S\ref{six}. Equal characteristic already follows
from Theorem~\ref{th:two}(i).
\end{proof}

\labelled{Scope of the avoidance}
This removes every coheight bound for a finite exceptional
set, and also allows an infinite set under the stated covering
condition. An infinite collection of exceptional primes of
coheight one cannot be covered at the first step, since those
primes are pairwise incomparable. The proof provides no such
cover in general. For a regular local map the finite covering
condition need not pass by this argument to a smooth stage:
a prime of coheight greater than one can acquire infinitely
many specializations above it. We retain condition $(\mathrm F)$
there.

\par\Needspace{10\baselineskip}
\subsection{What remains without a formal fibre condition}

\begin{cor}\label{unrestricted}
Let $R$ be any regular local ring with $2$ invertible.
For every $d\ge8$ one has
\[
                          \HH^{d-3}(R)=0.                \tag{S2}
\]
In particular, with no resolution or formal fibre assumption,
when $9\le d\le12$ we have
\[
 \begin{gathered}
     \HH^a(R)=0\quad(a>d-4),\qquad \HH^4(R)=0,\\
     W_{\nr}(K/R)/\rho_R W(R)\ \xrightarrow[\ d_5\ ]{\sim}\ \HH^5(R),
     \qquad
     \HH^a(R)\ \xrightarrow[\ d_5\ ]{\sim}\ \HH^{a+5}(R)
                         \quad (1\le a\le3).
 \end{gathered}                                             \tag{S3}
\]
Thus the only possible obstructions that need to be tested
are as follows. Each entry is a group required to vanish.
\[
\begin{array}{c|l}
 d&\text{obstructions}\\\midrule
 9&W_{\nr}(K/R)/\rho_R W(R)\\
 10&W_{\nr}(K/R)/\rho_R W(R),\ \HH^1(R)\\
 11&W_{\nr}(K/R)/\rho_R W(R),\ \HH^1(R),\ \HH^2(R)\\
 12&W_{\nr}(K/R)/\rho_R W(R),\ \HH^1(R),\ \HH^2(R),\ \HH^3(R)
\end{array}
\]
\end{cor}
\begin{proof}
Use Lemma~\ref{smallSemi} at two for a mixed-characteristic local
ring and \S\ref{dfjkcheck} away from two. Equal characteristic is
already known. Together with Theorems~\ref{th:tail} and
\ref{th:odd}(i), (S2) leaves no column beyond eight for $d\le12$.
Only $d_5$ can be nonzero after the residue differential.
By shifted vanishing and generic injectivity every permanent
term in a positive column is zero, including column eight
in total degree zero. The fourth column has no possible arrow
in either direction. The four arrows with sources in columns
zero through three therefore give (S3), since the permanent
part in column zero is exactly the image of $W(R)$.
\end{proof}

In dimension twelve, for example, $(F_3)$ and $L_5,O_6$ kill
the last three obstructions by Proposition~\ref{threeBad}.
The remaining quotient measures the failure of weak purity.
This reduction uses no resolution in dimension seven.
It is the additional criterion of \S\ref{twelveSection}
that uses $O_7$.

\par\Needspace{9\baselineskip}
\section{Descent to a regular local limit}\label{limit14}

Throughout this section all rings in a filtered system are
Noetherian regular local rings, all maps are local and 2 is
invertible. The limit \(R=\varinjlim A_i\) is also assumed
Noetherian regular local. Proposition~\ref{limitall} treats
arbitrary transition maps under an assumption on localizations.
Under flatness we only require exactness of the stages themselves.

\par\Needspace{6\baselineskip}
\subsection{Descent by the support filtration}
\begin{prop}\label{flat14}
Suppose (G) is exact for every \(A_i\). It is exact for \(R\)
under any one of the following conditions.
\begin{enumerate}\setlength\itemsep{2pt}
\item The maps \(A_i\to R\) are flat.
\item \(\dim A_i\le\dim R\) at all stages.

\end{enumerate}
\end{prop}
\begin{proof}
We may always pass to a cofinal subsystem. Lift parameters
\(x_1,\ldots,x_d\) of \(R\) to one stage. At every later stage
their lifts are independent modulo the maximal ideal squared,
by the same residue-field argument as in Lemma~\ref{seminj14}.
In (2) they form a full parameter system, so the maps to \(R\)
are flat by \cite[Tag 07DY]{FlatLim}. This reduces (2) to (1).

\labelled{The flat case}
Use the criterion of \S\ref{completion}. Descend a symmetric
object of \(\T^{a+1}(R)\) to one stage. This is finite data
consisting of a bounded finite free complex, a symmetric map,
a homotopy for symmetry, and a homotopy inverse with its two
homotopies. The support is the inverse image of the support at
that stage by flat base change and faithful flatness on local rings.

For a flat local map of these rings each prime \(P\) downstairs
of height \(h\) has a prime of height \(h\) above it. Indeed
take a minimal prime over its extended ideal. It contracts to
\(P\) by going down, and after localization its maximal ideal
is the radical of an ideal generated by the \(h\) parameters
at \(P\). Use the height theorem and going down. Thus the
descended complex has support in codimension at least \(a+1\).
Its class becomes zero on relaxing the bound to \(a\) at that
stage. Pull back this vanishing to \(R\), which preserves the
bound by going down. This proves (1).

\end{proof}

\par\Needspace{6\baselineskip}
\subsection{Passing from a base to a regular local map}
\begin{prop}[Regular local maps]\label{smaller14}
Let $B$ be regular local with $2$ invertible. Assume either
$\dim B\le8$ or condition $(\mathrm F)$ and the resolution
inputs of Theorem~\ref{th:two} for $\dim B=9,10,11$.
Then (G) is exact for the target of any regular local
homomorphism \(B\to D\) of Noetherian rings. The conclusion
also holds for regular local filtered colimits, with local
maps, of local essentially smooth algebras over such bases,
which may vary.
\end{prop}
\begin{proof}
For each localization of a stage, localize its base at the
contraction and denote the resulting map by \(B\to A\).
In (M) of \S\ref{move}, \(A_{\m_B A}\) has dimension
\(\dim B\) by flatness and the zero-dimensional localized
fibre. If $\dim B\le8$ apply the identity-map case of
Theorem~\ref{th:two} from \S\S\ref{six}, \ref{lastbounds} and
\ref{end}. Otherwise the localized base still satisfies
$(\mathrm F)$ by Lemma~\ref{goodQuot}(1), and its row requires
at most the original resolution hypotheses. The map to
$A_{\m_B A}$ is local essentially smooth with extended maximal
ideal. By Lemma~\ref{goodQuot}(3) the target satisfies
$(\mathrm F)$ too. Hence Proposition~\ref{threeBad} applies.
In both cases all positive cohomology groups vanish there.
By (M) the same holds on \(A\), and the edge map then identifies
the augmentation. Apply Proposition~\ref{limitall}.
For a regular homomorphism use Popescu's theorem \cite{Pop},
localizing each smooth approximant at the inverse image of
the target maximal ideal. All inverted elements were already
units in the target.
\end{proof}

This completes the proof of \thmref{th:two}.

\par\Needspace{6\baselineskip}
\subsection{An obstruction to bounded approximation}\label{count14}
We construct a countable ramified regular local ring of dimension
eight which cannot be a filtered colimit, with local maps, of
Nagata regular local rings of dimension at most eight. It illustrates
why the dimension of the approximating rings in \cite{Swan}
matters when using a dimension bound.
\labelled{A power series with two transcendence properties}
Fix \(p>2\). Choose \(c_j\in\{0,1\}\) so that
\[
          F(X)=\sum_{j\ge1}c_j X^{pj}\in\Z[[X]]
\]
is transcendental modulo \(p\) over \(\F_p(X)\) and \(F(\alpha)\)
is transcendental over \(\mathbb Q\) for every nonzero
\(\alpha\in\overline{\mathbb Q}_p\) algebraic over \(\mathbb Q\)
with \(|\alpha|_p<1\). For the first condition only countably
many sequences are excluded. For any fixed such \(\alpha\)
the map from sequences to values is injective by the strictly
dominant first differing term. Thus the second condition also
excludes only countably many sequences.

Put \(u_n=\sum_{j>n}c_j x^{p(j-n)}\). Inside \(\Z_p[[x]]\) let
\[
 A_n=\Z_{(p)}[x,u_n]_{(p,x,u_n)},\qquad
 A=\bigcup_{n\ge0} A_n,\qquad u_n=x^p(c_{n+1}+u_{n+1}).
\]
These are localized polynomial rings at the finite stages,
by transcendence modulo \(p\) after clearing a common
\(p\)-power in a putative relation. The maps are local.
The union is local with maximal ideal \((p,x)\).
The map \(A/p\to\F_p[[x]]\) is injective by the same
transcendence. For a nonzero numerator modulo \(p\), let
\(v\) be the order of its series. Substitution through a
stage \(m\) with \(p(m-n)>v\) writes that numerator as
\(x^v\) times a unit there, since every term involving
\(u_m\) has larger \(x\)-order. Hence \(A/p\) is a DVR.
Also \(A/(x)=\Z_{(p)}\) by the displayed recursion.

\labelled{The open where \(x\) is invertible}
The ring \(A[1/x]\) is a localization of the factorial ring
\(\Z_{(p)}[x,x^{-1},u_0]\), since all \(u_n\) are in that
ring. There is no prime of height at least two in this
localization. Indeed a prime containing \(p\) is \((p)\)
by the DVR assertion. A prime of height at least two
avoiding \(p\) would, after inverting \(p\), give a maximal
ideal of the two-variable Laurent polynomial algebra over
\(\mathbb Q\). Its residue field is a number field.

Let \(P\) be its contraction to \(A\). A valuation ring of
\(\Fr(A/P)\) dominating \(A/P\) gives a place above \(p\),
since \(p\) lies in the maximal ideal. Thus we may embed
the number field in \(\overline{\mathbb Q}_p\) at this place.
The images \(\alpha,\beta_n\) of \(x,u_n\) all have absolute
value less than one, with \(\alpha\ne0\). The recursion gives
\[
            \beta_0=\sum_{j=1}^n c_j\alpha^{pj}
                           +\alpha^{pn}\beta_n .
\]
Taking the limit contradicts the choice of \(F\).

Every nonzero prime of \(A\) avoiding \(x\) is consequently
principal. Take a generator after inverting \(x\), clear
denominators and divide by the largest possible power of
\(x\) in \(A\). This power is finite by the embedding in
\(\Z_p[[x]]\). Since \(x\) is prime, the resulting principal
ideal is saturated for \(x\). Primes containing \(x\) are
finitely generated by the description of \(A/(x)\). Hence
\(A\) is Noetherian by the prime ideal criterion. It is
regular of dimension two since \(p,x\) generate the maximal
ideal and \(A/p\) is a DVR.

\labelled{An eight-dimensional ring with finite residue field}
Form the local ring at the origin
\[
 R=\big(A[\pi,z_1,\ldots,z_5,y]/(\pi z_1 z_2-p)\big)
                      _{(x,\pi,z_1,\ldots,z_5,y)} .
\]
It is countable regular local of dimension eight, with
residue field \(\F_p\). The equation has nonzero linear
term \(-p\) in the ambient local ring. The curve
\[
                     R/(\pi,z_1,\ldots,z_5,y^p-u_0)
\]
is integral. Indeed \(u_0\bmod p\) is not a \(p\)-th power
in \(\F_p(x,\bar u_0)=\Fr(A/p)\), by transcendence.
But its completion is
\[
         \F_p[[x,y]]/\big((y-\textstyle\sum_{j\ge1}c_j x^j)^p\big)
\]
since \(A/p\) is a DVR with uniformizer \(x\) and residue
field \(\F_p\). In particular \(R\) is not Nagata.

\labelled{Why no bounded presentation exists}
Suppose \(R\) had the filtered presentation of
Proposition~\ref{flat14} by Nagata regular local rings of
dimension at most eight. Lift the eight parameters and \(u_0\)
to one stage \(D\). Then \(D\to R\) is faithfully flat by
the parameter argument. The residue fields are identical
since the target field is prime. The completions are isomorphic,
since the associated graded map is an isomorphism of polynomial
rings on the specified parameters. Equivalently use induction
on the powers of the maximal ideals and pass to the limit.

Let \(J\) in \(D\) be generated by the lifted equations of
the curve. Then \(D/J\) injects into \(R/JR\), so is a domain.
Its completion is the same nonreduced ring just computed.
This contradicts the Nagata hypothesis. Even a single local
map \(D\to R\) with these lifts and the stated properties is
impossible.

\labelled{Exactness of the example}
For the displayed ring take \(B\) to be the local ring at
the origin of \(A[\pi,z_1,z_2]/(\pi z_1 z_2-p)\).
Then \(R\) is a local polynomial algebra in four variables
over the regular local ring \(B\) of dimension four.
The target of (M) is computed on a regular local ring of
dimension four. Apply \cite[Corollary 10.4]{BW} there,
then use the edge map of \S\ref{six}. This proves integral
exactness on \(R\), independently of the preparation of
threefolds.

\par\Needspace{10\baselineskip}
\labelled{Infinitely many exceptional curve points}
The finite covering condition restricts
the method. For $9\le d\le12$ localize the polynomial ring
$R[w_1,\ldots,w_{d-8}]$ at the origin, and call it $R_d$.
For every integer $a\ge1$ take the prime
\[
  q_a=(\pi,z_1,\ldots,z_5,y^p-u_0,\ w_1-x^a,\ w_2,\ldots,w_{d-8}),
\]
where the last list is empty for $d=9$. Its quotient is the
integral curve just computed. These are distinct primes of
coheight one since the $x^a$ are distinct on that curve.
The completed curve is nonreduced even at the generic formal
fibre. Indeed the completion is flat over the domain, so
localization at the nonzero elements of that domain cannot
kill the displayed nonzero nilpotent. Thus every $q_a$ is
exceptional, and no finite list of curve points covers them.
Nevertheless all these rings satisfy exactness by the same
regular local map from the four-dimensional $B$. Consequently
the covering condition can fail even when exactness holds.

\par\Needspace{10\baselineskip}
\section{Finite models in higher dimensions}\label{higherCases}

We continue to use $2\in R^\times$. We first record a consequence
which is independent of any further geometry of the exceptional
image. Throughout this section take $R$ excellent and assume
$L_5,O_6$. The index of a class in column $c$ is $i=d-c$.

\begin{cor}\label{boundsExtra}
All columns $c\ge5$ with $d-c\le6$ vanish. Column four vanishes
for $d\le15$. For $12\le d\le16$ the only columns at least five
that still need to be treated for exactness are as follows.
\[
\begin{array}{c|c|c|c}
 d&\text{columns to check}& i\text{ in column five}
       &\dim D\text{ at most in column five}\\
\midrule
12&5&7&4\\
13&5,6&8&5\\
14&5,6,7&9&6\\
15&5,6,7,8&10&7\\
16&5,6,7,8,9&11&8
\end{array}
\]
Here $D$ is the deleted image in Proposition~\ref{k:regint}.
\end{cor}
\begin{proof}
The first statement is Theorem~\ref{g:elevenTh}. For column four
the higher targets start in column nine, of index at most six
when $d\le15$. All further targets vanish as well. The permanent
piece lies in the generic kernel in degree zero. Use
Theorem~\ref{th:inj}. Once all columns from five on vanish, the
same argument and shifted vanishing give exactness. The last
column of the table is $i-3$.
\end{proof}

\subsection{Using column four on a finite centre}

The choice of index $i+4$ uses the last column with no incoming
higher differential. Compared with index $i+1$, the number of
equations drops by three, while the first outgoing target has
the same support index $i-5$.

Let $7\le i\le11$ and $d\ge i+5$. We can assume mixed
characteristic $(0,p)$, as the equal characteristic result is
already known. Choose $1\le m\le6$ elements $x_1,\ldots,x_m$
of a single regular parameter system with
$p\notin (x_1,\ldots,x_m)$. Write $H_a=V(x_a)$,
$X_J=\bigcap_{a\in J}H_a$, $X_\varnothing=X$, and
$U=X-\bigcup_a H_a$. Put $C_J=C\times_X X_J$.
All the intersections on the base are regular local and have
characteristic zero.

\begin{lem}\label{finiteHigh}
Suppose $T$ is finite over $X$, $\dim T\le i-3$. At a closed
point $t$ write $e_t=\edim\OO_{T,t}$ and let $r_t$ be the
rank of the images of the $m$ parameters in the cotangent
space of that local ring. Assume
\[
                       e_t+m-r_t\le i+4.                  \tag{H1}
\]
After generic extension there is a regular finite centre $C$ of
pure index $i+4$ containing $T$ over $X$. Each $C_J$ is regular
of pure index $i+4-|J|$ and
\[
                     H_i(C_U)\otimes\La=0 .               \tag{H2}
\]
\end{lem}
\begin{proof}
Embed $T$ into $\PP^N_X$ and use $N+d-i-4$ independent general
high equations in its ideal. Off $T$ no point of the closed fibre
survives, since the number of equations exceeds $N$. At $t$
the ambient cotangent dimension is $N+d$. The specified parameters
span an $m$-plane by smoothness of the ambient over $X$. The image
of the ideal of $T$ has dimension $N+d-e_t$ and meets this plane
in dimension $m-r_t$. Thus (H1) supplies all the required directions
modulo the plane. Impose independence at the finitely many $t$.
This is a nonempty open condition by generation. Regularity for
every $J$ follows first at the closed fibre and then everywhere
by properness. The same argument gives finiteness and the expected
indices. The empty target can always be omitted.

No component of $C_J$ has positive characteristic. On $X_J$ the
extra condition $p=0$ lowers the ambient index by one. Off $T$,
elimination of one coefficient per equation bounds the index
there by $i+3-|J|$. On $T$ the bound is $i-3<i+4-|J|$.
Thus the semilocal rings $C_J$ satisfy the characteristic
hypothesis of Proposition~\ref{semiTail}. They have the required
presentations by the displayed cuts and parameter equations
in an affine chart containing the closed fibre. One may choose
this chart after generic extension and use properness.

For $h=i+4-|J|$ consider column four on $C_J$. The first possible
higher target has column nine and support index
\[
                         h-9=i-5-|J|\le6 .
\]
All the higher targets therefore vanish at two by (S1),
with negative indices read as zero. There is no incoming
higher differential. By periodicity take the row of total
degree zero. The permanent term is a subquotient of the
positive filtration of $W(C_J)$, zero at two by generic
injectivity in Lemma~\ref{seminj14}. The coefficient line is
free by semilocality. Thus
$H_{i-|J|}(C_J)\otimes\La=0$ for every $J$, including
$\varnothing$. Remove the parameter divisors in succession.
For removal of one more divisor, the two outside terms in
localization are the group on the previous open and the
group one index lower on the corresponding section of that
open. Induction for all the intersections proves (H2).
\end{proof}

\subsection{A criterion for a class and its exceptional image}

\begin{xthm}\label{classHigh}
Let $7\le i\le11$, $d\ge i+5$ and $z\in H_i(X)$. Use the
preceding hypotheses and in addition $O_i$. After generic
extension take a presentation of $z$ by unimodular symmetric
lines on regular projective models over $X-D$ from
Propositions~\ref{k:regint} and~\ref{p:replacement}, with
$\dim D\le i-3$ and $o\in D$. Suppose that for some parameters
as above the reduced closure
\[
                   D'=\overline{D\cap U}_{\red}
\]
has a finite model $T\to D'$ which is an isomorphism over $U$
and satisfies (H1). We allow $D'$ empty. Then
\[
         z|_U=0\quad\text{at two, after generic extension}.
                                                               \tag{H3}
\]
If $d=i+5$, then $z=0$ integrally. For $d>i+5$ the same conclusion
holds if column $d-i-1$ vanishes on every nonempty parameter
intersection $X_J$ used after the extensions.
\end{xthm}
\begin{proof}
Replace $T$ by the reduced closure of its part over $U$. This
does not increase the left side of (H1), since $e_t-r_t$ is the
cotangent dimension after quotient by the chosen parameters.
The finite map is projective. Dominate it by an admissible blowup
of $D'$ supported in $D'-U$ \cite[Tag 081T]{Stacks}. Lift its ideal
by inverse image to $X$. The strict transform of $D'$ maps to
$T$, and the ambient blowup is unchanged off $D'-U$. Take graph
closures of the models over this ambient modification, retaining
only components of full image index. The original open over
$X-D$ is unchanged.

\labelled{Ordinary resolution suffices here}
Make the closures regular above $D$ using the proof of
Proposition~\ref{g:puncture} with no prescribed boundary.
For clarity, at a generic point $q$ of maximal dimension in
the nonregular image, the local projective model has dimension
$i-\delta(q)\le i$ and regular puncture. Use
Lemma~\ref{g:trunc}, an ordinary blowup from $O_i$ on the
complete model and descent of its centre on a finite thickening
as in Proposition~\ref{g:descend}. In residue characteristic
zero use ordinary completion. Extend the centre by closure.
The monic covers with their coefficient variables preserve
regularity off $V(q)$ wherever it was present, by
Lemma~\ref{g:linear}. The nonregular image is closed by
excellence and properness. Its maximal dimension and then the
number of its components of that dimension decrease, also at
the last closed point. The resulting models still map to the
ambient modification after generic extension. On $X-D$ use
the transfer of Lemma~\ref{g:transfer}. This preserves the sum
of the pushed coefficients and introduces no odd orders there.
The target $T$ undergoes only the generic extensions.

Write the odd divisor on a regular model as $F+\sum_a F_a$.
Put in $F$ the primes meeting the inverse image of $U$, and
assign each other prime to one $H_a$ over which it lies.
Discard top components absent over $U$ for this calculation.
The map on $F$ factors through the strict transform of $D'$,
by the generic points and reducedness. Thus it gives a single
map $F\to T\to C$ using Lemma~\ref{finiteHigh}. In particular
this argument requires no compatibility of separate choices
of lifts on different branches of $F$.

\labelled{Removing all the twists}
Realize $F$ by the first blowup of Proposition~\ref{k:ambient}.
Here $h=i+4$ and $b(C)=0$, so (K7) holds. All unused parameter intersections
on the ambient remain regular and transverse, by the parameter
charts of the blowup and regularity of each $C_J$. For $F_a$
use the vertical construction of that proposition successively,
adding a projective factor and blowing up the current section by
$x_a$ times the indicated linear subspace. The centre pulls back
to $F_a$ since $x_a$ lies in its ideal. At each step the equations
of the centre and the unused parameter equations are independent
parameters wherever they meet. This follows on the charts from
the additional independent projective coordinates, and proves the
same assertion for the next step. Use total pullbacks of the
earlier exceptional divisors. The first blowup gives the bound
$b(P)\le\dim P-i-1$ by (K8), and each vertical blowup increases
the fibre bound by at most the added projective dimension.
Thus Proposition~\ref{k:fixed} applies. Over $U$ only the first
exceptional divisor remains. In (K6) its error pushes to a cycle
on $C_U$, since the residues of index $i-1$ factor through $T$
of dimension at most $i-3$. Equation (H2) kills this error at
two. The original and the new top pushes agree on homology by
restriction off $D$, since $D$ has no points of index $i$.
This proves (H3).

\labelled{Back to the local base}
Localization now puts the class in the image of
$H_i(\bigcup_a H_a)\otimes\La$. For two closed sets the complexes
on the intersection, the direct sum on the two sets, and the
union form a short exact sequence in that order, by the point
terms. Induction on the number of divisors therefore suffices
to kill the union group if all $H_{i-|J|+1}(X_J)$ vanish at two
for nonempty $J$. Their common column is $d-i-1$.
When $d=i+5$ this is column four in dimensions at most
$i+4\le15$, covered by Corollary~\ref{boundsExtra}.
The other case uses the stated hypothesis. Retract the generic
extensions and apply \S\ref{dfjkcheck} for the integral assertion.
\end{proof}

\labelled{A family with singularities outside parameter divisors}
Here is a test of the geometry of (H1). For each $12\le d\le16$
put $i=d-5$ and $e=\min(d-7,\lfloor d/2\rfloor)$.
Over an infinite perfect field $k$ of odd characteristic take
$M>d\lfloor(d-1)/e\rfloor$ general vector subspaces of dimension
$e$ in $k^d$. Any two meet only at zero and any
$\lceil d/e\rceil$ span $k^d$. These finitely many open conditions
hold by the rank test on matrices. In a power series ring over a
Cohen DVR of $k$ lift a nonzero linear equation of each subspace
to a linear form $\ell_a$ and put
\[
       R=V[[z_1,\ldots,z_d]]/(p-\textstyle\prod_{a=1}^{M}\ell_a).
\]
This is excellent regular local of dimension $d$ because the
defining equation has linear term $p$ in the ambient parameters.
Each subspace defines a formal plane in $\Spec R$ with quotient
$k[[t_1,\ldots,t_e]]$, obtained by imposing its linear equations
and $p$. On that plane take the reduced hypersurface
\[
             (t_1^2-t_2^3)(t_3^2-t_4^3)=0 .
\]
Let $D$ be the reduced union of these hypersurfaces. Its dimension
is $e-1\le i-3$. Its singular locus contains on each plane the
integral intersection of the two factors, whose tangent space
is that entire plane. Indeed the quotient embeds by the two
cusp parametrizations into a power series ring, as is seen by
reducing to powers zero and one of $t_1,t_3$ and comparing
exponents. Both factors vanish in the local maximal ideal
along the intersection, so their product has order at least two.

A parameter divisor containing one such integral intersection
must contain its tangent plane in the tangent hyperplane.
At most $\lfloor(d-1)/e\rfloor$ planes can lie in any one
hyperplane. Hence even the singular locus cannot be covered by
the divisors of one parameter system. Nevertheless the disjoint
union of the displayed hypersurfaces maps finitely to $D$ and
is an isomorphism off the closed point. Take one general
parameter avoiding the factors of $p$ and the generic points
of the hypersurfaces. Then $D'=D$ and (H1) follows from
$e+1\le i+4$. This is an example for the target condition.
It does not assert that these particular schemes occur as the
deleted images of nonzero classes.

\labelled{Scope}
For dimension twelve only column five remains, so a construction
of these finite models for every prepared class would suffice.
For example, the condition holds when the components separate
off the indicated divisors and their individual closures have
embedding dimension at most $i+4-m$ at the closed points.
In general $D$ itself can have full embedding dimension and a
finite modification with the required behaviour on $U$ has
not been constructed. In dimensions thirteen through sixteen
one must also account for the further columns in the table.
The argument proves vanishing of values of $\Theta_{\pi,D}$
satisfying the criterion. It leaves the unrestricted image
of (17) open.

\subsection{Dimension twelve with a projective model}\label{twelveSection}

Let $d=12$ and $i=7$. Throughout this subsection $R$ is excellent
and $2$ is invertible. Assume $L_5$ and $O_7$. The only remaining
column at least five is $\HH^5(R)=H_7(X)$.
We give a second criterion, using an index-ten centre. It allows
positive-dimensional fibres on the model of the deleted image.
First we need the next case of Corollary~\ref{k:nine}.

\begin{lem}[Surface cycles on a projective centre]\label{projSurface}
Let $P$ be excellent regular projective of pure index $g\ge5$
over $X$ with $b(P)\le g-3$. Then $H_2(P)=0$.
\end{lem}
\begin{proof}
Pass to infinite residue fields by generic extension. Take the
finite normalizations of the integral surfaces in a cycle.
They are finite over their supports in $P$, although the supports
need not be finite over $X$. Use the proof of
Lemma~\ref{k:prepared} with $P$ as the target and $j=2$.
Here are the points relevant to this use at the endpoints of
the complex.

Pair the residues at index one by the towers of projective
lines in \S\ref{trees14}, using the finite normalizations of
the image curves in the intermediate fields. Away from finitely
many closed points of $P$ the pieces and marks are regular,
the marks disjoint on each piece and identified in pairs.
This follows from excellence, properness and the computation
over each generic curve point. At the remaining closed points
the local surface calculation of Lemma~\ref{k:prepared} has
index shift zero. Resolve the normal surfaces there, separate
the marks and form the intervening projective bundles on the
identified normalizations. The closed point fields are finite
extensions of the infinite residue field. Attach the filling
of Proposition~\ref{fill} to the reduced fibre curves with the
actual remaining boundary. These attachments are over disjoint
closed points. The projective bundles of \S\ref{glue} match the
ample restrictions even on complete marked curves. No smaller
image set remains to be discarded. This gives a projective
surface $V$ over $P$ carrying a top cycle with the prescribed
push and embedding dimensions at most $0,2,4$ at indices $2,1,0$.

In $\PP^N_P$ cut $N+g-4$ independent high equations through
$V$. At index $s$ with embedding dimension $e$ the rank-failure
codimension is at least $5-s-e\ge 1+s$. Thus after generic
localization the intersection is regular of index four, by
the argument of (K11). Its degree-two edge is onto by dimension.
Apply Propositions~\ref{p:replacement} and~\ref{k:fixed},
using $b(P)\le g-2-1$ for the fixed target, and descend.
\end{proof}

\begin{cor}\label{centreTen}
For every regular projective $P$ of pure index $3\le g\le10$
with $b(P)\le3$, the edge in degree three is onto.
If $b(P)\le2$, then $H_{g-3}(P)=0$.
\end{cor}
\begin{proof}
In column three no higher differential enters, and the only
possible outgoing target in this range is column eight, of
index $g-8$. When this is two use Lemma~\ref{projSurface},
and when it is one use Lemma~\ref{curveProjective}. At index
zero cut $g-1$ high equations through a closed point. They
avoid the rest of the closed fibre as $g-1>3$ in this case,
and are independent at that point. The regular local curve
so obtained kills its entry by the DVR residue, as in
Lemma~\ref{sevenExtra}. Negative indices require nothing.
The edge from degree three is therefore onto.
For $b(P)\le2$, Proposition~\ref{k:flip} and retraction kill its image.
\end{proof}

\begin{xthm}[A projective criterion in dimension twelve]\label{projTwelve}
Use the preparation, parameters and notation of
Theorem~\ref{classHigh} for $i=7$. In place of its finite
model suppose that $T\to D'$ is projective, an isomorphism
over $U$, and $b(T)\le2$. For each $t\in T_k$ let
$s=\trdeg_k\kappa(t)$, $e_t=\edim\OO_{T,t}$ and $r_t$ be the
rank of the parameter images in this cotangent space. It suffices
that
\[
                   e_t+2s+m-r_t\le10.                  \tag{H4}
\]
Then $z=0$ integrally. In particular this holds for a regular
projective model of dimension at most four, with closed fibre
of dimension at most two, which is an isomorphism away from
at most four of the indicated parameter divisors.
\end{xthm}
\begin{proof}
Pass to the reduced closure of the part over $U$. This cannot
increase $e_t-r_t$ and gives $\dim T\le4$. Embed $T$ in
$\PP^N_X$ and cut by $N+2$ high equations through it. Modulo
the parameter plane the rank available at $t$ is
$N+12-s-e_t-m+r_t$. The failure of independence has coefficient
codimension at least
\[
                   11-s-e_t-m+r_t\ge s+1.
\]
Thus no failure survives on the closed fibre. Off $T$ in
that fibre the $N+2$ values have no common zero. As in
Lemma~\ref{g:rank} we get a regular projective centre $C$
of index ten. All $C_J$ are regular of index $10-|J|$,
and $b(C_J)\le2$. As $m\le6$, Corollary~\ref{centreTen}
applies to every one of them, giving
\[
                           H_{7-|J|}(C_J)=0.
\]
Successive localization gives $H_7(C_U)=0$. Also
$10-b(C)\ge8$, which implies (K7).

The remaining proof of Theorem~\ref{classHigh} uses only
projectivity of $T\to D'$, its isomorphism over $U$, its
dimension bound, the preceding vanishing and (K7). Indeed
domination by an admissible blowup applies to this projective
modification as well. Its strict transform gives the single
map from the odd divisor, and (K6) pushes the error to $C_U$.
Column four on the parameter intersections then kills the
class by the same union argument. Finally if $T$ is regular
of dimension at most four, $e_t\le4-s$. Thus $s\le2$ and
$m\le4$ imply (H4).
\end{proof}

\subsection{A three-dimensional closed fibre}\label{fibreThree}

For $b(C)=3$ the bound in (K7) is attained with equality.
The last step of Proposition~\ref{k:flip} can now fail, but
its failure has a regular finite support. We use the
degree-three edge $\e_3$ defined as in (P1). The first contributing column is three and there is no
incoming higher differential.

\par\Needspace{10\baselineskip}
\begin{prop}[The degree-three edge at the limiting fibre dimension]
\label{threeEdge}
Let $P$ be regular projective of pure index $g\ge3$ over $X$,
with $b(P)\le3$. For a line $L$ on $P$, after generic extension
every class in $W^3(P,L)$ comes by closed pushforward from a
degree-zero class with the adjunction twist on a regular
codimension-three subscheme finite over $X$. In particular,
if $L=\omega_P$ and $g-3<d$, the composite
\[
           W^3(P,\omega_P)\xrightarrow{\e_3} H_{g-3}(P)
                     \longrightarrow H_{g-3}(X)
\]
vanishes.
\end{prop}
\begin{proof}
Use (K12)--(K13), stabilizing to $n\ge4$. Take at least $n+7$
steps with final intersection dimension odd. In the path count
of Proposition~\ref{k:flip} at most three units of cost are
available on the closed fibre. Every surviving path reaches
zero, since before the first zero there are at most three
upward steps. After the last zero the only way to end above
one is to finish with
\[
                          0,\ 1,\ 2,\ 3 .
\]
In fact reaching three costs $1+2=3$, and descending and
returning to three would cost more. Thus the closed locus of
intersection dimension at least three has zero-dimensional
closed fibre. We verify its scheme structure at those points.

At the start of the last three changes the two lagrangians
are complementary on a neighbourhood. Trivialize $L$ and use
dual frames $e_1,\ldots,e_n$ and $f_1,\ldots,f_n$ in these
lagrangians. Adapt the first frame to the first quotient, so
the new lagrangian is spanned by $f_1,e_2,\ldots,e_n$.
Write $b$ for the value of the second quotient on $f_1$.
At a point of the indicated path it is zero and the restriction
to the remaining span is surjective. Adapt $e_2,\ldots,e_n$
to that restriction. The next lagrangian is spanned by
\[
                  f_1-b e_2,\quad f_2+b e_1,\quad
                  e_3,\ldots,e_n .
\]
Write $c,d'$ for the values of the last quotient on the first
two displayed vectors and adapt $e_3,\ldots,e_n$ to its
remaining restriction. The last lagrangian has basis
\[
 f_1-b e_2-c e_3,\quad f_2+b e_1-d'e_3,\quad
 f_3+c e_1+d'e_2,\quad e_4,\ldots,e_n .
\]
These formulas follow by taking the hyperplane kernel and the
other isotropic line in its orthogonal quotient. Intersection
with the fixed lagrangian has dimension at least three exactly
where $b=c=d'=0$. The equations are the entries of the remaining
three-by-three alternating block after splitting off the unit
minor in the projection onto the first lagrangian. In particular
they define the usual rank locus scheme-theoretically.

Before generic localization, $b$ is a free coefficient coordinate
over the first step and $c,d'$ are two free coordinates over the
second. This follows from generation of each twisted dual bundle
and a choice of an invertible minor, as in \S\ref{p:conv}.
The frame changes use only the preceding choices and the
surjective restrictions to the remaining spans. Thus the rank
locus is regular of codimension three at every closed-fibre
point. By properness these charts cover the rank locus $Z$,
and $Z$ is finite over $X$ by upper semicontinuity and proper
quasi-finiteness. Off $Z$ the intersection has constant rank
one, by parity. Its line in degree one is a lagrangian for
(K12). Localization and regular closed d\'evissage therefore
give the class on $Z$ with line
$L|_Z\otimes\det N_{Z/P}$. For $L=\omega_P$ this is $\omega_Z$.
On the edge the closed push is the top cycle by the dimension
filtration. Apply Theorem~\ref{p:main} to $Z$ and retract on $X$.
\end{proof}

\begin{cor}[The remaining specialization group]\label{threeSpecial}
In Theorem~\ref{projTwelve} take a single parameter $x$ and
allow $b(T)\le3$, retaining (H4). Let $C$ be the index-ten
centre cut out there, $C_H=V(x)\subset C$, and $C_U=C[1/x]$.
Use $\partial$ for the localization boundary on point homology.
Define
\[
 \begin{split}
 \sigma_x:H_7(C)&\longrightarrow H_6(C_H),\qquad
       a\longmapsto\partial\big(\ang{x}\,a|_{C_U}\big),\\
 Q_x(C)&=
 \frac{\ker\big(H_6(C_H)\longrightarrow H_6(C)\big)}
      {\im\sigma_x}.
 \end{split}                                                   \tag{H5}
\]
The push $H_7(C_U)\to H_7(U)$ factors through $Q_x(C)$ by
$\partial$. In particular, $z=0$ if the boundary of the error
in (K6) belongs to $\im\sigma_x$ after localization at two.
Here one uses the error after push to $C_U$. It suffices that
$Q_x(C)$ vanish at two.
\end{cor}
\begin{proof}
The cut and the regularity argument are unchanged. Now
$10-b(C)\ge7$, so (K7) holds. By Corollary~\ref{centreTen}
the degree-three edge on $C$ is onto. Proposition~\ref{threeEdge} gives
\[
                         H_7(C)\longrightarrow H_7(X)
                         \quad\text{zero}.
\]
Consequently both restrictions of $H_7(C)$ and their products
by $\ang{x}$ have zero push to $U$, by the projection formula.
The cokernel of these two maps to $H_7(C_U)$ is (H5), by the
localization sequence. This proves the factorization.
The residues on the odd divisor still contract on $T$ by
dimension. Hence (K6), followed by localization on $X$ and
the column-four calculation on $H$, proves the assertion.

Apply Corollary~\ref{centreTen} also to $C_H$. Thus after generic extension
each numerator class in (H5) is represented by a form on a
regular finite subscheme of index six by Proposition~\ref{threeEdge}.
In applying this statement the extension is by variables over
$R$, also for $C_H$. If that representative lifts to a regular
finite subscheme of index seven on $C$ with regular parameter
section and a unimodular lift of the form, its class is in
$\im\sigma_x$. Indeed the residue of $\ang{x}$ times the
lift is the given form by adjunction, and proper push commutes
with the boundary. For this test it is enough to work after
generic extension and retract the resulting vanishing on $X$.
\end{proof}

\begin{prop}[Henselian lifting on a fixed centre]\label{hensFixed}
Suppose $R$ is henselian. Let $C$ be regular projective of
pure index $5\le g\le10$ over $X$, with $b(C)\le3$ and regular
parameter section $C_H$ of pure index $g-1$. Then
\[
       H_{g-3}(C)\longrightarrow H_{g-4}(C_H),\qquad
       a\longmapsto \partial\big(\ang{x}\,a|_{C[1/x]}\big)
\]
is surjective. In particular (H5) vanishes for $g=10$.
\end{prop}
\begin{proof}
We work on $C_H$ over $R$ itself. By Corollary~\ref{centreTen}
it suffices to treat the edge
of a degree-three Witt class $\alpha$ on $C_H$. There is
a point about the order of the operations. The generic
extension of a henselian ring need not be henselian. We first
return to a finite \'etale local extension, allowing the
finite support to become a complete intersection with
singularities.

\labelled{Specialization of the finite support}
Apply Proposition~\ref{threeEdge} to $\alpha$. Write $\mathbf t$
for all the coefficient variables, $r$ for their number.
Over $R(\mathbf t)$ we have a regular codimension-three
immersion with finite source and a unimodular form there
whose perfect pushforward equals $\alpha$. Spread the
immersion, the form and this equality to a principal open
of $\A^r_R$ meeting the generic point of the closed fibre.
We can take the immersion to be regular of codimension three
and its source $Z$ finite over that open. Indeed all the
data have finite presentation. The local Koszul resolutions
and the invertible determinant of the form persist after
shrinking. Failure of quasi-finiteness has closed image by
properness. Equality in the Witt group uses only finitely
many complexes, morphisms and neutral relations, which also
spread after shrinking. Equivalently one can spread the
lagrangian triangles, including the isomorphisms of their
cones, using bounded bundle models and roofs.

Choose a point of the residue open over a sufficiently large
odd degree separable extension, using the ground field when
infinite. Lift the extension by a monic polynomial to a finite
\'etale local ring $R'$ over $R$. This ring is henselian.
In coefficient space over $R'$ work locally at the chosen
rational closed-fibre point. Choose lifts $a_j$ of its coordinates
such that $t_1-a_1,\ldots,t_r-a_r$ form a regular sequence
on $Z$ there, allowing empty support. Here is the verification.
At each point of $Z$ over the chosen point the local ring is
Cohen--Macaulay of dimension $g-4+r$, by the regular immersion
in the polynomial extension of $C_H$. After $l$ regular cuts
all local components have dimension $g-4+r-l$, whereas the
fibre over the closed point of $\Spec R'$ has dimension at
most $r-l$ by finiteness. Thus no associated prime contains
the maximal ideal of $R'$. Pick an element of that ideal
outside the finitely many associated primes by prime avoidance.
Adding sufficiently high powers of it to a prescribed lift
of the next coordinate avoids all those primes. Indeed distinct
powers have distinct images modulo each prime, since the
element is a nonzero nonunit there. This proves the induction.

Specializing along this section therefore preserves the Koszul
resolutions. Perfect pushforward for the closed immersion
commutes with the specialization, including the adjunction
pairing, by tensoring these resolutions and their exterior
pairings. We have expressed $\alpha_{R'}$ as the push of a
unimodular form on a finite codimension-three regular immersion
$Z_0\hookrightarrow (C_H)_{R'}$. Regularity of $Z_0$ itself
is unnecessary.

\labelled{Lifting the equations}
Split $Z_0$ into its finite local factors. Near the closed
point of one factor lift its three local equations to an
affine neighbourhood in $C_{R'}$. They form a regular
sequence together with $x$, by reduction modulo $x$ and
permutability. Their intersection is quasi-finite over $R'$
at the point, since its closed fibre is the same there as
for $Z_0$. By henselianity the local factor at that point is
finite over $R'$ \cite[Tag 04GJ]{Stacks}. It is a closed
subscheme of $C_{R'}$, since it is an immersion proper over
the base and the target is separated. Its parameter section
is the required local factor of $Z_0$, by equality in the
local ring. The different lifts are disjoint since any
intersection would meet the closed fibre. Their union $Z_1$
is finite lci of index $g-3$ with $x$ a nonzerodivisor.

Trivialize the adjunction lines on the finite local factors,
compatibly with the section by $x$. Lift the symmetric
matrices entrywise to $Z_1$. Their determinants are units
since they are units on the section. Take the top cycle
of the lifted form and push it to $C_{R'}$. Its specialization
by $\sigma_x$ is the original edge over $R'$. Indeed the
lattice given by the lifted bundle with pairing multiplied
by $x$ has dual lattice $x^{-1}$ times that bundle. The
quotient pairing is the given form on $Z_0$ with the
adjunction orientation. This computes the boundary also at
nonreduced generic points by finite-length d\'evissage.
All components of $Z_1$ have index $g-3$, and the
calculation commutes with closed pushforward.

Finally transfer along $R'/R$ with the functional of
\S\ref{p:conv}. It commutes with the localization boundary
and multiplication by $\ang{x}$ and retracts restriction.
This proves surjectivity over $R$.
\end{proof}

\begin{cor}[A model over the henselian base]\label{hensTwelve}
In dimension twelve retain the assumptions of
Theorem~\ref{projTwelve} and allow $b(T)\le3$.
Suppose $R$ is henselian and the parameters and the
projective model $T$ with (H4) are defined over $R$ before
the generic extensions. More precisely the model needed for
the prepared class is obtained from this $T$ by base change.
Then $z=0$. For regular such models of dimension at most
four, $m\le3$ suffices for (H4).
\end{cor}
\begin{proof}
Choose the centre through $T$ before generic extension,
allowing a finite \'etale local extension of odd degree.
Indeed the rank test of Theorem~\ref{projTwelve} on the
closed fibre gives a dense open of residue coefficients.
As in Lemma~\ref{earlyCut}, use a finite regular stratification
to test the conormal ranks. At a point of index $s$ the bad
codimension is at least $s+1$, so the bad incidence does not
dominate coefficient space. Any lift of an allowed residue
vector has the required independent cotangent classes since
the generators vanish on $T$. Off $T$ the closed-fibre
avoidance uses only the values. Properness gives regularity
of every $C_J$. The resulting ring is still henselian.

Keep this centre fixed. The proof of Corollary~\ref{threeSpecial}
through (K6) places $z|_U$ in the image of $H_7(C_U)$ at two
after generic extensions. This image assertion descends.
For one variable spread the equality to an open as in
\S\ref{p:conv} and apply multiplication by $\ang{g}$, the
boundary and the odd degree transfer there, simultaneously
on $C_U$ and $U$. These operations commute with projective
pushforward by the pointwise projection formula and
localization. They retract the original class on $U$.
Iterate over the variables.

\labelled{Removing several parameter divisors}
For disjoint $J,I\subseteq\{1,\ldots,m\}$ set
$C_{J,I}=C_J[1/\prod_{a\in I}x_a]$. We claim that
$H_{7-|J|}(C_{J,I})$ is generated by restrictions from
$H_{7-|J|}(C_J)$ multiplied by products of the
$\ang{x_a}$ for $a\in I$. Induct on $|I|$. For $a\in I$
put $I'=I-\{a\}$. The boundary along $x_a$ takes values
in $H_{6-|J|}(C_{J\cup\{a\},I'})$. By induction each term
there is a product times a restriction from $C_{J\cup\{a\}}$.
Lift the latter by Proposition~\ref{hensFixed} on $C_J$,
of index $10-|J|\ge5$ since $m\le6$. Multiply the restricted
lift by $\ang{x_a}$ and by the other factors. Its boundary is
the required term, since the other factors are units on
$C_{J,I'}$. After subtraction localization and the induction
for $C_{J,I'}$ prove the claim. For $J=\varnothing$ all
these generators push to zero by Corollary~\ref{centreTen},
Proposition~\ref{threeEdge} and the projection formula.
Transfer back from the initial finite \'etale extension and
finish on the union of the parameter divisors as in
Theorem~\ref{projTwelve}. For a regular model of dimension at
most four and $m\le3$, $e_t+2s+m-r_t\le7+s\le10$.
\end{proof}

The fixed-base proviso matters. The preparation of
Proposition~\ref{k:regint} can introduce a deleted image
depending on the coefficient variables. The argument does
not descend a centre constructed only for such an image.
Over a general local base, lifting equations near a point
in the proof of Proposition~\ref{hensFixed} gives a
quasi-finite neighbourhood. The finite local factor used
in that proof is then unavailable in general. We have not
proved vanishing of the map out of (H5) for arbitrary bases.

\subsection{Induction without an upper bound on the dimension}

The bound $i\le11$ in Lemma~\ref{finiteHigh} comes only from the
range of (S1). The following formulation separates that bound
from the existence of finite models.

\labelled{The geometric condition in index $i$}
Consider the excellent semilocal rings $A$ of
Proposition~\ref{semiTail}, with common maximal height $n\ge i+5$.
Work on a connected component, so $A$ is a domain.
Require that for every integral cycle class of index $i$ there
exist a preparation as in Theorem~\ref{classHigh} and a choice of
at most six simultaneous parameters for which $D'$ has a finite
model as there, satisfying (H1) at all its closed points. This
may be done after generic extensions. Include all closed points
in $D$. The parameters are to be independent modulo the square
of every maximal ideal. In case of positive residue characteristic
$p$ also require that $p$ be nonzero on each component of the
full parameter intersection. The latter suffices for all partial
intersections by localization at the maximal ideals. The case of
empty $D'$ is allowed. Denote the condition by $\mathcal F_i$.
It asks for no Witt group vanishing on the model or on the
parameter sections.

\begin{xthm}[Finite models and the first possible failure]\label{uniformHigh}
Fix $M\ge7$. Assume $L_5,O_M$ and $\mathcal F_i$ for
$7\le i\le M$. Then \textup{(S1)} holds through index $M$.
In particular an excellent regular local ring with two invertible
of dimension at most $M+5$ satisfies integral Gersten exactness.
Under the resolution assumptions alone, a first failure of
\textup{(S1)} in index $i\le M$, of least maximal height in that
index, must violate the finite model condition for that class.
\end{xthm}
\begin{proof}
Work at two and choose a least failing index $i$ and then a
least $n$. We have $i\ge7$ by Proposition~\ref{semiTail}.
Clear an odd denominator to take an integral representative.
Suppose it admits the specified preparation and finite model.
Apply the construction of Theorem~\ref{classHigh}. We verify
the induction hypotheses at both places where the previous
numerical bound was used.

First, the centre cuts have $N+n-i-4>N$ equations. The argument
of Lemma~\ref{finiteHigh} applies over all the closed fibres at
once. It gives $C_J$ regular semilocal of common maximal height
$i+4-|J|$. Each such ring has the presentation required in
Lemma~\ref{seminj14}. Indeed take an affine chart containing
the finite closed fibre, so it contains the entire finite scheme.
Lift the new equations to the old affine presentation after
clearing denominators. Independence after the old equations
gives independence of the combined list. The dimension estimate
on $p=0$ works at every closed fibre of positive characteristic,
so all components have characteristic zero. The possible targets
from column four are in columns $4+r$ with $r\ge5$ and have
indices $i-|J|-r<i$. They vanish by minimality of $i$. Thus
the same generic injectivity argument proves (H2).
The resolution steps use only $O_i$ and the successive choices
over a semilocal base described in Proposition~\ref{semiTail}.
All inverse images of the unused parameters remain regular
at the successive blowups as before. This proves (H3).

Second, the groups needed on nonempty intersections of the
parameter divisors have index $i-|J|+1$ and column $n-i-1$.
Their rings again satisfy the semilocal hypotheses, by the
independence and characteristic requirements. If $n-i>5$,
these groups vanish by minimality of $i$ or, for $|J|=1$,
of $n$. If $n-i=5$, use column four again. The possible
higher targets have indices at most $i-|J|+1-5<i$, and
Lemma~\ref{seminj14} kills the permanent contribution.
The union argument and retraction give a contradiction.

For the local assertion in mixed characteristic, all columns
$c\ge5$ have $i=d-c\le M$. Use the comparison away from two
and the coniveau argument of \S\ref{six}. Equal characteristic
was already covered in Theorem~\ref{th:two}.
\end{proof}

Thus the same finite model problem suffices in every dimension.
The proof does not establish $\mathcal F_7$, even for a local
base of dimension twelve. In that case, with a single parameter,
(H1) asks for embedding dimension at most ten on the parameter
section of the model at each closed point, since this embedding
dimension is $e_t-r_t$. In particular the bound is automatic for
a finite model of embedding dimension at most ten, and permits
eleven when the parameter has nonzero cotangent class.

\subsection{A fixed deleted image for which the criterion fails}

The dimension bound on the deleted image alone cannot imply
the geometric condition. There is an obstruction already in
dimension twelve, even with a single normal component.

\begin{prop}\label{fullCone}
For every $d=i+5\ge12$ there is a complete ramified regular
local ring $R$ of mixed characteristic $(0,p)$, $p$ odd, and
a normal integral closed subscheme $D$ of dimension $i-3$
such that for every choice of the parameters in
Theorem~\ref{classHigh}, the closure $D'$ equals $D$ and
no finite model of $D'$ as in that theorem satisfies (H1).
The obstruction persists under generic extensions.
\end{prop}
\begin{proof}
Let $k$ be an infinite perfect field of characteristic $p$,
let $V$ be its Cohen DVR and fix distinct $a_1,\ldots,a_d\in k$.
Use arbitrary lifts $\tilde a_b\in V$ and set
\[
 Q_\ell=\sum_{b=1}^d\tilde a_b^{\,\ell}z_b^2\quad(0\le\ell\le7),
 \qquad
 R=V[[z_1,\ldots,z_d]]/(p-Q_0).
\]
The $z_b$ form a regular system of parameters and $p$ has order
two. Set $D=\mathop{V}(p,Q_1,\ldots,Q_7)$ in $\Spec R$, with coordinate
ring
\[
 A=k[[z_1,\ldots,z_d]]/(\bar Q_0,\ldots,\bar Q_7).
\]
Every eight columns of the coefficient matrix are independent
by the Vandermonde determinant. In particular the equations
express $z_1^2,\ldots,z_8^2$ in terms of the remaining squares.
Monic division successively in the first eight variables makes
$A$ finite free of rank $2^8$ over $k[[z_9,\ldots,z_d]]$.
It is a complete intersection of dimension $d-8=i-3$.

At a nonclosed prime of $A$ at least nine of the $z_b$ have
nonzero image in its residue field. Otherwise independence of
the corresponding columns would force all the squares to vanish.
Eight such columns give an invertible minor of the matrix of
partial derivatives, since $2$ is a unit. The eight equations
are therefore independent in the localized ambient cotangent
space. Thus $A$ is regular off its closed point. Serre's
criterion and the complete intersection property give normality,
and the normal local ring $A$ is a domain.

The map of cotangent spaces from $R$ to $A$ is an isomorphism,
as all defining relations lie in the square of the maximal ideal.
No parameter vanishes at the generic point of $D$. Hence the
complement of any of the allowed unions of parameter divisors
is dense in $D$. In any proposed finite model, take the reduced
closure of its part over this dense open. It is finite birational
over $D$, hence is $D$ itself by normality. At the closed point
the images of the $m$ parameters are independent. On this
closure the left side of (H1) is consequently
\[
                       d+m-m=d>i+4 .
\]
Passing to the closure could only have decreased that quantity,
as it is $m$ plus the embedding dimension of the parameter
section. This excludes the original model as well.
The generic extensions are localized polynomial extensions, so
normality persists and the cotangent spaces at the extended
closed point are obtained by scalar extension. The same argument
therefore applies after those extensions.
\end{proof}

This example concerns a prescribed $D$. It gives no nonzero
class in column five. In particular a proof of $\mathcal F_i$
must use the freedom to prepare a representative of the class
or some restriction on the images produced by that preparation.
\par\Needspace{9\baselineskip}
\subsection{An image separating the two criteria}\label{scrollExample}

Here is a four-dimensional normal image in dimension twelve
for which the finite condition is impossible but the projective
criterion works. The example tests the conditions on $D$ alone.

Take an infinite perfect field $k$ of odd characteristic and a
Cohen DVR $V$ of $k$. Consider the twelve monomials
\[
          z_{ab}=u_a s^{3-b}t^b,\qquad
           1\le a\le3,\quad 0\le b\le3 .
\]
Their graded algebra $S$ is the section ring of $\OO(1,3)$
on $\PP^2_k\times\PP^1_k$. Indeed every monomial of bidegree
$(l,3l)$ is a product of $l$ displayed generators. This is a
normal domain: its exponent monoid consists of all nonnegative
integer vectors satisfying the one equation that the last two
exponents sum to three times the sum of the first three, hence
is saturated. Equivalently $S$ is the intersection of the
polynomial ring with the degree-zero Laurent subring for weights
$(3,3,3,-1,-1)$ inside the Laurent polynomial ring. Both rings
in that intersection are integrally closed. Its dimension is four,
since its fraction field is generated by the three $u_as^3$
and $t/s$, which are independent.

Let $Q=z_{10}z_{12}-z_{11}^2$ in the twelve independent
coordinates, and put
\[
 R=V[[z_{ab}]]/(p-Q),\qquad D=\Spec\widehat{S_{S_+}}\subset\Spec R .
\]
Here the map to the completed local ring uses the displayed
monomials and reduction modulo $p$. The relation $Q$ vanishes.
The ring $R$ is regular and ramified, and $D$ is normal by
excellence of $S$. The twelve degree-one monomials are linearly
independent, so $D$ has full embedding dimension. The argument
of Proposition~\ref{fullCone} excludes (H1) for any allowed
choice of parameters.

Over $\PP^1_k$ take the total space of
$\OO(-3)^{\oplus3}$. Each of the three coordinate rows is a
multiple of $(s^3,s^2t,st^2,t^3)$, so this total space embeds
as a closed vector subbundle of $\A^{12}_k\times\PP^1_k$
and maps projectively to $\Spec S$. Off the vertex the line
$[s:t]$ is recovered from any nonzero row by the inverse of
the degree-three Veronese embedding. The scalar coordinates
are then recovered in its local frames. These maps are inverse
as scheme maps, as can also be checked on $z_{a0}\ne0$ and
$z_{a3}\ne0$, which cover the complement of the vertex.
The fibre over the vertex is $\PP^1_k$. Base change to $D$
is regular on the source because localization and completion
of the excellent ring $S$ are regular maps. Thus we have
a regular projective model $T$ over $D$ with $b(T)=1$.

Take $x=z_{30}$, a parameter not dividing $p$, since $Q$
is nonzero modulo $x$ in the power series presentation.
Then $D'=D$ and the modification is an isomorphism over
$U=X-V(x)$. At every closed-fibre point
$e_t+2s+1-r_t\le5+s\le6$. Theorem~\ref{projTwelve} therefore
annihilates any class admitting this deleted image. The example
does not require that a nonzero class with that image exist.

\par\Needspace{10\baselineskip}
\section{Perfect lifting on a fixed intersection}\label{fixed}

In the last three sections return to \(d=8\), \(2\in R^\times\)
and \(\Xp=X\setminus\{o\}\). The following tests are not needed for \thmref{th:two}. They address
the stronger requirement that a given support be kept fixed. Let \(Y\) be as in \S\ref{replace} and suppose
\(\delta(B)\le2\). Put
\[
 Q_Y=W^2_{\coh}(Y,\cL)\big/
       \im\big(W^2_{\perf}(Y,\cL)\longrightarrow W^2_{\coh}(Y,\cL)\big).
\]
Let \(C_B^\bullet=\varinjlim_{B\subset V\subset Y}C^\bullet(V,\cL)\),
over open neighbourhoods of \(B\), with codimension indexing
on \(Y\). This complex records germs on neighbourhoods of \(B\).

\begin{prop}[Fixed intersection]\label{fixedth}
Suppose \(k\) is infinite. Restriction induces an injection
\(Q_Y\hookrightarrow H^2(C_B^\bullet)\).
A cycle \(z\) lifts perfectly if and only if one can find a
degree-one cochain \(b\) on \(Y\) with
\[
             \Supp(z-\dd b)\cap B=\varnothing .
\]
Here support means the union of closures of nonzero terms.
A perfectly lifted cycle pushes to zero in \(\HH^5(R)\).
\end{prop}
\begin{proof}
An alternating bundle of positive rank admits a twisted section
which is nowhere zero on \(B\), by \S\ref{sections}.
On a smaller neighbourhood, reduce by this isotropic line
and repeat. Thus every perfect class vanishes on a neighbourhood
of \(B\). Conversely, if a coherent class vanishes there, coherent
localization \cite[Example 1.5.2 and Theorem 1.5.5]{B} represents
it by a symmetric complex with homology supported on the closed
complement. The complex is acyclic on the neighbourhood and
perfect at the other stalks, which are regular by descent from
\(\wh Y\). Perfection is local for a bounded coherent complex.
The symmetric object therefore belongs to the full perfect
subcategory. The degree-two edge identification and exactness
of filtered colimits give the injection. Extend a primitive
from the open by retaining its point terms to obtain \(b\).
Conversely delete the closed support of the discrepancy.
The final assertion follows from Proposition~\ref{finite}
and Lemma~\ref{final}.
\end{proof}

\labelled{Separating the surface and curve equations}
For an intersection in \(\Xp\), let \(\Sigma\) consist of the
generic points of the surface components of \(B\). Define
\(C_\Sigma^\bullet\) similarly, with zero complex for empty
\(\Sigma\). The projection \(C_B^\bullet\to C_\Sigma^\bullet\)
is degreewise onto, since each surviving point term can be
retained on \(Y\). Put \(K^\bullet\) equal to its kernel.

The exact sequence
\[
 H^1(C_\Sigma^\bullet)\xrightarrow{\Delta}H^2(K^\bullet)
 \longrightarrow H^2(C_B^\bullet)\longrightarrow H^2(C_\Sigma^\bullet)
\]
first asks for \(\dd b_\Sigma=z|_\Sigma\). Once this is solved,
choose a lift \(\widetilde b\) of \(b_\Sigma\). The remaining test is
\[
         [z-\dd\widetilde b]=0
           \quad\text{in }H^2(K^\bullet)/\im\Delta .
\]
Every finite cochain in \(K^\bullet\) meets \(B\) in only
finitely many curve points. A single term can meet several
of them. This is why the criterion asks for one primitive on
a common neighbourhood.

\par\Needspace{6\baselineskip}
\subsection{Three equations in the original ring}

For a pure three-dimensional reduced support \(S\subset X\)
write \(Y=V(f_1,f_2,f_3)\cap\Xp\) for a regular sequence
through \(S\). Call it admissible if the completed singular
locus on the puncture contracts into a closed set of index
at most two in \(Y\).

\begin{prop}[Cotangent criterion]\label{original}
Assume \(k\) infinite. Suppose that on \(\wh S\) off the
closed point the embedding dimensions at indices \(3,2,1\)
are at most \(0,2,4\), respectively, except for finitely
many points of index one. At each exceptional contraction
\(P\) require
\[
          \dim R/P\le2,\qquad
          \edim\cO_{S,P}\le\htp P-3.
\]
Then one can choose an admissible triple regular on the
puncture, so all cycles on this support lift perfectly.
\end{prop}
\begin{proof}
Use the rank calculation in the proof of Lemma~\ref{five}
with \(N=0\) away from
the exceptional formal points. They are closed in the puncture.
At the finitely many contractions the second inequality supplies
three independent cotangent directions in the original ideal.
Apply case~3 of \S\ref{select} along with the completed conditions.
The first inequality bounds the closures of contractions of
all possible formal failures. The cuts have height three by
independence off the support and the height theorem. This proves
the assertion.
\end{proof}

\labelled{Finiteness of the exceptions}
If the bounds at indices three and two hold everywhere,
rank at most two for the image of the support ideal in the
ambient cotangent space can occur only at index one on the
puncture. This is a constructible set by the conormal
stratification, hence finite. At an exceptional contraction of
index one or two the required original embedding dimension
is at most four or three respectively. For a prepared support
the formal fibre over each generic point is regular by descent
from the corresponding finite field extension in Proposition~\ref{prep3prop14}.
At an index-one point over such a generic point, the local
ring of the completed support is then regular of dimension
two. Consequently a failure of the index-one bound cannot
contract to a generic point of a prepared support.

\labelled{Variation}
With \(f_1,f_2\) fixed the classes for different third equations
can be compared by pushforward to degree three on the common
two-equation intersection. Any sum of images of perfect lifts
pushes to zero by Proposition~\ref{fixedth}. The next example shows
why the lift itself need not persist as the equations vary.

\par\Needspace{9\baselineskip}
\section{A parity obstruction at a curve point}\label{parity}

We give a local obstruction in the coherent point complex.
Let \(A\) be a four-dimensional Noetherian local complete intersection
with \(2\) invertible and residue field \(L\). Suppose
\[
       \operatorname{gr}_{\mathfrak n} A
            \simeq L[X_1,\ldots,X_5]/(q)
\]
for a nonsingular quadratic form \(q\), where \(\mathfrak n\)
is the maximal ideal. Assume the projective quadric
\(Q\) has an \(L\)-rational line, as it will in the application.
Use the line duality of the Gorenstein ring, up to any free
line twist. Write \(e_{\mathfrak n}\) for Hilbert--Samuel
multiplicity.

\begin{prop}[Local obstruction]\label{oddtest}
The homomorphism on codimension-two cochains
\[
  \nu_A(w)=\sum_{\htp P=2}
       \big(\operatorname{rk}w_P\bmod 2\big)\,
       e_{\mathfrak n}(A/P)\pmod 2
\]
annihilates every boundary. Hence \(\nu_A(w)=1\) for a cycle
obstructs any perfect lift of its degree-two coherent class.
\end{prop}

\begin{proof}
The associated graded ring is a domain, so \(A\) is a domain.
The exceptional divisor in the blowup of \(\mathfrak n\)
is the smooth quadric \(Q\), effective Cartier with normal
bundle \(\cO_Q(-1)\). The blowup is regular along \(Q\),
since a regular quotient by a nonzerodivisor implies regularity.
Every point specializes to a point above the closed point
by properness. Consequently \(A\) is regular on its puncture
and is normal by the complete intersection property and
Serre's criterion. The punctured Picard group is zero by
Grothendieck's parafactoriality theorem \cite[Tag 0F2I]{SP}.
Thus every height-one prime is principal.

\labelled{Rank modulo two}
For an integral prime divisor \(H=V(f)\) its coefficient
line is trivialized by the adjunction generator for \(f\).
This generator extends over all of \(H\). For a line in this
basis represented by \(a\in\kappa(H)^\times\), the rank modulo
two of its boundary is \(\operatorname{div}_H(a)\bmod2\).
Indeed clear a square denominator. At each point of codimension
one on \(H\), the integral lattice has dual quotient of length
\(\ell(\cO_{H,P}/a\cO_{H,P})\) for the resulting integral
coefficient. Finite-length d\'evissage computes rank parity
by this length. Adding a square divisor makes no change modulo
two. This proof allows \(H\) singular and uses its Gorenstein
duality, since it is Cartier in \(A\). Diagonalizing accounts
for every cochain. The global adjunction generator on \(H\)
is essential in this argument.

\labelled{A degree on the blowup}
Denote the blowup by \(\widetilde X\) and the inclusion of the
exceptional divisor by \(i\). For a two-cycle \(Z\) on \(\Spec A\)
take its strict transform termwise and put
\[
          \mu(Z)=\deg\big(c_1(\cO_Q(1))\cap
                       i^![\widetilde Z]\big)\pmod2 .
\]
For an integral term this is its multiplicity modulo two.
Indeed the strict transform is the blowup of the closed point
on that term. Intersection with the exceptional divisor gives
the projectivized tangent cone with its scheme multiplicities.
Its degree is the Hilbert--Samuel multiplicity, by the Hilbert
polynomial of the associated graded ring.

For \(Z=\operatorname{div}_H(a)\), compare \(\widetilde Z\)
with the principal divisor of \(a\) on \(\widetilde H\).
Their difference is a sum of surfaces on \(Q\). The principal
divisor contributes zero by compatibility of Cartier Gysin
with rational equivalence \cite[Tags 02T7 and 02TK]{SP}.
A vertical surface \(B\subset Q\) contributes
\(-\deg_{\cO_Q(1)} B\) by self-intersection. Every surface on
\(Q\) has even degree. Indeed a tangent hyperplane section at
a rational point is an integral quadric cone with complement
\(\mathbb A^3_L\). Divisor localization shows that its class
generates \(\operatorname{CH}_2(Q)\), and its degree is two.
Thus \(\mu\) kills the required principal divisors. Combining
the two computations gives the assertion about boundaries.

Finally \(W^2_{\perf}(A)=0\), since alternating spaces over a
local ring with a free value line are hyperbolic. In dimension
four the coherent edge isomorphism identifies \(W^2_{\coh}(A)\)
with the degree-two cohomology of the point complex. Hence an
odd value cannot come from a perfect class.
\end{proof}

\par\Needspace{9\baselineskip}
\section{A pencil with exactly one lifting member}\label{pencil}
Fix any odd prime \(p\). Take the DVR \(V=\mathbb Z[r]_{(p)}\),
with residue field \(k=\mathbb F_p(r)\). Put
\[
  R=\big(V[t,u,v,a,b,c,d,e]/(p-u^2-v^3)\big)_
                             {(t,u,v,a,b,c,d,e)}.
\]
The ambient local ring has dimension nine. The relation has
linear term \(p\), so \(R\) is regular local of dimension eight,
ramified of mixed characteristic \((0,p)\). On the locus \(u=v=0\)
we have a local polynomial space in \(t,a,b,c,d,e\) over \(k\).
Use the free \(t\)-coordinate throughout. For the other five
coordinates the letters \(a,\dots,e\) in spans stand for their
coordinate vectors. Define three regular threefolds \(S_i\)
and fourfolds \(W_i\) by
\[
\begin{array}{c|ll|l}
 i&S_i\text{ in the five coordinates}&
 W_i\text{ in the five coordinates}&S_i\text{ in } W_i\\ \hline
 1&\langle a,d\rangle&\langle a,b,d\rangle& b=0\\
 2&\langle c,e\rangle&\langle a,c,e\rangle& a=0\\
 3&\langle b,d+e\rangle&\langle b,c,d+e\rangle& c=0
\end{array}
\]
Here a span denotes a linear subspace. On \(W_i\) use the
one-dimensional form of coefficient \(b,a,c\), respectively,
in a free adjunction basis. Write \(w\) for their sum as a
four-cochain on \(X\) and set \(z=\partial w\).
Each coefficient has a simple zero at \(S_i\) and is a unit
at every other divisor. Hence \(z\) has just the three indicated
terms, all of odd rank. This convention fixes all orientations
without requiring a separate sign for each inclusion.

Put
\[
\begin{split}
 Q_2&=ae+cd+b(d-e)+ac,\\
 G_3&=abc+ade+be(e-d)+cd(d-e),\\
 Y_{[\lambda:\mu]}&=V(u,v,\lambda Q_2+\mu G_3),
                  \qquad [\lambda:\mu]\in\PP^1(k).
\end{split}                                                    \tag{Pen}
\]
The last equation is taken modulo \(u,v\). Both polynomials
vanish on every \(S_i\). Each triple is regular since its
third equation is nonzero in the domain \(R/(u,v)\).
On each \(Y\) the three terms constitute a coherent cycle
by injectivity of its point complex into the one on \(X\).

\begin{prop}[Failure of generic perfect lifting]\label{pencilth}
Every member of \textup{(Pen)} is admissible. On the punctured
member the degree-two class of \(z\) has a perfect lift
if and only if \(\lambda=0\). In particular the obstruction
can occur on an excellent ring for a cycle already zero
in \(\HH^5(R)\).
\end{prop}

\begin{proof}
The three supports meet on the \(t\)-axis, whose generic point
is the height-seven prime
\(\mathfrak q=(u,v,a,b,c,d,e)\).
First let \(\lambda\ne0\). The Hessian of \(Q_2\) in the
displayed order of the five coordinates has determinant \(-2\).
The gradient of the third equation is an invertible matrix
over the local ring times the column of those five coordinates.
Indeed its linear part is the invertible Hessian multiplied
by \(\lambda\), and the remaining matrix entries can be taken
in the maximal ideal. This proves regularity outside the axis
also after completion.

At \(\mathfrak q\) the local ring of \(Y\) has dimension four
and associated graded ring \(k(t)[a,b,c,d,e]/(Q_2)\).
The localizations of all three \(S_i\) are regular surfaces
of multiplicity one. The projective tangent quadric contains
their lines. Thus Proposition~\ref{oddtest} gives
\[
                   \nu_{\cO_{Y,\mathfrak q}}(z)=1+1+1=1
                   \quad\text{in }\mathbb Z/2.
\]
Restriction to this local ring precludes a perfect lift on
the punctured member.

For \(\lambda=0\) each \(W_i\) lies in \(Y\) by direct
substitution. Transitivity of the coefficient lines identifies
\(w\) with a degree-one cochain on this member. Its boundary
is \(z\), so the zero perfect class suffices.

\labelled{Checking the formal locus for the cubic}
The projective singular
locus of \(G_3\) is finite over an algebraic closure.
On \(a=1\), differentiation in \(b,c\) gives
\(c=e(d-e)\), \(b=-d(d-e)\). Substituting in \(G_3=0\)
and in the derivative in \(a\) gives
\[
            de(1+(d-e)^2)=de(1-(d-e)^2)=0 .
\]
Thus \(de=0\). With \(e=0\) the derivative in \(e\) gives
\(d(1+d^2)=0\), and with \(d=0\) the derivative in \(d\)
gives \(e(1+e^2)=0\).
On \(a=0\) the derivatives in \(b,c\) force \(d=e\).
The remaining conditions include \(bc+d^2=0\) and
\(d(c-b)=0\), which give finitely many projective points.
This computation includes characteristic three, since the
equation itself was used. The affine cone over this finite
set, times the \(t\)-axis, has dimension at most two. Its
completion has the same dimension, and all completed singular
points contract into this set by the derivative test.
\end{proof}

\labelled{Varying the entire triple}
This obstruction persists on an open set of the jets of
\emph{all three} equations through the fixed union.
In \(R_{\mathfrak q}\) their linear parts lie in the span of
\(u,v\), since the three two-planes span the other five
directions. On the open where their rank is two, use row
operations to choose two parameters and cancel the linear
part of the third. In the regular quotient by the first two
the quadratic initial term of the third lies in a polynomial
ring on five variables. On a fixed minor chart it is
computed by row reduction modulo \(\mathfrak q^3\), followed
by setting \(u,v\) equal to zero in degree two. Its Hessian
being invertible is open, and the triple \(u,v,Q_2\)
shows nonemptiness. This assertion about coefficient parameters
uses lists containing the three displayed equations, with
independent coefficients. At every such jet the same three
regular surfaces still have multiplicity one, so the parity
test again excludes a lift. Higher-order changes preserving
these jets cannot fix the problem.

\labelled{What the example rules out}
A general choice of three equations through a given cycle
cannot be justified solely by regularity away from the
support and the small size of the completed singular locus.
Here the bad members even have completed singular locus of
dimension one. The successful member was selected by imposing
the fourfolds of a primitive. The proof in \S\ref{end} allows the support to change before choosing the equations.

\clearpage\markright{References}
\pdfbookmark[0]{References}{refs}
\begingroup\normalsize
\renewcommand{\refname}{\large\color{ink}References}

\endgroup
\end{document}